\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=2.4cm,top=2.1cm,bottom=2.1cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,enumitem,xcolor,multicol}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\hypersetup{pdftitle={Exact Longest Increasing Subsequence under Point Assignments in O-tilde(n\textasciicircum(1/3)) Time, and a Lower Bound},pdfkeywords={longest increasing subsequence, LIS, dynamic data structures, online matrix-vector conjecture, conditional lower bounds, Lean 4},pdfauthor={Joshua Andersson}}
\usepackage[nameinlink,capitalise]{cleveref}
\newcommand{\tO}{\widetilde{O}}
\newcommand{\LIS}{\operatorname{LIS}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Lg}{L}              
\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/lemma/before}{\par\addpenalty{-300}}
\AddToHook{env/theorem/before}{\par\addpenalty{-300}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\crefname{enumi}{part}{parts}
\Crefname{enumi}{Part}{Parts}
\newcommand{\ol}[1]{\overline{#1}}                 
\newcommand{\lgg}{\ell}                            
\newcommand{\val}{\operatorname{val}}              
\newcommand{\valo}{\operatorname{val}^{0}}         
\newcommand{\free}{\operatorname{free}}
\newcommand{\op}[1]{\textnormal{\textsc{#1}}}      
\newcommand{\Screen}{\op{Screen}}
\newcommand{\Ends}{\op{Ends}}
\newcommand{\Gains}{\op{Gains}}
\newcommand{\Paths}{\op{Paths}}
\newcommand{\Test}{\op{Test}}

\newenvironment{procedure}[1]{\par\medskip\noindent\begin{minipage}{\linewidth}\hrule height0.6pt\smallskip
  \noindent #1\par\smallskip\hrule\smallskip\small\begin{enumerate}[label=\footnotesize\arabic*,leftmargin=2.1em,itemsep=1.5pt,topsep=0pt,parsep=0pt]}
  {\end{enumerate}\smallskip\hrule height0.6pt\end{minipage}\par\medskip}
\newcommand{\pl}[2]{\item\hspace*{#1em}\parbox[t]{\dimexpr\linewidth-#1em\relax}{\raggedright #2\strut}}
\newcommand{\ch}{\operatorname{ch}}                 
\newcommand{\Pts}{\mathcal{P}}                      
\newcommand{\Keys}{\mathcal{K}}                     
\newcommand{\cs}{c^{*}}                             
\newcommand{\js}{j^{*}}
\newcommand{\ks}{k^{*}}
\newcommand{\fo}{\hat f}                            
\newcommand{\Gm}{\Gamma}
\newcommand{\up}{^{+}}                              
\newcommand{\dn}{^{-}}                              
\newcommand{\Build}{\op{Build}}
\newcommand{\Probe}{\op{Probe}}
\newcommand{\External}{\op{External}}
\newcommand{\Local}{\op{Local}}
\newcommand{\polylog}{\log^{O(1)}}
\makeatletter
\newcommand{\paperpart}[1]{\par
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<15\baselineskip
    \clearpage
  \else
    \addpenalty{-300}\vspace{5ex plus 1ex minus .5ex}%
  \fi
  \refstepcounter{part}\def\@currentlabelname{#1}%
  {\centering\Large\bfseries Part~\thepart.\enspace #1\par}\nopagebreak\vspace{1ex}\addcontentsline{toc}{part}{\texorpdfstring{Part~\thepart.\enspace #1}{Part \thepart. #1}}\@afterheading}
\makeatother
\crefname{part}{Part}{Parts}

\crefname{appendix}{Appendix}{Appendices}
\AtBeginDocument{\abovedisplayskip=8pt plus 2pt minus 4pt \belowdisplayskip=\abovedisplayskip}
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{2ex \@plus .5ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother
\title{Exact Longest Increasing Subsequence under Point Assignments\\ in $\tO(n^{1/3})$ Time, and a Lower Bound}
\author{Joshua Andersson\\
\normalsize Master's student, Chalmers University of Technology, Gothenburg, Sweden\\
\normalsize ORCID: \href{https://orcid.org/0009-0001-6927-7740}{0009-0001-6927-7740}}
\date{December 2026}
\let\oldthebibliography\thebibliography
\renewcommand\thebibliography[1]{\oldthebibliography{#1}%
  \setlength{\itemsep}{0pt plus 1pt}\setlength{\parsep}{0pt}%
  \setlength{\rightskip}{0pt plus .75em}}
\makeatletter
\renewcommand\l@section[2]{\@dottedtocline{1}{0em}{1.6em}{#1}{#2}}
\renewcommand\l@part[2]{\par\addvspace{3pt}{\bfseries\@dottedtocline{0}{0em}{0em}{#1}{#2}}}
\newcommand\shortcontents{\par\medskip{\footnotesize\setlength{\columnsep}{2.2em}\setlength{\premulticols}{20\baselineskip}\begin{multicols}{2}[{{\normalsize\noindent\textbf{Contents}}}]\@starttoc{toc}\end{multicols}}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We maintain the exact length of a longest increasing subsequence (LIS, strictly increasing) of an array of $n$ integers. Given a polynomial bound on the absolute values in advance, our Monte Carlo algorithm samples antichains and reports the LIS length of the whole array in $\tO(n^{1/3})$ time per point assignment.
For fixed $B\ge1$ and up to $n^B$ assignments chosen from prior reports alone, with probability at least $1-n^{-B}$ all reports are correct and every assignment meets this bound.

Suppose one uniform randomised word RAM serves all $n\ge1$ with $\Theta(\log(n+1))$-bit words and a fixed polynomial address bound on every run. One word can address any array position (see \cref{gl:section} for word widths and simulation).
Fix $a\ge0$, a polynomial $P$, $c>0$ and $\eta(n)\ge0$ tending to zero.
For every initial array of one-word integers and every stream of $t\ge0$ point assignments, both fixed before randomisation, the RAM must report whole-array LIS parity online after each assignment with error $\le1/3$ per report.
If expected total time including setup and reports is at most $P(n)+ct\,n^{a+\eta(n)}$, the online Boolean matrix--vector multiplication (OMv) conjecture on uniform RAMs with logarithmic word width implies $a\ge1/5$.

For subarrays (range LIS) our deterministic worst-case times are $n^{1-a+o(1)}$ per assignment and $n^{a+o(1)}$ per query, $0\le a\le1$. We group pairs of range ends into rectangles and certify on which of them the recent changes shift the LIS length by a constant. If a bound $n$ on the number of list places is known in advance, both exponents for assignments also hold for every single insertion and deletion.
Before this paper and its companion, the best exponents were $1/2$ for the whole array (Akiba, deterministic) and $2/3$ for ranges at equal times (Entropy World, randomised).

Hidden factors are huge. Lean~4 proofs cover counted programs for assignments (a variant for the whole array) and the lower-bound reduction for declared costs. AI systems directed by the author produced results, proofs and formalisation. No human has reviewed them.
\end{abstract}
\section{Introduction}\label{sec:intro}
An \emph{assignment} $A[x]:=y$ sets one entry of an integer array $A[1..n]$. Values may repeat. Positions may be empty at the start and are then ignored. We want the exact length $\LIS$ of a longest \emph{strictly} increasing subsequence.
\begin{itemize}[nosep]
\item \emph{The whole array} (\cref{part:whole,part:lower}). Report $\LIS(A[1..n])$ after every assignment.
\item \emph{Ranges} (\cref{part:ranges}). A \emph{query} $(l,r)$ with $1\le l\le r\le n$ asks for $\LIS(A[l..r])$.
\end{itemize}
Querying $(1,n)$ solves the first problem. In \cref{tab:history} the upper bounds use the word RAM of \cref{sec:prelim}. We call~\cite{Andersson26} the \emph{first paper} and~\cite{AnderssonBelow26} the \emph{companion paper}.

\begin{table}[!tb]\centering
\small\setlength{\tabcolsep}{3pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}\toprule
\emph{Whole array} & \multicolumn{2}{l}{Assignment with report} & Guarantee\\\midrule
recompute & \multicolumn{2}{l}{$O(n\log n)$} & deterministic\\
Kociumaka, Seddighin~\cite{KS21} & \multicolumn{2}{l}{$\tO(n^{2/3})$} & randomised\\
Akiba~\cite{Akiba26dynamic} & \multicolumn{2}{l}{$O(\sqrt n\log^2n)$} & deterministic, worst-case\\
\textbf{\cref{thm:cube}} & \multicolumn{2}{l}{$\tO(n^{1/3})$} & randomised, worst-case w.h.p.\\\midrule
\textbf{\cref{gl:thm}}, OMv bound & \multicolumn{2}{l}{$\alpha\ge1/5$ in $P(n)+t\,n^{\alpha+o(1)}$} & expected total, all lengths\\\midrule[0.8pt]
\emph{Ranges} & Assignment & Query & Guarantee\\\midrule
array only & $O(1)$ & $\tO(n)$ & deterministic\\
rebuilt static index~\cite{Tiskin,KS21} & $\tO(n)$ & $\polylog n$ & deterministic\\
first paper~\cite{Andersson26}, $3/4\le\alpha\le1$ & $\tO(n^{\alpha})$ & $\tO(n^{3(1-\alpha)})$ & randomised, exp.\ amortised\\
Entropy World~\cite{EntropyWorld26} & $O(n^{2/3}\log^{16}n)$ & $O(n^{2/3}\log^{16}n)$ & randomised, amortised\\
\textbf{\cref{cor:line}}, $0\le\alpha\le1$ & $n^{\alpha+o(1)}$ & $n^{1-\alpha+o(1)}$ & deterministic, worst-case\\
companion~\cite{AnderssonBelow26}, $0<\alpha<1$ & $n^{\alpha}$ & $n^{\beta(\alpha)+\eps}$ & randomised, amortised\\\midrule
OMv bound~\cite{Andersson26} & $n^{\alpha}$ & $n^{b}$ & $2\alpha+b\ge1$, $\alpha+2b\ge1$\\\bottomrule
\end{tabular*}
\caption{Exact LIS under point assignments. $\tO$ hides powers of $\log n$ for polynomially bounded values.
In \cref{thm:cube} the value bound is known in advance. With high probability (w.h.p.) all reports are right and every assignment meets its time bound. Space may grow with the stream (\cref{thm:space} gives a variant).
For ranges, amortisation concerns assignments alone. All query bounds are worst-case.
The $a$ of \cref{cor:line} is $1-\alpha$. The companion paper has $\beta(\alpha)=\max\{1-2\alpha,(1-\alpha)/2\}$, for any fixed $\eps>0$.
In~\cite{Andersson26,EntropyWorld26,AnderssonBelow26} all answers are right w.h.p. As in \cref{thm:cube}, the horizon is polynomial and fixed in advance, and the adversary sees only answers.
Both lower bounds assume OMv and polynomial setup.
In \cref{gl:thm} one uniform randomised word RAM (\cref{sec:lower-intro}) reports whole-array LIS parity online after each assignment. For every fixed initial array and stream of $t$ assignments, the error is $\le1/3$ per report. The expected total counts setup once and all reports. The polynomial $P$, hidden constant and $o(1)$ are uniform in $t$. For fixed horizons see \cref{gl:horizon}.
The range bound compares amortised assignments and worst-case queries
for a polynomial horizon chosen in advance to cover the reduction's streams.
The bound need not hold for every shorter horizon. For randomised structures
we use it only when the time bounds hold on every draw and all answers are
correct together with high probability.
No human has reviewed the proofs and the formalisation of the bold rows or the companion paper yet (\cref{sec:formal}).}\label{tab:history}
\end{table}

\subsection{Result for the whole array}\label{sec:whole}

\begin{theorem}[Whole array]\label{thm:cube}
There is a constant $C$ such that for every $B\ge1$ the following holds, where the constants in $O(\cdot)$ depend on $B$ only. Let $n\ge2$ and $U\ge1$. There is a randomised structure for arrays of $n$ positions in which all values, those at the start and those that are assigned later, have absolute value at most $U$. The number $U$ is known in advance. Every assignment brings an integer; positions may be empty at the start, but no assignment empties one. The structure draws $O(\log^2n)$ random
bits once, in preprocessing. Consider any initial array, any adversary that chooses every assignment from the lengths reported so far, and any number $t\le n^B$ of assignments. With probability at least $1-n^{-B}$ all of the following hold.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{cube:right} After each of the $t$ assignments the structure reports $\LIS(A[1..n])$.
\item\label{cube:prep} Preprocessing takes $O(n\log^C(n+U))$ time.
\item\label{cube:time} Every single assignment, with its report, takes $O(n^{1/3}\log^C(n+U))$ time.
\end{enumerate}
\end{theorem}

If $U$ is polynomial in $n$, then for every $\eps>0$ these bounds are $O(n^{1/3+\eps})$ for an assignment and $O(n^{1+\eps})$ for preprocessing. \Cref{sec:background} says what is known about $C$. In \cref{part:whole} we write $\tO$ for factors polylogarithmic in $n+U$, and do not count logarithms.

\paragraph{What the theorem needs, and what it does not give.}
\begin{itemize}[nosep]
\item \emph{No ranges.} The structure cannot be asked for a subarray.
\item \emph{The values must have a bound that is known in advance.} The searches run over a range computed from $U$.
\item \emph{Fixed positions.} No assignment empties a position, and nothing is inserted or deleted. \Cref{sec:indel} adds this: to empty a position has the same bound as every single assignment (\cref{cor:empty}), and insertions and deletions have the same exponents, too: amortised with a simple array with gaps (\cref{cor:indel,cor:growth}), and for every single one with a longer array (\cref{lem:sweeps}), if a bound for the number of places is known in advance (\cref{cor:single}). For the whole array $n^B$ then limits the number of all operations.
\item \emph{It is Monte Carlo, for the lengths and for the time.} With probability at most $n^{-B}$ a reported length may be wrong, without a sign of it, and we claim nothing about the time. So the theorem gives no bound for the expected time.
\item \emph{The number of assignments is limited in advance.} The bound $n^B$ enters the number of random bits. The adversary sees the lengths, but not the running times or the random bits.
\item \emph{Space.} The structure of the theorem may need more and more space the longer it runs. A variant with the same bounds needs only $n\polylog(n+U)$ words (\cref{thm:space}).
\item \emph{No practical claim.} The theorem is about growth, and the constants in the formal proof are huge (\cref{sec:background,app:formal}).
\end{itemize}

\subsection{Lower bounds for the whole array}\label{sec:lower-intro}
For online Boolean matrix--vector multiplication (OMv), read $M\in\{0,1\}^{d\times d}$, then $d$ vectors $v\in\{0,1\}^d$. Output each $Mv$ (OR and AND) before reading the next.
Henzinger et al.~\cite[Conjecture~1.1]{HKNS15} conjecture that no randomised algorithm gets all products right with probability $\ge2/3$ per input in $O(d^{3-\delta})$ worst-case total time including setup, for any fixed $\delta>0$.

For each row, one array entry selects a line of columns. The LIS length is a known target, reduced by one if the row and $v$ share a one there (\cref{gl:score}). So parity suffices.

We use OMv on uniform RAMs with $\Theta(\log(d+1))$-bit words.
For these lower bounds it suffices to consider initially full arrays. Initial and assigned values are one-word integers and may repeat.

\paragraph{Streams of every length.}
One uniform randomised word RAM with $\Theta(\log(n+1))$-bit words serves all $n\ge1$. A fixed polynomial in $n$ bounds addresses on every run. One word can address any array position (see \cref{gl:section} for word widths and simulation).
Fix $a\ge0$, a polynomial $P$, $c>0$ and $\eta(n)\ge0$ tending to zero.
For every initial array and stream of $t\ge0$ assignments, both fixed before randomisation, the RAM must report whole-array LIS parity online after each assignment with error $\le1/3$ per report.
If expected total time including setup and reports is at most $P(n)+ct\,n^{a+\eta(n)}$, OMv implies $a\ge1/5$, also for exact lengths (\cref{gl:thm}).

\Cref{gl:threshold} gives the same bound for $[\LIS\ge K]$ if the guarantees hold for every $K\in[1,n]$ given at setup whenever $\LIS\in\{K-1,K\}$ initially and after each assignment.

\Cref{gl:paid} drops the threshold promise. In the model of \cref{gl:thm}, assignments are silent and paid queries report whole-array parity online.
Fix $b\ge0$. Require error $\le1/3$ per query and expected total time $\le P(n)+cn^{\eta(n)}(tn^a+qn^b)$ for every fixed initial array and interleaving of $t$ assignments and $q$ queries. OMv implies $a\ge1/5$ or $2a+b\ge1$.

\begin{remark}[A fixed horizon]\label{gl:horizon}
Assume the OMv conjecture. Fix $B>4/5$ and $a\ge0$.
Suppose one uniform randomised word RAM in the model of \cref{gl:thm} meets
the following requirements for all large $N$. It computes any horizon parameter
from $N$ during setup. Consider any initial array of length $N$ and any stream
of $t\le N^B$ assignments, both fixed before any random bits are drawn.
The task is to report whole-array LIS parity online after each assignment.
For each assignment the probability of reporting a wrong bit is at most $1/3$.
With probability at least $23/24$ the RAM finishes setup, all $t$ assignments and
all $t$ reports in $\tO(N)+tN^{a+o(1)}$ total time, uniformly over these inputs.
A missing report counts as failure to finish. Then $a\ge1/5$, even for values in $[1,N]$.
This covers the guarantees of \cref{thm:cube,thm:space} on such a RAM with $B=1$
and $U=N$, using the low bit of each length. See \cref{gl:restart} for the proof.
\end{remark}

This comparison needs no expected time bound. At $B=1$, $U=N$, a gap remains between the conditional exponent bound $1/5$ and our upper bound $1/3$. Equality at $1/5$ is open.

\paragraph{Cell probes.}
\Cref{gl:probes} holds unconditionally even for online parity with free setup, $O(\log n)$-bit cells and addresses, all persistent state in cells and error $\le1/3$ per answer per fixed stream.
For all large $n$ and all $m\ge n$, some fixed input forces $\Omega(m\log n/\log\log n)$ expected probes in total over $3m$ assignments, counting automatic reports or one query on $[1,n]$ after each assignment.

\subsection{Results for ranges}\label{sec:intro-ranges}
An assignment in our deterministic structures may also empty a position. \Cref{sec:indel} extends this to the randomised structure and gives insertions and deletions for both problems.
Two simple solutions mark the ends of the possible trade-off. One stores only the array and computes every answer from scratch in $O(n\log n)$ time. The other rebuilds a static range-LIS index after every assignment~\cite{Tiskin,KS21}. Our structure for ranges covers the line between them.

\begin{theorem}[Ranges]\label{cor:line}
Let $\eps>0$. For all $n\ge1$ and all $0\le a\le1$ there is a deterministic structure for an array of $n$ positions in which every query takes $O((n+1)^{a+\eps})$ time and every assignment $O((n+1)^{1-a+\eps})$ time.
Preprocessing time and space are $O((n+1)^{1+\eps})$. The constants depend on $\eps$ only. For $a=1/2$ both operations take $O((n+1)^{1/2+\eps})$ time.
\end{theorem}

We prove two more precise theorems. In both, an index of the present array is built for every $E$ assignments. \Cref{thm:main} builds it at once, so its assignments are amortised. \Cref{thm:worst} spreads the work over the next $E$ assignments. This bounds every single one. Let
\[ \Lg=\lfloor\log_2(n+2)\rfloor+1\qquad\text{and}\qquad\lgg=\lfloor\log_2(\Lg+2)\rfloor+1 . \]
So $\Lg$ is about $\log n$ and $\lgg$ about $\log\log n$.

\begin{theorem}[Ranges, precise form]\label{thm:main}
There is a constant $c$ such that the following holds with $\Phi=2^{\,c\lfloor\sqrt{\Lg\,\lgg}\rfloor}$. For all $n\ge1$ and $E\ge1$ there is a deterministic structure for an array of $n$ positions with the following properties.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{main:query} After any $t\ge0$ assignments every query is answered exactly, in at most $(1+e)\Phi$ time. Here $e<E$ is the number of different positions that were assigned by the last $t\bmod E$ assignments.
\item\label{main:assign} For every $t$, the first $t$ assignments take at most $t\,(\lfloor n/E\rfloor+1)\Phi$ time in total. A single one takes at most $(n+1)\Phi$ time.
\item\label{main:prep} Preprocessing takes at most $(n+1)\Phi$ time, and the space is at most $(n+E+1)\Phi$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Ranges, worst-case assignments]\label{thm:worst}
There is a constant $c$, with $\Phi$ as in \cref{thm:main}, such that for all $n\ge1$ and $E\ge1$ there is a deterministic structure for an array of $n$ positions with the following properties.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{worst:query} After any $t\ge0$ assignments every query is answered exactly, in at most $(1+e)\Phi$ time. Here $e$ is the number of different positions that were assigned by the last $E+(t\bmod E)$ assignments, or by all $t$ assignments if $t<E$. So $e<2E$.
\item\label{worst:assign} Every single assignment takes at most $(\lfloor n/E\rfloor+1)\Phi$ time.
\item\label{worst:prep} Preprocessing takes at most $(n+1)\Phi$ time, and the space is at most $(n+E+1)\Phi$.
\end{enumerate}
\end{theorem}

The term $E$ in the space is needed only for a log of $E$ assignments in \cref{thm:worst}. For \cref{thm:main} our structure uses at most $(n+1)\Phi$ space.
Since $\sqrt{\Lg\,\lgg}=o(\log n)$, we have $\Phi=n^{o(1)}$. With $E=\lceil(n+1)^{a}\rceil$ \cref{thm:worst} gives \cref{cor:line}.

The factor $\Phi$ is larger than every power of $\log n$. In the formal proof $c=153$. With this constant $\Phi$ exceeds $n$ itself, unless $n$ has more than about $440{,}000$ binary digits. So we make no claim about practical running times.

\paragraph{Comparison.}
Like the first paper, Entropy World~\cite{EntropyWorld26} samples positions for long answers. It gives exponent $2/3$ for both operations with a polylogarithmic factor and states no trade-off. Our deterministic structure treats all lengths alike and gives exponent $1/2$ for equal times, with the larger factor $\Phi$.

\paragraph{The companion paper.}
At assignment exponent $\alpha=1-a$, \cref{cor:line} gives query exponent $1-\alpha$ deterministically, with worst-case times.
For every fixed $0<\alpha<1$ and $\eps>0$, the companion paper~\cite{AnderssonBelow26} gives $O(n^\alpha)$ amortised time per assignment, after $O(n^{1+\eps})$ time for preprocessing, and $O(n^{\beta(\alpha)+\eps})$ worst-case time per query, where
\[
  \beta(\alpha)=\max\{1-2\alpha,(1-\alpha)/2\}<1-\alpha .
\]
At $\alpha=1/3$ an assignment takes $O(n^{1/3})$ and a query $O(n^{1/3+\eps})$ time. So with the query $(1,n)$ after each assignment it also reports the length for the whole array in $O(n^{1/3+\eps})$ amortised time. \Cref{thm:cube} loses only powers of $\log n$ (for polynomially bounded values) and, with high probability, bounds every single assignment with its report.
The companion structure is Monte Carlo. For any fixed $B\ge1$ all answers in up to $n^B$ operations are correct with probability at least $1-n^{-B}$ against an adversary seeing only answers. All time bounds and the $O(n^{1+\eps})$ bounds on preprocessing and space hold for every draw. Nothing here depends on that paper.

\paragraph{Lower bounds for ranges.}
Under OMv, the first paper~\cite{Andersson26} shows that polynomial preprocessing, amortised assignment time $n^\alpha$ and worst-case query time $n^b$ for arbitrary subarrays require
\[
   2\alpha+b\ge1 \quad\text{and}\quad \alpha+2b\ge1
   \qquad\Longleftrightarrow\qquad b\ge\beta(\alpha).
\]
On the curve the first inequality is tight for $\alpha\le1/3$, the second for $\alpha\ge1/3$ and both at $(1/3,1/3)$.
The companion paper meets this conditional bound up to $n^\eps$ in the time for a query for every fixed $0<\alpha<1$. This compares exponents for a polynomial horizon chosen in advance to cover the reduction's streams.
The bound need not hold for every shorter horizon. For randomised structures
we use it only when the time bounds hold on every draw and all answers are
correct together with high probability.
The deterministic line of \cref{cor:line} meets the curve only at $\alpha=0,1$, up to $n^{o(1)}$.

Under OMv, Gawrychowski and Janczewski~\cite[Theorem~9]{GJ21lower} earlier excluded $O(n^{1/3-\eps})$ amortised time for insertions, deletions and range queries together, for any fixed $\eps>0$. Both reductions use varying intervals and give no such bound for the whole array alone.

\subsection{Two problems, two methods}\label{sec:two}

For the whole array there is one left end. Everything to the left of a position can be summed up in one function, the \emph{profile}: its value at $z$ is the largest length with values at most $z$. We store the values where it grows. An assignment removes the old point, if present, and inserts a new one. Each step moves, adds or removes at most one stored value. For range queries every left end has its own profile, and this method does not apply as it stands. Conversely, an assignment followed by the query $(1,n)$ in our deterministic structure costs $n^{1/2+o(1)}$ with the best choice of $a$ in \cref{cor:line}. The two algorithms share the Monge property, a few lemmas about maxima and search trees that rest on them (\cref{sec:prelim}).

\subsection{The idea for the whole array}\label{sec:cube-idea}
Draw every non-empty position $h$ as a \emph{point} $(h,A[h])$. An increasing subsequence is a \emph{chain} of points that goes up and to the right.

\paragraph{Blocks and profiles.} Cut the positions into blocks of $M$ positions, with $M\approx n^{2/3}$. Let $f_k(z)$ be the largest length of a chain in the first $k$ blocks with all values at most $z$. We call $f_k$ the \emph{profile} at boundary $k$. The answer is the last profile at the largest value. A block turns the profile before it into the one behind it:
\[
 f_k(z)=\max_{x\le z}\bigl(f_{k-1}(x)+T_k(x,z)\bigr),
\]
where $T_k(x,z)$ is the longest chain in block $k$ with values in $(x,z]$.

Let a point appear in block $k$. Then $f_k$ increases by $1$ on an interval of values, and stays the same elsewhere. This is again so at boundary $k+1$, with another interval, and so on (\cref{fig:chain}). The interval may become empty, and then nothing changes any more. A profile grows by at most $1$ from one value to the next, so we store the set of values where it grows, in a search tree. An
interval of change moves, adds or removes at most one element of this set.

So every block needs two operations. A \emph{local event} is a point that appears in the block or disappears. An \emph{external event} is a change of the incoming profile by $\pm1$ on an interval. Both have to return the interval on which the outgoing profile changes. An assignment has at most two local events, but up to $2n/M\approx2n^{1/3}$ external ones. If an external event takes polylogarithmic time and a local one $\tO(n^{1/3})$, then we are done.

\begin{figure}[!htb]\centering
\begin{tikzpicture}[>=stealth]
\draw[gray] (0.26,0)--(0.26,3.99); \node[above,font=\small] at (0.26,3.99) {$f_0$};
\draw[gray] (2.86,0)--(2.86,3.99); \node[above,font=\small] at (2.86,3.99) {$f_1$};
\draw[gray] (5.46,0)--(5.46,3.99); \node[above,font=\small] at (5.46,3.99) {$f_2$};
\draw[gray] (8.06,0)--(8.06,3.99); \node[above,font=\small] at (8.06,3.99) {$f_3$};
\draw[gray] (10.66,0)--(10.66,3.99); \node[above,font=\small] at (10.66,3.99) {$f_4$};
\draw[gray] (0.26,0)--(10.66,0); \node[rotate=90,font=\small] at (-0.09,1.995) {value};
\node[below,font=\small] at (1.56,-0.02) {block $1$};
\node[below,font=\small] at (4.16,-0.02) {block $2$};
\node[below,font=\small] at (6.76,-0.02) {block $3$};
\node[below,font=\small] at (9.36,-0.02) {block $4$};
\draw[gray!80] (0.52,0.38)--(3.64,1.14)--(5.2,1.33)--(5.72,2.09)--(6.24,2.66)--(8.32,3.04)--(9.88,3.61);
\fill[gray!70] (0.52,0.38) circle (1.3pt);
\fill[gray!70] (1.04,1.52) circle (1.3pt);
\fill[gray!70] (1.56,2.47) circle (1.3pt);
\fill[gray!70] (2.08,2.28) circle (1.3pt);
\fill[gray!70] (2.6,2.85) circle (1.3pt);
\fill[gray!70] (3.12,3.42) circle (1.3pt);
\fill[gray!70] (4.16,3.8) circle (1.3pt);
\fill[gray!70] (4.68,3.23) circle (1.3pt);
\fill[gray!70] (5.2,1.33) circle (1.3pt);
\fill[gray!70] (5.72,2.09) circle (1.3pt);
\fill[gray!70] (6.24,2.66) circle (1.3pt);
\fill[gray!70] (6.76,0.76) circle (1.3pt);
\fill[gray!70] (7.28,0.19) circle (1.3pt);
\fill[gray!70] (7.8,0.57) circle (1.3pt);
\fill[gray!70] (8.32,3.04) circle (1.3pt);
\fill[gray!70] (8.84,0.95) circle (1.3pt);
\fill[gray!70] (9.36,1.71) circle (1.3pt);
\fill[gray!70] (9.88,3.61) circle (1.3pt);
\fill[gray!70] (10.4,1.9) circle (1.3pt);
\node[draw,circle,inner sep=1.6pt,thick,fill=white] at (3.64,1.14) {}; \node[font=\small,anchor=north west] at (3.54,1.09) {new point};
\draw[line width=2.6pt] (5.46,1.074)--(5.46,2.156);
\draw[line width=2.6pt] (8.06,1.264)--(8.06,3.107);
\draw[line width=2.6pt] (10.66,2.974)--(10.66,3.867);
\draw[->,thick] (3.76,1.19)--(5.36,1.615);
\draw[->,thick] (5.56,1.615) to[bend left=12] (7.96,2.185);
\draw[->,thick] (8.16,2.185) to[bend left=12] (10.56,3.42);
\end{tikzpicture}
\caption{A point appears in block $2$. The thick bars are the values at which the profile increases by $1$. They form one interval at every boundary. The new point causes a local event in block $2$ and external events in blocks $3$ and $4$. The grey line is a longest chain after the event.}\label{fig:chain}
\end{figure}

\paragraph{Why external events could be cheap.} The function $T_k$ does not change in an external event, only the weights $f_{k-1}(x)$ do. The least and the greatest start $x$ of a best chain do not move down when $z$ moves up. So the values $z$ for which every best start lies in a given interval form an interval themselves, and its ends are found by binary search, if we can compute $f_k(z)$ and the least and the greatest best start for any single $z$. For this one can keep a search tree over
the starts whose nodes store at which $z$ the better start changes from the left half to the right half. An external event breaks this tree only at the two ends of the interval of change. The problem is the local event: one new point can change $T_k(x,z)$ for so many pairs that such a tree over the whole block would have to be repaired at about $M$ places.

\begin{figure}[t]\centering
\begin{tikzpicture}[>=stealth]
\fill[gray!12] (0,0.7) rectangle (8.4,4.1);
\draw[gray] (0,0)--(0,4.6) (8.4,0)--(8.4,4.6);
\draw[gray,dashed] (0,0.7)--(8.4,0.7) (0,4.1)--(8.4,4.1);
\node[right,font=\small] at (8.4,4.1) {$\beta$}; \node[right,font=\small] at (8.4,0.7) {$\alpha$};
\node[left,font=\small] at (0,0.9) {$x$}; \node[right,font=\small] at (8.4,3.7) {$z$};
\node[above,font=\small] at (0,4.6) {$f$}; \node[above,font=\small] at (8.4,4.6) {$\hat f$};
\draw[densely dotted] (8,1.4)--(6.4,1.8)--(5.6,2.8)--(3.6,3.2)--(1.6,3.8);
\draw[thick] (0,0.9)--(0.8,1.6)--(1.2,2.4)--(5.6,2.8)--(6.8,3)--(7.2,3.4)--(7.6,3.6)--(8.4,3.7);
\fill[gray!60] (0.4,0.6) circle (1.3pt);
\fill[gray!100] (0.8,1.6) circle (1.3pt);
\fill[gray!100] (1.2,2.4) circle (1.3pt);
\fill (1.6,3.8) circle (2pt); \node[font=\small,anchor=south west] at (1.58,3.8) {$p_5$};
\fill[gray!60] (2,1.2) circle (1.3pt);
\fill[gray!60] (2.4,2.2) circle (1.3pt);
\fill[gray!60] (2.8,4) circle (1.3pt);
\fill[gray!60] (3.2,0.2) circle (1.3pt);
\fill (3.6,3.2) circle (2pt); \node[font=\small,anchor=south west] at (3.58,3.2) {$p_4$};
\fill[gray!60] (4,0.4) circle (1.3pt);
\fill[gray!60] (4.4,0.8) circle (1.3pt);
\fill[gray!60] (4.8,2) circle (1.3pt);
\fill[gray!60] (5.2,1) circle (1.3pt);
\fill (5.6,2.8) circle (2pt); \node[font=\small,anchor=north west] at (5.58,2.8) {$p_3$};
\fill[gray!60] (6,4.2) circle (1.3pt);
\fill (6.4,1.8) circle (2pt); \node[font=\small,anchor=north west] at (6.38,1.8) {$p_2$};
\fill[gray!100] (6.8,3) circle (1.3pt);
\fill[gray!100] (7.2,3.4) circle (1.3pt);
\fill[gray!100] (7.6,3.6) circle (1.3pt);
\fill (8,1.4) circle (2pt); \node[font=\small,anchor=north west] at (7.98,1.4) {$p_1$};
\draw[<-] (1.04,1.94)--(1.3,1.55) node[below right,font=\small,inner sep=1pt] {first leg};
\draw[<-] (6.97,3.26)--(6.7,3.75) node[above,font=\small,inner sep=1pt] {second leg};
\end{tikzpicture}
\caption{One block and one window $(\alpha,\beta]$ of values. The big points are all points of the window that have rank $3$; they form an antichain. The line is a best chain from the start $x$ to the end $z$. It contains the pivot $p_3$, so its length is the sum of two legs, $3+3$ with $p_3$ in the first one. The window and the rank are chosen by hand to show the legs. The algorithm would drop this rank, because it has $5$ of only $16$ points (\cref{sec:cube-windows}).}\label{fig:window}
\end{figure}
\paragraph{Short and long chains.} Let $S\approx n^{1/3}$, so $M=S^2$. We cut the values into \emph{windows} in which the longest chain has length about $S$. If a best chain of a block is not longer than about $S$, it lies in one such window. One new point changes at most two of these windows, and we shall see that it breaks the search tree of a window at $O(S)$ places only. This is
affordable. Longer chains need higher windows, up to the whole block, and there the damage would be too large. Here we use the length of the chain.

\paragraph{Sampled antichains.} The sample is that of Kociumaka and Seddighin~\cite{KS21}. They draw random ranks and use that after few changes a longest subsequence still passes through the \emph{layers} of these ranks. They cut the sequence into parts between the layers. We use the points of a layer in another way, as pivots with scores to both sides, and we do so in windows of many lengths.

Take a window in which the best chain has length about $D\ge S$, and give each of its points a rank: the length of a longest chain in the window that ends there. Points of the same rank form an antichain; they go down and to the right. A chain with $\Omega(D)$ points meets $\Omega(D)$ of the $O(D)$ ranks. So one random rank hits the chain with constant
probability, and $O(\log n)$ random ranks miss it with a very small one. We keep only the points of the sampled ranks and call them \emph{pivots}. If a best chain contains a pivot $p$, then its length is
\[ \bigl(\text{best way from the left to }p\bigr)+\bigl(\text{best way from }p\text{ to the right end, up to the value }z\bigr), \]
and every pivot, also a wrong one, gives a true lower bound. So one best chain with a pivot is enough. For \emph{every} pair $x<z$ we need that $(x,z]$ lies in one of the lowest windows, which have no pivots, or in a higher one with a pivot for which this sum is $T_k(x,z)$. A window with $m$ points has about $D$ ranks, so a typical rank has $m/D$ points. We leave out the ranks with more. For all windows together these are $\tO(M/S)=\tO(S)$ pivots. A local event repairs a function for each of them, and an external event still goes through $O(\log^2n)$ search trees only.

The sampled ranks must stay good while the block changes. We build each block anew after about $S$ local events. Then at most $S$ points of a chain are new, and chains that are much longer than $S$ keep most of their old points.

\paragraph{What the random bits have to survive.} The ranks are chosen before the first assignment, and the adversary sees the answers. But as long as all answers are right, a brute-force program without random bits would have given the same ones. So we take the sequence of arrays that arises if all answers are right. It is fixed before the bits are drawn, and a union bound over
its arrays shows that with high probability the sampled ranks are good for all of them. By induction, on this event the true sequence of arrays is the one that occurs.

\paragraph{Local events.} Two problems remain. First, the scores of all pivots must be kept under the $S$ changes. For this we cut a window of length $D$ along $D/S$ staircases into strips in which chains have length $S$ only (\cref{sec:legs}). A change happens in one strip, where it costs $\tO(S)$, and passes through the later strips like an external event, once for each pivot. Second, we have to find the values $z$ where the outgoing profile
changes. It is an interval, but a binary search needs one of its elements to start from. We show that $\tO(S)$ candidates are enough (\cref{sec:search}).

\paragraph{Worst case.} Building a block takes $\tO(M)$ time, and this is paid by the last $\Omega(S)$ local events in it. To bound every single assignment, the next copy of a block is built in the background (\cref{sec:background}).

\subsection{The idea for ranges}\label{sec:idea}
This subsection can be read independently of the idea for the whole array.

\paragraph{Cutting by value.} We sort the elements by value and, for equal values, by decreasing position. Read in this order, an array is a sequence of \emph{positions}, and we think of a position as a height. A strictly increasing subsequence of the array is a sequence of elements whose heights increase in this order. A query
$(l,r)$ asks for the longest such sequence with heights in $(l-1,r]$.

Cut the sequence of heights into $k$ consecutive parts. Let $T_t(x,z)$ be the length of a longest increasing subsequence of the $t$-th part with heights in $(x,z]$. An increasing subsequence of the whole climbs from part to part. If we write down the height that it has reached at each cut, we get a \emph{path} $x=p_0\le p_1\le\dots\le p_k=z$, and the answer for $(x,z]$ is the largest value $\sum_tT_t(p_{t-1},p_t)$ of a path (\cref{fig:paths}).

\paragraph{A snapshot and a few edits.} We build an index for a fixed array, the \emph{snapshot}. It is a tree of large degree $K$ over the elements in the order above. A node of the tree stands for the elements below it. The \emph{score} of a node for a pair $(x,z)$ is the length of a longest increasing subsequence of its elements with heights in $(x,z]$. The index knows all scores of all nodes in the snapshot, through a static range-LIS index for each node. It also has, for each node, a small index that finds the best height at the cut between the node and the siblings that follow it.
An assignment changes nothing in this index. Instead, a query brings the $e$ positions that have been assigned since. Each of them gives at most two \emph{edits}: an old element leaves the tree, and a new one enters where its value belongs. After every $E$ assignments we take a new snapshot. So everything depends on one question: how can a query deal with these at most $2e$ edits in $(1+e)\,n^{o(1)}$ time?

\paragraph{Most differences are constant.} Take one node, and let $\Delta(x,z)$ be its present score minus its score in the snapshot. If $d$ edits are below the node, then $\Delta$ is a sum of $d$ functions, one for each edit, with values in $\{0,1\}$ or $\{0,-1\}$. The Monge property gives them a simple shape:
if such a function is not zero at $(x,z)$ and at $(x',z')$ with $x\le x'$ and $z\le z'$, then it is not zero on the whole rectangle between them. A \emph{box} is a set $[x_0,x_1]\times[z_0,z_1]$ of pairs with $x_0\le z_0$ and $x_1\le z_1$, and only the pairs with $x\le z$ count. Take a list of boxes in which no box begins before the end of the previous one, neither in $x$ nor in $z$ (\cref{fig:idea}, left). There $\Delta$ is constant on all but at most $2d$ boxes. Where it is constant, the snapshot answers
all questions about the box.

\begin{figure}[t]\centering
\begin{tikzpicture}[font=\footnotesize,line width=0.4pt,yscale=0.88]
\draw[->] (-0.1,0) -- (4.5,0) node[below left] {start};
\draw[->] (0,-0.1) -- (0,5.3) node[below right] {end};
\draw[dashed,black!60] (0,0) -- (4.3,4.3);
\draw[line width=0.8pt] (0.25,0.75) rectangle (0.75,1.35);
\draw[line width=0.8pt] (0.95,1.55) rectangle (1.35,2.0);
\draw[line width=0.8pt,fill=blue!10] (1.55,2.35) rectangle (2.95,3.75);
\draw[line width=0.8pt] (3.15,3.95) rectangle (3.45,4.35);
\draw[line width=0.8pt] (3.6,4.55) rectangle (4.05,4.95);
\fill[blue!65!black] (1.55,2.35) circle (1.9pt) (2.95,3.75) circle (1.9pt);
\fill (1.55,3.75) circle (1.5pt) (2.95,2.35) circle (1.5pt);
\node[left] at (1.55,2.35) {$(x_0,z_0)$};
\node[right,fill=white,inner sep=1.2pt] at (3.05,3.55) {$(x_1,z_1)$};
\node[above left,inner sep=2pt] at (1.6,3.75) {$(x_0,z_1)$};
\node[below right,inner sep=2pt] at (2.75,2.3) {$(x_1,z_0)$};
\begin{scope}[shift={(6.6,0)}]
\fill[blue!10] (0,0.7) -- (1.9,1.0) -- (3.8,2.2) -- (5.7,2.7) -- (7.6,3.5) -- (7.6,4.8) -- (5.7,4.0) -- (3.8,3.3) -- (1.9,2.3) -- (0,1.7) -- cycle;
\foreach \x/\l in {0/{cut $0$},1.9/{cut $1$},3.8/{cut $2$},5.7/{cut $3$},7.6/{cut $4$}} {
  \draw[dashed,black!60] (\x,0.2) -- (\x,5.1);
  \node[below] at (\x,0.2) {\l};}
\draw[blue!65!black,line width=1pt] (0,0.7) -- (1.9,1.0) -- (3.8,2.2) -- (5.7,2.7) -- (7.6,3.5);
\draw[blue!65!black,line width=1pt] (0,1.7) -- (1.9,2.3) -- (3.8,3.3) -- (5.7,4.0) -- (7.6,4.8);
\draw[black!75,line width=0.8pt,dash pattern=on 2.5pt off 1.5pt] (0,1.2) -- (1.9,1.35) -- (3.8,2.95) -- (5.7,3.2) -- (7.6,4.45);
\node[left] at (0,0.7) {$x_0$}; \node[left] at (0,1.7) {$x_1$}; \node[left] at (0,1.2) {$x$};
\node[right] at (7.6,3.5) {$z_0$}; \node[right] at (7.6,4.8) {$z_1$}; \node[right] at (7.6,4.45) {$z$};
\draw[line width=2.4pt] (3.8,2.2) -- (3.8,3.3) (5.7,2.7) -- (5.7,4.0);
\node[blue!65!black] at (1.0,2.3) {$p'$}; \node[blue!65!black] at (1.0,0.6) {$p$};
\node at (4.75,4.75) {child $3$}; \node at (0.95,4.75) {child $1$}; \node at (2.85,4.75) {child $2$}; \node at (6.65,4.75) {child $4$};
\end{scope}
\end{tikzpicture}
\caption{Left: an ordered list of boxes, and the corners of one box; here $(x_1,z_0)$ does not count, as $x_1>z_0$. Right, for a box with $x_1<z_0$: optimal paths $p\le p'$ for $(x_0,z_0)$ and $(x_1,z_1)$ through four children. Every pair $(x,z)$ of the box with $x\le z$ has an optimal path (dashed) between them. For the third child only the box of the starts and ends on the two thick segments matters.}\label{fig:idea}
\end{figure}

\paragraph{Certificates.} We have to find out where $\Delta$ is constant without computing it everywhere. Take a box $[x_0,x_1]\times[z_0,z_1]$. Let $p$ be an optimal path for the pair $(x_0,z_0)$ through the children of the node, and $p'$ one for the pair $(x_1,z_1)$, chosen such that $p$ is above $p'$ at no cut. For every pair $(x,z)$ of the box with $x\le z$, some optimal path lies between $p$ and $p'$ (\cref{fig:idea}, right). This path enters the $t$-th child at a height between $p_{t-1}$ and $p'_{t-1}$ and leaves it at a height between $p_t$ and $p'_t$. So for this child, only one small box matters.
Two optimal paths in the snapshot give a second small box in each child. Suppose that the difference of each child is constant on each of its two small boxes, where the two constants may differ. Then, as we shall show, $\Delta$ is constant on the large box, or it is at least monotone in $x$ and in $z$. So we also test whether $\Delta$ has the same value at the corners of the box. This is the \emph{certificate}: if all small boxes are constant and the corners agree, then $\Delta$ is constant on the large box.

Without a certificate the box is \emph{undecided}. Then a small box was left undecided by its child, or $\Delta$ is really not constant on the large box. The children have $d$ edits together. So if a child with $d'$ edits leaves at most $ud'$ boxes of a list undecided, for some number $u$, then one test at the node fails for at most $2ud+2d$ boxes of a list. From one level of the tree to the next, this bound grows by a constant factor. A
long list must not cost a path for each of its boxes. We first test one box that contains the whole list, and halve the list again and again where the test fails. In the end at most $4ud+4d$ boxes are undecided.

\paragraph{Finding the paths.} The certificate needs optimal paths in the present. To find the path for $(x,z)$, we go from cut to cut and want to know, for each height $s$ at the cut, the best score of the children so far from $x$ to $s$. This is a function of $s$ with up to $n$ jumps. But its difference to the same function in the snapshot has at most $2d$ jumps, so we carry only this difference. For a list of pairs in which neither $x$ nor $z$ ever goes down, we first find the path of the pair in the middle, then those in the middle of the two halves, and so on. Each new
path lies between the two nearest paths that are already known. So the new paths of one round are confined to boxes that increase in both coordinates, and for all of them together the differences have at most $2d$ more pieces than there are new paths. The step through one child is a question of the same kind to the child, with starts and ends exchanged.

\paragraph{The recursion.} A node calls each of its children $(\log n)^{O(1)}$ times. The numbers of edits of all children add up to that of the node, so on each level of the tree the total number of edits is at most $2e$, and each level multiplies the cost by $(\log n)^{O(1)}$ only, not by $K$. A node with edits also does some work for each of its $K$ children. With $J$ levels, the cost is $(1+e)\cdot K\cdot(\log n)^{O(J)}$. The degree $K=2^{\Theta(\sqrt{\log n\log\log n})}$ gives $J=O(\sqrt{\log n/\log\log n})$ and balances the two factors. This is the reason for the form of $\Phi$. Every step is deterministic.

\subsection{Related work}\label{sec:related}
The first paper~\cite{Andersson26} describes the older work on dynamic LIS, and we repeat only what is closest. For the LIS of the whole array under updates, Kociumaka and Seddighin~\cite{KS21} gave the first exact algorithm with sublinear update time, $\tO(n^{2/3})$, with randomisation. Akiba~\cite{Akiba26dynamic} gave a deterministic one with worst-case update time
$O(\sqrt n\log^2n)$. These algorithms do not answer range queries. They also insert and delete elements, which moves all later ones. Our structures can do this, too, if a bound for the number of places is known in advance (\cref{cor:indel,cor:single}); without it our bounds are amortised (\cref{cor:growth}). \Cref{thm:cube} also needs a bound for the values in advance.
Akiba's result is itself proved in Lean, and the proof is registered in the Palomar registry~\cite{Akiba26dynamic}. The formal theorem is about one program of a small comparison machine, completely defined in the statement. It covers insertions, deletions and substitutions, for every adaptive history, in $O(\sqrt{n+1}\log^2(n+2))$ steps in the worst case, with near-linear initialisation and space. We have such theorems, too, for the whole array and for ranges, and there the machine is a word RAM (\cref{sec:formal}). In ours the number of operations and a bound for the values are fixed in advance, and the constants are very large. For the whole array our formal theorem on a machine is randomised and covers substitutions only.
Approximations can be maintained much faster~\cite{MS20,GJ21approx}: the structure of Gawrychowski and Janczewski~\cite{GJ21approx} takes polylogarithmic time for an insertion or deletion, for every constant relative error, and it also answers approximate \emph{range} queries, in $O(\log^2n)$ time.

For static arrays, range-LIS indexes follow from the semi-local string comparison of Tiskin~\cite{Tiskin}; further results are due to Karthik and Rahul~\cite{KR24}, Korogi~\cite{Korogi26}, di Gravina and Di Gregorio~\cite{dGdG26} and Akiba~\cite{Akiba26range}. The last one answers a query for any rectangle of positions and values in $O(\log^*n)$ time after $n^{1+o(1)}$ preprocessing, and does not handle updates.

The closest precedent for our main tool for ranges, the index of a fixed array that answers a query together with $e$ hypothetical changes (\cref{thm:snapshot}), is in~\cite{dGdG26}. After $\tO(n)$ preprocessing, di Gravina and Di Gregorio compute the LIS of a concatenation of $f$ fragments of a fixed array in $\tO(1+f(1+s))$ time, where $s$ is the answer. They also consider $e$ deletions and insertions that are given with the query and forgotten afterwards, a problem that they call static sensitivity. A range then consists of at most $e+1$ fragments of the old array and at most $e$ new elements, interleaved in the order of the query, also at the ends. For $f$ fragments the bound is about $f$ times the answer, which is not sublinear for long answers. In \cref{thm:snapshot} the time does not depend on the answer.

The companion paper~\cite{AnderssonBelow26} uses sampled antichains and the structures for scores from \cref{part:whole} to answer range queries. It compares optimal paths in an older state of the array and in the present one, and so brings scores up to date for an ordered list of questions at once. With random bits and amortised assignments, it has a smaller query exponent than \cref{cor:line} at the same assignment exponent $0<\alpha<1$ (\cref{sec:intro-ranges}).

Several ingredients are older. \Cref{sec:cube-idea} says what we take from Kociumaka and Seddighin~\cite{KS21} and what we do differently. That best rows are in order goes back to the totally monotone matrices of Aggarwal et al.~\cite{Aggarwal87}, the use of a random sample that, for each of polynomially many pairs $(x,z)$ with long chains, meets one fixed longest chain, to hitting sets as in~\cite{UllmanYannakakis91}, and building a structure again in the background to the global rebuilding of Overmars and van Leeuwen~\cite{OvermarsLeeuwen81,Overmars83}.

\subsection{How this paper was made}\label{sec:made}
The algorithms, the proofs, the formalisation and most of the text were produced by AI systems, directed by the author: Anthropic's Claude and OpenAI's Codex, which we used side by side. The search for related work was also done mostly by AI systems, last in December 2026.
The proofs and the formalisation were reviewed by AI systems only. \Cref{sec:formal} says which claims are checked by Lean, which are not, and what the reviews found.
I directed the work and have read the paper, but I have not checked the proofs. I take responsibility for its publication.

\subsection{How to read this paper}\label{sec:guide}
For the ideas alone see \cref{sec:cube-idea,sec:idea}. \Cref{fig:map} shows the routes through the proofs.
\begin{itemize}[nosep]
\item \emph{Whole array.} Read \cref{sec:prelim}, \cref{part:whole} and \cref{app:strip,app:static}. \Cref{sec:cube-cost} gives the amortised bound (\cref{thm:cube-amortised}). \Cref{sec:background} gives the bound for each assignment and the space variant (\cref{thm:cube,thm:space}).
\item \emph{Lower bounds.} For \cref{gl:thm} read \cref{part:lower} alone. For the fixed horizon of \cref{thm:cube} see \cref{gl:horizon} and its proof in \cref{gl:restart}.
\item \emph{Ranges.} For \cref{cor:line,thm:main,thm:worst} read \cref{sec:prelim}, \cref{part:ranges} and \cref{app:selector}.
\item \emph{Insertions and deletions.} \Cref{sec:indel} uses only the statements of the algorithmic results.
\end{itemize}
For the formalisation see \cref{sec:formal,app:formal}. \Cref{app:symbols} lists notation.

\begin{figure}[t]\centering
\begin{tikzpicture}[>=stealth,bx/.style={draw,fill=white,inner sep=1.5pt,align=center,font=\scriptsize\linespread{.85}\selectfont,execute at begin node={\hyphenpenalty=10000\relax}},pr/.style={bx,line width=.9pt},hd/.style={font=\small\bfseries,anchor=base}]
\node[hd] at (2.45,1.06) {\cref{part:whole}.\enspace Whole array};
\node[bx,minimum width=4.9cm,minimum height=0.74cm] at (2.45,0.08) {\ref{sec:prelim}\ \ Common preliminaries};
\node[bx,text width=4.78cm,minimum height=0.84cm] at (2.45,-1.55) {\ref{sec:cube-prelim}\ \ Points and staircases};
\node[bx,text width=4.78cm,minimum height=0.84cm] at (2.45,-2.68) {\ref{sec:chain}\ \ The chain of blocks};
\node[bx,text width=4.78cm,minimum height=0.84cm] at (2.45,-3.81) {\ref{sec:cube-windows}\ \ Windows, layers, sampling};
\node[bx,text width=4.78cm,minimum height=0.47cm] at (2.45,-4.755) {\ref{sec:probe}\ \ Probes};
\node[bx,text width=4.78cm,minimum height=0.47cm] at (2.45,-5.505) {\ref{sec:local}\ \ Local events};
\node[bx,text width=4.78cm,minimum height=0.47cm] at (2.45,-6.255) {\ref{sec:legs}\ \ The legs of a layer (App.\ \ref{app:strip}, \ref{app:static})};
\node[bx,text width=4.78cm,minimum height=0.84cm] at (2.45,-7.2) {\ref{sec:cube-cost}\ \ The total cost, amortised};
\node[pr,text width=4.78cm,minimum height=0.84cm] at (2.45,-8.33) {\ref{sec:background}\ \ Copies in the background\\\textbf{\cref{thm:cube,thm:space}}};
\draw[->] (2.45,-0.29)--(2.45,-1.13);
\draw[->] (2.45,-1.97)--(2.45,-2.26);
\draw[->] (2.45,-3.1)--(2.45,-3.39);
\draw[->] (2.45,-4.23)--(2.45,-4.52);
\draw[->] (2.45,-4.99)--(2.45,-5.27);
\draw[->] (2.45,-5.74)--(2.45,-6.02);
\draw[->] (2.45,-6.49)--(2.45,-6.78);
\draw[->] (2.45,-7.62)--(2.45,-7.91);
\node[hd] at (7.78,1.06) {\cref{part:lower}.\enspace Lower bounds};
\node[bx,minimum width=4.9cm,minimum height=0.74cm] at (7.78,0.08) {\ref{gl:section}\ \ Whole-array LIS};
\node[bx,draw=none,text width=4.78cm,minimum height=0.84cm] at (7.78,-1.55) {The marker and the line\\\cref{gl:score}};
\node[pr,text width=4.78cm,minimum height=0.84cm] at (7.78,-2.68) {\hyperref[gl:proof]{\S\ref*{gl:proof}\ \ Proof of \textbf{\cref*{gl:thm}}}\\(parity after each assignment)};
\node[bx,draw=none,text width=4.78cm,minimum height=0.84cm] at (7.78,-3.81) {One fixed threshold\\\cref{gl:threshold}};
\node[bx,draw=none,text width=4.78cm,minimum height=0.84cm] at (7.78,-4.94) {One paid interval\\\cref{gl:paid}};
\node[bx,draw=none,text width=4.78cm,minimum height=0.84cm] at (7.78,-6.07) {A fixed horizon\\\cref{gl:horizon}};
\node[bx,draw=none,text width=4.78cm,minimum height=0.84cm] at (7.78,-7.2) {Proof for a fixed horizon\\\cref{gl:restart}};
\node[bx,draw=none,text width=4.78cm,minimum height=0.84cm] at (7.78,-8.33) {Cell probes without OMv\\\cref{gl:probes}};
\node[hd] at (13.11,1.06) {\cref{part:ranges}.\enspace Ranges};
\node[bx,minimum width=4.9cm,minimum height=0.74cm] at (13.11,0.08) {\ref{sec:prelim}\ \ Common preliminaries};
\node[bx,text width=2.25cm,minimum height=0.84cm] at (11.845,-1.55) {\ref{sec:index}\ \ The index\\(App.\ \ref{app:selector})};
\node[bx,text width=2.25cm,minimum height=0.84cm] at (14.375,-1.55) {\ref{sec:edits}\ \ What an edit changes};
\node[bx,text width=4.78cm,minimum height=0.84cm] at (13.11,-2.68) {\ref{sec:certificates}\ \ Certificates};
\node[bx,text width=4.78cm,minimum height=0.84cm] at (13.11,-3.81) {\ref{sec:paths}\ \ Procedures and paths};
\node[bx,text width=4.78cm,minimum height=0.84cm] at (13.11,-4.94) {\ref{sec:screening}\ \ Screening};
\node[bx,text width=4.78cm,minimum height=0.84cm] at (13.11,-6.07) {\ref{sec:gains}\ \ Ends and gains};
\node[bx,text width=4.78cm,minimum height=0.84cm] at (13.11,-7.2) {\ref{sec:cost}\ \ The cost of the recursion};
\node[pr,text width=4.78cm,minimum height=0.84cm] at (13.11,-8.33) {\ref{sec:rebuild}\ \ Rebuilding\\\textbf{\cref{cor:line,thm:main,thm:worst}}};
\draw[->] (11.845,-0.29)--(11.845,-1.13);
\draw[->] (14.375,-0.29)--(14.375,-1.13);
\draw[->] (11.845,-1.97)--(11.845,-2.26);
\draw[->] (14.375,-1.97)--(14.375,-2.26);
\draw[->] (13.11,-3.1)--(13.11,-3.39);
\draw[->] (13.11,-4.23)--(13.11,-4.52);
\draw[->] (13.11,-5.36)--(13.11,-5.65);
\draw[->] (13.11,-6.49)--(13.11,-6.78);
\draw[->] (13.11,-7.62)--(13.11,-7.91);
\end{tikzpicture}
\caption{Read each column from the top. An arrow leads from a section to a later one that uses it. In the other direction, \cref{sec:cube-windows,sec:probe,sec:local} use data structures that are built in \cref{sec:legs}. What they need is stated as (F1) and (F2) in \cref{sec:repair}. The two algorithms share \cref{sec:prelim}. The middle column stands alone. Thick boxes mark theorem proofs. A program checks the arrows in the outer columns against the references and omits arrows implied by others.}\label{fig:map}
\end{figure}
\shortcontents

\section{Common preliminaries}\label{sec:prelim}

After this section, \cref{part:whole,part:ranges} can be read independently of each other. \Cref{part:lower} needs no preliminaries.

\paragraph{Keys.}
The array is $A[1..n]$. A position holds an integer or is \emph{empty}; a \emph{cell} is a non-empty position together with its value. Empty positions never belong to a subsequence. We give the cell at position $h$ the
\emph{key} $(A[h],-h)$ and compare keys lexicographically. Distinct cells have distinct keys. For positions $h<h'$ we have
\[ \text{key of }h<\text{key of }h'\iff A[h]<A[h'], \]
because equal values give $-h>-h'$. So a set of cells is a strictly increasing subsequence of the array if and only if position and key increase together along it. This is the only place where equal values and empty positions matter.

If all values have absolute value at most $U$, we can also use an integer as the key, with the same order:
\begin{equation}\label{eq:key}
(A[h]+U)(n+1)+(n+1-h)\ \in\ \{1,\dots,Y\},\qquad Y=(2U+1)(n+1).
\end{equation}
It determines $h$. So different positions never have the same key, even at different times.

\paragraph{Words and transfers.} A \emph{word} is a finite sequence of distinct positive integers, which we call \emph{heights}. An array gives words in two ways. In \cref{part:whole} we list the cells by increasing position and write down their keys. In \cref{part:ranges} we list them by increasing key and write down their positions. Both times the increasing subsequences of the word are the increasing subsequences of the array.

\begin{definition}\label{def:transfer}
The \emph{transfer} of a word $w$ is the function that maps $0\le x\le z$ to the largest length $T_w(x,z)$ of an increasing subsequence of $w$ with all heights in $(x,z]=\{x+1,\dots,z\}$.
We call $x$ the \emph{start} and $z$ the \emph{end}. Starts and ends are also called heights, so $0$ is allowed as a height there.
\end{definition}

\begin{lemma}\label{lem:transfer}
Let $T$ be the transfer of a word $w$.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{tr:unit} $T(x,x)=0$. For $x<z$, both $T(x,z)-T(x+1,z)$ and $T(x,z)-T(x,z-1)$ are $0$ or $1$.
\item\label{tr:concat} Let $w=w_1w_2$, with transfers $T_1$ of $w_1$ and $T_2$ of $w_2$. Then $T(x,z)=\max_{x\le s\le z}\bigl(T_1(x,s)+T_2(s,z)\bigr)$.
\item\label{tr:monge} (Monge property) $T(x,z)+T(x',z')\ge T(x,z')+T(x',z)$ for $x\le x'\le z\le z'$.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{tr:unit} One more height in the window $(x,z]$ adds at most one element to a subsequence.

\ref{tr:concat} Take an increasing subsequence of $w_1w_2$ in $(x,z]$. Let $s$ be the largest height of its part in $w_1$, or $s=x$ if this part is empty. Then the part in $w_1$ lies in $(x,s]$ and the part in $w_2$ in $(s,z]$. Conversely, a subsequence of $w_1$ in $(x,s]$ and one of $w_2$ in $(s,z]$ together form an increasing subsequence of $w_1w_2$.

\ref{tr:monge} By induction on the length of $w$. For the empty word all terms are $0$. For a single height $h$, $T(x,z)=[x<h]\,[h\le z]$, where $[P]$ is $1$ if the statement $P$ is true and $0$ otherwise, and
\[ T(x,z)+T(x',z')-T(x,z')-T(x',z)=\bigl([x<h]-[x'<h]\bigr)\bigl([h\le z]-[h\le z']\bigr). \]
If both factors are non-zero, then $x<h\le x'$ and $z<h$, which contradicts $x'\le z$. So the expression is $0$. For a longer word write $w=w_1w_2$ with non-empty $w_1$ and $w_2$, and let $s$, $s'$ be optimal in \ref{tr:concat} for $(x,z')$ and $(x',z)$. If $s\le s'$, then $x\le s\le s'\le z$, and the induction hypothesis for $w_2$ gives $T_2(s,z)+T_2(s',z')\ge T_2(s,z')+T_2(s',z)$. Hence
\[ T(x,z)+T(x',z')\ge T_1(x,s)+T_2(s,z)+T_1(x',s')+T_2(s',z')\ge T(x,z')+T(x',z). \]
If $s'<s$, then $x\le x'\le s'\le s$, and the hypothesis for $w_1$ gives $T_1(x,s')+T_1(x',s)\ge T_1(x,s)+T_1(x',s')$. We use $s'$ for the pair $(x,z)$ and $s$ for the pair $(x',z')$ and get the same inequality.
\end{proof}

We shall often use the Monge property in one of the forms
\begin{equation}\label{eq:swap}
T(x,z')-T(x,z)\le T(x',z')-T(x',z),\qquad T(x,z)-T(x',z)\ge T(x,z')-T(x',z')
\end{equation}
for $x\le x'\le z\le z'$: a later start gains more from a later end.

\paragraph{Winners.} In \cref{part:whole,part:ranges} we maximise sums of a weight and a score, again and again. The \emph{rows} are the elements $i$ of a finite ordered set, and the \emph{columns} the elements $j$ of an ordered set. Some pairs $(i,j)$ are \emph{feasible}, and they have integer \emph{scores} $\sigma(i,j)$. For rows $i<i'$ and columns $j<j'$ we demand:
\begingroup\abovedisplayshortskip=\abovedisplayskip
\begin{equation}\label{eq:crossing}
\begin{gathered}
\text{if $(i,j')$ and $(i',j)$ are feasible, then so are $(i,j)$ and $(i',j')$,}\\
\text{and then }\sigma(i,j)+\sigma(i',j')\ge\sigma(i,j')+\sigma(i',j).
\end{gathered}
\end{equation}
\endgroup
Every row has an integer \emph{weight} $\omega(i)$, and $g(j)=\max_i(\omega(i)+\sigma(i,j))$ over the feasible rows; a row where the maximum is attained is a \emph{best row} at $j$. By the Monge property, \eqref{eq:crossing} holds for the score $T(x,z)$ of a transfer, with the pairs $x\le z$ as the feasible ones, if the rows are starts and the columns are ends, and also if the rows are ends and the columns are starts. Weights do not matter in \eqref{eq:crossing}.
If the rows are divided into groups of consecutive rows, and a group gets the largest value of its rows, then \eqref{eq:crossing} holds for the groups as well: take the best rows of two groups for the right-hand side. The next lemma is the well-known monotonicity of row maxima in totally monotone matrices~\cite{Aggarwal87}, with the roles of rows and columns exchanged.

\begin{lemma}[Winners]\label{lem:winners}
The least best row and the greatest best row do not decrease with $j$. If a row is best at two columns, then it is best at every column between them where it is feasible.
\end{lemma}
\begin{proof}
Let $j<j'$, let $i'$ be best at $j$ and $i$ best at $j'$, and $i<i'$. By~\eqref{eq:crossing} and optimality, $i$ is also best at $j$ and $i'$ at $j'$. This excludes that $i'$ is the least best row at $j$ and $i$ the least best row at $j'$, and also that both are the greatest. For the last claim, let $p$ be best at $j_1<j_2$, and let $i$ be best at $j\in(j_1,j_2)$. If $i<p$, apply the first observation to $j_1$ and $j$, and if $i>p$, to $j$ and $j_2$. Then $p$ is best at $j$.
\end{proof}

\begin{lemma}[Interval]\label{lem:interval}
Let the weights of the rows in an interval $I$ increase by $1$, and let $g\up$ be the new maxima. Only columns with a feasible row count here. Then $g\up(j)-g(j)\in\{0,1\}$, and it is $1$ if and only if all best rows at $j$ for the \emph{new} weights lie in $I$. The columns where $g$ increases form an interval: ``the least best row is $\ge\min I$'' holds from some column on, and ``the greatest best row is $\le\max I$'' up to some column.
\end{lemma}
\begin{proof}
Clearly $g\le g\up\le g+1$. If a new best row lies outside $I$, then its value has not changed, so $g(j)\ge g\up(j)$. If all of them lie in $I$, then before the change all rows had values at most $g\up(j)-1$, as all values are integers. The rest is \cref{lem:winners}.
\end{proof}

The lemma is also used when weights decrease. Then the state before the change is the higher one, and the best rows are those of that state. We write $\up$ for the higher and $\dn$ for the lower of two states, no matter which one comes first.

\paragraph{Switch trees.} Let row $i$ be feasible for the columns from some $j_i$ on, with $j_i$ non-decreasing in $i$; if it is feasible nowhere, $j_i=\infty$. (If it is feasible for the columns \emph{up to} some non-decreasing $j_i$, we reverse both orders.) The \emph{switch tree} is a balanced binary tree over the rows. An inner node stores two \emph{switches}. We look at the columns where the right half of its rows has a feasible row; then the left half has one, too. The switches are the first of these columns at which the maximum over the right half is at least that over the left half, and the first at which it is larger; if there is no such column, the switch is $\infty$. By \cref{lem:winners} for the two halves as rows, the right half stays ahead after a switch. So one finds the least and the greatest best row at a column by going down the tree. We evaluate only single values $\omega(i)+\sigma(i,j)$ and test whether a row is feasible at a column; in all our uses this test is no more expensive than a value.

\begin{lemma}[Switch tree]\label{lem:switch}
Let a single value $\omega(i)+\sigma(i,j)$ be computable in $\tau$ time, and let the numbers of rows and of columns be at most $2^\lambda$, with $\lambda\ge1$. A switch tree over $m$ rows can be built in $O(m\lambda(\lambda+\tau))$ time. At a column where some row is feasible it returns the least and the greatest best row in $O(\lambda+\tau)$ time, and those among an interval of rows, if one of them is feasible there, in $O(\lambda(\lambda+\tau))$ time. Suppose that weights and scores change, that the feasible pairs stay the same, and that \eqref{eq:crossing} holds again after the change. We call a pair of neighbouring rows a \emph{seam} if the difference of their values changes at some column where both are feasible. Let a list of pairs of neighbouring rows be given that contains all seams. Then the tree can be repaired in $O(\lambda^2(\lambda+\tau))$ time for each pair of the list.
\end{lemma}
\begin{proof}
To find a best row, we go down the tree and evaluate one row at the end. An interval of rows consists of $O(\lambda)$ nodes. A switch is found by binary search over the columns, and every test goes down the two halves. So the tree is built from the leaves upwards in the stated time. If a node has no seam between two of its rows, then all differences between its values stay the same, and with them its switches. For every pair of the list there is at most one node at each depth that contains both rows. We compute the switches of these nodes again, from below.
\end{proof}

\emph{Parts without an answer.} A tree without rows is empty. As $j_i$ is non-decreasing, a node has a feasible row at a column if and only if its first row is feasible there. We test this before we go down a tree, or down one of the nodes of an interval. If the test fails, or if there is no row, this part is skipped and gives no answer. Whenever we combine several trees or nodes, we compare only the answers that exist, and if there are none, the result is that there is no answer.

A node holds no values, only switches. So nothing has to be done if all rows of a tree change by the same amount. All our search trees are changed by copying the path from the root. Then the tree before the change is still available~\cite{DSST89}, and we may evaluate values in both states.

\paragraph{Model.}
We use a word RAM. A position, a value, the number $E$ of \cref{thm:main}, the bound $U$ of \cref{thm:cube}, and every number that is polynomial in these or in $n$ takes $O(1)$ machine words. No structure, as we describe it in the text, stores a number that grows with the number of operations. (One formal program does, see \cref{app:formal}.)
For the counted upper-bound programs, the intended implementation uses a constant number of word operations per step. The two explicit RAM theorems count instructions directly. For the lower-bound reductions Lean checks declared costs. Their word-RAM cost needs a separate argument (\cref{sec:formal}).

\paragraph{Work that is paid in parts.} For bounds that hold for every single assignment, a long computation is spread over many of them: it is stopped after a given number of steps and resumed later. A sequential program can do this in constant time, if nobody else writes to what it reads or has written, and nobody reads what it has written before it is finished. We shall check this condition whenever we use it.

\paragraph{Static range-LIS.}
We need one known tool. Recall that $\Lg=\lfloor\log_2(n+2)\rfloor+1$. The tool is due to Tiskin~\cite{Tiskin}, in a stronger form; the version here is Lemma~2.4 of~\cite{Andersson26}.

\begin{lemma}[Static range-LIS]\label{lem:static}
For a word $w$ with $m$ heights, all of them at most $n$, one can build in $O((m+1)\Lg^2)$ time a structure that returns $T_w(x,z)$ for any $0\le x\le z\le n$ in $O(\Lg)$ time. If the heights are at most $Y$ instead of $n$, the same holds with $\log_2(Y+2)$ in place of $\Lg$.
\end{lemma}
\begin{proof}
Replace the heights by their ranks $1,\dots,m$, and let $B[i]$ be the index in $w$ of the height with rank $i$. An increasing subsequence of $w$ with heights in $(x,z]$ is an increasing subsequence of the subarray of $B$ whose ranks belong to heights in $(x,z]$. Two binary searches find the ends of this subarray, and the structure for static range-LIS answers in $O(\log(m+2))$ time.
\end{proof}

\paperpart{The whole array}\label{part:whole}
\section{Points and staircases}\label{sec:cube-prelim}

In this part we draw the array in the plane. The keys are the integers of~\eqref{eq:key}, and every binary search is over integers from $0$ to $M+Y$, so it takes $O(\log(n+U))$ rounds. We write $\tO$ for factors polylogarithmic in $n+U$.

\paragraph{Points and vertices.} We work with one block of $M$ positions, numbered $1,\dots,M$. A \emph{point} $c=(c_1,c_2)$ has a position $c_1\in[1,M]$ and a key $c_2\in[1,Y]$. The set $\Pts$ of points always has at most one point in every position and for every key. A \emph{vertex} is a pair $u=(u_1,u_2)$ of integers with $0\le u_1\le M$ and $0\le u_2\le Y$. We write $u\le v$ if this holds in both
coordinates, and $u<v$ if it holds strictly \emph{in both} coordinates. A \emph{chain} is a sequence of points $c^1<c^2<\cdots$, and the \emph{length} of a set of points is the length of its longest chain. For vertices $u\le v$ let
\[ \ch(u,v)=\text{the length of }\{c\in\Pts:u<c\le v\}. \]
So a point is the upper right corner of its unit square. If $u\not\le v$, we set $\ch(u,v)=-\max(0,u_1-v_1)-\max(0,u_2-v_2)<0$. The \emph{transfer} of the block is $T(x,z)=\ch((0,x),(M,z))$ for $0\le x\le z\le Y$. This is the transfer of \cref{def:transfer} for the word of the keys of the block, in the order of the positions.

\paragraph{Staircases.} A \emph{staircase} $\Gm$ is a sequence of vertices $\Gm(0)=(M,0),\dots,\Gm(M+Y)=(0,Y)$ in which every step goes one to the west (position $-1$) or one to the north (key $+1$). The vertex $\Gm(s)$ is the only one of $\Gm$ on the diagonal $u_2-u_1=s-M$. A vertex $u$ on this diagonal is \emph{under} $\Gm$ if $u\le\Gm(s)$, and otherwise it is \emph{past} $\Gm$; then $u>\Gm(s)$. If $u\le\Gm(t)$ for any $t$, then $u$ is under $\Gm$: otherwise
$u>\Gm(s)$, but either the position or the key of $\Gm(t)$ is at most that of $\Gm(s)$. So the set of vertices under $\Gm$ is closed downwards. It contains the axes, and every such set belongs to a staircase. We write $\Gm\le\Gm'$ if $\Gm(s)\le\Gm'(s)$ for all $s$. The lowest staircase goes along the axes, and the highest one through $(M,Y)$.

\begin{lemma}[Split]\label{lem:cut-split}
Let $u\le v$ be vertices, $u$ under $\Gm$, and $v$ past $\Gm$ or on it. Then
$\ch(u,v)=\max\{\ch(u,w)+\ch(w,v):w\in\Gm,\ u\le w\le v\}$.
\end{lemma}
\begin{proof}
``$\ge$'' is clear. Take a longest chain and walk from $u$ to $v$ with unit steps to the east and north, and one diagonal step from $c-(1,1)$ to $c$ for each point $c$ of the chain. Let the offset of a vertex $w$ on the diagonal of $\Gm(s)$ be $w_1-\Gm(s)_1$. A diagonal step increases it by $1$. For a step east or north the neighbouring vertex of $\Gm$ has a position that is the same or differs by one, and the offset increases by $0$ or $1$. It is at most $0$ at $u$ and at least $0$ at $v$. So the walk visits a vertex $w$ of offset $0$, that is, of $\Gm$. No point of the chain is divided there.
\end{proof}

For two staircases $\Gm\le\Gm'$ we use the matrix $K(s,t)=\ch(\Gm(s),\Gm'(t))$, $0\le s,t\le N$, where $N=M+Y$. The next lemma is a form of Tiskin's description of such matrices~\cite{Tiskin}. We give a proof because our staircases are arbitrary and we need the labels.

\begin{lemma}[Kernel]\label{lem:kernel}
Let $\Gm\le\Gm'$. There is a permutation $\pi$ of $\{1,\dots,N\}$ such that
\begin{equation}\label{eq:kernel}
K(s,t)=-\Gm(s)_2-\bigl(M-\Gm'(t)_1\bigr)+\#\{\xi\le s:\pi(\xi)\le t\}\qquad\text{for all }s,t.
\end{equation}
If step $\xi$ of $\Gm$ goes west through a position without a point, then step $\pi(\xi)$ of $\Gm'$ goes west through the same position. If step $\xi$ goes north through a key without a point, then step $\pi(\xi)$ goes north through the same key.
\end{lemma}
\begin{proof}
\emph{The permutation.} The first two terms in~\eqref{eq:kernel} are $K(s,0)$ and $K(0,t)$, and $K(0,0)=0$. So the claim is that for every $t\ge1$ there is a number $\eta(t)$ such that
\begin{equation}\label{eq:column}
K(s,t)-K(s,t-1)=[s\ge\eta(t)]-[\text{step $t$ of $\Gm'$ goes west}]\qquad\text{for all }s,
\end{equation}
and that $\eta$ is a permutation; then $\pi=\eta^{-1}$. If $\Gm'=\Gm$, then for $t\ge s$ the number $-K(s,t)$ counts the steps to the west from $s$ to $t$, and for $t\le s$ the steps to the north from $t$ to $s$. So~\eqref{eq:column} holds with $\eta(t)=t$. We can go from $\Gm$ to $\Gm'$ through staircases by adding one unit square at a time: if the current staircase $\Gm''\le\Gm'$ is not $\Gm'$, take $s$ with $\Gm''(s)\ne\Gm'(s)$ and the
least coordinate sum of $\Gm''(s)$. If step $s$ of $\Gm''$ went north, then $\Gm''(s-1)$ would have a smaller sum, so it would be $\Gm'(s-1)$, and $\Gm'$ would have a step to the east. So step $s$ goes west, and likewise step $s+1$ goes north, and $\Gm''(s)$ can be replaced by $\Gm''(s)+(1,1)$.

Now let~\eqref{eq:column} be true for a staircase $\Gm'$ that goes west and then north at $v=\Gm'(t)$, and replace $v$ by $v'=v+(1,1)$. For a start $u=\Gm(s)$ let $A,B,C$ be the scores to $\Gm'(t-1)=v+(1,0)$, to $v$, and to $\Gm'(t+1)=v+(0,1)$, and $B'$ the score to $v'$. With $\xi=\eta(t)$ and $\xi'=\eta(t+1)$ we have $A-B=1-[s\ge \xi]$ and $C-B=[s\ge \xi']$. Note that $u$ does not exceed $v$ in both coordinates, since it is under $\Gm'$.

If $v'\in\Pts$, then $B'=B+1$. For $u\le v$ this is so because $v'$ is the only point in its position and with its key. If $u\not\le v$, then exactly one coordinate of $u$ is too large, and it exceeds that of $v'$ by one less. So $B'-A=[s\ge \xi]$ and $C-B'=[s\ge \xi']-1$. As the new steps go north and then west, this is~\eqref{eq:column} with the same $\eta$.

If $v'\notin\Pts$, then $B'=\max(A,C)$: for $u\le v$, a chain cannot use both the position $v'_1$ and the key $v'_2$, since the two points would not be comparable. If only the position of $u$ is too large, then $B'=A=C+1$, and if only the key is, then $B'=C=A+1$. So
\begin{align*}
B'-A&=\max(0,\,[s\ge \xi]+[s\ge \xi']-1)=[s\ge\max(\xi,\xi')],\\
C-B'&=\min([s\ge \xi]+[s\ge \xi'],\,1)-1=[s\ge\min(\xi,\xi')]-1.
\end{align*}
This is~\eqref{eq:column} with the two values $\xi,\xi'$ in decreasing order.

\emph{Labels.} Let step $\xi$ of $\Gm$ go west from $u=(j,x)$ to $u'=(j-1,x)$, and let there be no point in position $j$. For $v=\Gm'(t)$ with $v_1\ge j$ we have $\ch(u,v)=\ch(u',v)$, and for $v_1\le j-1$, $\ch(u',v)=\ch(u,v)+1$. By~\eqref{eq:kernel} the difference is $[\pi(\xi)\le t]$. So $\pi(\xi)$ is the step in which $\Gm'$ goes through position $j$. The case of a key is the same with the coordinates exchanged.
\end{proof}

\begin{lemma}[Monge]\label{lem:cut-monge}
Let $u,u',v,v'$ be vertices with $u'_1\le u_1$, $u_2\le u'_2$, $v'_1\le v_1$ and $v_2\le v'_2$. If $u'\le v$ and $u\le v'$, then all four pairs are comparable, and $\ch(u,v)+\ch(u',v')\ge\ch(u,v')+\ch(u',v)$.
\end{lemma}
\begin{proof}
We have $u_1\le v'_1\le v_1$ and $u_2\le u'_2\le v_2$, so $u\le v$; similarly $u'\le v'$. Let $\Gm$ be the lowest staircase through $u$ and $u'$, and $\Gm'$ the highest staircase through $v$ and $v'$. All vertices under $\Gm$ that are not on an axis are $\le u$ or $\le u'$, so they are under $\Gm'$, and $\Gm\le\Gm'$. Let $u=\Gm(s)$, $u'=\Gm(s')$, $v=\Gm'(t)$ and $v'=\Gm'(t')$. Then $s\le s'$ and $t\le t'$. By~\eqref{eq:kernel} the left side
minus the right side is the number of $\xi\in(s,s']$ with $\pi(\xi)\in(t,t']$.
\end{proof}

We say that $u'$ is \emph{north-west} of $u$ if $u'_1\le u_1$ and $u'_2\ge u_2$. The lemma says: a start further north-west gains at least as much from moving the end north-west. So~\eqref{eq:crossing} holds if the rows are starts and the columns are ends, both ordered from south-east to north-west, and feasible means $\le$. The order of the starts $(0,x)$ and of the ends $(M,z)$ is that of $x$ and of $z$.

\begin{lemma}[One point]\label{lem:one-point}
Let $\Gm\le\Gm'$, and let $\cs=(\js,\ks)$ be a point past $\Gm$ and under $\Gm'$. Let $K\up$ and $K\dn$ be the matrices with and without $\cs$. Then $K\up(s,t)-K\dn(s,t)\in\{0,1\}$, and it is $0$ unless $\Gm(s)<\cs\le\Gm'(t)$. For fixed $s$ the columns $t$ where it is $1$ form an interval. For fixed $t$ the rows where it is $1$ form an interval $[r_0(t),r_1(t)]$ or the empty set, and where they are not empty, $r_0(t)$ and $r_1(t)$ do not increase with $t$.
\end{lemma}
\begin{proof}
If $\Gm(s)<\cs\le\Gm'(t)$ does not hold, then $\cs$ is not between $\Gm(s)$ and $\Gm'(t)$. Let it hold. Let $\Gm^*$ be a staircase that arrives at $\cs$ by a step north and leaves it by a step west, and let $\cs=\Gm^*(a)$. No other vertex $w$ of $\Gm^*$ has $\cs\le w$, and none has $w<\cs$. By \cref{lem:cut-split} for $\Gm^*$,
\[ K\up(s,t)=\max_{w\in\Gm^*,\ \Gm(s)\le w\le\Gm'(t)}\bigl(\ch\dn(\Gm(s),w)+[w=\cs]+\ch\dn(w,\Gm'(t))\bigr); \]
at $w=\cs$ we use that no other point has the position or the key of $\cs$. The rows are the vertices $w=\Gm^*(j)$, in the order of $j$. (This is not the order $\le$ of vertices.) For fixed $s$ we take the rows with $\Gm(s)\le w$, and $w$ is feasible for $t$ if $w\le\Gm'(t)$. Then \cref{lem:interval} applies with $I=\{\cs\}$. For fixed $t$ it applies with starts and ends exchanged. So the difference is $1$ if and only if $j_0(s,t)\ge a$ and $j_1(s,t)\le a$, where $j_0$ and $j_1$ are the least and the greatest $j$ of a best row in the higher state. By \cref{lem:winners} in both directions, neither of them decreases with $s$ or with $t$. The $s$ with $\Gm(s)<\cs$ do not depend on $t$. So where the difference is $1$ for some $s$, $r_0(t)$ is the first of these $s$ with $j_0(s,t)\ge a$, and it does not increase with $t$. The same holds for $r_1(t)$, the last of them with $j_1(s,t)\le a$.
\end{proof}

For the starts $(0,x)$ and the ends $(M,z)$ this is \cref{lem:one-edit} of \cref{part:ranges}, with the same proof. We give it twice, so that the two parts can be read independently.

\section{The chain of blocks}\label{sec:chain}

Let $S\ge2$ be an integer that is at most polynomial in $n+U$, and $M=S^2$. At the end we take $S$ about $n^{1/3}$. We cut the positions into $n'=\lceil n/M\rceil$ blocks of $M$ positions, and fill up the last one with empty positions. For $0\le k\le n'$ let $f_k(z)$ be the length of the set of points in the first $k$ blocks with keys at most $z$. We call $f_k$ the \emph{profile} at \emph{boundary} $k$. So $f_0=0$, the answer is $f_{n'}(Y)$, and with the transfer $T_k$ of block $k$
\begin{equation}\label{eq:profile}
f_k(z)=\max_{0\le x\le z}\bigl(f_{k-1}(x)+T_k(x,z)\bigr).
\end{equation}
This is \cref{lem:transfer}\ref{tr:concat}. A profile starts with $f_k(0)=0$, and it grows by $0$ or $1$ from $z-1$ to $z$. We store the set $\{z\ge1:f_k(z)>f_k(z-1)\}$, the set of \emph{tails}, in a balanced search tree with the sizes of the subtrees. So $f_k(z)$ is computed in $\tO(1)$ time.

\paragraph{Events.} An assignment to a non-empty position is two \emph{events}: the old point disappears, and then the new one appears. An assignment to an empty position is one event. For each event let $\up$ mark the state with the point and $\dn$ the state without it.

\begin{lemma}\label{lem:profile-interval}
An event does not change the profiles before its block. At every boundary $k$ behind it there is an interval $I_k$, possibly empty, with $f_k\up=f_k\dn+[\,\cdot\in I_k]$. If $I_k=\emptyset$, then $I_{k+1}=\emptyset$.
\end{lemma}
\begin{proof}
At the first boundary behind the event, $f_k(z)$ is the score from the vertex $(0,0)$ to $(kM,z)$ in the strip of the first $k$ blocks. This is \cref{lem:one-point} for one start and the highest staircase. For the later boundaries we use \cref{lem:interval} with the rows $x$, the columns $z$, the weights $f_{k-1}$ and the scores $T_k$.
\end{proof}

If $I_k=[z_1,z_2]$ is not empty, then in the step from $f_k\dn$ to $f_k\up$ the value $z_1$ becomes a tail, and $z_2+1$ is no tail any more (if $z_2<Y$). So \emph{one tail moves}, or one is added.

\paragraph{One block.} The next sections are about one block. It has a set $\Pts$ of points, the profile $f$ that enters it, and the profile $\fo(z)=\max_{x\le z}(f(x)+T(x,z))$ that leaves it. A \emph{copy} of a block is a data structure with the following operations.
\begin{itemize}[nosep]
\item $\Build(\Pts_0,f)$ makes a copy for the present points $\Pts_0$ and the present profile $f$.
\item $\Probe(z)$ returns $\fo(z)$ and what we need to know about the best starts.
\item $\External(I,\pm)$ is an external event: $f$ increases or decreases by $1$ on the interval $I$. It returns the interval on which $\fo$ changes.
\item $\Local(\cs,\pm)$ is a local event: the point $\cs$ appears or disappears. It returns the interval on which $\fo$ changes.
\end{itemize}
The copy reads $f$ from the search tree of the tails, before and after the event. The \emph{age} of a copy is the number of local events since it was built. In \cref{sec:cube-windows} we define when a set $\Pts$ of points is \emph{covered} by a copy. This depends on $\Pts$, on the points $\Pts_0$ at the build, and on the random numbers, but not on $f$.

\paragraph{The rule of the higher state.} To find an interval of change we compare two states. The searches that use \cref{lem:interval} ask for best rows in the \emph{higher} one. All our structures are changed by copying paths, so both versions are available after a change. We change the structure first, and these searches come afterwards: in the new version if a point appears or $f$ increases, and in the old version if a point disappears or $f$ decreases. We shall not repeat this. Nor shall we repeat that a tree without a feasible row gives no answer and is skipped, as explained after \cref{lem:switch}. Two kinds of steps in \cref{sec:search} are different and say so: a test of one column asks in both states, and the procedure $\op{Walk}$ asks in the lower one.

\Cref{tab:levels} is a map of what follows. The next four sections prove two theorems. In the first one, $\tO$ also hides a factor $Q^{O(1)}$, where $Q$ is the number of random numbers; in \cref{sec:cube-cost} we choose $Q=O(\log n)$.

\begin{table}[ht]\centering
\small\setlength{\tabcolsep}{4.5pt}\begin{tabular}{@{}lllll@{}}\toprule
 & Number & Stored & External event & Local event\\\midrule
Block & $\lceil n/M\rceil$ & tails, a copy & $\tO(1)$ & $\tO(S+M/S)$\\
Window, scale $D$ & $O(1+M/D)$ & see the next two rows & at most $4$ change & at most $2$ change\\
Short window & $O(M/S)$ & matrix, one tree & $\le2$ seams & $O(S)$ seams, $\tO(S)$\\
Layer & $\le Q$ & $r$ pivots, two trees & $\le2$ seams per tree & $O(r)$ seams, and strips\\
Strip & $O(1+D/S)$ & kernel, scores, selector & no change & one $\tO(S+r)$, others $\tO(r)$\\\bottomrule
\end{tabular}
\caption{The levels of the structure (\cref{sec:cube-windows,sec:probe,sec:local,sec:legs}). The windows are counted for one block and one scale $D$, the layers for one window, and the strips for one layer. A window has $m_W$ points at the build and chains of length $O(D)$, and $r\le m_W/D$. There are $O(\log M)$ scales.}\label{tab:levels}
\end{table}

\begin{theorem}[One block]\label{thm:block}
Let a copy be built from $\Pts_0$, and let at most $S$ local events and any number of external events follow. Suppose that all sets of points since the build, with $\Pts_0$, are covered. Then all operations return the right results. $\Build$ takes $\tO(M)$ time, $\Probe$ and $\External$ take $\tO(1)$, and $\Local$ takes $\tO(S+M/S)$.
\end{theorem}

\begin{theorem}[Sampling]\label{thm:sampling}
Let $\Pts_0$ be a set of points of a block, and let a sequence of at most $S$ local events lead from $\Pts_0$ to $\Pts$. Let all this be fixed before $Q$ random numbers are drawn uniformly. The probability that $\Pts$ is not covered by the copy built from $\Pts_0$ is at most $(2M)^2(31/32)^Q$.
\end{theorem}

\begin{procedure}{$\op{Event}(\cs,\pm)$: a point appears or disappears in block $k$. One event of an assignment.}
\pl{0}{change the array; $I:=\Local(\cs,\pm)$ in block $k$ \hfill\emph{one local event}}
\pl{0}{\textbf{while} $I\ne\emptyset$ \textbf{and} $k\le n'$:}
\pl{1.5}{move one tail at boundary $k$, such that $f_k$ changes by $\pm1$ on $I$}
\pl{1.5}{$k:=k+1$; \textbf{if} $k\le n'$ \textbf{then} $I:=\External(I,\pm)$ in block $k$ \hfill\emph{at most $n'-1$ external events}}
\pl{0}{\textbf{if} the block of $\cs$ has had $\lfloor S/2\rfloor$ local events since its copy was built: $\Build$ it again}
\end{procedure}

After the last event of an assignment we report the number of tails at boundary $n'$.

\paragraph{The structure, amortised.} We build a block again after $\lfloor S/2\rfloor$ local events. This is the last line of the procedure; the background version of \cref{sec:background} needs that the limit is half of the $S$ events that \cref{thm:block} allows. By \cref{thm:block} an assignment takes
\begin{equation}\label{eq:sum}
\tO\Bigl(\underbrace{S+\frac MS}_{\text{local events}}+\underbrace{\frac nM}_{\text{external events}}+\underbrace{\frac MS}_{\text{build, amortised}}\Bigr)
\end{equation}
time as long as everything is covered. For $M=S^2$ and $S=\Theta(n^{1/3})$ this is $\tO(n^{1/3})$. We come back to it in \cref{sec:cube-cost}, together with the order in which the random numbers, the array and the assignments are chosen.

\section{Windows, layers and sampling}\label{sec:cube-windows}

We describe what a copy stores and when it covers a set of points. Let $\Pts_0$ be the set of points at the build, and $T_0$ its transfer.

\paragraph{Windows.} A \emph{scale} is a number $D=S2^i\le M$ with $i\ge0$. For each scale we cut the keys at $0=\beta_0<\beta_1<\dots<\beta_g=Y$. Here $\beta_{j+1}$ is the largest $\beta\le Y$ with $T_0(\beta_j,\beta)\le400D$. As $T_0$ grows in steps of $1$, we have $T_0(\beta_j,\beta_{j+1})=400D$ for all $j<g-1$, and $\beta_j+1$ is the key of a point of $\Pts_0$ for $0<j<g$. A \emph{window} of scale $D$ is an interval $(\beta_{j-1},\beta_{j+1}]$ with $0<j<g$, or
$(0,Y]$ if $g=1$ (\cref{fig:window}). We write it as $W=(\alpha,\beta]$, and denote by $m_W$ the number of points of $\Pts_0$ with keys in it.

\begin{lemma}[Windows]\label{lem:windows}
For every scale $D$ the following holds.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{win:length} In each window the points of $\Pts_0$ have length at most $800D$.
\item\label{win:number} There are at most $1+M/(400D)$ windows. Every key lies in at most two of them, every $z\in[0,Y]$ in at most three of the closed intervals $[\alpha,\beta]$, and $\sum_Wm_W\le2M$.
\item\label{win:fit} If $T_0(x,z)<400D$ and $x<z$, then there is a window with $\alpha\le x$ and $z\le\beta$.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{win:length} A window consists of at most two pieces. \ref{win:number} The pieces are disjoint. So the sum of all $T_0(\beta_j,\beta_{j+1})$ is at most $|\Pts_0|\le M$, and $400D(g-1)\le M$. The other claims are clear. \ref{win:fit} Let $\beta_{j-1}\le x<\beta_j$. If $j=g$, take the last window. If $j<g$ and $z>\beta_{j+1}$, then $j+1<g$ and $T_0(x,z)\ge T_0(\beta_j,\beta_{j+1})=400D$, a contradiction.
\end{proof}

\paragraph{Short windows.} The windows of the smallest scale $D=S$ are called \emph{short}. For a short window we can compute $T(x,z)$ for all $\alpha\le x\le z\le\beta$, also in the present state (\cref{sec:strip}).

\paragraph{Layers.} The other windows, those of the scales $D\ge2S$, get layers. In such a window $W$ the \emph{rank} of a point of $\Pts_0$ is the length of a longest chain of points of $\Pts_0$ in $W$ that ends there. The ranks are between $1$ and $800D$. Two points of the same rank are not comparable. So the points of one rank form an \emph{antichain}: when we sort them by increasing key, their positions decrease.

Let $P_D$ be the power of two in $[800D,1600D)$. A random number $\chi$ consists of $\lceil\log_2(1600M)\rceil$ uniform bits. For each scale it gives the rank $1+(\chi\bmod P_D)$, which is uniform in $\{1,\dots,P_D\}$. We draw $Q$ independent random numbers $\chi_1,\dots,\chi_Q$ in preprocessing. All blocks, copies, windows and scales use the same numbers. In a window $W$ of scale $D$ the number $\chi_q$ selects the points of $\Pts_0$ with its rank.
If there are more than $m_W/D$ of them, we drop them, because they would be too expensive. If there are none, there is nothing to store. Otherwise they are a \emph{layer} of $W$, and its points are called \emph{pivots}. So every layer has a pivot, and
\begin{equation}\label{eq:pivots}
\text{a layer of a window $W$ of scale $D$ has at most $m_W/D$ pivots.}
\end{equation}
Pivots are used as vertices. They stay in the structure until the next build, also if their points disappear.

\begin{definition}\label{def:covered}
Let $\Pts$ be a set of points after some local events. It is \emph{covered} if for all $0\le x<z\le Y$ there is a window with $\alpha\le x$ and $z\le\beta$ such that the window is short, or one of its layers has a pivot $p$ with
\begin{equation}\label{eq:covered}
x<p_2\le z\qquad\text{and}\qquad\ch((0,x),p)+\ch(p,(M,z))=T(x,z).
\end{equation}
\end{definition}
The definition is about \emph{all} pairs, also those where no point has the key $x+1$. So it does not depend on which starts are looked at later.

\begin{proof}[Proof of \cref{thm:sampling}]
Let $\Keys$ be the set of the keys of all points that have been in the block since the build. We first reduce the number of pairs. Let $0\le x<z\le Y$. If $\Keys$ has no element in $(x,z]$, then $T_0(x,z)=0$, and by \cref{lem:windows}\ref{win:fit} there is a short window. Otherwise let $z'$ be the largest element of $\Keys$ with $z'\le z$, and $x'$ the largest one of $\Keys\cup\{0\}$ with $x'\le x$. So $x'\le x<z'\le z$, and no point ever has a key in $(x',x]$ or $(z',z]$. Let a window $(\alpha,\beta]$, and possibly a pivot $p$, be as in the definition for $(x',z')$. Then $\alpha\le x'\le x$, and $z\le\beta$, because $\beta=Y$ or $\beta+1\in\Keys$. The key $p_2$ is in $\Keys$, so $x<p_2\le z'$. The three scores in~\eqref{eq:covered} are the same for $(x,z)$ as for $(x',z')$. So the window and the pivot are also right for $(x,z)$.

As $|\Keys|\le M+S$, it remains to look at $(M+S+1)(M+S)\le(2M)^2$ pairs $(x,z)$. Fix one, and let $\Lambda=T(x,z)$. As $\Pts_0$ and $\Pts$ differ in at most $S$ points, $|\Lambda-T_0(x,z)|\le S$.

If $\Lambda\le104S$, then $T_0(x,z)\le105S<400S$, and by \cref{lem:windows}\ref{win:fit} there is a short window. Otherwise let $D$ be the largest scale with $52D<\Lambda$. Then $D\ge2S$, and $\Lambda\le104D$, because $2D$ is not a scale only if $2D>M\ge \Lambda$. So $T_0(x,z)\le105D<400D$, and there is a window $W$ of scale $D$ with $\alpha\le x$ and $z\le\beta$.

Let $c^1<\dots<c^\Lambda$ be a chain of $\Pts$ with keys in $(x,z]$. At most $S\le D/2$ of its points are not in $\Pts_0$. More than $51D$ are, and they have different ranks in $W$. A rank with more than $m_W/D$ points is dropped; there are fewer than $D$ such ranks. So for more than $50D$ ranks, the points of this rank are kept and one of them is in the chain. A point $p$ of the chain satisfies~\eqref{eq:covered}. The rank given by $\chi_q$ is one of
these with probability more than $50D/P_D>1/32$. The numbers are independent, so all $Q$ of them fail with probability at most $(31/32)^Q$. The union bound over the pairs gives the theorem.
\end{proof}

\paragraph{Which events are needed.} We now fix the order of the choices. Let the initial array and the adversary be given. An adversary with random decisions of its own is a mixture of deterministic ones, so let the adversary be a function from the lengths reported so far to the next assignment. The \emph{true history} is the sequence of arrays that arises if every reported length is correct. It depends on the initial array and on the adversary, but not on the random numbers. The same is true for the
moments when the blocks are built. In the true history of $t$ assignments there are at most $n'+2t$ builds, and at most $2t$ local events. Each event gives one copy one new point set. So altogether there are at most $n'+4t$ pairs of a copy and one of its point sets, the first ones included.

\begin{lemma}\label{lem:true-history}
With probability at least $1-(n'+4t)(2M)^2(31/32)^Q$, all point sets in the true history are covered by their copies. If this is so, then all $t$ reported lengths are right, and all operations stay within the time bounds of \cref{thm:block}.
\end{lemma}
\begin{proof}
The first claim is \cref{thm:sampling} and the union bound. For the second, we show by induction that after every event the array is that of the true history and all profiles are right. The next assignment is the one of the true history, because so far all lengths were right. The block of its event has a copy of age at most $S$ with covered point sets, so \cref{thm:block} applies to the local event, and in the same way to the later external events.
\end{proof}

So the adversary may see the reported lengths: until the first error its assignments are those of the true history, which does not depend on the random numbers. After an error we claim nothing.

\section{Probes and external events}\label{sec:probe}

\paragraph{Rows.} Let $\Keys$ be the set of the keys of all points that have been in the block since the build. For a column $z$ let $X(z)=\{y-1:y\in\Keys,\ y\le z\}\cup\{z\}$. We call its elements the \emph{rows} at $z$. Let $\lambda(z)$ and $\rho(z)$ be the least and the greatest \emph{best row}, that is, the least and the greatest $x\in X(z)$ with $f(x)+T(x,z)=\fo(z)$.

\begin{lemma}[Rows]\label{lem:rows}
The maximum of $f(x)+T(x,z)$ over all $x\in[0,z]$ is attained in $X(z)$. The functions $\lambda$ and $\rho$ do not decrease.
\end{lemma}
\begin{proof}
If $x<z$ is not a row, then no point has the key $x+1$, so $T(x+1,z)=T(x,z)$ and $f(x+1)\ge f(x)$. So the next row above $x$ is at least as good. For the monotonicity let $z<z'$, let $i'$ be a best row at $z$ and $i<i'$ a best row at $z'$. Then $i<z$, so $i+1\in\Keys$ and $i$ is also a row at $z$. By the Monge property $i$ is best at $z$, and $i'$ is best among all starts at $z'$. So the best rows at $z'$ include one that is $\ge i'$. This excludes both that $i'=\lambda(z)$ and $i=\lambda(z')$, and that $i'=\rho(z)$ and $i=\rho(z')$.
\end{proof}

By \cref{lem:rows}, \cref{lem:interval} holds with $X(z)$ as the set of rows at each column $z$, although this set changes with $z$.

\paragraph{What is stored.}
\begin{itemize}[nosep]
\item For each short window $W=(\alpha,\beta]$, a structure for the values $T(x,z)$, $\alpha\le x\le z\le\beta$, and a switch tree for $f(x)+T(x,z)$. Its rows are the $x\in[\alpha,\beta)$ with $x+1\in\Keys$, and its columns are $z\in[\alpha,\beta]$.
\item For each layer with pivots $p_1,\dots,p_r$, sorted by increasing key, a structure for the \emph{first legs} and the \emph{second legs}
\begin{equation}\label{eq:legs}
a_i(x)=\ch((0,x),p_i)\quad(\alpha\le x<p_{i,2}),\qquad b_i(z)=\ch(p_i,(M,z))\quad(p_{i,2}\le z\le\beta).
\end{equation}
\item For each layer a \emph{first tree}: a switch tree with the same rows $x$ as above and the pivots $i$ as columns, for the values $f(x)+a_i(x)$. A row $x$ is feasible for $i$ if $x<p_{i,2}$; the rows $x\ge p_{r,2}$ are feasible for no pivot. For each $i$ the row $p_{i,2}-1$ is feasible. The value of a best row is the \emph{weight} $w_i$ of $p_i$.
\item For each layer a \emph{second tree}: a switch tree with the pivots as rows and $z\in[\alpha,\beta]$ as columns, for the values $w_i+b_i(z)$, feasible if $p_{i,2}\le z$.
\end{itemize}
Condition~\eqref{eq:crossing} holds in all these trees by \cref{lem:cut-monge}: the pivots, ordered by increasing key, go from south-east to north-west. The weights are not stored; $w_i$ is computed from the first tree. A single value is computed in $\tO(1)$ time (\cref{sec:legs}). In \cref{sec:repair} the trees with the rows $x$ get a small companion for the rows that are added after the build. In this section the word \emph{tree} means both together; one of the two may give no answer (see after \cref{lem:switch}), and then the other one decides.

\paragraph{Probe.} $\Probe(z)$ asks every window with $\alpha\le z\le\beta$. A short window returns its best value at $z$ and its least and greatest best row. A layer does the same as follows. The second tree gives the least and the greatest best pivot at $z$. The first tree gives the least best row for the first of them, and the greatest best row for the second. By \cref{lem:winners} these are the least and the greatest row that are best in the layer. A window without a row $x\le z$ and a layer without a pivot $p_{i,2}\le z$ return nothing. In addition we always take the row $x=z$ with the value $f(z)$.
The probe returns the largest value, the least and the greatest row that belong to it, and a \emph{best pivot}, if there is one. For this it takes a layer that reaches the largest value, and in it the least best pivot at $z$. So a returned pivot $p_i$ has $p_{i,2}\le z$, and $w_i+b_i(z)$ is the returned value. If the present set of points is covered, this is $\fo(z)$, by the next lemma. If no layer reaches the largest value, no pivot is returned.

\begin{lemma}[Probe]\label{lem:probe}
If the present set of points is covered, then $\Probe(z)$ returns $\fo(z)$, $\lambda(z)$ and $\rho(z)$. If no pivot is returned, then for every best row $x<z$ there is a short window with $\alpha\le x$ and $z\le\beta$. A probe takes $\tO(1)$ time.
\end{lemma}
\begin{proof}
Every value that we compare is $f(x)$ plus the length of an existing chain with keys in $(x,z]$, for a row $x$. So it is at most $f(x)+T(x,z)$. Conversely let $x$ be a best row. If $x=z$, we have its value. If $x<z$, then $x+1\in\Keys$. By \cref{def:covered} there is a short window that has $x$ as a row and reads $T(x,z)$, or a pivot $p$ in a layer with $x$ as a row, such that the sum of the two legs is $T(x,z)$. In the second case the layer of $p$ reaches the maximum. So the maximum is right, and every best row $x<z$ is also a best row of a short window or of a layer that reaches the maximum. Each of these returns its least and its greatest best row. So the least and the greatest row of the probe are $\lambda(z)$ and $\rho(z)$. There
are $O(\log M)$ scales, at most three windows for $z$ in each, and at most $Q$ layers in a window. The factor $Q$ is covered by $\tO$ in \cref{thm:block}.
\end{proof}

\paragraph{External events.} Let $f\up=f\dn+[\,\cdot\in I]$ with $I=[x_1,x_2]$. By \cref{lem:interval} the interval on which $\fo$ changes is
\begin{equation}\label{eq:external}
\{z:\lambda\up(z)\ge x_1\}\cap\{z:\rho\up(z)\le x_2\},
\end{equation}
where $\lambda\up$ and $\rho\up$ belong to the higher state. Both sets are found by binary search with $\tO(1)$ probes in the higher state. If $f$ increases, the copy has this state only after its trees have been changed. So the search comes last in the procedure below.

We now change the copy. The points do not change, so neither do the scores and the legs. Consider the rows of a window $(\alpha,\beta]$. If neither $x_1$ nor $x_2+1$ lies in $(\alpha,\beta]$, then either all its rows are in $I$ or none is. Then all values in its trees change by the same amount, and nothing has to be done. This leaves at most four windows of each scale. In the tree of a short window, and in the first tree of a layer, there are at most two seams, at the two ends of $I$. In the second tree the rows are the pivots, and
their weights are the maxima of the first tree. By \cref{lem:interval} the weights change on an interval of pivots. It is found by binary search with the first tree in the higher state. So here, too, there are at most two seams.

We describe a seam by a number $c$: in a tree with the rows $x$ it is the pair of the last row below $c$ and the first row that is at least $c$. A tree and its companion have different rows, so each of them has its own pair. If one of the two rows is missing, there is nothing to repair. In the second tree the seam $i$ is the pair of the pivots $i-1$ and $i$, and if no weight changes, nothing has to be repaired there. By \cref{lem:switch} all this takes $\tO(1)$ time.

\begin{procedure}{$\External([x_1,x_2],\pm)$}
\pl{0}{\textbf{for} each window $(\alpha,\beta]$ that contains $x_1$ or $x_2+1$:}
\pl{1.5}{short window: repair its tree at the seams $x_1$ and $x_2+1$}
\pl{1.5}{each layer: repair the first tree at the same seams; find the interval $[i_1,i_2]$ of the pivots whose weight changes, with the first tree in the state $\up$; if there is one, repair the second tree at the seams $i_1$ and $i_2+1$}
\pl{0}{\textbf{return} the interval~\eqref{eq:external}, found with $\Probe$ in the state $\up$}
\end{procedure}

This proves the part of \cref{thm:block} about $\Probe$ and $\External$.

\section{Local events}\label{sec:local}

Let the point $\cs=(\js,\ks)$ appear or disappear. Let $\up$ be the state with $\cs$, and $\dn$ the one without it. The profile $f$ is the same in both. All results of this section need that the point sets of both states are covered.

If $\cs$ appears, then $\ks$ may be a new key. So we begin with a step that changes no score: we put $\ks$ into $\Keys$, and the start $\ks-1$ becomes a row of all trees that belong to $\ks$, with its values \emph{without} $\cs$. From now on $\dn$ is the state after this step. So both states have the same rows. By \cref{def:covered}, which does not mention the rows, the state $\dn$ is still covered, and \cref{lem:probe} holds for it.

\subsection{Changing the copy}\label{sec:repair}

A window $W=(\alpha,\beta]$ with $\ks\notin(\alpha,\beta]$ does not change, because all scores that belong to it are about chains with keys in $W$. At most two windows of each scale contain $\ks$. We use two facts that are proved in \cref{sec:legs} and the appendices.
\begin{itemize}[nosep]
\item[(F1)] For a short window, the structure for $T(x,z)$ can be built in $\tO(m_W+1)$ time and changed in $\tO(S)$ time. The change returns a list of $O(S)$ pairs of neighbouring starts $x-1,x$ that contains all those for which $T(x,z)-T(x-1,z)$ changes at some $z$. It also returns, for all $z\in[\ks,\beta]$, the interval of all $x\in[\alpha,\ks)$ with $T\up(x,z)>T\dn(x,z)$, as a function of $z$ with $O(S)$ pieces.
\item[(F2)] For a layer with $r$ pivots in a window of scale $D$, the structure for the legs can be built in $\tO(m_W+1)$ time and changed in $\tO(S+(r+1)(1+D/S))$ time. The change returns for each $i$ the interval on which $a_i$ changes, and the one on which $b_i$ changes. We keep the second one until the event is over and call it $H_p$ for the pivot $p=p_i$. In windows that do not contain $\ks$, no leg changes, and $H_p=\emptyset$.
\end{itemize}

\emph{Short windows.} The rows of the switch tree are only some of the starts. The difference between two neighbouring rows is the sum of the differences between the adjacent starts from one to the other. Each pair of adjacent starts lies between only one pair of neighbouring rows. So the list of (F1) gives $O(S)$ pairs of neighbouring rows that contain all seams, and we repair the tree in $\tO(S)$ time.

\emph{Layers.} By (F2) we know for each $i$ the interval of rows on which $a_i$ changes. So the first tree has at most two seams for each pivot, at the ends of this interval, together at most $2r$. The second tree has only $r$ rows, and we build it again in $\tO(r)$ time.

\emph{The new row.} We do not insert $\ks-1$ into the large tree of a short window, or into a large first tree. Each of these trees gets a small companion, a second switch tree for the rows that were added since the build. There are at most $S$ of them. At each local event in the window we build the companion again, once with the new row and the old scores and once with the new scores, in $\tO(S)$ time. In a first tree the new row, with the old scores, is never better than the best old row, so no weight changes then. If $\ks$ is already in $\Keys$, nothing is inserted. A tree and its companion are always repaired together, also in an external event, and with the same seams, each at its own rows. A search asks both and takes the better result, and the least or the greatest row if they are equally good. If one of them has no feasible row at the column, only the other one counts.

The time for one window and all its layers is $\tO(S+(r+1)(1+D/S))$, where $r\le m_W/D\le M/D$ by~\eqref{eq:pivots}. As $S\le D\le M$,
\[ (r+1)\Bigl(1+\frac DS\Bigr)\le\frac MD+\frac MS+1+\frac DS\le1+\frac{3M}S . \]
There are $O(\log M)$ scales. So a local event changes the copy in $\tO(S+M/S)$ time.

\subsection{Finding the interval of change}\label{sec:search}

Let $J=\{z:\fo\up(z)>\fo\dn(z)\}$. As in the proof of \cref{lem:profile-interval}, with $f$ in place of $f_{k-1}$, it is an interval, and $J\subseteq[\ks,Y]$. For a single $z$ we can \emph{test} whether $z\in J$ by a probe in each state. If we know one element of $J$, we find both ends by binary search. We now describe a set of $\tO(S+M/S)$ columns that contains an element of $J$ unless $J$ is empty.

\begin{lemma}\label{lem:J}
A column $z\ge\ks$ is in $J$ if and only if every best row $x$ in the state $\up$ satisfies $x<\ks$ and $T\up(x,z)>T\dn(x,z)$. If $z\in J$, then all best rows in the state $\up$ are also best in the state $\dn$. In particular $\lambda\up(z)\ge\lambda\dn(z)$ for $z\in J$.
\end{lemma}
\begin{proof}
Every value $f(x)+T(x,z)$ grows by $0$ or $1$ when $\cs$ appears, and by $0$ if $x\ge\ks$. So $\fo\dn(z)=\fo\up(z)-1$ if and only if all rows that are best in $\up$ have grown. In this case they have the value $\fo\up(z)-1=\fo\dn(z)$ in $\dn$.
\end{proof}

\paragraph{Bands in short windows.} Take a short window $(\alpha,\beta]$ that contains $\ks$. For $z\in[\ks,\beta]$ let $[r_0,r_1]$ be the interval of all $x\in[\alpha,\ks)$ with $T\up(x,z)>T\dn(x,z)$. A \emph{band} is a maximal interval of columns $z$ on which it is not empty and stays the same. By (F1) there are $O(S)$ bands. In each band we find by binary search the first column $z$ with $\lambda\up(z)\ge r_0$, if there is one, and test it.

\begin{lemma}[Bands]\label{lem:bands}
If there is a $z\in J$ with $z\le\beta$ and $\lambda\up(z)\ge\alpha$ in a short window $(\alpha,\beta]$, then one of these tests finds an element of $J$.
\end{lemma}
\begin{proof}
By \cref{lem:J} all best rows at $z$ in the state $\up$ are in $[\alpha,\ks)$ and gain. So $\alpha<\ks\le z\le\beta$, $z$ lies in a band, and $r_0\le\lambda\up(z)$, $\rho\up(z)\le r_1$. Let $s$ be the column that we test in this band. Then $s\le z$, and since $\rho\up$ does not decrease, $r_0\le\lambda\up(s)\le\rho\up(s)\le\rho\up(z)\le r_1$. So all best rows at $s$ gain, and $s\in J$.
\end{proof}

\paragraph{The walk.} Now we look for elements of $J$ whose best chains use pivots. We walk through the columns from $\ks$ upwards, with probes in the \emph{lower} state $\dn$.

\begin{procedure}{$\op{Walk}$: columns to test, for the change at $\cs$. All probes and pivots in the state $\dn$, unless stated otherwise.}
\pl{0}{$q:=\ks$}
\pl{0}{\textbf{while} $q\le Y$, for at most $r_{\mathrm{all}}+g_{\mathrm{short}}+1$ rounds: \hfill\emph{$r_{\mathrm{all}}$ pivots, $g_{\mathrm{short}}$ short windows in the copy}}
\pl{1.5}{$\Probe(q)$; \textbf{if} $\lambda\dn(q)\ge\ks$ \textbf{then stop}}
\pl{1.5}{\textbf{if} it returns a best pivot $p$, in a window $(\alpha,\beta]$:}
\pl{3}{by binary search, $q':=$ the last $y\in[q,\beta]$ with $w+b\dn(y)=\fo\dn(y)$, where $w$ is the weight and $b$ the second leg of $p$}
\pl{3}{$i:=$ the first column in $[q,q']\cap H_p$, if there is one \hfill\emph{here $b\up>b\dn$}}
\pl{3}{test $q$ and $q'$, and $i$ if there is one;\quad $q:=q'+1$}
\pl{1.5}{\textbf{else}: take the short window $(\alpha,\beta]$ with $q\le\beta$ and the least $\alpha$;\quad $q:=\beta+1$}
\end{procedure}

\begin{lemma}[Walk]\label{lem:walk}
If $J\ne\emptyset$, then a test in a band or in the walk finds an element of $J$. The walk has at most $r_{\mathrm{all}}+g_{\mathrm{short}}+1$ rounds, where $r_{\mathrm{all}}$ is the number of all pivots of the copy and $g_{\mathrm{short}}$ the number of its short windows.
\end{lemma}
\begin{proof}
Let $z\in J$. We follow the walk until it stops or a round treats an interval of columns that contains $z$.

\emph{The walk stops at $q\le z$.} Then $\lambda\up(z)\ge\lambda\dn(z)\ge\lambda\dn(q)\ge\ks$ by \cref{lem:J,lem:rows}. But $\lambda\up(z)<\ks$ by \cref{lem:J}. So this does not happen.

\emph{No pivot at $q$, and $q\le z\le\beta$.} Since $\lambda\dn(q)<\ks\le q$, by \cref{lem:probe} there is a short window that contains $\lambda\dn(q)$ and $q$ in the closed interval. So $\alpha\le\lambda\dn(q)$ for the window in the walk. As above $\lambda\up(z)\ge\lambda\dn(q)\ge\alpha$, and \cref{lem:bands} applies to this window.

\emph{A pivot $p$ at $q$, and $q\le z\le q'$.} We show that one of $q$, $q'$, $i$ is in $J$. Let $w$ be the weight of $p$ in $\dn$, so $w\up\ge w$ is its weight in $\up$, and let $b$ be its second leg. By the choice of $q'$ and the last claim of \cref{lem:winners}, explained below, $\fo\dn=w+b\dn$ on all of $[q,q']$. If $b\up(y)>b\dn(y)$ for some $y\in[q,q']$, then $\fo\up(y)\ge w\up+b\up(y)>\fo\dn(y)$, so $y\in J$. In particular $i\in J$ if it exists. Now suppose that it does not exist, that is, $b\up=b\dn$ on
$[q,q']$. Let $d(y)=\fo\up(y)-b\up(y)$ for $y\in[q,q']$. We claim that
\begin{equation}\label{eq:peak}
d(z)\le\max(d(q),d(q')).
\end{equation}
Then one of $q,q'$, call it $y$, satisfies
$\fo\up(y)=d(y)+b\up(y)\ge d(z)+b\dn(y)=\fo\up(z)-b\dn(z)+b\dn(y)>\fo\dn(z)-b\dn(z)+b\dn(y)=w+b\dn(y)=\fo\dn(y)$, so $y\in J$.

To prove~\eqref{eq:peak}, take any staircase $\Gm$ through $p$. By \cref{lem:cut-split}, $\fo\up(y)$ is the maximum over the vertices $u\in\Gm$ with $u_2\le y$ of a weight $\omega(u)$, the best way from the left side to $u$, plus $\ch\up(u,(M,y))$. Let $u$ be best at $z$. If $u=p$ or $u$ comes before $p$ on $\Gm$, we compare the columns $q\le z$. By \cref{lem:cut-monge}, $u_2\le p_2\le q$ and
\[ \ch\up(u,(M,z))-b\up(z)\le\ch\up(u,(M,q))-b\up(q). \]
We add $\omega(u)$ and get $d(z)\le d(q)$. If $u$ comes after $p$, we compare the columns $z\le q'$ and get $d(z)\le d(q')$ in the same way.

\emph{The columns where $p$ is best.} Use the same staircase in the state $\dn$. If $p$ is a best pivot at some column, then its weight $w$, a maximum over the rows of its window, is $\omega(p)$, and $p$ is a best row of $\Gm$ there. So by \cref{lem:winners} the columns $z\in[p_2,\beta]$ at which $p$ is a best pivot, that is, with $w+b\dn(z)=\fo\dn(z)$, form an interval. Hence $q'$ can be found by binary search. The question is this equation, and not whether $\Probe(y)$ returns $p$: it may return another best pivot.

\emph{The number of rounds.} After a round with a pivot $p$, either $q>\beta$, or $p$ is no longer best at $q$ and never becomes best again. So every pivot is treated once. After a round without pivot, $q$ is behind the window that was taken. There is at most one more round, in which the walk stops. So the cap in line~2 stops the walk only if a set of points is not covered.
\end{proof}

By~\eqref{eq:pivots} and \cref{lem:windows}\ref{win:number} the number $r_{\mathrm{all}}$ of all pivots is at most
\[ \sum_DQ\sum_W\frac{m_W}D\le2MQ\sum_{i\ge0}\frac1{S2^i}\le\frac{4MQ}S, \]
and $g_{\mathrm{short}}\le1+M/(400S)$. The cap on the number of rounds keeps this bound for the time also when the set of points is not covered. Each round makes $\tO(1)$ probes, and so does each of the $O(S)$ bands. So the search takes $\tO(S+M/S)$ time. Unlike the searches that use \cref{lem:interval}, the walk makes its probes in the lower state, and a test makes one in each state. Both versions of the copy are available. With \cref{sec:repair} this proves the part of \cref{thm:block} about $\Local$, up to (F1) and (F2).

\begin{remark}
The walk needs the test of $i$. The following example is only an illustration: the block has $8$ positions, which is not a number $S^2$, and we choose the pivot by hand. Let the first block hold $12,16,20,47,48,\text{empty},46,44$, let $47$ be the first value of the next block, and let $45$ be assigned to the empty position. The length grows from $5$ to $6$, by $12,16,20,45,46,47$. The profile behind the first block grows at the values $46$ and $47$ only. If $12$ is the only pivot and only the walk looks for $J$, then the round starts at $45$ and ends behind $48$, and without the test of $i$ the change is missed. For the test of $q$ we know no such example; the proof uses it.
\end{remark}

\section{The legs of a layer}\label{sec:legs}

This section proves (F1) and (F2). The proof of (F1) is at the end of \cref{sec:strip}. For (F2) we fix a layer with the pivots $p_1,\dots,p_r$ in a window $W=(\alpha,\beta]$ of scale $D$, and keep the second legs $b_i(z)=\ch(p_i,(M,z))$. The first legs are second legs in the block that is turned by $180$ degrees: a point $c$ becomes $(M+1-c_1,Y+1-c_2)$, a vertex $u$ becomes $(M-u_1,Y-u_2)$, and the order of the pivots is reversed. To save letters we write $\alpha=0$, $\beta=Y$, and $m=m_W$, and speak of points only if their
key is in the window. We need that
\begin{itemize}[nosep]
\item[(i)] a value $b_i(z)$ can be read in $\tO(1)$ time, before and after an event;
\item[(ii)] a local event takes $\tO(S+(r+1)(1+D/S))$ time and returns for each $i$ the interval where $b_i$ changes.
\end{itemize}

\paragraph{What we use of a block and its windows.} Only the following is used. The pivots are an antichain of points at the build. In the turned block they are an antichain of vertices. The proofs use only this, and that there are at most as many pivots as points at the build. The points of the window at the build have length at most $800D$, or $800S$ in a short window. At most $S$ local events follow. It does not matter that a block has $S^2$ positions, nor how the windows and the ranks were chosen. So (F1) and (F2) hold in other rectangles, too (the companion paper~\cite{AnderssonBelow26} uses this).

\begin{figure}[t]\centering
\begin{tikzpicture}[x=0.4cm,y=0.235cm,>=stealth]
\draw[gray!60] (0,0) rectangle (22,22);
\draw[thick] (22,0)--(22,1)--(13,1)--(13,3)--(9,3)--(9,9)--(5,9)--(5,15)--(1,15)--(1,22)--(0,22);
\draw[thick,densely dashed] (22,0)--(22,4)--(17,4)--(17,12)--(14,12)--(14,16)--(13,16)--(13,18)--(3,18)--(3,22)--(0,22);
\draw[thick,densely dotted] (22,0)--(22,7)--(19,7)--(19,20)--(7,20)--(7,22)--(0,22);
\draw[thick] (22,0)--(22,22)--(0,22);
\draw[line width=2.6pt] (17,11)--(17,12)--(14,12)--(14,16)--(13,16)--(13,18)--(12,18);
\draw[line width=2.6pt] (18,20)--(12,20);
\draw[line width=2.6pt] (18,22)--(12,22);
\fill (13,1) circle (2.2pt); \node[anchor=north east,font=\small,inner sep=2pt] at (13,1) {$p_1$};
\fill (9,3) circle (2.2pt); \node[anchor=north east,font=\small,inner sep=2pt] at (9,3) {$p_2$};
\fill (5,9) circle (2.2pt); \node[anchor=north east,font=\small,inner sep=2pt] at (5,9) {$p_3$};
\fill (1,15) circle (2.2pt); \node[anchor=north east,font=\small,inner sep=2pt] at (1,15) {$p_4$};
\fill[gray] (16,2) circle (1.4pt); \node[anchor=south west,font=\scriptsize,gray,inner sep=1pt] at (16,2) {$1$};
\fill[gray] (7,10) circle (1.4pt); \node[anchor=south west,font=\scriptsize,gray,inner sep=1pt] at (7,10) {$1$};
\fill[gray] (2,16) circle (1.4pt); \node[anchor=south west,font=\scriptsize,gray,inner sep=1pt] at (2,16) {$1$};
\fill[gray] (17,4) circle (1.4pt); \node[anchor=south west,font=\scriptsize,gray,inner sep=1pt] at (17,4) {$2$};
\fill[gray] (3,18) circle (1.4pt); \node[anchor=south west,font=\scriptsize,gray,inner sep=1pt] at (3,18) {$2$};
\fill[gray] (18,5) circle (1.4pt); \node[anchor=south west,font=\scriptsize,gray,inner sep=1pt] at (18,5) {$3$};
\fill[gray] (12,11) circle (1.4pt); \node[anchor=south west,font=\scriptsize,gray,inner sep=1pt] at (12,11) {$2$};
\fill[gray] (4,19) circle (1.4pt); \node[anchor=south west,font=\scriptsize,gray,inner sep=1pt] at (4,19) {$3$};
\fill[gray] (19,6) circle (1.4pt); \node[anchor=south west,font=\scriptsize,gray,inner sep=1pt] at (19,6) {$4$};
\fill[gray] (10,14) circle (1.4pt); \node[anchor=south west,font=\scriptsize,gray,inner sep=1pt] at (10,14) {$2$};
\fill[gray] (6,20) circle (1.4pt); \node[anchor=south west,font=\scriptsize,gray,inner sep=1pt] at (6,20) {$4$};
\fill[gray] (20,8) circle (1.4pt); \node[anchor=south west,font=\scriptsize,gray,inner sep=1pt] at (20,8) {$5$};
\fill[gray] (15,13) circle (1.4pt); \node[anchor=south west,font=\scriptsize,gray,inner sep=1pt] at (15,13) {$3$};
\fill[gray] (8,21) circle (1.4pt); \node[anchor=south west,font=\scriptsize,gray,inner sep=1pt] at (8,21) {$5$};
\fill[gray] (21,12) circle (1.4pt); \node[anchor=south west,font=\scriptsize,gray,inner sep=1pt] at (21,12) {$6$};
\fill[gray] (14,17) circle (1.4pt); \node[anchor=south west,font=\scriptsize,gray,inner sep=1pt] at (14,17) {$3$};
\node[draw,circle,inner sep=1.4pt,thick,fill=white] at (11,7) {}; \node[font=\small,anchor=south east,inner sep=2pt] at (11,7) {$\cs$};
\node[font=\small,anchor=west] at (22.15,3.8) {$\Gm_1$};
\node[font=\small,anchor=west] at (22.15,6.8) {$\Gm_2$};
\node[font=\small,anchor=west] at (22.15,21.8) {$\Gm_3$};
\node[font=\small,anchor=north] at (20.5,-0.1) {$\Gm_0$};
\end{tikzpicture}
\caption{The strips of a layer with four pivots, for $S=2$; the small numbers are the side ranks. So $g=3$, and strip $\nu$ holds the side ranks $2\nu-1$ and $2\nu$. All staircases begin in the lower right corner and end in the upper left one. A point $\cs$ appears in strip $1$. The thick lines are the places where the scores from $p_2$ grow: one interval on each of $\Gm_1$, $\Gm_2$, $\Gm_3$.}\label{fig:strips}
\end{figure}

\subsection{Strips}\label{sec:strips}

Let $\Gm_0$ be a staircase through all pivots. We call the points past $\Gm_0$ \emph{relevant}. No vertex of $\Gm_0$ is greater than $p_i$ in both coordinates, so every point $c>p_i$ is relevant. Hence only relevant points matter for the second legs. The rest of this section uses nothing else about $\Gm_0$.

We choose $\Gm_0$ as follows. The vertices that are greater than no pivot form a set that is closed downwards and contains the axes. Let $\Gm_0$ be the staircase to which this set belongs. It goes through all pivots, because they are an antichain. Between two neighbouring pivots it first goes north and then west. The relevant points are now exactly the points $c$ with $c>p_i$ for some $i$. For the first legs, we take the turned $\Gm_0$ in the turned block. On the diagonal of a point $c$ there is one vertex of $\Gm_0$, and it is either $\ge c$ or $\le c-(1,1)$. In the second case $c$ is past $\Gm_0$, and in the first case the turned point is past the turned $\Gm_0$. So each point of the window is relevant for exactly one of the two kinds of legs, and a local event changes only one of the two structures. The points that are comparable to no pivot belong to the first legs. They are on no chain that ends in a pivot, so they change no score there.

At the build, let the \emph{side rank} of a relevant point be the length of a longest chain of relevant points that ends there, and let $\Lambda$ be the largest side rank, or $0$ if there is no relevant point. So $\Lambda\le800D$. Let $g=\max(1,\lceil\Lambda/S\rceil)=O(1+D/S)$. We choose staircases
\[ \Gm_0\le\Gm_1\le\dots\le\Gm_g \]
as follows (\cref{fig:strips}). $\Gm_0$ is the staircase through the pivots that we have just chosen, $\Gm_g$ is the highest staircase of all, and for $0<\nu<g$, $\Gm_\nu$ is the highest staircase that has all relevant points of side rank $\nu S+1$ past it. The vertices under $\Gm_\nu$ are thus those that are not $\ge$ any of these points. A point of side rank $>\nu S$ is one of these points or dominates one, and a point of side rank $\le\nu S$ does not. So \emph{strip} $\nu$, the set of relevant points that are past $\Gm_{\nu-1}$ and under $\Gm_\nu$,
contains exactly the side ranks from $(\nu-1)S+1$ to $\nu S$. The staircases are in order, because each point of side rank $\nu S+1$ dominates one of side rank $(\nu-1)S+1$, and no vertex of $\Gm_0$ is $\ge$ a relevant point.

The staircases stay fixed until the next build, and new points join the strip in which they lie. So a strip has length at most $S$ at the build and at most $2S$ at any time. The staircases have $O(m+r)$ turns in total and are stored by their turns.

For $0\le\nu\le g$ and a vertex $\Gm_\nu(s)\ge p_i$ let $d_\nu(i,s)=\ch(p_i,\Gm_\nu(s))$. As $(M,z)$ is a vertex of $\Gm_g$, the function $b_i$ is a part of $d_g(i,\cdot)$. Let $K_\nu(s,t)=\ch_\nu(\Gm_{\nu-1}(s),\Gm_\nu(t))$, where $\ch_\nu$ counts only points of strip $\nu$. By \cref{lem:cut-split}
\begin{equation}\label{eq:step}
d_\nu(i,t)=\max_s\bigl(d_{\nu-1}(i,s)+K_\nu(s,t)\bigr)\quad(\nu\ge2),\qquad d_1(i,t)=K_1(s_i,t),
\end{equation}
where $p_i=\Gm_0(s_i)$, and $s$ runs over the \emph{feasible} rows: those with $p_i\le\Gm_{\nu-1}(s)\le\Gm_\nu(t)$. They form an interval. With the rows $s$, columns $t$ and weights $d_{\nu-1}(i,\cdot)$, \eqref{eq:crossing} holds by \cref{lem:cut-monge}.

A local event at a relevant point $\cs$ in strip $\nu_0$ goes through the strips as follows. For $\nu<\nu_0$ nothing changes. At $\nu=\nu_0$ the matrix $K_\nu$ changes, and each $d_\nu(i,\cdot)$ changes by $\pm1$ on an interval, by \cref{lem:one-point} (take $\Gm$ through $p_i$ as the lower staircase). For $\nu>\nu_0$ the matrix stays the same, the weights change on an interval, and by \cref{lem:interval} $d_\nu(i,\cdot)$ again changes on an interval. If the interval is empty for some $i$, then it stays empty for this $i$. This is the chain of blocks once more, on a small scale: a strip in the role of a block, and
$r$ profiles instead of one. There are $rg=O(r(1+D/S))$ pairs $(i,\nu)$, so we can afford $\tO(1)$ time for each, and $\tO(S+r)$ for strip $\nu_0$.

\paragraph{How the values are stored.} We store $d_\nu(i,s)$ as the value at the build plus a sum of $\pm1$ for the intervals on which it has changed since then. For each $\nu$ the intervals of all $i$ are in one range tree as in \cref{sec:strip}, but with weights and their sums in place of the subtree sizes: an interval $[x,y]$ with the sign $\pm1$ puts weights $\pm1$ and $\mp1$ at $(i,x)$ and $(i,y+1)$, and the opposite ones at $(i+1,x)$ and $(i+1,y+1)$. The sum for $i$ at $s$ is the sum of all weights at $(i',s')$ with $i'\le i$ and $s'\le s$, and takes $\tO(1)$ time. The values at the build are scores from $p_i$ to a vertex among the points at the build. For them we use the following structure, which does not change until the next build. It is proved in \cref{app:static}.

\begin{lemma}[Static scores]\label{lem:static-scores}
Let $p_1,\dots,p_r$ be vertices with $p_i\not\le p_j$ for all $i\ne j$ (an antichain), and let $m$ points be given. One can build in $\tO(m+r)$ time a structure that returns $\ch(p_i,u)$ for any $i$ and any vertex $u\ge p_i$ in $\tO(1)$ time.
\end{lemma}
\subsection{The matrix of a strip}\label{sec:strip}

Let $\Gm\le\Gm'$ be staircases, and let a set of points past $\Gm$ and under $\Gm'$ be given. By \cref{lem:kernel} the matrix $K$ of this strip is described by the permutation $\pi$, and we know $\pi(\xi)$ for all steps $\xi$ of $\Gm$ whose position or key belongs to no point. We call the other steps, at most two for each point, \emph{marked}, and store $\pi(\xi)$ for them. Let $\pi_0(\xi)$ be the step of $\Gm'$ with the same position or the same key as $\xi$. If $K_0$ is the matrix without points, then
\[ K(s,t)=K_0(s,t)+\#\{\xi\le s\text{ marked}:\pi(\xi)\le t\}-\#\{\xi\le s\text{ marked}:\pi_0(\xi)\le t\}. \]
We keep the pairs $(\xi,\pi(\xi))$, and likewise the pairs $(\xi,\pi_0(\xi))$, in a \emph{range tree}: a binary tree over all steps $\xi$, of which we store only the nodes that contain a pair, and at each node a search tree with subtree sizes over the second coordinates of its pairs. A change copies the paths to the changed pairs. So $K(s,t)$ is read in $\tO(1)$ time, in the state before an event and in the state after it.

\begin{lemma}[Strip]\label{lem:strip}
For a strip with $m$ points and two staircases with $m'$ turns the description of $K$ can be built in $\tO(m+m'+1)$ time. If a point appears or disappears and the length of the strip is at most $\Lambda$ before and after that, then at most $2\Lambda+2$ values $\pi(\xi)$ change, and the changed values can be found in $\tO(\Lambda+1)$ time. Let $\cs$ be the point, and $[r_0(t),r_1(t)]$ the intervals of \cref{lem:one-point}. If $\pi\dn(\xi)>\pi\up(\xi)$, then $r_0(t)=\xi$ for all $t\in[\pi\up(\xi),\pi\dn(\xi))$.
If $\pi\dn(\xi)<\pi\up(\xi)$, then $r_1(t)=\xi-1$ for all $t\in[\pi\dn(\xi),\pi\up(\xi))$. Together this gives $r_0$ and $r_1$ wherever they are defined.
\end{lemma}
The proof is in \cref{app:strip}. The last part is quickly seen: by~\eqref{eq:kernel}, the difference $K\up-K\dn$ increases by $[\pi\up(\xi)\le t]-[\pi\dn(\xi)\le t]$ from row $\xi-1$ to row $\xi$. It increases exactly at $\xi=r_0(t)$, and decreases exactly at $\xi=r_1(t)+1$.

\paragraph{The list of the pieces.} After an event we need the intervals $[r_0(t),r_1(t)]$ as a list. Let $\Delta(s,t)=K\up(s,t)-K\dn(s,t)$, and let $\mathcal X$ be the set of the at most $2\Lambda+2$ steps $\xi$ with $\pi\up(\xi)\ne\pi\dn(\xi)$. If $\mathcal X$ is empty, then $\Delta=0$ everywhere, and the list is empty. (This does not happen if $\cs$ is in the strip: from the end of the step of $\Gm$ through the position of $\cs$ to the beginning of the step of $\Gm'$ through it, $\cs$ is the only point.) The permutations $\pi\up$ and $\pi\dn$ are equal outside of $\mathcal X$, so they map $\mathcal X$ onto the same set of columns $t_1<t_2<\cdots$. We sort $\mathcal X$ once by $\pi\up$ and once by $\pi\dn$. There are no ties, because no value of a permutation occurs twice. So the $j$-th steps $\xi_j$ and $\xi'_j$ in the two orders have $\pi\up(\xi_j)=t_j=\pi\dn(\xi'_j)$, and $\xi_j\ne\xi'_j$ by the definition of $\mathcal X$. By~\eqref{eq:kernel},
\[ \Delta(s,t)-\Delta(s,t-1)=[\xi_j\le s]-[\xi'_j\le s]\quad\text{for }t=t_j, \]
and this difference is $0$ for all other $t\ge1$.

We go through both lists together and keep the interval $I$ of all rows $s$ with $\Delta(s,t)=1$. For $t<t_1$ it is empty, since $\Delta(s,0)=0$. At $t=t_j$ we replace it as follows.
\begin{itemize}[nosep]
\item[(i)] If $I$ is empty, the new interval is $[\xi_j,\xi'_j-1]$.
\item[(ii)] If $I=[r_0,r_1]$ and $\xi_j=r_1+1$, the new interval is $[r_0,\xi'_j-1]$. It is empty if $\xi'_j=r_0$.
\item[(iii)] If $I=[r_0,r_1]$ and $\xi_j\ne r_1+1$, the new interval is $[\xi_j,r_1]$.
\end{itemize}
This is right for the following reason. By \cref{lem:one-point}, for each $t$ the function $\Delta(\cdot,t)$ is $1$ on an interval and $0$ elsewhere. So it goes up at most once, and only by $1$. In case~(i) the new function goes up at $\xi_j$ and down at $\xi'_j$, and $\xi_j<\xi'_j$ because it is never negative. Otherwise the old one goes up at $r_0$ and down at $r_1+1$, and we add a step up at $\xi_j$ and a step down at $\xi'_j$. One step up has to cancel with a step down, so $\xi_j=r_1+1$ or $\xi'_j=r_0$. In case~(ii) the steps at $r_0$ and $\xi'_j$ are left, and in case~(iii) those at $\xi_j$ and $r_1+1$.

The interval stays the same until the next column of the list, and behind the last one it is empty, since $\Delta(s,M+Y)=0$. So each non-empty interval gives one product of an interval of rows and an interval of columns. These are at most $2\Lambda+2$ products, their union is the set of all $(s,t)$ with $\Delta(s,t)=1$, and the list is made in $\tO(\Lambda+1)$ time.

This proves (F1). The points of a short window form one strip between the lowest and the highest staircase of the rectangle $[0,M]\times[\alpha,\beta]$. Its length is at most $800S$ at the build and $801S$ later. The starts $(0,x)$ are vertices of the lowest staircase, and the ends $(M,z)$ are vertices of the highest. The difference $T(x,z)-T(x-1,z)$ can change only if the value $\pi(\xi)$ of the step from $(0,x-1)$ to $(0,x)$ changes. The list has at most $1602S+2$ products. We restrict the rows to the left side and the columns to the right side, and leave out the products that become empty.

\subsection{Selecting the best row}\label{sec:strip-select}

For each strip $\nu\ge2$ we need a structure that finds, for given $i$ and $t$, the maximum in~\eqref{eq:step}, also if $s$ is restricted to an interval. We write $K$ for $K_\nu$, $d$ for $d_{\nu-1}$, and $\Gm\le\Gm'$ for the two staircases. The rows are the $N+1=M+Y+1$ vertices of $\Gm$. Take a balanced binary tree over the rows. A node $\kappa$ stands for an interval $[s_1,s_2]$ of rows. We consider $\kappa$ only for sources $i$ and columns $t$ for which all its rows are feasible: $i\in I_\kappa$ and $t\in J_\kappa$,
where $I_\kappa=\{i:p_i\le\Gm(s)\text{ for }s_1\le s\le s_2\}$ and $J_\kappa=\{t:\Gm(s)\le\Gm'(t)\text{ for }s_1\le s\le s_2\}$. Both are intervals. Any interval of feasible rows is a union of $O(\log N)$ such nodes. We say that a step $\xi$ of $\Gm$ is \emph{inside} $\kappa$ if $s_1<\xi\le s_2$. A step stays marked until the next build, even if its point disappears.

\emph{Nodes without marked steps.} Let $\kappa$ have no marked step inside. Then within $\kappa$ the staircase $\Gm$ goes north first and then west. For suppose that it goes west into a vertex $u$ and then north. Because $\Gm=\Gm_{\nu-1}$ is the highest staircase that has certain points past it, $u+(1,1)$ is one of these points. They belong to strip $\nu$, so both steps are marked. Let $\Gm(s^*)$ be the corner; $s^*$ is the last row of $\kappa$ with the position $\Gm(s_1)_1$, and is found by binary search among the turns of $\Gm$. It dominates all vertices of the node, so $d(i,s)\le d(i,s^*)$. And $K(s,t)=K(s^*,t)$ for $t\in J_\kappa$, because no point of the strip has a position or a key
between those of $\Gm(s)$ and $\Gm(s^*)$. So $s^*$ is a best row in $\kappa$ for all $i\in I_\kappa$ and $t\in J_\kappa$.

\emph{Nodes with marked steps.} We store these nodes only, $\tO(m)$ in number. Let $\kappa$ be one of them, with the halves $\kappa'$ and $\kappa''$. For $i\in I_\kappa$ let $\theta_\kappa(i)$ be the first $t\in J_\kappa$ at which the best value in $\kappa''$ is at least the one in $\kappa'$, or $\infty$. By \cref{lem:winners} $\kappa''$ stays ahead from there on. We store $\theta_\kappa$ as a function with few pieces, in a search tree. A best row in $\kappa$ is found by going down the tree, in $\tO(1)$ time. When we come to a node that is not stored, we stop: it has no marked step inside, and its corner $s^*$ is a best row. For an interval of feasible rows we compare the best rows of $O(\log N)$ nodes.

The next lemma says how a switch can move when a point $\cs=(\js,\ks)$ of the strip appears or disappears (\cref{fig:node}). Let $[t_0,t_1]=\{t:\cs\le\Gm'(t)\}$. A point of an earlier strip changes the weights $d(i,\cdot)$ and not the matrix; this case is treated in \cref{lem:strip-selector}.

\begin{figure}[t]\centering
\begin{tikzpicture}[x=0.58cm,y=0.25cm,>=stealth]
\clip (10.4,3.4) rectangle (27,22.6);
\draw[gray!55,line width=5pt] (21,13)--(21,21)--(17,21);
\draw[thick] (21,0)--(21,7)--(16,7)--(16,12)--(13,12)--(13,21)--(0,21);
\draw[thick] (21,0)--(21,21)--(0,21);
\draw[line width=2.4pt] (17,7)--(16,7)--(16,12)--(13,12)--(13,13);
\draw[line width=2.4pt] (21,16)--(21,21)--(18,21);
\draw[thin,densely dashed] (18,16) -- (18,7);
\draw[thin,densely dashed] (18,16) -- (13,16);
\fill[gray] (17,8) circle (1.5pt);
\fill[gray] (14,13) circle (1.5pt);
\fill[gray] (19,9) circle (1.5pt);
\fill[gray] (15,15) circle (1.5pt);
\fill[gray] (20,11) circle (1.5pt);
\node[draw,circle,inner sep=1.4pt,thick,fill=white] at (18,16) {}; \node[font=\small,anchor=north east,inner sep=2.5pt] at (18,16) {$\cs$};
\node[draw,fill=white,inner sep=1.7pt] at (19,21) {}; \node[font=\small,anchor=south,inner sep=3pt] at (19,21) {$\theta_\kappa(1),\theta_\kappa(2)$ before};
\node[draw,fill=white,inner sep=1.7pt] at (21,16) {}; \node[font=\small,anchor=south west,inner sep=3pt] at (21,16) {$\theta_\kappa(1),\theta_\kappa(2)$ after};
\node[draw,fill=white,inner sep=1.7pt] at (21,15) {}; \node[font=\small,anchor=north west,inner sep=3pt] at (21,15) {$\theta_\kappa(3)$};
\node[font=\small,anchor=north east,inner sep=3pt] at (16,11) {$\kappa$};
\node[font=\small,anchor=north west] at (21.1,6.4) {$\Gm$};
\node[font=\small,anchor=west] at (21.1,18.8) {$\Gm^{\prime}$};
\end{tikzpicture}
\caption{A node $\kappa$ of the selector of a strip; only the upper right part of the block is shown, and the pivots $p_1,p_2,p_3$ are outside. The point $\cs$ appears; the grey points are those of the strip. Thick on $\Gm$: the rows of $\kappa$. They lie between the two steps of $\Gm$ through $\js$ and $\ks$, to which the dashed lines lead. Thick on $\Gm'$: the columns $[t_0,t_1]$, the only ones where a score changes. They are a part of $J_\kappa$ (grey). In $\kappa$ the values $\pi(\xi)$ of two steps change, and the switch $\theta_\kappa(i)$ moves along $\Gm'$ between two squares, for $i=1$ and $i=2$. For $i=3$ it lies before $t_0$ and stays. Outside $\kappa$, a dashed step is inside $O(\log N)$ nodes; these are treated in full.}\label{fig:node}
\end{figure}

\begin{lemma}[Switches]\label{lem:switches}
\begin{enumerate}[label=(\alph*),nosep]
\item\label{sw:mono} $\theta_\kappa(i)$ does not increase with $i$.
\item\label{sw:values} $\theta_\kappa(i)$ is $\infty$, the first element of $J_\kappa$, or $\pi(\xi)$ for a marked step $\xi$ inside $\kappa$.
\item\label{sw:event} Let $\cs$ lie in strip $\nu$, the one that $\kappa$ belongs to. Suppose that neither the step of $\Gm$ through $\js$ nor the one through $\ks$ is inside $\kappa$. If no $\pi(\xi)$ with $\xi$ inside $\kappa$ changes, then $\theta_\kappa$ stays the same. Otherwise $[t_0,t_1]\subseteq J_\kappa$, and only those $\theta_\kappa(i)$ can change that are in $[t_0,t_1+1]$, or that are $\infty$ if $t_1$ is the last element of $J_\kappa$. They have such a value again after the change.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{sw:mono} This is \cref{lem:winners} in the other direction, with the rows $s$ and the columns $i$.

\ref{sw:values} Which half is ahead can change with $t$ only where a difference $K(s,t)-K(s-1,t)$ with the step $s$ inside $\kappa$ changes, and by~\eqref{eq:kernel} this happens only at $t=\pi(s)$. For an unmarked step $\pi(s)$ is the step of $\Gm'$ through the same position or key. All $t\in J_\kappa$ are before it in the case of a position and not before it in the case of a key. So $\pi(s)$ is not in $J_\kappa$ or it is its first element.

\ref{sw:event} The set $J_\kappa$ does not depend on the points. As $\cs$ is past $\Gm$, it counts in no score from a pivot to a vertex of $\Gm$, so the weights $d(i,\cdot)$ stay the same. If no $\pi(\xi)$ changes, then the differences in \ref{sw:values} stay the same, and with them the half that is ahead at each $t$. Let $\pi(\xi)$ change. By \cref{lem:strip}, $\xi$ is $r_0(t)$ or $r_1(t)+1$ for some $t$, so it lies between the steps of $\Gm$ through $\js$ and $\ks$ or is one of them. These are not inside $\kappa$. So $\Gm(s)<\cs$ for all rows $s$ of $\kappa$, and $[t_0,t_1]\subseteq J_\kappa$. At a column outside $[t_0,t_1]$ no value changes, and the same half is ahead before and after. So if $\theta_\kappa(i)<t_0$, it stays the first column where $\kappa''$ is ahead. If $\kappa''$ is not ahead at $t_1+1\in J_\kappa$, then it is not ahead at any column up to $t_1+1$, before and after, and $\theta_\kappa(i)$ does not change.
\end{proof}

\begin{lemma}[Selector of a strip]\label{lem:strip-selector}
The structure for strip $\nu$ can be built in $\tO(m_\nu+1)$ time, where $m_\nu$ is the number of its points. If a point of an earlier strip appears or disappears, and $d(i,\cdot)$ changes by $\pm1$ on one interval, it can be repaired for this $i$ in $\tO(1)$ time. If a point appears in the strip or disappears, it can be repaired in $\tO(S+r)$ time.
\end{lemma}
\begin{proof}
\emph{Build.} We treat the nodes from below. If $I_\kappa$ or $J_\kappa$ is empty, there is no switch to compute. Otherwise we go through the possible values $t\in J_\kappa$ of $\theta_\kappa$ in increasing order. At each $t$ we look for the first $i\in I_\kappa$ for which $\kappa''$ is at least as good as $\kappa'$. The sources from there on have this property, so $i$ is found by binary search. Those of them that had it not before get $\theta_\kappa(i)=t$. If there is no such $i$, nothing is set at this $t$. The sources that are left at the end get $\infty$. This takes $\tO(1)$ time for each marked step inside $\kappa$, and each marked step is inside $O(\log N)$ nodes.

\emph{One source.} Let $d(i,\cdot)$ change on $[x_1,x_2]$. The new weights are again scores from $p_i$, so in a node that is not stored the corner is still a best row. Only nodes that contain both $x_1-1$ and $x_1$, or both $x_2$ and $x_2+1$, have a seam. There are at most two of them on each level. We go down from the root through those that are stored, and on the way back we compute $\theta_\kappa(i)$ again by binary search over $t$, if $i\in I_\kappa$ and $J_\kappa\ne\emptyset$. If not, there is nothing to compute in $\kappa$, but there may be in its halves. This changes the function $\theta_\kappa$ at one place. It uses only the weights of $i$. So if the weights of several sources change, we can treat one source after the other.

\emph{One point.} Let $\cs$ appear in the strip or disappear. The step of $\Gm$ through $\js$ and the step through $\ks$ are marked from now on, and nodes that had no marked step inside may have to be made. Two kinds of nodes are repaired: those that have one of these two steps inside, and the other ones that have a step $\xi$ inside for which $\pi(\xi)$ changes. By \cref{lem:switches}\ref{sw:event} all other switches stay. We treat all these nodes together, from the leaves up, so that the halves of a node are right when we come to it.
In a node of the first kind, one of $O(\log N)$, we compute $\theta_\kappa(i)$ again for all $i\in I_\kappa$, in $\tO(r)$ time, if $J_\kappa\ne\emptyset$. In a node of the second kind, by \ref{sw:mono} the $i\in I_\kappa$ whose switch can change form an interval. For them we repeat the sweep of the build, over $t_0$ and the new values $\pi(\xi)\in(t_0,t_1]$ for marked $\xi$ inside $\kappa$. The ones that are left at the end get $t_1+1$ if $t_1+1\in J_\kappa$, and otherwise $\infty$.

It remains to count the values in the sweeps. They belong to steps $\xi$ between the steps through $\js$ and $\ks$, with $\pi(\xi)\in(t_0,t_1]$. By the count in the proof of \cref{lem:strip} there are at most $2\cdot2S+2$ of them. Each is inside $O(\log N)$ nodes. The strip gives us a list of all of them with the new values, by the same proof; the steps whose value has not changed are in it, too, and the sweep needs them. We sort it by the values once and pass it down from the root: each node gives to each half the pairs whose steps are inside it, and we do not go into a node that has neither a step with a changed value nor one of the steps through $\js$ and $\ks$ inside.
\end{proof}

\subsection{A local event}\label{sec:layer-event}

\paragraph{Versions.} The range tree of $K_\nu$, the functions $d_\nu(i,\cdot)$ and the selectors are changed by copying paths, so each of them exists in the states $\up$ and $\dn$. The searches (A) and (B) below ask only about the state $\up$. If $\cs$ appears, they use the matrix, the weights and the selector after the repair in the procedure, and if $\cs$ disappears, those before it. The numbers $r_0(t),r_1(t)$ compare the two states and do not belong to either.

\begin{procedure}{$\op{Legs}(\cs,\pm)$: a relevant point appears in strip $\nu_0$ or disappears. Returns for each $i$ the interval on which $b_i$ changes.}
\pl{0}{change the matrix of strip $\nu_0$ (\cref{lem:strip}); this gives $r_0(t)$ and $r_1(t)$; \ \textbf{if} $\nu_0\ge2$: repair the selector of strip $\nu_0$}
\pl{0}{\textbf{for} each $i$ with $p_i<\cs$: \ $H_i:=$ the $t$ at which $d_{\nu_0}(i,t)$ changes, by (A); \quad for all other $i$: $H_i:=\emptyset$}
\pl{0}{add $\pm1$ on $H_i$ to the stored function $d_{\nu_0}(i,\cdot)$, for all $i$}
\pl{0}{\textbf{for} $\nu=\nu_0+1,\dots,g$ \textbf{and} each $i$ with $H_i\ne\emptyset$:}
\pl{1.5}{repair the selector of strip $\nu$ for $i$ and the change of $d_{\nu-1}(i,\cdot)$ on $H_i$}
\pl{1.5}{$H_i:=$ the $t$ at which $d_\nu(i,t)$ changes, by (B); \quad add $\pm1$ on $H_i$ to $d_\nu(i,\cdot)$}
\pl{0}{\textbf{return} $H_i\cap[0,Y]$ for each $i$}
\end{procedure}

\paragraph{What is returned.} In the loops $H_i$ belongs to a whole staircase, and the next strip needs all of it. The last staircase $\Gm_g$ goes north from $(M,0)$ to $(M,Y)$ and then west. So $\Gm_g(z)=(M,z)$ and $b_i(z)=d_g(i,z)$ for $z\le Y$, and $b_i$ changes exactly on $H_i\cap[0,Y]$. The other elements of $H_i$ belong to ends on the upper side; there can be such elements when $b_i$ does not change at all. For the first legs the procedure runs in the turned block. If it returns $[z_1,z_2]$ there, then $a_i$ changes on $[Y-z_2,Y-z_1]$.

\paragraph{Full columns.} In strip $\nu_0$ we look at the columns $t\in[t_0,t_1]$, those with $\cs\le\Gm_{\nu_0}(t)$. Such a column is \emph{full} if $[r_0(t),r_1(t)]\ne\emptyset$, that is, if some value $K_{\nu_0}(s,t)$ changes. The full columns need not form an interval (\cref{fig:full}). So a binary search must not ask its question at any column. Let $u(t)$ be the first full column $\ge t$, or $\infty$ if there is none. It is found in $\tO(1)$ time by binary search in the sorted list of the $O(S)$ pieces of \cref{lem:strip}.

\begin{figure}[ht]\centering
\begin{minipage}{.42\linewidth}\centering\begin{tikzpicture}[x=0.42cm,y=0.42cm]
\draw[gray!40,very thin] (0,0) grid (9,9);
\draw[line width=1.1pt,gray] (9,0)--(9,4)--(2,4)--(2,9)--(0,9);
\draw[line width=1.1pt] (9,0)--(9,9)--(0,9);
\fill[gray!60] (1,3) circle (.17);
\fill[gray!60] (2,4) circle (.17);
\fill[black] (3,5) circle (.17);
\fill[black] (4,8) circle (.17);
\fill[gray!60] (6,1) circle (.17);
\fill[black] (9,6) circle (.17);
\draw[fill=white] (2.8,-0.2) rectangle ++(.4,.4);
\draw[fill=white] (-0.2,1.8) rectangle ++(.4,.4);
\node at (8,7) {$\ast$}; \node[font=\small,below left=-1pt] at (8,7) {$\cs$};
\draw[fill=black] (9,7) circle (.2); \node[font=\footnotesize,right=2pt] at (9,7) {$7$};
\draw[fill=white] (9,8) circle (.2); \node[font=\footnotesize,right=2pt] at (9,8) {$8$};
\draw[fill=white] (9,9) circle (.2); \node[font=\footnotesize,above=2pt] at (9,9) {$9$};
\draw[fill=black] (8,9) circle (.2); \node[font=\footnotesize,above=2pt] at (8,9) {$10$};
\node[font=\small,gray] at (4.6,3.4) {$\Gm_1$}; \node[font=\small] at (1.2,8.35) {$\Gm_2$}; \node[font=\small,below] at (3,-.15) {$p$};
\end{tikzpicture}\end{minipage}\hfill
\begin{minipage}{.55\linewidth}\centering\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}lcccc@{}}\toprule
column $t$ & $7$ & $8$ & $9$ & $10$\\
vertex $\Gm_2(t)$ & $(9,7)$ & $(9,8)$ & $(9,9)$ & $(8,9)$\\\midrule
rows that gain, $[r_0(t),r_1(t)]$ & $[13,13]$ & -- & -- & $[6,9]$\\
full & yes & no & no & yes\\
$u(t)$ & $7$ & $10$ & $10$ & $10$\\
best rows at $t$, state $\up$ & $[5,7]$ & $[5,7]$ & $[5,7]$ & $[6,7]$\\
$\op{Low}(t)$ & no & yes & yes & yes\\
$\op{High}(t)$ & no & no & no & no\\
$t\in H$ & no & no & no & yes\\
\bottomrule\end{tabular}\end{minipage}
\caption{Full columns in an example of the search~(A). The vertices $(3,0)$ and $(0,2)$ (white squares), which take the place of the pivots, and the points are chosen freely, so this is not a state of a copy that was built from a block. The strips are made with $S=2$. The points are $(1,3),(2,4),(6,1)$ (grey) and $(3,5),(4,8),(9,6)$ (black). The black ones are strip $2$, between $\Gm_1$ and $\Gm_2$. The point $\cs=(8,7)$ appears. The table is for $p=(3,0)$. The columns 7 and 10 are full, but those between them are not.}\label{fig:full}
\end{figure}

\paragraph{(A) The search in strip $\nu_0$.} The rows are the feasible rows $s$ of~\eqref{eq:step} with the weights $d_{\nu_0-1}(i,s)$; for $\nu_0=1$ this is the row $s_i$ alone. At a full column $t$ the values of the rows in $[r_0(t),r_1(t)]$ differ by $1$ in the two states, and all others are equal. So as in \cref{lem:interval}, $t\in H_i$ if and only if $t$ is full and all best rows for $i$ and $t$ in the state $\up$ lie in $[r_0(t),r_1(t)]$. We ask two questions about a column $t$, both \emph{at the column} $u(t)$:
\begin{itemize}[nosep]
\item[] $\op{Low}(t)$: are all best rows at $u(t)$ at least $r_0(u(t))$?
\item[] $\op{High}(t)$: is some best row at $u(t)$ greater than $r_1(u(t))$?
\end{itemize}
If $u(t)=\infty$, both answers are yes.

\begin{lemma}[Search with full columns]\label{lem:full}
Both answers are no up to some $t$ and yes from there on. Let $a$ and $b$ be the first $t\in[t_0,t_1]$ with the answer yes to $\op{Low}$ and to $\op{High}$, or $t_1+1$ if there is none. If $a<b$, then $H_i=[u(a),b-1]$, and otherwise $H_i=\emptyset$.
\end{lemma}
\begin{proof}
As $t$ increases, $u(t)$ and the best rows do not decrease, and $r_0,r_1$ do not increase from one full column to the next. This gives the first claim. A full column $t$ has $u(t)=t$. So it is in $H_i$ if and only if $\op{Low}(t)$ is yes and $\op{High}(t)$ is no, that is, if $a\le t<b$. If $a\ge b$, there is none. Let $a<b$. As $\op{High}(b-1)$ is no, $u(b-1)$ is finite. If $b-1$ were not full, then $b\le t_1$ and $u(b)=u(b-1)$, and $\op{High}(b)$ would be no, too. So $b-1$ is full, and $u(a)\le u(b-1)=b-1$. Hence $u(a)$ is the least and $b-1$ the greatest element of $H_i$, and $H_i$ is an interval by \cref{lem:one-point}.
\end{proof}
So two binary searches over $t$ find $H_i$. In \cref{fig:full}, $\op{Low}$ is no at $7$ and yes from $8$ on, and $\op{High}$ is never yes. So $a=8$ and $b=11$. The column $8$ is not full, and $H=[u(8),10]=\{10\}$.

\paragraph{(B) The search in a later strip.} The weights change on the old $H_i=[x_1,x_2]$, which is the same for all $t$. We search only among the columns with a feasible row. By \cref{lem:cut-split} these are the $t$ with $p_i\le\Gm_\nu(t)$. They form an interval, and two binary searches find its ends. By \cref{lem:interval} the new $H_i$ consists of those among them for which all best rows in the state $\up$ lie in $[x_1,x_2]$. Let $a$ be the first of these columns where all best rows are at least $x_1$, and $b$ the first where some best row is greater than $x_2$. If one of them does not exist, we take the number behind the last of these columns for it. We find $a$ and $b$ by binary search. If $a<b$, then the new $H_i$ is $[a,b-1]$, and otherwise it is empty.

In both searches, whether all best rows are $\ge r_0$, say, is decided by comparing the maximum over all feasible rows with the maximum over those below $r_0$. If there are none below $r_0$, their maximum is $-\infty$. For this we need the selector for intervals of rows.

\begin{lemma}\label{lem:layer}
The structure for the legs of a layer has the properties \textnormal{(i)} and \textnormal{(ii)}, and it can be built in $\tO(m_W+1)$ time. So \textnormal{(F2)} holds.
\end{lemma}
\begin{proof}
By induction over the strips, the sets $H_i$ and the functions $d_\nu(i,\cdot)$ are right, as shown above. An event costs $\tO(S)$ for the matrix of strip $\nu_0$, $\tO(S+r)$ for its selector, and $\tO(1)$ for each of the $rg$ pairs $(i,\nu)$. This is $\tO(S+(r+1)(1+D/S))$. The intervals $H_i\cap[0,Y]$ are those of~(ii). A value $b_i(z)=d_g(i,t)$ with $\Gm_g(t)=(M,z)$ is a stored value plus a sum over a range tree, in either state. The build takes $\tO(m_\nu+1)$ time for each strip, besides the turns of the staircases, and $\tO(m_W+r)$ for the static scores and the staircases. Here $r\le m_W$, and since $\Lambda\le m_W$, there are at most $1+m_W/S$ strips.
\end{proof}

\paragraph{The build of a copy.} It remains to show that $\Build$ takes $\tO(M)$ time.

\begin{procedure}{$\Build(\Pts_0,f)$}
\pl{0}{build the structure of \cref{lem:static} for $T_0$; $\Keys:=$ the keys of $\Pts_0$}
\pl{0}{\textbf{for} each scale $D=S,2S,4S,\dots\le M$: \ find $\beta_1,\beta_2,\dots$ by binary search with $T_0$; \textbf{for} each window $W$:}
\pl{1.5}{\textbf{if} $D=S$: build the matrix of $W$ and its switch tree, and go to the next window}
\pl{1.5}{compute the ranks of the points in $W$; \textbf{for} $q=1,\dots,Q$: \textbf{if} at least one and at most $m_W/D$ points have the rank given by $\chi_q$, build a layer:}
\pl{3}{for the first and the second legs: staircases, matrices of the strips, static scores, selectors}
\pl{3}{the first tree, then the second tree}
\end{procedure}

The structure for $T_0$ takes $\tO(M)$ time and is read in $\tO(1)$ time. We sort the points of the block once by their keys. For each scale the intervals $(\beta_j,\beta_{j+1}]$ take their points from the front of this list, and a window gets the points of its one or two intervals and sorts them by position. The ranks are computed point by point, in this order, in $\tO(m_W+1)$ time~\cite{Fredman75}. The side rank of a relevant point $c$ is $1+\ch((0,0),c-(1,1))$, where only the points count that are relevant for the same legs. We read these numbers from a structure of \cref{lem:static-scores} with the single source $(0,0)$. A window without points gets an empty tree. By (F1), (F2) and \cref{lem:switch} everything else takes $\tO(m_W+1)$ time for each short window and each layer. There are $O(\log M)$ scales and at most $Q$ layers in a window, and by \cref{lem:windows}\ref{win:number} the sum of $m_W+1$ over the windows of one scale is $O(M)$. So the build takes $\tO(M)$ time, and the proof of \cref{thm:block} is complete.

\section{The total cost, amortised}\label{sec:cube-cost}

We now have \cref{thm:block,thm:sampling}. This section proves \cref{thm:cube} with one change: the bound in part~\ref{cube:time} is amortised.

\begin{theorem}[Amortised version]\label{thm:cube-amortised}
\Cref{thm:cube} holds with the following in place of \ref{cube:time}: for every $t'\le t$ the first $t'$ assignments, with their reports, take at most $t'\cdot O(n^{1/3}\log^C(n+U))$ time together.
\end{theorem}
\begin{proof}
\emph{Parameters.} Let $S=\max(2,\lceil n^{1/3}\rceil)$ and $M=S^2$. So $M=O(n^{2/3})$, and there are $n'=\lceil n/M\rceil=O(n^{1/3})$ blocks. By \cref{lem:true-history} an error has probability at most $(n'+4t)(2M)^2(31/32)^Q$. As $t\le n^B$, this is at most $n^{-B}$ for some $Q=O(\log n)$, where the constant depends on $B$ only. The random numbers have $Q\lceil\log_2(1600M)\rceil=O(\log^2n)$ bits. We assume from now on that no error occurs.

\emph{Preprocessing.} We go through the blocks from left to right. If the points of a block are added to the set of tails in the order of their positions, a point with the key $y$ makes $y$ a tail, and the next larger tail, if there is one, disappears~\cite{Fredman75}. This takes $\tO(1)$ time for each point. The sets of tails at the $n'$ boundaries are versions of \emph{one} tree that is changed by copying paths. (Separate trees would take up to $n'n$ time.) Then each block is built in $\tO(M)$ time. All this takes $\tO(n'M)=\tO(n)$ time.

\emph{Assignments.} An assignment has at most two events. By \cref{thm:block} one event takes $\tO(S+M/S)$ time in its own block, and $\tO(1)$ time in each of the at most $n'$ later blocks and at each boundary. A block is built again after $\lfloor S/2\rfloor$ local events. We charge the $\tO(M)$ time to these events, $\tO(M/S)$ to each. So the first $t'$ assignments take
\[ t'\cdot\tO\bigl(S+M/S+n/M+1\bigr)=t'\cdot\tO(n^{1/3}) \]
time.
\end{proof}

For any $S\ge2$ and $M>S$ that are at most polynomial in $n+U$, the method takes $\tO(S+M/S+n/M)$ time. The product of the three terms is $n$, so their sum is never less than $n^{1/3}$. This is a limit of the choice of $S$ and $M$ in this method, not of the problem.

\section{Every single assignment: copies in the background}\label{sec:background}

The amortised version has one expensive step: a block is built again within one assignment, in $\tO(M)=\tO(n^{2/3})$ time. All else is already bounded for each assignment. We now build the next copy of a block while the present one still answers. This is a standard idea, and \cref{sec:worst} uses it, too. What is special here is the kind of events. An event in the block itself is rare for the block but expensive. An event from an earlier block is cheap, but one assignment, with its two events, causes up to $2(n'-1)\approx2n^{1/3}$ of them.

\paragraph{The structure.} Let $q=\lfloor S/2\rfloor\ge1$. Each block has a \emph{present copy}, which does all events at once and answers, a \emph{job}, which makes the next copy, and a counter for the local events since the last \emph{order}. When a copy is \emph{ordered}, the job is to build it for the points of the block and the incoming profile at this moment. Later events at the block are done on the present copy, and they are also written into a \emph{log}, a queue. When the build is finished, the job performs the logged events on its new copy, in their order. After $q$ local events since the order, the new copy takes over, and the next one is ordered. In preprocessing we build the first copy and order the second one.

\paragraph{Who pays.} By \cref{thm:block} there is a number $G=\tO(1)$ such that an external event takes at most $G$ steps, a local event at most $G(S+\lfloor M/S\rfloor)$ and a build at most $G(M+1)$. We measure the work of a job in units of $G$ steps:
\[ \text{build: }M+1,\qquad\text{logged external event: }1,\qquad\text{logged local event: }V=S+\lfloor M/S\rfloor . \]
Let $R$ be the number of units that a job has left. In one \emph{round} the job does at most $G$ steps. So a round reduces $R$ by at least $1$ unless $R=0$.
\begin{procedure}{The job of a block, with the budget $G$ of a round, $V=S+\lfloor M/S\rfloor$ and $X=\lfloor(M+1)/q\rfloor+1$}
\pl{0}{$\op{Round}$: \textbf{if} no piece of work is unfinished, begin the next one: the build that was ordered, and after it the first event in the log; \textbf{if} there is none, return; do $G$ steps of the piece, or fewer if it ends}
\pl{0}{\emph{external event}: do it on the present copy; append it to the log; do $1$ round}
\pl{0}{\emph{local event}: do it on the present copy; append it to the log; do $V+X$ rounds; \textbf{if} it is the $q$-th one since the last order: the new copy replaces the present one, and the next copy is ordered}
\end{procedure}

An external event adds $1$ to $R$ and pays for one round, so $R$ is not larger than before: external events never delay the job. A local event adds $V$ to $R$ and pays for $V+X$ rounds. So $R$ falls by $X$, or becomes $0$.

\begin{lemma}\label{lem:background}
Let the budget of a round be at least $G$. When a new copy takes over, its job is finished: it has done all logged events. No copy ever sees more than $S$ local events. After every event a job has at most $M+1$ units left.
\end{lemma}
\begin{proof}
At the order $R=M+1$. External events do not increase $R$, and each of the $q$ local events reduces it by $X$ or to $0$. Since $qX\ge M+1$, $R=0$ after the $q$-th one. The new copy has then seen $q$ local events, those in the log. It answers until the next copy takes over, which is after $q$ more. So it sees at most $2q\le S$ local events. The first copy sees only $q$.
\end{proof}

Each entry of a log is at least one unit of work. So after every event a log has at most $M+1$ entries, and an array of $M+2$ cells is enough for it.

External events do not count for the age, because the definition of ``covered'' does not depend on the profile $f$. They pay for one round and not for a whole logged event: a local one costs $\tO(S)$, and in $n^{1/3}$ blocks this would be $\tO(n^{2/3})$ for one assignment.

\paragraph{What the work reads.} A job is paid in parts, so we have to check the condition of \cref{sec:prelim}. It runs over many assignments, while the array and the profiles change. It reads only four things.
\begin{enumerate}[nosep]
\item The random numbers. They never change.
\item The points of the block at the time of the order. The array itself is overwritten, so each block also keeps its cells in a balanced search tree that is changed by copying paths. The job gets the root of the version at the order.
\item The profile $f$ at the order, and one entry of the log for each logged event: its point or its interval, the sign of the change, and the profile $f$ before and after it. The trees of the tails are changed by copying paths, too. So an entry consists of numbers and of roots of trees that are never written to again. The log itself grows in the meantime. But the job takes an entry out of it in one step, when it begins this piece of work, and keeps it until the piece is finished.
\item Its own unfinished copy. Nobody else has access to it before it takes over.
\end{enumerate}

\begin{proof}[Proof of \cref{thm:cube}]
We use the parameters of \cref{sec:cube-cost}. An assignment has at most two events. An event makes one local event at one block. This takes $\tO(S+M/S)$ time on the present copy, and $(V+X)G=\tO(S+M/S)$ for the job. It also makes at most $n'$ external events, each with $\tO(1)$ time on the present copy and $G=\tO(1)$ for the job. To take over a copy is to replace a pointer. (The memory of the old copy can be given back in parts, as in \cref{sec:worst}.) So every single assignment takes $\tO(S+M/S+n/M+1)=\tO(n^{1/3})$ time.

In the true history of $t$ assignments there are at most $2n'+2t$ copies, and each event gives a new set of points to at most two of them. So in \cref{lem:true-history} we have to replace $n'+4t$ by $2n'+6t$, and $Q=O(\log n)$ is still enough. By \cref{lem:background} the age of a copy is at most $S$. On the event of \cref{lem:true-history} all copies, also the unfinished ones, work as in \cref{thm:block}, and all lengths are right. Preprocessing still takes $\tO(n)$ time.
\end{proof}

\paragraph{The budget and the exponent.}\label{par:budget} The program has to know how much work to do in one round. In the text this is $G$, a constant times a fixed power of $\log(n+U)$ and a power of $Q$ for which the bounds of \cref{thm:block} hold. In the formal program it is explicit. Let $L'=\lfloor\log_2(n+M+U+5)\rfloor+1$. The budget of a round is
\[ 2^{300}(Q+1)^2\,L'^{\,44}, \]
and it is computed in preprocessing. By the formal proof a unit of work takes at most $\kappa\cdot2(Q+1)^2L'^{\,44}$ steps for a constant $\kappa$, and the Lean kernel checks that $\kappa\le2^{299}$. So on the event of \cref{lem:true-history} no job is late when its copy has to take over. As $Q=O(\log n)$, the factor $(Q+1)^2$ brings two more logarithms, and $C=46$ for every single assignment, as in the amortised bound.

The program has a branch for late jobs all the same, as a safeguard. Such a job is thrown away, and a new copy is built at once. It starts from the same points as the next copy, which is ordered at this moment, so there are no new pairs of a copy and a point set. Hence the lengths are right for \emph{every} budget, if all point sets in the true history are covered.

We did not try to reduce these numbers. In the formal theorem the constant in $O(\cdot)$ is $2^{662}(3B+8)^2$, for integers $B$. With $B=1$, $U=n$ and the natural logarithm of the formal theorem, this bound for an assignment is below $n\log_2n$ only from about $n=10^{509}$ on (for \cref{thm:space} below, from about $2\cdot10^{513}$ on). So these are statements about growth. All numbers in this paragraph are those of the program in \cref{tab:lean}. A second formal program follows our procedures (\lean{thm_cube_text}, see \cref{sec:formal}); it gets its budget as a number, made of the same kind of factors with a constant that is not displayed, and for a smaller budget nothing is proved about it.

\paragraph{Space.} The structure above may need more and more memory the longer it runs. Its trees share most of their nodes at first, but this can get lost, and we prove no bound. So we also build the \emph{whole} structure again and again in the background, as in \cref{sec:worst}.

\begin{theorem}[Space]\label{thm:space}
There is a variant of the structure of \cref{thm:cube} with the same properties, for which in the same event the space is at most $O(n\log^C(n+U))$ words after preprocessing and after each assignment.
\end{theorem}
\begin{proof}
Time is divided into \emph{periods} of $2M$ assignments. At the beginning of a period a new structure of \cref{thm:cube} is ordered for the array of this moment, with the old random numbers. During the first $M$ assignments of the period it is built, and each of them pays an equal part. During the other $M$ it catches up: each assignment performs two logged assignments of this period on it, the last time the present one and the one before. So at the end of the period it has seen all $2M$. It takes over, the old structure is dropped, and the next one is ordered. In preprocessing we build the first structure.

\emph{Time.} The build takes $\tO(n)$ steps, so each part has $\tO(n/M)=\tO(n^{1/3})$. The logged assignments take $\tO(n^{1/3})$ each.

\emph{What the work reads.} The build is paid in parts. It reads the random numbers, the array for which the previous structure was ordered, and the list of the assignments between that order and its own; in the first period, the initial array and an empty list. None of these is changed any more. The build makes its array from the last two, and keeps a copy of it for the next order. The catching up reads the log of the present period, which still grows. But each part of it begins and ends within one assignment: assignment number $M+j$ of the period, $1\le j\le M$, is first written into the log, and then the entries $2j-1$ and $2j$ are performed on the new structure. They are there, as $2j\le M+j$.

\emph{Correctness.} As long as all lengths are right, every structure starts from an array of the true history and gets the assignments that follow in it. The dates of the orders are fixed. A structure that performs $t_0$ assignments has at most $2n'+6t_0$ pairs of a copy and a point set, as in the proof of \cref{thm:cube}. Until assignment $t$ there are at most $t/(2M)+2$ structures, and every assignment is performed on at most two of them. As $n'\le S\le M$, this gives at most $(t/(2M)+2)\cdot2n'+12t\le4n'+13t$ pairs, in place of $n'+4t$ in \cref{lem:true-history}. As $t\le n^B$, $Q=O(\log n)$ is enough, with a constant that depends on $B$ only.

\emph{Space.} The structure that answers was ordered one period ago, and the one that was dropped last two periods ago, unless they were built in preprocessing. So everything that is stored was made in preprocessing or in the last three periods, the present one included. A step makes $O(1)$ words, and a period has $2M\cdot\tO(n^{1/3})=\tO(n)$ steps, and so has preprocessing. The dropped structure is given back in parts during the present period, which costs $\tO(n/M)=\tO(n^{1/3})$ time for each assignment.
\end{proof}
The formal proof has $C=46$ here, too, for the time and for the space. There the build has an explicit budget of the same kind, which is always enough on the event above. There is again a branch for a structure that is late after the first $M$ assignments of its period: it is built at once, still for the array at the beginning of the period.

\paperpart{Lower bounds}\label{part:lower}
\section{Lower bounds for whole-array LIS}\label{gl:section}

Online Boolean matrix-vector multiplication (OMv) gives us an $n\times n$
Boolean matrix and then $n$ Boolean vectors of length $n$. We must output
each product, using OR and AND, before seeing the next vector. For any fixed
$\eps>0$, the OMv conjecture~\cite[Conjecture~1.1]{HKNS15} rules out a
randomised algorithm with worst-case total time $O(n^{3-\eps})$, including
preprocessing, that gets all products right with probability at least $2/3$
on each input.

An array $X$ holds one-word integers, possibly repeated. A point assignment
sets one entry. A \emph{chain} is a strictly increasing subsequence.
Write $\LIS(X)$ for the length of a longest chain in the whole array.

Both problems use a uniform word RAM. One word can address any input
position. Its width is computable in polynomial time from the matrix
dimension $n$ or the array length $N$. We include the time to compute the
array word width when choosing the setup exponent $k$. We assume
the OMv conjecture for $\Theta(\log(n+1))$-bit words with any sufficiently
large fixed constant factor. We can simulate each operation on a smaller
word, including overflow, in constant time.

\begin{theorem}\label{gl:thm}
Assume the OMv conjecture. Fix $a\ge0$, a polynomial $P$, a constant
$c>0$ and a nonnegative function $\eta$ tending to zero. Suppose one
randomised word RAM has the following guarantees for every array length
$N\ge1$. Words have $\Theta(\log(N+1))$ bits. A fixed polynomial in $N$
with integer coefficients bounds all addresses on every run.

For every initial array $X$ and every finite stream of $U\ge0$ point
assignments, both fixed before any random bits are drawn, the structure
reports $\LIS(X)\bmod 2$ online after each assignment, before it receives
the next. Each answer has error probability at most $1/3$. Expected total
time, including preprocessing and all reports, is at most
\[
                        P(N)+c\,U N^{a+\eta(N)} .
\]
Then $a\ge1/5$.
\end{theorem}

We use $P(N)+U N^{a+o(1)}$ as shorthand for the displayed bound.
It allows $P(N)$ once, however long the stream. The $o(1)$ depends only
on $N$. The factor $c$ applies even at $N=1$. Taking the low bit gives
the same lower bound for exact length. The conclusion excludes a uniform
exponent below $1/5$. It leaves equality open.

\subsection{How to select a line}

Let $A,B,C$ be positive integers. Integer intervals include both endpoints.
A Boolean matrix $M$ has $C$ rows and $AB$ columns
$(i,r)\in[1,A]\times[1,B]$. Let $v$ be a Boolean vector on these columns.
Extend both by zeros outside the column set, including at $i=0$.
A \emph{hit} in row $j\in[1,C]$ is a column with $M_{j,i,r}v_{i,r}=1$.
Each column lies on one line $\ell=r+ij$. Put $w=B+AC$.
For $\ell\in[1,w]$ let
\[
 P_{j,\ell}=\bigvee_{i=1}^{A}(M_{j,i,\ell-ij}\land v_{i,\ell-ij}).
 \qquad\text{Then}\qquad (Mv)_j=\bigvee_{\ell=1}^w P_{j,\ell}.
\]
Store $v$ once, in $A$ lists, one per $i$. Set the row by editing the
ends of the array. One entry, the \emph{marker}, selects the line.
The length will fall short of a known target by exactly $P_{j,\ell}$.
Thus parity tells us whether the line contains a hit.

For a positive integer $d$, take $A=C=d$ and $B=d^2$. There are $d^3$
vector bits and $2d^2$ lines per row. We will use $O(d^3)$ assignments
per vector on $\Theta(d^5)$ entries. For one copy, the expected total time over $u$ vectors,
including setup and all reports, is at most $P(N)+O(u d^{3+5a+o(1)})$.
The term per vector saves a power of $d$ over scanning all $d^4$ matrix entries if $a<1/5$.

\paragraph{Why the bins alternate.}
Divide the values into ordered \emph{bins}. A chain cannot go to a lower bin.
Yet on line $\ell$ the coordinate $r=\ell-ij$ drops by $j$ per list.
Set $S=2C+1$ and give $(i,r)$ bin $z(i,r)=2r+Si$.
Then $z(i,\ell-ij)=2\ell+i(S-2j)$. We chose the smallest integer $S$
that keeps the step positive even at $j=C$. Since $2r$ is even and $S$ is
odd, a bin has the parity of its list. In the segment between two lists,
the bin tells us which list can have a candidate there.

\subsection{The array}\label{gl:array}

Put $Z=2w+(A+1)S$ and use bins $1,\ldots,Z$. Within a bin the values are
ordered by their integer \emph{offsets}, with ties preserved. A
\emph{sentinel} exceeds all bins. The position order in $X$ is
\[
  \text{left list},\quad
  (\text{boundary }i,\ \text{segment }i)_{i=0}^A,\quad
  \text{right list},\quad \text{sentinel}.
\]

\paragraph{Boundaries.}
Call bin $z$ \emph{proper} at $i$ if $z\equiv i\pmod 2$.
Then $z=z(i,r)$ for a unique integer $r=(z-Si)/2$, even outside the list.
Boundary $0$ is the marker at offset $0$ in bin $2\ell$.
Put $q=2C+2$. At boundary $i\in[1,A]$ list one \emph{candidate}
$(i,r)$ of offset $qv_{i,r}$ in bin $z(i,r)$ for each $r$ from $w-i$
down to $1-iC$. This includes all real columns and every $r=\ell-ij$.
Bins decrease from $2w+(2C-1)i$ to $2+i$, within $[1,Z]$.
A chain takes at most one candidate per list.

\paragraph{Why each height occurs twice.}
Each segment has layers of heights $1,\ldots,C,C,\ldots,1$ in order.
At height $t$ list all $Z$ bins in decreasing order, with an increasing
run of $W_t=8t+8$ entries in each. A chain uses at most one bin per layer.
Each end offers $p_j=8j+4$ entries per bin at row $j$. An extra step
of one bin costs $p_j$ entries at the ends.

Only the $g_j=2(C+1-j)$ layers with $t\ge j$ offer more than $p_j$.
At the target length they must occupy $g_j$ consecutive bins.
The advance is $g_j-1=S-2j$, the step from $(i,r)$ to $(i+1,r-j)$.
As $j$ rises by one the step drops by two, so we need two fewer layers.
The marker fixes the first bin of segment $0$ at $2\ell$.
The first and last of the $g_j$ layers both have height $j$.
Even for $j=C$ they occupy distinct bins, so each can fit its own boundary.

\paragraph{Runs.}
Segment $i$ uses start runs in bins proper at $i$, and end runs in
bins proper at $i+1$. The offsets in order are
\[
\begin{array}{ll}
  \text{Start at }z(i,r),\quad\mu=2t+M_{t,i,r}
        & [1,\mu],\quad[q+1,q+W_t-\mu],\\[2pt]
  \text{End} & [-(W_t-2t),-1],\quad[1,2t].
\end{array}
\]
Neither run contains $0$ or $q$. The \emph{middle} of a run consists of
its offsets strictly between them. For fixed $i,z$ the runs are nested sets.
From $t$ to $t+1$ the start middle grows by one to three and $W_t$ by eight.
The two parts of an end run grow by six and two.

Between an end run and a start run of height $j$ in its bin, a candidate
at $0$ rules out the $2j$ middle entries before it. At $q$ it rules out
the $2j+M_{j,i,r}$ middle entries after it. This costs one extra entry
exactly at a hit (\cref{gl:fig}).

\paragraph{Ends.}
List bins in increasing order and slots $h=0,\ldots,p_C-1$ in order
per bin. At row $j$ activate $h<p_j$ at offsets $-2W_C+h$ on the left
and $2W_C+h$ on the right. Since $p_C<W_C$, these lie below and above
the runs and candidates in that bin. Fill inactive slots with sentinels.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\footnotesize,line width=.45pt]
\begin{scope}[x=.34cm,y=.25cm]
\foreach \h/\z in {0/10,3/13,6/16,9/19}{
  \draw[black!38,densely dashed] (0,\h) -- (21,\h);
  \node[left] at (-.2,\h) {$\z$};}
\node[above] at (-1,9.5) {bin};
\node[below] at (-1,-.6) {$t$};
\foreach \s in {0,1,2}{
  \begin{scope}[shift={({7*\s},0)}]
  \node[above] at (3.5,9.5) {segment $\s$};
  \foreach \k/\t in {1/1,2/2,3/3,4/3,5/2,6/1}{
    \node[below] at (\k,-.6) {$\t$};
    \foreach \h in {0,...,9}{\fill[black!25] (\k,\h) circle (.52pt);}}
  \draw[blue!65!black,thick] (0,{3*\s}) -- (2,{3*\s}) -- (5,{3*\s+3}) -- (7,{3*\s+3});
  \foreach \k in {2,...,5}{\fill (\k,{3*\s+\k-2}) circle (1.7pt);}
  \end{scope}}
\foreach \x/\h/\txt in {0/0/marker,7/3/{$(1,3)$},14/6/{$(2,1)$}}{
  \node[above,inner sep=2pt,fill=white] at (\x,{\h+.35}) {\txt};
  \fill[blue!65!black] (\x,\h) ++(-2.2pt,-2.2pt) rectangle ++(4.4pt,4.4pt);}
\end{scope}
\begin{scope}[shift={(8.05,0)},x=.42cm,y=.25cm]
\node[above] at (8,9.5) {Offsets in bin $13$ at the first list};
\foreach \h/\txt in {7.7/before,4.5/candidate,1.3/after}
  \node[anchor=west,inner sep=0pt] at (-.5,\h) {\txt};
\draw[fill=blue!9,draw=blue!65!black] (2.9,6.6) rectangle (11.5,8.8);
\node at (5.15,7.7) {$-20,\ldots,-1$};
\foreach \x in {1,...,4} \node at ({7+\x},7.7) {$\x$};
\node[draw,dashed,black!65,inner sep=2pt] at (7,4.5) {$0$};
\node at (10,4.5) {or};
\node[fill=blue!65!black,text=white,inner sep=2.3pt] at (13,4.5) {$8$};
\foreach \x in {1,...,5}{
  \node at ({7+\x},1.3) {$\x$};
  \draw[black!65] ({6.7+\x},.3) -- ({7.3+\x},2.3);}
\draw[fill=blue!9,draw=blue!65!black] (13.35,.2) rectangle (16.6,2.4);
\node at (15,1.3) {$9,\ldots,27$};
\node[below] at (10,-.6) {five entries lost};
\end{scope}
\end{tikzpicture}
\caption{Take $A=2$, $B=4$, $C=3$, $j=2$ and $\ell=5$. Each column of dots
is a layer of height $t$. Black dots show chosen runs. Squares show
the marker and candidates $(1,3),(2,1)$ in bins $10,13,16$. At $(1,3)$
the matrix bit is one. Offset $8$ costs five later entries.
The dashed $0$ would cost four earlier ones.}\label{gl:fig}
\end{figure}

\subsection{The length of a longest chain}

Fix row $j$ and put $p=p_j$. Each layer with $t\ge j$ offers a bonus
$W_t-p=8(t-j)+4$ over $p$. Define the total bonus per segment and
the target length by
\[
  R_j=2\sum_{t=j}^C(W_t-p)=8(C+1-j)^2,\qquad
  H_j=p(Z+A+2)+(A+1)R_j-2jA+A+2 .
\]

\begin{lemma}\label{gl:score}
For every vector $v$, row $j$ and marker setting $\ell$,
$\LIS(X)=H_j-P_{j,\ell}$.
\end{lemma}

\begin{proof}
A chain takes at most one sentinel. Any chain without one can append
the last. Thus deleting all sentinels lowers the optimum by exactly one.

\smallskip\noindent\emph{A chain on the line.}
For $0\le i\le A+1$ put $z_i=2\ell+i(S-2j)$.
All bins fit since $2\le z_0$ and $z_{A+1}\le 2w+(A+1)S=Z$.
Take the marker and, at each list $i$, candidate $(i,\ell-ij)$ in bin
$z_i$. In segment $i$ use layers $j,\ldots,C,C,\ldots,j$ in order.
Take one full run per layer in consecutive bins $z_i$ through $z_{i+1}$.
These are $g_j$ runs with $pg_j+R_j$ entries in all. The first is a
start run and the last an end run by the parities of $z_i,z_{i+1}$.

At a candidate of offset $0$ remove the preceding middle. At $q$ remove
the following middle. The remaining runs fit strictly on either side.
These removals are disjoint since $g_j\ge2$. The first run of segment $0$
starts above the marker. Take all active left entries through $z_0$,
all active right entries from $z_{A+1}$ on, and the last sentinel.
Counting bins in both ends and all segments gives
\[
 z_0+\sum_{i=0}^A(z_{i+1}-z_i+1)+Z+1-z_{A+1}=Z+A+2 .
\]
Thus the ends and segments give $p(Z+A+2)+(A+1)R_j$ before removals.
For $f$ hits on the line we lose $2jA+f$. The marker, candidates and
sentinel add $A+2$, giving $H_j-f$.

Line $1$ has no hit since $1-ij\le0$ at every list. Its chain without
the marker has length $H_j-1$. Only the marker changes with $\ell$,
so this chain works at every setting, even with several hits on the selected line.

\smallskip\noindent\emph{An upper bound for any chain.}
Ignore sentinels and redefine $z_i$ as the last bin taken so far,
recorded just after boundary $i$ even if skipped. Record $z_{A+1}$
just before the right list. Use $1$ at any record with no entry yet taken.
Bins never decrease. The ends contribute at most $pz_0+p(Z+1-z_{A+1})$.
Segment $i$ uses only bins in $[z_i,z_{i+1}]$.

Allow segment $i$ a total of $p(z_{i+1}-z_i+1)+R_j$ entries.
This gives $p$ per bin of its interval and a bonus $W_t-p$ for each
layer with $t\ge j$. A \emph{copy} of a bin means all its runs in one
segment. For each used copy choose a layer of maximum height $t$ among
those used in it. Different bins choose different layers since the bins
in a layer run backwards. By nesting, all $k$ offsets taken in the copy
belong to the chosen run. They are distinct, so $k\le W_t$.

The unused allowance is the \emph{slack}. A used copy leaves
$\max(p,W_t)-k$ after counting its chosen bonus, if any.
An unused copy in the interval leaves $p$. Each unchosen layer with
$t\ge j$ leaves its whole bonus. This accounts for all slack.

\smallskip\noindent\emph{Loss at a list.}
For each $1\le i\le A$ we can deduct $2j$ from the allowances, plus
one if the chain takes a hit there. We charge these units to the slack
of bin $z_i$ in segments $i-1$ and $i$.

If a copy is unused, charge one unused copy alone. It has slack
$p>2(2j+1)$. Now suppose both copies are used.

If $z_i$ is improper at $i$, the chain skipped the list since all its
candidates are proper. The left copy has start runs and the right has
end runs. A left offset above $q$ exceeds every right offset.
A negative right offset is below every left offset. Thus both copies
can use only middle offsets. For either copy with maximum height $t$
the slack is at least
$\max(p,W_t)-(2t+1)\ge6j+5>2(2j+1)$.
Charge either copy $2j$.

If $z_i=z(i,r)$ is proper, the left copy has end runs and the right
has start runs. Their middles at height $j$ are
$[1,2j]$ and $[1,2j+M_{j,i,r}]$. Charge each copy for the offsets of
its height-$j$ middle that the chain misses in \emph{all} layers of
that copy. Each common offset is missed on at least one side since
equal values cannot both be taken. This gives $2j$ even on a skip.
At a selected hit the candidate has offset $q$ and the right copy
also misses $2j+1$.

For $t\ge j$ the $W_t-k$ missing offsets cover the charge by nesting.
For $t<j$ the middle grows by at most $3(j-t)$ up to height $j$.
The slack then exceeds the charge since
\[
  p-k=(W_t-k)+8(j-t)-4>(W_t-k)+3(j-t).
\]

Each list charges a copy at most $2j+1$. Two charges on bin $z$ of
segment $i$ require $z_i=z=z_{i+1}$. By parity one boundary is improper.
A used copy pays there only if its neighbour is used too, since an unused
neighbour pays alone. Thus a doubly charged copy has slack greater than
$2(2j+1)$. No charge uses an unchosen bonus.

\smallskip\noindent\emph{Equality forces the line.}
The bin sum is still $Z+A+2$. Allow $A+2$ for the marker, candidates
and sentinel. Deduct $2jA$ plus one per selected hit. This gives at most
$H_j$, with equality only if we take the marker, one candidate per list
and no hit. Thus $z_i$ is proper for $0\le i\le A$.

An unused bin in an interval would leave slack even after two charges.
A maximum height below $j$ would leave slack even after its one possible
proper charge. Shorter layers may still contribute in the same bin as
a taller one. All positive bonuses must be claimed. Thus the $g_j$ layers
of height at least $j$ match the interval bins one to one. Hence
\[
 z_0=2\ell,\qquad z_{i+1}-z_i=g_j-1=S-2j,\qquad
 z_i=2\ell+i(S-2j)=z(i,\ell-ij).
\]
All candidates on the line were taken, so $P_{j,\ell}=0$ as required.
\end{proof}

\subsection{From assignments to OMv}\label{gl:proof}

\paragraph{Sizes and integer values.}
Boundary and segment offsets lie in $[-W_C,2W_C-1]$ since $q<W_C$.
Including the ends gives $[-2W_C,3W_C]$. Encoding offset $x$ in bin $z$
by $10W_C z+x$ preserves order. All values are positive and at most
the sentinel $10W_C(Z+1)=O(Cw)$ since $Z=\Theta(w)$.

Each segment has $2Z\sum_{t=1}^C W_t=8ZC(C+3)$ entries.
Candidate list $i$ has $w+(C-1)i$ entries. Adding both ends, the
marker and the final sentinel gives length
\[
 N=Z\bigl(8C(C+3)(A+1)+2p_C\bigr)+Aw+(C-1)A(A+1)/2+2
   =\Theta(AC^2w).
\]
Only the $AB$ real candidates, the marker and $2Z(p_C-p_1)$ end slots
can change.

\begin{proof}[Proof of \cref{gl:thm}]
Suppose the guarantees hold for $a<1/5$. Set $A=C=d$ and $B=d^2$.
Then $w=2d^2$, $Z=6d^2+3d+1$ and $N=48d^5+O(d^4)$.
The values, the targets $H_j$ and the number of mutable positions are
all $O(d^3)$. Positions take $O(\log(d+1))$ bits.

\smallskip\noindent\emph{One block.}
Start at the zero vector, row $C$ and marker $w$. Store $H_j$ for each
row and the positions of candidates and end slots. Scan each new vector
$v$ and change only candidates whose bits differ from the previous vector
$v_{\rm old}$. Reset the ends to row $1$ and sweep up to $C$.
For $j\to j'$ enumerate only $\min(p_j,p_{j'})\le h<\max(p_j,p_{j'})$
in each bin of both ends. This takes $2Z|p_j-p_{j'}|$ assignments.
Reset and sweep thus cost $2Z(p_C-p_1)$ each, zero if $C=1$.

At each row move the marker from $w>1$ through $1,\ldots,w$.
All moves change it. Read only these reports. By \cref{gl:score},
disagreement with $H_j\bmod 2$ gives $P_{j,\ell}$. OR over lines per row.
With $\operatorname{Ham}$ denoting Hamming distance, the exact count per vector is
\[
  \operatorname{Ham}(v_{\rm old},v)+4Z(p_C-p_1)+Cw=O(d^3)
  \quad\text{assignments}.
\]
Scanning, listing edits and decoding take $O(d^3)$ other word operations.

\smallskip\noindent\emph{Block size and padding.}
First fix an integer $k\ge1$ so $O(d^k)$ covers construction, $P(N)$
and the address range of one copy. Choose a rational
$0<\lambda<\min\{1/3,1/(2k)\}$ and set $d=\lfloor n^\lambda\rfloor$.
Use $\lceil n/d\rceil\lceil n/d^3\rceil=O(n^2/d^4)$ blocks of size $d\times d^3$.
Pad missing rows, columns and vector entries with zeros. Give each
block its part of the vector. OR the results for each real row and
output the product before reading the next vector.

\smallskip\noindent\emph{Voting.}
Without truncation the OMv input fixes every edit, regardless of answers.
Use $r_n=108\lceil\log_2 n\rceil+1$ independent copies per block,
including independent preprocessing. Reuse them for all $n$ vectors.
Vote at each marker before taking ORs. At one vote errors are independent,
each of probability at most $1/3$. By Hoeffding's inequality a majority
errs with probability at most $\exp(-r_n/18)\le n^{-6}$. The union bound
over $O(n^3/d)$ votes gives error below $1/6$ for large $n$.
Votes need not be independent.

\smallskip\noindent\emph{Total time.}
Give copies disjoint address ranges of size one plus the fixed bound.
Their total size is polynomial in $n$. Addresses, values and indices fit in
$O(\log n)$-bit words. Charge constant time per step from setup onwards
for a counter and a time check. Each copy pays $P(N)$ once and serves
$O(nd^3)$ assignments. Since $N=\Theta(d^5)$ and $\eta(N)\to0$,
its expected cost is at most $P(N)+O(nd^{3+5a+o(1)})$.
Let $\tO$ hide powers of $\log n$. Summing over blocks and copies,
including input, voting, decoding and output, gives expected time
\[
 \tO\bigl(n^2d^k+(n^2/d^4)\,nd^{3+5a+o(1)}\bigr)
 =\tO\bigl(n^2d^k+n^3/d^{1-5a-o(1)}\bigr).
\]
The exponents of $n$ are $2+\lambda k<5/2$ and $3-\lambda(1-5a)+o(1)$.

\smallskip\noindent\emph{A time limit.}
Choose a rational $0<\delta<\min\{1/2,\lambda(1-5a)\}$ to absorb
the logarithms and uniform $o(1)$. For some fixed positive integer $c_0$,
$T(n)=\lceil c_0 n^{3-\delta}\rceil$ bounds the expectation on every input
for all large $n$. Hard-code the constants. Binary search comparing fixed
integer powers computes $T(n)$ and $d$ in $O(\log n)$ steps on
$O(\log n)$-bit words, without evaluating $\eta$.

Stop after $6T(n)$ steps, even during setup. By Markov's inequality the
timeout probability is at most $1/6$. On timeout finish with dummy products
in online order in $O(n^2)$ time. Total error is at most $1/3$
even if errors and running time are correlated. Solving small sizes directly
gives worst-case time $O(n^{3-\delta})$, contradicting OMv.
\end{proof}

\subsection{Two variants}

\begin{remark}[One fixed threshold]\label{gl:threshold}
Give the structure a threshold $K\in[1,N]$ at preprocessing.
\Cref{gl:thm} holds for the indicator $[\LIS\ge K]$ if the guarantees
apply to every $K$ and every stream with $\LIS\in\{K-1,K\}$ initially
and after each assignment. Our family has $K=\Theta(N^{3/5})$.
\end{remark}
\begin{proof}
During end edits the last sentinel of $X$ stays in place, so deleting
all sentinels still lowers its optimum by one. After deletion, activation
just inserts an entry. Thus the optimum cannot decrease on an advance.
Taking $v=0$ shows that $H_j$ is nondecreasing.

Set $D=H_C-H_1$ and $K=H_C+D$. Let $F$ be the sentinel value.
Append $D$ pairs. For pair $h=1,\ldots,D$ put $u=F+2h-1$.
Use $(u,u+1)$ if $h\le H_C-H_j$ (active) and $(u,u)$ otherwise.
Every chain in $X$ can continue through all pairs. They add
$D+H_C-H_j$, giving $K-P_{j,\ell}$ by \cref{gl:score}.

Prepend $F+2D+1,\ldots,F+2D+K-1$ in order. A chain using this prefix
cannot enter the suffix. The length is the maximum of $K-1$ and the suffix optimum.

On an advance deactivate pairs before activating end slots. On reset
deactivate end slots before activating pairs. The suffix optimum first
weakly decreases, then weakly increases. Both endpoints are at most $K$.
A partly updated vector is a legal vector. Each marker move sets a legal
line. Thus the promise holds throughout and marker reads give $1-P_{j,\ell}$.

Reset and sweep switch $D$ pairs each, one write per pair.
We add $2D$ writes per vector and $2D+K-1$ positions.
Since $0\le D\le H_C=\Theta(d^3)$, the array still has $\Theta(d^5)$
entries. The largest value is $O(d^3)$ and fits in one word.
The same time and error estimates apply.
\end{proof}

\begin{remark}[One paid interval]\label{gl:paid}
In the model of \cref{gl:thm}, assignments now give no output.
A query asks for LIS parity on $[1,N]$. Fix $a,b\ge0$ and $P,c,\eta$
as before. For every initial array and every finite interleaving of $U$
assignments and $Q$ queries fixed before the random bits, require
online answers with error at most $1/3$ per query and expected total time at most
\[
           P(N)+c\bigl(U N^{a+\eta(N)}+Q N^{b+\eta(N)}\bigr).
\]
Then under OMv, $a\ge1/5$ or $2a+b\ge1$.
\end{remark}
\begin{proof}
Remove the marker. In every start run set $\mu=2t-M_{t,i,r}$,
keeping $W_t$ unchanged. For row $j$ let $G_j=H_j-1$ and let $L$ be
the new LIS length. Let $s$ count all hits in that row, $f$ the largest
number on one line and $u$ the number of lists containing a hit. Then
\[
                  [s>0]\le f\le L-G_j\le u\le s .
\]
On a line with $f$ hits the chain of \cref{gl:score} omits the marker
and loses $2jA-f$ entries at the lists. This gives $G_j+f$.
For the upper bound record $z_0$ just after the left list. Nesting and
the growth bound of three persist. A selected candidate at offset $0$
excludes $2j$ middle offsets before it. At $q$ it excludes
$2j-M_{j,i,r}$ after it.
Thus we can deduct at least $2j-M_{j,i,r}v_{i,r}$.
At a skipped list in a proper bin, two used copies share at least
$2j-1$ middle offsets. The missing candidate covers the possible
deficit of one. Unused copies, improper bins and double charges work
as before. Hence only a selected hit can raise the bound, by at most
one per list.

\smallskip\noindent\emph{Isolating a hit.}
An even gain can hide hits from a parity query. Take $A=B=2$, $C=1$,
all matrix bits one and $v$ with ones only at $(1,2),(2,1)$. Both hits
are on line $3$, so $L=277$ and $G_1=275$.
For each scale $h=0,\ldots,\lceil\log_2(AB)\rceil$ try
$r_n=108\lceil\log_2 n\rceil+1$ independent masks. A mask keeps each
vector bit independently with probability $\rho=2^{-h}$ and sets the rest
to zero.
If $s>0$, then at $h=\lceil\log_2 s\rceil$ we have $1/2<s\rho\le1$.
For $s=1$ the hit always survives at this scale. For $s\ge2$ the
probability that exactly one hit survives is
\[
      s\rho(1-\rho)^{s-1}\ge\tfrac12(1-1/s)^{s-1}>1/(2e).
\]
Then the masked length is $G_j+1$. If $s=0$, every mask gives $G_j$.

\smallskip\noindent\emph{Block dimensions.}
Suppose $a<1/5$ and $2a+b<1$. Choose a rational $x>a$ close enough
that $5x<1$ and $2x+b<1$. Choose a rational
$\max\{3x,b\}<y<1-2x$. For a positive integer $m$ put
$A=C=\lfloor m^x\rfloor$ and $B=\lfloor m^{y-x}\rfloor$.
Since $y>3x$, $AC=o(B)$ and $w,Z=\Theta(B)$.
The array takes $O(AC^2w)=O(m^{2x+y})$ positions, fewer than $m$
for all sufficiently large $m$. Pad to exactly $m$ with copies of
the final sentinel. Strictness keeps the answer unchanged. Values
are $O(Cw)=O(m^y)$.

Fix an integer $k\ge1$ so $O(m^k)$ covers all setup as before.
Choose a rational $0<\lambda<\min\{1/3,1/(2k)\}$ and put $m=\lfloor n^\lambda\rfloor$.
Zero-pad the square problem as in \cref{gl:thm}. The block dimensions
are $C$ by $AB$, both at most $n$, so there are $O(n^2/m^{x+y})$ blocks.

\smallskip\noindent\emph{Streams and errors.}
Draw one fresh mask per block, vector, scale and trial, independently
of the voters' coins. The $r_n$ copies of a block share the mask.
Their coins are independent. Each copy starts at row $C$ with the zero
vector and serves all trials, scales and vectors. For each masked vector update the
candidates, reset the ends and sweep the rows. Query once per row.
Vote first. Take the OR of disagreements with $G_j\bmod 2$ over
trials, scales and blocks for each real row. Output before reading the next vector.

A block row with $s>0$ misses isolation with probability at most
$\exp(-r_n/(2e))\le n^{-6}$. Over all blocks and rounds there are
$O(n^3/m^y)$ row results. Thus the probability of any such miss is
below $1/9$ for large $n$. Condition on all masks. The OMv input now
fixes the full streams, independently of the voters' coins. The per-query
guarantee and the same majority bound apply. A union bound over
$O(n^3\log^2 n)$ votes gives probability below $1/9$ of any wrong vote.

\smallskip\noindent\emph{Time.}
Switching from the previous masked vector changes at most $AB$ candidates.
Thus for every mask each copy uses at most $AB+4Z(p_C-p_1)=O(m^y)$
assignments and exactly $C=O(m^x)$ queries. Retain a coordinate if
$h$ fresh fair bits are all zero. Since $h=O(\log n)$, the work outside
the structures after setup, including votes, is $\tO(m^y)$ per block
and vector, hence $\tO(n^3/m^x)$ in total.

For any fixed masks apply the expected time guarantee to each copy's
full stream. It pays $P(m)$ once. Each masked vector contributes
$O(m^{y+a+\eta(m)}+m^{x+b+\eta(m)})$ to this bound. Summing over
vectors, blocks, trials, scales and copies gives expected total time
\[
 \tO\bigl(n^2m^k+(n^3/m^{x+y})(m^{y+a+\eta(m)}+m^{x+b+\eta(m)})\bigr)
 =\tO\bigl(n^2m^k+n^3/m^{\min\{x-a,y-b\}-o(1)}\bigr).
\]
This bound is uniform in the masks. As before take
$T(n)=\lceil c_0 n^{3-\delta}\rceil$ with a new $c_0$ and rational
$0<\delta<\min\{1/2,\lambda(x-a),\lambda(y-b)\}$.
The same integer power comparisons compute $m,A,B$ and $T(n)$
in $O(\log n)$ word operations.
Stop after $9T(n)$ steps and finish online as before. Markov's inequality
adds at most $1/9$ to the error. The three failure probabilities sum to
at most $1/3$. With small sizes solved directly, the worst-case time is
$O(n^{3-\delta})$, contradicting OMv.
\end{proof}

\paragraph{Earlier range bounds.}
For exact LIS on arbitrary subarrays, OMv excludes $O(N^{1/3-\eps})$ amortised time
for insertions, deletions and queries for any fixed $\eps>0$~\cite[Theorem~9]{GJ21lower}.
With polynomial preprocessing the exponents $a,b$ for amortised point assignments
and worst-case range queries satisfy $2a+b\ge1$ and $a+2b\ge1$ under OMv~\cite{Andersson26}.
We compare exponents for a polynomial horizon chosen in advance to cover the reduction's streams.
The bound need not hold for every shorter horizon. For randomised structures
we use it only when the time bounds hold on every draw and all answers are
correct together with high probability.
Both results use varying intervals.

\subsection{A fixed horizon and a bound without OMv}\label{gl:restart}

\begin{proof}[Proof of \cref{gl:horizon}]
Suppose $a<1/5$. Choose a rational $s$ with $\max\{a,1-B\}<s<1/5$.
Split any fixed stream of $u$ assignments into periods of
$L=\lfloor N^{1-s}\rfloor\le N^B$ assignments. Keep the true array by
applying every assignment. Start each period with three independent copies
built from this array. Limit each copy to $D=N\lceil\log_2(N+2)\rceil^k$
steps per period, including setup. Since $L N^{a+o(1)}=o(N)$, a large enough
fixed integer $k$ covers the stated time for all large $N$.
Stop a copy at its limit, even during an operation. Use zero for every
missing report in the period, even if the copy halts early.
The input fixes each starting array and all edits despite any errors.
Thus for each copy and period, even a short last period, the probability
of a timeout or a missing report is at most $1/24$.
By a union bound each bit has error at most $1/3+1/24=3/8$,
without conditioning on the running time.
Report the majority online. Independence gives error at most
$3(3/8)^2-2(3/8)^3=81/256<1/3$.
Compute $L$ by comparing integer powers as in the proof of \cref{gl:thm}.
Log writes and clear only the cells written. Each period then costs
$O(N+D)$ time with polynomially bounded addresses.
On every run the total time is $\tO((1+u/L)N)=\tO(N+uN^s)$, with logarithms
of $N$ only. This meets the expected time bound in \cref{gl:thm} with exponent $s$.
The reduction in its proof uses only positive values of size $O(d^3)$ for $N=\Theta(d^5)$,
hence values in $[1,N]$ for large $d$. Solving small instances directly
gives the same contradiction to OMv.
For \cref{thm:cube,thm:space} a fixed stream is allowed, and at $B=1$
the joint success probability is at least $1-1/N\ge23/24$ for large $N$.
\end{proof}

\begin{remark}[Without OMv]\label{gl:probes}
Online LIS parity needs $\Omega(\log N/\log\log N)$ expected amortised cell
probes with free setup, $O(\log N)$-bit cells and addresses, all persistent
state in cells and error $\le1/3$ per answer per fixed stream.
For large $N$ and any $m\ge N$, some fixed initial array in $[1,N]^N$ and
stream of $3m$ assignments force this bound. Include automatic reports
or one query on $[1,N]$ after each assignment.

Let $r=\lceil\log_2N\rceil$, $B=r^{20}$, $h=\lfloor\log_B N\rfloor-1
=\Theta(r/\log r)$. List the complete $B$-ary tree of height $h$ in
preorder without its root. Allocate consecutive ranks from $1$ in preorder
with siblings reversed, two per internal vertex and four per leaf.
At vertex $v$ with first rank $z$ put $(z,z+1-X_v)$, followed at leaves by
$(z+2,z+2+F_v)$.
Chains follow paths since sibling subtrees occur in opposite orders.
Prepend the next $2h+1$ ranks in order and pad with trailing ones
($6B^h+2h+1\le6N/B+2h+1=o(N)$). A path to leaf $u$ offers
$2h+1+F_u-\sum_{v\text{ on path}}X_v$ entries. With one flag set,
$\LIS=2h+1+[\text{its path is clear}]$, where clear means all marks on that path are zero.

Initially all bits are zero. In round $t$ ($0\le t<m$) visit level
$1+(t\bmod h)$. If it has $s$ vertices, let $v$ be vertex number
$1+(\lfloor t/h\rfloor\bmod s)$ in a fixed order. Assign $v$ one fresh independent bit $X_v$ of
mean $p=1/r$. Choose an independent uniform leaf. Its test starts with
the assignment that sets its flag and ends with the automatic parity
report or the following query (even means clear). Then reset the flag. By averaging
it suffices to bound the expected total over streams and coins. Assume
it is below $mh$.

Pick a uniform round in the second half. Reveal the coins (a tape per
operation) and inputs except this round's leaf and the current marks on
one level of size $s$. The last $hs\le hN/B=o(N)$ rounds, including this
one, assigned each such mark once. Memory before them is known and differs
from pre-test memory in $O(sh^2)$ cells on average since each write counts
at most $hs$ times.

Let $g_z$ be the fraction of leaves probing address $z$ within $r$ test
probes from the same real pre-test state. Send current cells with
$g_z>r^8/s$, addresses included ($O(s/r^6)$ bits as $\sum g_z\le r$).
For each trial message $M$, patch the old memory with the cells in $M$.
First simulate each leaf's test separately from this same state before
the flag assignment, for at most $r$ probes without rejection,
fixing impossible branches in advance. Freeze the set of unsent
addresses probed by at least a $1/(sr^5)$ fraction of the leaves.
Replay each test from the same state on the same tapes, rejecting just
before its first probe in this set. For the actual message, a first differing
read before rejection must hit a changed cell of smaller simulated frequency.
This has probability $O(sh^2)/(sr^5)=o(p)$ by a union bound.

Let $E$ mean simulated \emph{clear} without rejection or timeout and $Y$ the
path bit at this level. Given the revealed data, each trial message $M$
fixes the fraction $a_v$ of leaves below $v$ satisfying $E$.
For $D_M=\sum_v a_v(0.6p-X_v)$, $\mathbb E e^{D_M}\le1$ by independence
and $e^{-a}\le1-0.6a$ on $[0,1]$. For the actual message $M_*$,
$\mathbb E e^{D_{M_*}}\le\sum_M\mathbb E e^{D_M}\le\exp(O(s/r^6))$.
Apply Jensen's inequality, divide by $s$ and average over the revealed data.
Each vertex here covers $1/s$ of the leaves, so
$0.6p\Pr(E)\le\Pr(E,Y=1)+O(r^{-6})\le p/3+o(p)$.
Indeed $\Pr(Y=1)=p$ and on each such stream the real test reports
\emph{clear} with probability at most $1/3$ over the coins.

Thus $\Pr(E)\le5/9+o(1)$. The real test reports \emph{clear} within $r$
probes with probability $\ge2/3-hp-O(h/r)=2/3-o(1)$ by Markov's inequality
(mean test cost at most $2h$). If this happens but $E$ fails, either a read
differed before rejection or the real test reached a rejecting address.
Among $\le sr^6$ rejecting addresses, those with $g_z<1/(sr^8)$ have
$\sum g_z\le r^{-2}$. Hence with probability $\ge1/9-o(1)$ a real probe
has $g_z\in[r^{-8},r^8]/s$. The $g_z$ are the same for all levels and the
bands are disjoint since $B>r^{16}$. Summing over levels and late rounds
gives $\Omega(mh)$ expected probes.
\end{remark}

\paperpart{Ranges}\label{part:ranges}
\section{The index of a snapshot}\label{sec:index}

In this part a word consists of positions. The \emph{word of the array} $A$, written $w(A)$, lists the non-empty positions by increasing key. For example, $A=(5,2,5,\text{empty},3)$ has the keys $(5,-1),(2,-2),(5,-3),(3,-5)$ and the word $w(A)=2\,5\,3\,1$. By the remark on keys in \cref{sec:prelim},
\begin{equation}\label{eq:answer}
\LIS(A[l..r])=T_{w(A)}(l-1,r).
\end{equation}
All heights are at most $n$. A pair $(x,z)$ with $0\le x\le z\le n$ is called \emph{feasible}. An interval of heights is a non-empty set $[a,b]=\{a,\dots,b\}$ of integers with $0\le a\le b\le n$.

\subsection{Paths}\label{sec:cutpaths}

Let $w=w_1\cdots w_k$ be a concatenation of $k\ge1$ words with transfers $T_1,\dots,T_k$. There are $k+1$ \emph{cuts}: cut $0$ before $w_1$, cut $t$ between $w_t$ and $w_{t+1}$, and cut $k$ after $w_k$. A \emph{path} from $x$ to $z$ is a sequence $p=(p_0,\dots,p_k)$ of heights with
\[ x=p_0\le p_1\le\dots\le p_k=z,\qquad \val(p)=\sum_{t=1}^kT_t(p_{t-1},p_t). \]
By \cref{lem:transfer}\ref{tr:concat}, $T_w(x,z)$ is the largest value of a path from $x$ to $z$, and a path with this value is called \emph{optimal} (\cref{fig:paths}). For two paths we write $p\le q$ if $p_t\le q_t$ at every cut $t$. The minimum $\min(p,q)$ and the maximum $\max(p,q)$ are taken at every cut.

\begin{lemma}[Uncrossing]\label{lem:uncross}
If $p$ and $q$ are paths, then so are $\min(p,q)$ and $\max(p,q)$, and
\[ \val(p)+\val(q)\le\val(\min(p,q))+\val(\max(p,q)). \]
\end{lemma}
\begin{proof}
Both are non-decreasing sequences. Consider the terms for $w_t$. If $p$ and $q$ have the same order at the cuts $t-1$ and $t$, then the terms on both sides are the same. Otherwise let, say, $p_{t-1}\le q_{t-1}$ and $q_t<p_t$. Then $p_{t-1}\le q_{t-1}\le q_t\le p_t$, and the Monge property gives $T_t(p_{t-1},p_t)+T_t(q_{t-1},q_t)\le T_t(p_{t-1},q_t)+T_t(q_{t-1},p_t)$.
\end{proof}

\paragraph{The other direction.} Let $\ol w$ be the word $w$ read backwards, with every height $h$ replaced by $n+1-h$. Increasing subsequences stay increasing, and $h\in(x,z]$ if and only if $n+1-h\in(n-z,n-x]$. So
\begin{equation}\label{eq:reverse}
T_{\ol w}(n-z,n-x)=T_w(x,z).
\end{equation}
Starts and ends exchange their roles, and $\ol{w_1w_2}=\ol{w_2}\,\ol{w_1}$. A path $p$ through $w_1,\dots,w_k$ becomes the path $(n-p_k,\dots,n-p_0)$ through $\ol{w_k},\dots,\ol{w_1}$, with the same value. Every statement about transfers can be applied in both directions. A height that is the lower one of two becomes the upper one. We call the direction of $w$ \emph{forward} and that of $\ol w$ \emph{backward}.

\begin{figure}[t]\centering
\begin{tikzpicture}[font=\footnotesize,line width=0.4pt,yscale=0.88,
  dot/.style={circle,draw,fill=white,inner sep=0pt,minimum size=4pt},
  used/.style={circle,fill=black,inner sep=0pt,minimum size=4.6pt},
  cross/.style={rectangle,fill=blue!65!black,inner sep=0pt,minimum size=4.6pt}]
\fill[blue!8] (0.00,0.450) rectangle (2.46,0.750);
\fill[blue!8] (2.46,0.750) rectangle (4.92,1.950);
\fill[blue!8] (4.92,1.950) rectangle (7.38,2.550);
\fill[blue!8] (7.38,2.550) rectangle (9.84,3.450);
\draw[dashed] (0.00,0.000) -- (0.00,3.840);
\node[below] at (0.00,-0.030) {cut $0$};
\draw[dashed] (2.46,0.000) -- (2.46,3.840);
\node[below] at (2.46,-0.030) {cut $1$};
\draw[dashed] (4.92,0.000) -- (4.92,3.840);
\node[below] at (4.92,-0.030) {cut $2$};
\draw[dashed] (7.38,0.000) -- (7.38,3.840);
\node[below] at (7.38,-0.030) {cut $3$};
\draw[dashed] (9.84,0.000) -- (9.84,3.840);
\node[below] at (9.84,-0.030) {cut $4$};
\node[above] at (1.23,3.810) {child $1$};
\node[below] at (1.23,-0.390) {$T_1(1,2)=1$};
\node[above] at (3.69,3.810) {child $2$};
\node[below] at (3.69,-0.390) {$T_2(2,6)=2$};
\node[above] at (6.15,3.810) {child $3$};
\node[below] at (6.15,-0.390) {$T_3(6,8)=1$};
\node[above] at (8.61,3.810) {child $4$};
\node[below] at (8.61,-0.390) {$T_4(8,11)=2$};
\node[left] at (-1.00,0.000) {$0$};
\node[left] at (-1.00,0.600) {$2$};
\node[left] at (-1.00,1.200) {$4$};
\node[left] at (-1.00,1.800) {$6$};
\node[left] at (-1.00,2.400) {$8$};
\node[left] at (-1.00,3.000) {$10$};
\node[left] at (-1.00,3.600) {$12$};
\draw[line width=0.9pt] (1.23,0.600) -- (2.87,0.900) -- (3.69,1.800) -- (6.15,2.100) -- (7.79,2.700) -- (9.43,3.000);
\node[dot] at (0.41,1.500) {};
\node[used] at (1.23,0.600) {};
\node[dot] at (2.05,2.400) {};
\node[used] at (2.87,0.900) {};
\node[used] at (3.69,1.800) {};
\node[dot] at (4.51,0.300) {};
\node[dot] at (5.33,3.300) {};
\node[used] at (6.15,2.100) {};
\node[dot] at (6.97,1.200) {};
\node[used] at (7.79,2.700) {};
\node[dot] at (8.61,3.600) {};
\node[used] at (9.43,3.000) {};
\draw[blue!65!black,line width=0.9pt] (0.00,0.300) -- (2.46,0.600) -- (4.92,1.800) -- (7.38,2.400) -- (9.84,3.300);
\node[cross] at (0.00,0.300) {};
\node[left,inner sep=2.5pt,blue!65!black] at (0.00,0.300) {$p_0=x$};
\node[cross] at (2.46,0.600) {};
\node[below right,inner sep=2.5pt,blue!65!black] at (2.46,0.600) {$p_1$};
\node[cross] at (4.92,1.800) {};
\node[below right,inner sep=2.5pt,blue!65!black] at (4.92,1.800) {$p_2$};
\node[cross] at (7.38,2.400) {};
\node[below right,inner sep=2.5pt,blue!65!black] at (7.38,2.400) {$p_3$};
\node[cross] at (9.84,3.300) {};
\node[right,inner sep=2.5pt,blue!65!black] at (9.84,3.300) {$p_4=z$};
\end{tikzpicture}
\caption{A word of $12$ heights, cut into four children, and the pair $(x,z)=(1,11)$. Keys increase from left to right, heights upwards. The path $1,2,6,8,11$ gives each child an interval of heights (shaded), and the children can use $1+2+1+2=6$ elements in these intervals. This is $T_w(1,11)$. The black polygon is a subsequence of this size.}\label{fig:paths}
\end{figure}

\subsection{The tree}\label{sec:tree}

A \emph{snapshot} is the array at a fixed moment. We now describe what we store for it. Nothing here depends on later changes.

Let the snapshot have $m\le n$ cells. We make $2m+1$ leaves, alternately \emph{gaps} and \emph{cells}: a gap, the cell with the smallest key, a gap, the next cell, and so on, up to a last gap. The word of a cell is its position, the word of a gap is empty. The gaps are the places where new cells will be put.

Let $K=2^{\lceil\sqrt{\Lg\,\lgg}\,\rceil}$. We begin with the leaves. As long as there are more than $K$ nodes, we group them from left to right into groups of $K$, the last of which may be smaller, make a node for each group, and go on with the new nodes. The at most $K$ nodes at the end become the children of the root (\cref{fig:tree}). For $m=0$ this is one gap. All leaves have the same depth. Leaves have \emph{level} $0$, their parents level $1$, and so on.
Let $J\ge0$ be the level of the children of the root; the root has level $J+1$. If $J\ge1$, then level $J-1$ has more than $K$ nodes, and all but the last have exactly $K^{J-1}$ leaves below them. So $2m+1>K\cdot K^{J-1}$, that is, $K^J\le2m\le2n<2^{\Lg+1}$. Since $J\log_2K$ is an integer, we get
\begin{equation}\label{eq:height}
J\sqrt{\Lg\,\lgg}\ \le\ J\log_2K\ \le\ \Lg,
\end{equation}
which is also true for $J=0$.

\begin{figure}[t]\centering
\begin{tikzpicture}[font=\footnotesize,line width=0.4pt,yscale=0.76,
  gap/.style={rectangle,draw,fill=white,minimum width=0.62cm,minimum height=0.5cm,inner sep=0pt},
  pt/.style={rectangle,draw,fill=black!12,minimum width=0.62cm,minimum height=0.5cm,inner sep=0pt},
  blk/.style={rectangle,draw,fill=white,rounded corners=2pt,minimum width=0.8cm,minimum height=0.5cm,inner sep=0pt}]
\foreach \i/\w in {1/2,3/4,5/6,7/3,9/1,11/5} { \node[pt] (l\i) at (0.95*\i,0) {$\w$}; }
\foreach \i in {0,2,4,6,8,10,12} { \node[gap] (l\i) at (0.95*\i,0) {}; }
\node[blk] (a) at (0.95,1.25) {};
\node[blk,fill=blue!25] (b) at (3.8,1.25) {$v$};
\node[blk,fill=red!15] (c) at (6.65,1.25) {};
\node[blk] (d) at (9.5,1.25) {};
\node[blk] (e) at (11.4,1.25) {};
\node[blk] (f) at (3.8,2.5) {$v'$};
\node[blk] (g) at (10.45,2.5) {};
\node[blk] (r) at (7.1,3.6) {root};
\foreach \p/\c in {a/l0,a/l1,a/l2,b/l3,b/l4,b/l5,c/l6,c/l7,c/l8,d/l9,d/l10,d/l11,e/l12,f/a,f/b,f/c,g/d,g/e,r/f,r/g} { \draw (\p.south) -- (\c.north); }
\draw[blue!65!black,line width=1.2pt] (2.5,-0.42) -- (5.1,-0.42); \node[below,blue!65!black] at (3.8,-0.45) {$w_v=4\,6$};
\draw[red!70!black,line width=1.2pt] (5.35,-0.42) -- (7.95,-0.42); \node[below,red!70!black] at (6.65,-0.45) {$w_v^+=3$};
\node[left] at (-0.5,0) {level $0$}; \node[left] at (-0.5,1.25) {level $1$}; \node[left] at (-0.5,2.5) {level $2$}; \node[left] at (-0.5,3.6) {level $3$};
\end{tikzpicture}
\caption{The tree for the array $A=(5,2,5,3,7,5)$, drawn with degree $3$. Its word is $2\,4\,6\,3\,1\,5$. The grey leaves are the cells, the white leaves are the gaps. For the node $v$, the word $w_v^+$ is that of the siblings that follow it.}\label{fig:tree}
\end{figure}

The word $w_v$ of a node $v$ is the concatenation of the words of its leaves, and its transfer is denoted by $C_v^0$. The word of the root is the word of the snapshot. If $v$ is not the root, let $w_v^+$ be the concatenation of the words of the siblings that follow $v$, and let $B_v$ be the transfer of $w_v^+$. For the root, $w_v^+$ is the empty word and $B_v=0$.
So $B_v(z,y)$ tells how a subsequence that has reached the height $z$ at the end of $v$ can go on to the height $y$ at the end of the parent of $v$, in the snapshot.

For every node we store the following, in both directions:
\begin{itemize}[nosep]
\item the structure of \cref{lem:static} for $w_v$;
\item the selector of \cref{lem:selector} below for the two words $w_v$ and $w_v^+$.
\end{itemize}
In the backward direction, the word of $v$ is $\ol{w_v}$, and the siblings that follow it are those that precede it in the forward direction. In what follows we describe everything for the forward direction and use the backward direction without further comment.

\subsection{Selectors}

A selector finds the best height in an interval, at the cut between two fixed words.

\begin{lemma}[Selector]\label{lem:selector}
Let $w_1$ and $w_2$ be words with $m$ heights together, all distinct, and with transfers $T_1$ and $T_2$. In $O((m+1)\Lg^3)$ time we can build a structure that does the following in $O(\Lg^2)$ time. Given $x\le y$ and an interval $I$ with $I\cap[x,y]\ne\emptyset$, it returns
\[ \max_{s\in I\cap[x,y]}\bigl(T_1(x,s)+T_2(s,y)\bigr) \]
and the least $s\in I\cap[x,y]$ for which the maximum is attained.
\end{lemma}
The selector in the other direction, for $\ol{w_2}$ and $\ol{w_1}$, returns the greatest such $s$, by~\eqref{eq:reverse}. The proof is in \cref{app:selector}.

\begin{lemma}[Cost of the index]\label{lem:build}
The index of a snapshot is built in $O((n+1)\,K\Lg^4)$ time.
\end{lemma}
\begin{proof}
Sorting the cells takes $O((n+1)\Lg)$ time. For a node $v$ with parent $v'$, the words $w_v$ and $w_v^+$ together have at most $|w_{v'}|$ heights. So by \cref{lem:static,lem:selector} everything stored at $v$ is built in $O((|w_{v'}|+1)\Lg^3)$ time, and everything at the children of $v'$ in $O((|w_{v'}|+1)K\Lg^3)$ time. The words of the nodes on one level have $m$ heights together, and there are at most $2m+1$ nodes on a level. By~\eqref{eq:height} there are $J+2\le\Lg+2$ levels. The same holds for the root itself.
\end{proof}

\section{What an edit changes}\label{sec:edits}

\subsection{The edits of a query}\label{sec:install}

Let $e$ positions be given, and suppose that the present array agrees with the snapshot at all others. We turn the snapshot into the present by at most $2e$ \emph{edits}. For a given position $h$ with a cell in the snapshot, the height $h$ leaves its leaf. For a given position $h$ with a cell in the present, the height $h$ enters a gap: we count, by binary search, the keys of the snapshot that are smaller than the key of the present cell. If there are $i$ of them, we take the gap with exactly $i$ cells before it. (If the key of the present cell occurs in the snapshot, it is the key of the cell at $h$ itself, and this is the gap directly before that cell.) Inside a gap the new heights are sorted by their keys. Then the concatenation of the present words of all leaves is the word of the present array.

The deletions are carried out first and then the insertions. So the heights are distinct at every moment, and every intermediate state is a word again. An edit belongs to one leaf, and hence to one node on every level. For a node $v$ let $d_v$ be the number of its edits. The numbers of the children of $v$ add up to $d_v$, and $d_v\le2e$ for the root. In the leaf of a cell there is at most one edit, a deletion; in a gap all edits are insertions.

The \emph{present word} of a node is the concatenation of the present words of its leaves. Its transfer is $C_v$, and
\[ \Delta_v=C_v-C_v^0 . \]
We fix a node $v$ with $d$ edits and leave out the index. The edits of $v$ lead from the word of the snapshot to the present word in $d$ steps, and each step inserts or deletes one height. \Cref{sec:one-edit} is about one step, and \cref{sec:boxes} puts the steps together.

\subsection{One edit}\label{sec:one-edit}

Let $w_1w_2$ be a word, $h$ a height that does not occur in it, and $w_1hw_2$ the word after its insertion. We write $T_1$, $T_2$, $T$ and $T'$ for the transfers of $w_1$, $w_2$, $w_1w_2$ and $w_1hw_2$. The function $\mu=T'-T$ is called the \emph{mask} of the insertion of $h$. A deletion of $h$ leads from $T'$ to $T$ and changes the transfer by $-\mu$.

Both $T$ and $T'$ are maxima over the same rows, and only one row has different values. The rows are the heights $s=0,\dots,n$ and one additional row $h^*$, which comes between $h-1$ and $h$. For a feasible pair $(x,z)$, a row $s$ is feasible if $x\le s\le z$, and its value is $T_1(x,s)+T_2(s,z)$. The row $h^*$ is feasible if $x<h\le z$, and its value is
\[ T_1(x,h-1)+T_2(h,z)\quad\text{without }h,\qquad T_1(x,h-1)+1+T_2(h,z)\quad\text{with }h . \]
Without $h$ the largest value is $T(x,z)$, by \cref{lem:transfer}\ref{tr:concat}; the row $h^*$ is not better than the row $h$. With $h$ it is $T'(x,z)$: an increasing subsequence of $w_1hw_2$ that uses $h$ consists of a part of $w_1$ in $(x,h-1]$, the height $h$, and a part of $w_2$ in $(h,z]$.

Condition~\eqref{eq:crossing} holds for the starts $x$ as columns when $z$ is fixed: the scores are $T_1(x,s)$, and $h^*$ has the same score as the row $h-1$. It also holds for the ends $z$ as columns when $x$ is fixed: the scores are $T_2(s,z)$, and $h^*$ has the same score as the row $h$.

Later we shall also ask for the best end in an interval, when every end has a weight. Let $Z=[z_0,z_1]$ and let $\omega:Z\to\Z$ be arbitrary. For a transfer $T$ and $x\le z_1$ let
\begin{equation}\label{eq:gain}
g_T(x)=\max_{z\in Z,\ z\ge x}\bigl(T(x,z)+\omega(z)\bigr).
\end{equation}

\begin{lemma}[One edit]\label{lem:one-edit}
\begin{enumerate}[label=(\alph*),nosep]
\item\label{edit:mask} For every feasible pair, $\mu(x,z)\in\{0,1\}$. It is $1$ if and only if $h^*$ is the only best row at $(x,z)$ in the state with $h$.
\item\label{edit:rect} (Rectangle) Let $x\le x'$ and $z\le z'$, and let $\mu(x,z)=\mu(x',z')=1$. Then $\mu=1$ on $[x,x']\times[z,z']$.
\item\label{edit:gain} (Gains) For $x\le z_1$, $g_{T'}(x)-g_T(x)\in\{0,1\}$, and the set of the $x$ where it is $1$ is an interval or empty.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{edit:mask} This is \cref{lem:interval} for a fixed $z$ and the interval $\{h^*\}$ of rows.

\ref{edit:rect} By \ref{edit:mask}, $h^*$ is feasible at both pairs, so $x\le x'<h\le z\le z'$, and all pairs of the rectangle are feasible. By \cref{lem:winners} the least and the greatest best row in the state with $h$ do not decrease when the start or the end increases. At $(x,z)$ the least one is $h^*$, and at $(x',z')$ the greatest one is $h^*$. So $h^*$ is the only best row on the whole rectangle.

\ref{edit:gain} We take the maximum over $z$ first. Then $g_T$ and $g_{T'}$ are maxima over the same rows, with the starts $x$ as columns. A row $s$ has the weight $\max_{z\in Z,z\ge s}(T_2(s,z)+\omega(z))$ and the score $T_1(x,s)$, for $x\le s$. The row $h^*$ has the score $T_1(x,h-1)$, for $x<h$, and the weight $\max_{z\in Z,z\ge h}(T_2(h,z)+\omega(z))$ without $h$, and one more with $h$. Rows without a $z$ are left out. If $h>z_1$, then $h^*$ is one of them, and $g_{T'}=g_T$. Otherwise $g_{T'}$ arises from $g_T$ when one row gains $1$, and \cref{lem:interval} applies.
\end{proof}

\subsection{Boxes and the counting lemma}\label{sec:boxes}

\begin{definition}\label{def:box}
A \emph{box} is a set $X\times Z$ of two intervals $X=[x_0,x_1]$ and $Z=[z_0,z_1]$ with $x_0\le z_0$ and $x_1\le z_1$. Only its feasible pairs count: a function is \emph{constant} on the box if it has the same value on all feasible pairs $(x,z)\in X\times Z$. A list of boxes $X_i\times Z_i$ is \emph{ordered} if $\max X_i\le\min X_{i+1}$ and $\max Z_i\le\min Z_{i+1}$ for all $i$. The \emph{hull} of some consecutive boxes $X_i\times Z_i,\dots,X_j\times Z_j$ of an ordered list is the box $[\min X_i,\max X_j]\times[\min Z_i,\max Z_j]$.
\end{definition}

So the pair of the lower ends and the pair of the upper ends of a box are always feasible. We call them the \emph{diagonal corners}. The other two corners are $(x_0,z_1)$, which is feasible, and $(x_1,z_0)$, which need not be (\cref{fig:box}). For every start $x\in X$ there is an allowed end in $Z$. Consecutive boxes of an ordered list may touch, and the same box may occur several times if it is a single pair. For a function $f$ on an interval of heights, a \emph{break} is an $x$ such that $x$ and $x+1$ are in the interval and $f(x)\ne f(x+1)$. A \emph{run} of $f$ is an interval on which $f$ is constant together with the value. A \emph{list of runs} of $f$ divides the interval on which $f$ is given into runs, in increasing order; neighbours in it may have the same value.

\input{sections/fig-box}

\begin{lemma}[Counting]\label{lem:count}
Let $\Delta=C-C^0$ for a node, or for the concatenation of some consecutive siblings, with $d$ edits.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{count:line} Let $(x^1,z^1),(x^2,z^2),\dots$ be feasible pairs with $x^1\le x^2\le\cdots$ and $z^1\le z^2\le\cdots$. Then $\Delta(x^i,z^i)\ne\Delta(x^{i+1},z^{i+1})$ for at most $2d$ indices $i$.
\item\label{count:box} In an ordered list of boxes, $\Delta$ is not constant on at most $2d$ boxes.
\item\label{count:gain} Let $X_1\times Z_1,X_2\times Z_2,\dots$ be an ordered list of boxes and let each box have its own weights $\omega_i:Z_i\to\Z$. Let $g_i$ and $g_i^0$ be the functions~\eqref{eq:gain} for $C$ and $C^0$ on $X_i$. Then the functions $g_i-g_i^0$ have at most $4d$ breaks together.
\end{enumerate}
\end{lemma}
\begin{proof}
$\Delta$ is a sum of $d$ functions $\pm\mu$, where $\mu$ is the mask of one edit. So for \ref{count:line} it suffices that $\mu(x^i,z^i)$ changes at most twice along the list. By \cref{lem:one-edit}\ref{edit:rect}, if $\mu$ is $1$ at two pairs of the list, then it is $1$ at all pairs between them.

\ref{count:box} If all $d$ masks are constant on a box, then so is $\Delta$. We show that one mask $\mu$ is not constant on at most two boxes. Suppose it is not constant on three. Then $\mu$ is $1$ at some pair of the first of them and at some pair of the last. Every feasible pair of the box in the middle lies between these two pairs in both coordinates. By \cref{lem:one-edit}\ref{edit:rect}, $\mu$ is $1$ on the whole box in the middle, a contradiction.

\ref{count:gain} We follow the $d$ edits one by one. One edit changes the function $g_i$ by $\pm1$ on the set of \cref{lem:one-edit}\ref{edit:gain}, and by $0$ elsewhere. This change has at most two breaks on $X_i$. If the mask is constant on $X_i\times Z_i$, then it has none: for the constant $0$ no value changes, and for the constant $1$ all values change by $1$, as every start in $X_i$ has an allowed end. By the proof of \ref{count:box} the mask is not constant on at most two boxes. So each edit contributes at most $4$ breaks.
\end{proof}

\section{Certificates}\label{sec:certificates}

This is the main tool of \cref{part:ranges}. We fix a node with $d$ edits and with the children $1,\dots,k$. Its transfers are $C$ in the present and $C^0$ in the snapshot, and $\Delta=C-C^0$. The transfers of the children are $T_1,\dots,T_k$ in the present and $T^0_1,\dots,T^0_k$ in the snapshot. We consider paths through the $k$ children. The value of a path $p$ in the present is $\val(p)=\sum_tT_t(p_{t-1},p_t)$, and in the snapshot it is $\valo(p)=\sum_tT^0_t(p_{t-1},p_t)$.

In this section we show how one can see from four paths that $\Delta$ is constant on a box. Later we need the same for the functions $g-g^0$, where $g$ and $g^0$ are the maxima~\eqref{eq:gain} for $C$ and $C^0$ with the same weights. Both are cases of one statement.

\subsection{The setting}

Let $X=[x_0,x_1]$ be an interval of starts. We consider four paths: $p$ and $p'$, which are optimal in the present, and $q$ and $q'$, which are optimal in the snapshot. The paths $p$ and $q$ start at $x_0$, and $p'$ and $q'$ start at $x_1$. We assume $p\le p'$ and $q\le q'$. ``Optimal'' has one of two meanings.
\begin{description}[nosep,leftmargin=1.2em]
\item[Weights.] Let $Z=[z_0,z_1]$ with $x_1\le z_1$, and let $\omega:Z\to\Z$ be weights. The \emph{allowed} ends for a start $x$ are the $z\in Z$ with $z\ge x$. For $x\in X$ let $g(x)=\max_z(C(x,z)+\omega(z))$ and $g^0(x)=\max_z(C^0(x,z)+\omega(z))$ over the allowed ends. The value of a path $\pi$ that ends in $Z$ is understood to include the weight $\omega(\pi_k)$ of its end. The four paths have allowed ends and the largest values for their starts.
\item[Pairs.] Let $X\times Z$ with $Z=[z_0,z_1]$ be a box. The paths $p$ and $q$ are optimal for the pair $(x_0,z_0)$, and $p'$ and $q'$ for the pair $(x_1,z_1)$. Here we fix \emph{one} end $z\in Z$, the only allowed one, and put $g(x)=C(x,z)$ and $g^0(x)=C^0(x,z)$ for the $x\in X$ with $x\le z$. So this is as above, with the single end $z$ and the weight $0$. What we prove holds for each $z\in Z$.
\end{description}
The \emph{corridor} of the present at cut $t$ is the interval $[p_t,p'_t]$, and that of the snapshot is $[q_t,q'_t]$. We say that the corridors \emph{meet} at cut $t$ if these two intervals have a common height; otherwise they are \emph{apart} there. At cut $0$ both corridors are $X$. We call the four paths \emph{certified} if for every child $t=1,\dots,k$ there are numbers $c_t$ and $c_t^0$ such that
\begin{equation}\label{eq:certified}
\begin{aligned}
T_t-T_t^0&=c_t\quad\text{on the box }[p_{t-1},p'_{t-1}]\times[p_t,p'_t],\\
T_t-T_t^0&=c_t^0\quad\text{on the box }[q_{t-1},q'_{t-1}]\times[q_t,q'_t].
\end{aligned}
\end{equation}

\begin{lemma}[Between]\label{lem:between}
For every $x\in X$ for which $g(x)$ is defined, there is a path $\pi$ in the present with the start $x$, an allowed end, the value $g(x)$, and $p\le\pi\le p'$. In the same way there is a path $\rho$ in the snapshot with the value $g^0(x)$ and $q\le\rho\le q'$.
\end{lemma}
\begin{proof}
Let $\pi$ be a path with the start $x$, an allowed end and the value $g(x)$. The path $\min(\pi,p)$ starts at $x_0$ and $\max(\pi,p)$ starts at $x$. In the case of pairs, $\min(\pi,p)$ ends at $z_0$ and $\max(\pi,p)$ at $z$. In the case of weights the two ends are $\pi_k$ and $p_k$ in some order, both are in $Z$, and the sum of the two weights is the same as for $\pi$ and $p$. So in both cases $\min(\pi,p)$ is not better than $p$, by the choice of $p$. By \cref{lem:uncross}, $\max(\pi,p)$ is then at least as good as $\pi$, and we replace $\pi$ by it. Now $\pi\ge p$. In the same way we replace $\pi$ by $\min(\pi,p')$, comparing $\max(\pi,p')$ with $p'$. Since $p\le p'$, we still have $\pi\ge p$. The proof for the snapshot is the same.
\end{proof}

\subsection{Corridors that always meet}

\begin{lemma}\label{lem:meet}
Suppose that the paths are certified and that the corridors meet at the cuts $0,\dots,\eta$. Then $c_t=c^0_t$ for $1\le t\le\eta$. If they meet at all cuts, then $g-g^0=\sum_tc_t$ wherever $g$ is defined. So in the case of pairs $\Delta=\sum_tc_t$ on the box $X\times Z$.
\end{lemma}
\begin{proof}
Let $\theta_t=\max(p_t,q_t)$. For $t\le\eta$ it lies in both corridors at cut $t$, and $\theta_{t-1}\le\theta_t$. So for $1\le t\le\eta$ the pair $(\theta_{t-1},\theta_t)$ is feasible and lies in both boxes of~\eqref{eq:certified}. Hence $c_t=c^0_t$.

Let the corridors meet at all cuts. Take the path $\pi$ of \cref{lem:between}. All its steps are in the boxes of the first line of~\eqref{eq:certified}. So its value in the snapshot is $g(x)-\sum_tc_t$, and $g^0(x)\ge g(x)-\sum_tc_t$. With the path $\rho$ we get $g(x)\ge g^0(x)+\sum_tc^0_t$ in the same way. The two sums are equal.
\end{proof}

\subsection{Corridors that are apart}

\begin{lemma}\label{lem:apart-feasible}
In the case of pairs, if the corridors are apart at some cut, then $x_1\le z_0$. So all pairs of the box are feasible.
\end{lemma}
\begin{proof}
If $p'_t<q_t$, then $x_1=p'_0\le p'_t<q_t\le q_k=z_0$. If $q'_t<p_t$, then $x_1=q'_0\le q'_t<p_t\le p_k=z_0$.
\end{proof}

\begin{lemma}[Exchange]\label{lem:exchange}
Let the paths be certified, and let $\eta'$ be the first cut where the corridors are apart. If the present is the lower one there, that is, $p'_{\eta'}<q_{\eta'}$, then $g-g^0$ does not increase on $X$. If the snapshot is the lower one, that is, $q'_{\eta'}<p_{\eta'}$, then $g-g^0$ does not decrease on $X$.
\end{lemma}
\begin{proof}
The present and the snapshot have symmetric roles: exchanging them changes the sign of $g-g^0$, and $(c_t,c^0_t)$ becomes $(-c^0_t,-c_t)$. So we may assume $p'_{\eta'}<q_{\eta'}$. We have $\eta'\ge1$. Let $x<x'$ be in $X$. We show
\begin{equation}\label{eq:claim}
g(x)-g(x')\ \ge\ g^0(x)-g^0(x').
\end{equation}

\emph{Two paths that cross.} Let $\pi$ be the path of \cref{lem:between} in the present for the \emph{larger} start $x'$, and $\rho$ the path in the snapshot for the \emph{smaller} start $x$. Then $\rho_0=x<x'=\pi_0$ and $\rho_{\eta'}\ge q_{\eta'}>p'_{\eta'}\ge\pi_{\eta'}$. So $\rho$ starts below $\pi$ and overtakes it. Let $\eta+1\le\eta'$ be the first cut with $\rho_{\eta+1}>\pi_{\eta+1}$ (\cref{fig:exchange}). So
\[ \rho_\eta\ \le\ \pi_\eta\ \le\ \pi_{\eta+1}\ <\ \rho_{\eta+1}. \]
We exchange the parts of $\pi$ and $\rho$ up to cut $\eta$ and get two paths,
\[ \tilde\pi=(\rho_0,\dots,\rho_\eta,\pi_{\eta+1},\dots,\pi_k)\quad\text{and}\quad\tilde\rho=(\pi_0,\dots,\pi_\eta,\rho_{\eta+1},\dots,\rho_k), \]
with the starts $x$ and $x'$ and the ends of $\pi$ and $\rho$. The end of $\tilde\pi$ is allowed for the start $x$, since $\pi_k\ge x'>x$. The end of $\tilde\rho$ is allowed for the start $x'$, since $\rho_k\ge\rho_{\eta+1}>\pi_{\eta+1}\ge x'$. As the ends are the same, so are their weights, and
\[ g(x)-g(x')\ge\val(\tilde\pi)-\val(\pi),\qquad g^0(x)-g^0(x')\le\valo(\rho)-\valo(\tilde\rho). \]
So for~\eqref{eq:claim} it suffices that
\begin{equation}\label{eq:exchange}
\val(\tilde\pi)-\val(\pi)\ \ge\ \valo(\rho)-\valo(\tilde\rho).
\end{equation}
Both sides are sums over the children $1,\dots,\eta+1$, since after them the paths agree.

\emph{The children before the crossing.} Let $1\le t\le\eta$. The step of $\rho$ in child $t$ is in the box of the snapshot and that of $\pi$ is in the box of the present, and $c_t=c^0_t$ by \cref{lem:meet}. So
\[ T_t(\rho_{t-1},\rho_t)-T_t(\pi_{t-1},\pi_t)=T^0_t(\rho_{t-1},\rho_t)-T^0_t(\pi_{t-1},\pi_t). \]

\emph{The child of the crossing.} Since $\eta<\eta'$, the corridors meet at cut $\eta$. Let $\theta=\max(\rho_\eta,p_\eta)$. We have $p_\eta\le\pi_\eta$, so $\rho_\eta\le\theta\le\pi_\eta$. The height $\theta$ is in the corridor of the present, as $p_\eta\le\theta\le\pi_\eta\le p'_\eta$. It is also in that of the snapshot: $\theta\ge\rho_\eta\ge q_\eta$, and both $\rho_\eta$ and $p_\eta$ are at most $q'_\eta$, the latter because the corridors meet. Now let $T=T_{\eta+1}$ and $T^0=T^0_{\eta+1}$. The pairs $(\rho_\eta,\rho_{\eta+1})$ and $(\theta,\rho_{\eta+1})$ are in the box of the snapshot in~\eqref{eq:certified}, and the pairs $(\theta,\pi_{\eta+1})$ and $(\pi_\eta,\pi_{\eta+1})$ are in the box of the present. With the Monge property in the form~\eqref{eq:swap} we get
\begin{align*}
T(\rho_\eta,\pi_{\eta+1})-T(\theta,\pi_{\eta+1})&\ \ge\ T(\rho_\eta,\rho_{\eta+1})-T(\theta,\rho_{\eta+1})\ =\ T^0(\rho_\eta,\rho_{\eta+1})-T^0(\theta,\rho_{\eta+1}),\\
T(\theta,\pi_{\eta+1})-T(\pi_\eta,\pi_{\eta+1})&\ =\ T^0(\theta,\pi_{\eta+1})-T^0(\pi_\eta,\pi_{\eta+1})\ \ge\ T^0(\theta,\rho_{\eta+1})-T^0(\pi_\eta,\rho_{\eta+1}).
\end{align*}
The sum of the two lines is
\[ T(\rho_\eta,\pi_{\eta+1})-T(\pi_\eta,\pi_{\eta+1})\ \ge\ T^0(\rho_\eta,\rho_{\eta+1})-T^0(\pi_\eta,\rho_{\eta+1}). \]
This and the equalities for the children $1,\dots,\eta$ give~\eqref{eq:exchange}.
\end{proof}

\begin{figure}[t]\centering
\begin{tikzpicture}[font=\footnotesize,line width=0.4pt,yscale=0.74,
  now/.style={blue!65!black,line width=1.1pt},
  old/.style={red!70!black,line width=1.1pt,dashed}]
\fill[blue!14] (0,0.3) -- (3.4,1.45) -- (7.6,2.15) -- (11,5.0) -- (11,6.2) -- (7.6,3.35) -- (3.4,2.75) -- (0,1.5) -- cycle;
\fill[red!14,opacity=0.75] (0,0.3) -- (3.4,0.85) -- (7.6,4.0) -- (11,5.0) -- (11,6.2) -- (7.6,5.2) -- (3.4,2.0) -- (0,1.5) -- cycle;
\foreach \x/\l in {0/{cut $0$},3.4/{cut $\eta$},7.6/{cut $\eta+1=\eta'$},11/{cut $k$}} {
  \draw[dashed,black!60] (\x,0) -- (\x,6.5);
  \node[below] at (\x,0) {\l};
}
\draw[now] (0,1.2) -- (3.4,2.4) -- (7.6,2.8) -- (11,5.6);
\draw[old] (0,0.6) -- (3.4,1.1) -- (7.6,4.6) -- (11,5.6);
\node[left] at (0,1.2) {$x'=\pi_0$}; \node[left] at (0,0.6) {$x=\rho_0$}; \node[right] at (11,5.6) {$z$};
\fill[blue!65!black] (0,1.2) circle (1.7pt) (3.4,2.4) circle (1.7pt) (7.6,2.8) circle (1.7pt);
\fill[red!70!black] (0,0.6) circle (1.7pt) (3.4,1.1) circle (1.7pt) (7.6,4.6) circle (1.7pt);
\fill (3.4,1.45) circle (1.7pt); \fill (11,5.6) circle (1.7pt);
\node[above left,inner sep=2pt] at (3.4,2.4) {$\pi_\eta$};
\node[below left,inner sep=2.5pt] at (3.4,1.1) {$\rho_\eta$};
\node[left,inner sep=4pt] at (3.4,1.55) {$\theta$};
\node[below right,inner sep=2.5pt] at (7.6,2.8) {$\pi_{\eta+1}$};
\node[above left,inner sep=2.5pt] at (7.6,4.6) {$\rho_{\eta+1}$};
\node[blue!65!black] at (9.6,3.35) {present};
\node[red!70!black] at (5.2,3.75) {snapshot};
\draw[blue!65!black,line width=2pt] (7.6,2.15) -- (7.6,3.35);
\draw[red!70!black,line width=2pt] (7.6,4.0) -- (7.6,5.2);
\node[below right,inner sep=2pt] at (7.7,2.15) {$[p_{\eta'},p'_{\eta'}]$};
\node[above left,inner sep=2pt] at (7.5,5.2) {$[q_{\eta'},q'_{\eta'}]$};

\end{tikzpicture}
\caption{The exchange in \cref{lem:exchange}, in the case of pairs. The two bands are the corridors. They meet at cut $\eta$, and they are apart at cut $\eta'$, where the snapshot is above the present. Here $\eta'=\eta+1$. The present path $\pi$ (solid) and the snapshot path $\rho$ (dashed) cross in the child $\eta+1$. The height $\theta$ lies between $\rho_\eta$ and $\pi_\eta$ and in both corridors, so it links the certified box of the snapshot, with the pairs $(\rho_\eta,\rho_{\eta+1})$ and $(\theta,\rho_{\eta+1})$, to that of the present, with the pairs $(\theta,\pi_{\eta+1})$ and $(\pi_\eta,\pi_{\eta+1})$.}\label{fig:exchange}
\end{figure}

\subsection{The certificate}\label{sec:certificate}

\begin{theorem}[Certificate]\label{thm:certificate}
Let the four paths be certified.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{cert:weights} \emph{(Weights)} If $g-g^0$ has the same value $c$ at $x_0$ and at $x_1$, then $g-g^0=c$ on $X$.
\item\label{cert:pairs} \emph{(Pairs)} Suppose $\Delta(x_0,z_0)=\Delta(x_1,z_1)=c$. If the corridors are apart at some cut, suppose also that $\Delta(x_0,z_1)=\Delta(x_1,z_0)=c$. Then $\Delta=c$ on the box $X\times Z$.
\end{enumerate}
\end{theorem}
\begin{proof}
If the corridors meet at all cuts, both claims follow from \cref{lem:meet}. Let them be apart at some cut. \ref{cert:weights} By \cref{lem:exchange}, $g-g^0$ is monotone on $X$, and its values at the two ends are equal.

\ref{cert:pairs} By \cref{lem:apart-feasible} all pairs are feasible. By \cref{lem:exchange}, $\Delta(\cdot,z)$ is monotone on $X$ for every $z\in Z$. We apply the lemma also in the backward direction, to the reversed box $(n-Z)\times(n-X)$ and the reversed paths. The reversed path of $p$ is $\ol p=(n-p_k,\dots,n-p_0)$. From $p\le p'$ we get $\ol{p'}\le\ol p$, so the two paths of each pair exchange their roles: we take $\ol{p'},\ol p$ and $\ol{q'},\ol q$. These are again optimal, ordered and certified, with the same numbers $c_t$ and $c^0_t$ for the reversed children. It says that $\Delta(x,\cdot)$ is monotone on $Z$ for every $x\in X$. Since $\Delta(x_0,z_0)=\Delta(x_0,z_1)=c$, $\Delta(x_0,\cdot)=c$ on $Z$. In the same way $\Delta(x_1,\cdot)=c$ on $Z$. So for every $z\in Z$ the monotone function $\Delta(\cdot,z)$ has the value $c$ at both ends of $X$, and is constant.
\end{proof}

\paragraph{Example.}\label{par:example} Let the snapshot be the array $A=(5,2,5,3,7,5)$ of \cref{fig:tree}, and let $A[4]:=6$ be the only assignment since then. The word changes from $2\,4\,6\,3\,1\,5$ to $2\,6\,3\,1\,4\,5$. The height $4$ leaves its leaf below the first child $v'$ of the root, and it enters a gap below the second child. So each of these two children has one edit. Their words change from $2\,4\,6\,3$ to $2\,6\,3$ and from $1\,5$ to $1\,4\,5$.

The node $v'$ has three children. Their words are $2\mid 4\,6\mid 3$ in the snapshot and $2\mid 6\mid 3$ now, so only the second one has an edit.
Take the box $[0,1]\times[4,5]$ at $v'$, and in each state the optimal paths of \cref{def:canonical} for the pairs $(0,4)$ and $(1,5)$. In the present they are $(0,2,2,4)$ and $(1,2,2,5)$, in the snapshot $(0,3,4,4)$ and $(1,3,5,5)$. For the second child this gives the boxes $\{2\}\times\{2\}$, where its difference is $c_2=0$, and $\{3\}\times[4,5]$, where it is $c_2^0=-1$. All other $c_t$ and $c^0_t$ are $0$. So the paths are certified. The corridors are apart at the cuts $1$ and $2$, so \cref{thm:certificate} asks for all four corners. There $\Delta=0$, so $\Delta=0$ on the box.
For the larger box $[0,1]\times[3,5]$ the paths in the snapshot are $(0,2,2,3)$ and $(1,3,5,5)$. In the second child they give the box $[2,3]\times[2,5]$, on which its difference is $0$ at $(2,2)$ and $-1$ at $(3,5)$. So these paths give no certificate for the large box, although $\Delta=0$ on all of it. Other optimal paths would: $(0,2,2,3)$ and $(1,2,2,5)$, in both states.

\begin{remark}\label{rem:needed}
\emph{A test at another corner is needed.} Let the node have three children with the snapshot words $4\,1$, the empty word, and $10\,5\,6$, and let $2,3,7,8,9$ be inserted into the second child. For the box $\{0,1\}\times\{9,10\}$ the four paths can be certified, and $\Delta=3$ at $(0,9)$ and at $(1,10)$. But $\Delta(0,10)=4$ and $\Delta(1,9)=2$.

\emph{The boxes of the snapshot are needed.} Let the snapshot words be empty, $3$ and $1$, and the present words empty, empty and $2\,1$. Consider the box $\{0,1\}\times\{2,3\}$ and, for its two pairs $(0,2)$ and $(1,3)$, the greatest optimal paths. The first line of~\eqref{eq:certified} is true, the corridors meet at all cuts, and $\Delta=0$ at both pairs. But $\Delta(1,2)=1$.

\emph{None of the conditions of \cref{thm:certificate} can be left out.} For each of them, in both cases, the formalisation has an example in which only this condition is violated and the conclusion is false. In the case of pairs this includes each of the two tests at another corner by itself.
\end{remark}

\section{What the procedures return, and how to find paths}\label{sec:paths}

To use certificates we have to find optimal paths, and the children have to screen lists of boxes. We keep the notation of \cref{sec:certificates} for a node, its children and their transfers. For $0\le t\le k$ let $P_t$ be the transfer of the concatenation of the first $t$ children in the present, and $P^0_t$ that in the snapshot. So $P_k=C$ and $P_0=0$.

\subsection{Which questions a child has to answer}\label{sec:why}

We want to find optimal paths in the present. Fix a start $x$. If we know $P_t(x,s)$ for all heights $s$ at cut $t$, then the next child gives
\[ P_{t+1}(x,z)=\max_{x\le s\le z}\bigl(P_t(x,s)+T_{t+1}(s,z)\bigr). \]
As a function of $z$ this has up to $n$ jumps, too many to be passed on from cut to cut. The difference
\[ \gamma_t(s)=P_t(x,s)-P^0_t(x,s) \]
has at most $2d$ breaks, by \cref{lem:count}\ref{count:line}. So we carry $\gamma_t$ instead, and write
\begin{equation}\label{eq:why}
P_{t+1}(x,z)=\max_{x\le s\le z}\bigl(T_{t+1}(s,z)+P^0_t(x,s)+\gamma_t(s)\bigr).
\end{equation}
This is a question to the child $t+1$ alone. The first term is its own present score, the second is stored in the index, in the backward direction, and the third is a function given by a short list of runs. Such a question will be called a \emph{request}. Here the end $z$ is given, and we search the best height $s$ \emph{before} the child.

The answer must be short as well. The next step needs $\gamma_{t+1}(z)=P_{t+1}(x,z)-P^0_{t+1}(x,z)$. Here
\[ P^0_{t+1}(x,z)=\max_{x\le s\le z}\bigl(T^0_{t+1}(s,z)+P^0_t(x,s)\bigr) \]
is the value of the same question without edits and without the function $\gamma_t$. We shall call it the \emph{free value}. So the child gets the differences at one cut, and it returns the value of~\eqref{eq:why} minus the free value, which is the difference at the next cut. The two long functions $P_t$ and $P^0_t$ are never written down. \Cref{lem:step} makes this precise.

\paragraph{Example.} In the example of \cref{sec:certificate} we ask for the range $(1,6)$, that is, for $C(0,6)$ at the root. So $x=0$, and $\gamma_0(0)=0$. The first child returns $\gamma_1$ on $[0,6]$: it is $0$ on $[0,5]$ and $-1$ at $6$, two runs. With these runs the second child returns $\gamma_2(6)=1$. As $P^0_2(0,6)=3$ is stored in the index, the answer is $4$. An optimal path is $(0,3,6)$. It stands for $2\,3$ in the first child and $4\,5$ in the second.

\subsection{Requests and the contract}

We define requests for the forward direction, where a start $x$ is given and an end $z$ is searched. In \eqref{eq:why} it is the other way round. So the child $t+1$ will be asked in the backward direction, where starts and ends exchange their roles. \Cref{tab:names} shows which part of~\eqref{eq:why} becomes which part of the definition. Let $B$ be the snapshot transfer of the siblings that follow the node.

\begin{table}[ht]\centering
\small\begin{tabular}{@{}lll@{}}\toprule
 & In \eqref{eq:why}, for the child $t+1$ & In \cref{def:request}, for a node\\\midrule
given & height $z$ behind the child & start $x\in X$\\
searched & height $s$ before the child & end $z\in Z$\\
own score & $T_{t+1}(s,z)$, before: $T^0_{t+1}(s,z)$ & $C(x,z)$, before: $C^0(x,z)$\\
stored score & $P^0_t(x,s)$, siblings before the child & $B(z,y)$, siblings behind the node\\
far end & start $x$ of the path & height $y$\\
list of runs & $\gamma_t(s)$ & $\delta(z)$\\
value, free value & $P_{t+1}(x,z)$, $P^0_{t+1}(x,z)$ & $g(x)$, $\free(x)$\\
result & $\gamma_{t+1}(z)$ & $g(x)-\free(x)$\\\bottomrule
\end{tabular}
\caption{The names of the parts of a request.}\label{tab:names}
\end{table}

\begin{definition}\label{def:request}
A \emph{request} at the node consists of a box $X\times Z$, a height $y\ge\max Z$, and a function $\delta:Z\to\Z$ that is given by runs. Its weights are
\[ \omega(z)=B(z,y)+\delta(z),\qquad z\in Z. \]
For a start $x\in X$ we write, as in~\eqref{eq:gain},
\[ g(x)=\max_{z\in Z,\,z\ge x}\bigl(C(x,z)+\omega(z)\bigr),\qquad g^0(x)=\max_{z\in Z,\,z\ge x}\bigl(C^0(x,z)+\omega(z)\bigr), \]
and we call $\free(x)=\max_{x\le z\le y}\bigl(C^0(x,z)+B(z,y)\bigr)$ the \emph{free value} of $x$. A list of requests is \emph{ordered} if the list of its boxes is ordered. The heights $y$ and the functions $\delta$ of different requests need not be related. For the time bounds we assume that every value of $\delta$ takes $O(1)$ words. In our recursion it is $0$ or a difference $\gamma_t(s)$ of two lengths, so its absolute value is at most $n$.

An \emph{ask} is a request together with one start $x\in X$. A list of asks is \emph{ordered} if the starts do not decrease, and any two consecutive asks have either the same request, or requests whose boxes are ordered.
\end{definition}

The \emph{canonical path} of an ask is one particular optimal path, defined in \cref{sec:canonical}. Each node offers four procedures. The numbers $u_j$ in the following theorem bound what may stay undecided; they are given by
\begin{equation}\label{eq:uj}
u_0=2,\qquad u_{j+1}=4u_j+4,\qquad\text{so }u_j=\tfrac13(10\cdot4^j-4)\le4^{j+1}.
\end{equation}

\begin{theorem}[Contract]\label{thm:contract}
Let the node have level $j$ and $d$ edits. For ordered lists, its procedures return the following.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{con:screen} $\Screen$ gets a list of boxes. For every box it returns either a number $c$ such that $\Delta=c$ on the box, or the answer \emph{undecided}. At most $u_jd$ boxes of the list are undecided.
\item\label{con:ends} $\Ends$ gets a list of requests, with one start $x\in X$ for each. It returns $g(x)$ and the least end $z$ for which the maximum in $g(x)$ is attained.
\item\label{con:gains} $\Gains$ gets a list of requests. For every request it returns the function $g-\free$ on $X$, as the list of its maximal runs.
\item\label{con:paths} $\Paths$ gets a list of asks, each with the request selector of its request (\cref{lem:reqsel}). For every ask it returns its canonical path in the present and the value $g(x)$.
\end{enumerate}
\end{theorem}

The proof is by induction on the level. In the induction step we describe the procedures of a node of level $j+1$ and assume that the theorem holds for its children. \Cref{tab:calls} shows which procedure uses which. The definitions are not circular: $\Paths$ uses only the children, then come $\Test$ and $\Screen$, and then $\Ends$ and $\Gains$. $\Paths$ is described in this section, $\Screen$ in \cref{sec:screening}, and $\Ends$ and $\Gains$ in \cref{sec:gains}, where the proof ends. A leaf has no children. We treat it as a node with a single child, namely itself, and say in \cref{sec:leaf} what replaces the calls.
If $d=0$, then $C=C^0$, $\Screen$ returns $0$ for every box, and for the others the index of the snapshot suffices.

\begin{table}[ht]\centering
\small\begin{tabular}{@{}lll@{}}\toprule
Procedure & Uses at the same node & Calls at each child\\\midrule
$\Paths$, per round & selectors & $1\times\Gains$, $1\times\Ends$\\
$\Test$ & $3\times\Paths$ & $2\times\Screen$\\
$\Screen$, per round & $1\times\Test$ & \\
$\Ends$ & $1\times\Screen$, $1\times\Paths$ & \\
$\Gains$ & $1\times\Screen$, and per round $1\times\Paths$ & per round $2\times\Screen$\\\bottomrule
\end{tabular}
\caption{The calls of the recursion. $\Test$ is a part of $\Screen$. The table gives upper bounds: $\Paths$ calls $\Ends$ only at the children $2,\dots,k$. All numbers of rounds are $O(\Lg)$, under the bound of \cref{sec:cost} for the lengths of the lists.}\label{tab:calls}
\end{table}

One tool uses only the snapshot. It finds best ends for $g^0$, and it is built from the selector of the node.

\begin{lemma}[Request selector]\label{lem:reqsel}
Let a request be given whose function $\delta$ has $H$ runs. In $O(H\Lg^3)$ time we can build a structure that does the following in $O(\Lg^3)$ time. Given $x\in X$ and an interval $I\subseteq Z$ with $I\cap[x,n]\ne\emptyset$, it returns the maximum of $C^0(x,z)+\omega(z)$ over all $z\in I$ with $z\ge x$, and the least $z$ where it is attained.
\end{lemma}
The proof is in \cref{app:selector}: a switch tree over the runs of $\delta$. Request selectors are built once, by the procedure that gets the requests, $\Ends$ or $\Gains$, at its start. It hands them to $\Paths$ with the asks, in every round the same ones. $\Paths$ itself builds none. If $Z$ is a single height, there is nothing to choose and nothing to build.

\subsection{Canonical paths}\label{sec:canonical}

There can be many optimal paths. We always choose the same one, such that the chosen paths of an ordered list are ordered. This rests on two consequences of the Monge property.

\begin{lemma}\label{lem:monotone}
Let $T$ be a transfer, $x\le x'$, and let $I=[\lambda_1,\lambda_2]$ and $I'=[\lambda_1',\lambda_2']$ be intervals with $\lambda_1\le\lambda_1'$ and $\lambda_2\le\lambda_2'$. Let $\omega$ be weights on $I\cup I'$. Suppose that $I\cap[x,n]$ and $I'\cap[x',n]$ are not empty. Let $z$ be the least height in $I\cap[x,n]$ where $T(x,\cdot)+\omega$ is maximal, and $z'$ the least height in $I'\cap[x',n]$ where $T(x',\cdot)+\omega$ is maximal. Then $z\le z'$. The same is true for the greatest heights.
\end{lemma}
\begin{proof}
This is \cref{lem:winners} with the heights of $I\cup I'$ as rows and two columns, first $(x,I)$ and then $(x',I')$; a height is feasible for $(x,I)$ if it lies in $I\cap[x,n]$, and for $(x',I')$ if it lies in $I'\cap[x',n]$. To see~\eqref{eq:crossing}, let $s<s'$, let $s$ be feasible for the second column and $s'$ for the first. Then $\lambda_1\le\lambda'_1\le s<s'\le\lambda_2\le\lambda'_2$ and $x\le x'\le s$. So both heights are feasible for both columns, and the inequality is the Monge property.
\end{proof}

\begin{lemma}\label{lem:split}
Let $P$ and $T$ be transfers. For $x\le z$ let $\phi(x,z)$ be the greatest $s\in[x,z]$ for which $P(x,s)+T(s,z)$ is maximal. If $x\le x'$, $z\le z'$, $x\le z$ and $x'\le z'$, then $\phi(x,z)\le\phi(x',z')$.
\end{lemma}
\begin{proof}
If $x'>z$, then $\phi(x,z)\le z<x'\le\phi(x',z')$. Otherwise $x'\le z$. For the fixed end $z$, \cref{lem:monotone} with the weights $T(s,z)$ on $[0,z]$ gives $\phi(x,z)\le\phi(x',z)$. For the fixed start $x'$ we use the other direction: by \cref{lem:monotone} for $\ol T$, with the start $n-z'\le n-z$ and the end $n-s$, the least best $n-s$ does not decrease when $z'$ is replaced by $z$. So $\phi(x',z)\le\phi(x',z')$.
\end{proof}

\begin{definition}\label{def:canonical}
The \emph{canonical path} of an ask with the start $x$ is the path $p$ with $p_0=x$, where $p_k$ is the least end for which the maximum in $g(x)$ is attained, and, for $t=k-1,\dots,1$, $p_t$ is the greatest $s\in[x,p_{t+1}]$ for which $P_t(x,s)+T_{t+1}(s,p_{t+1})$ is maximal.
\end{definition}
By induction on $t$, $P_t(x,p_t)=\sum_{i\le t}T_i(p_{i-1},p_i)$. So $p$ is an optimal path from $x$ to $p_k$, and $\val(p)+\omega(p_k)=g(x)$. The canonical path \emph{in the snapshot} is defined in the same way, with $C^0$, $P_t^0$ and $T_{t+1}^0$. For a single feasible pair $(x,z)$ we use the ask with $X=\{x\}$, $Z=\{z\}$, $y=z$ and $\delta=0$. Its weight is $\omega(z)=0$, it needs no request selector, and its canonical path is an optimal path from $x$ to $z$.

\begin{lemma}[Order]\label{lem:order}
In an ordered list of asks the canonical paths are ordered: $p\le p'$ if the ask of $p$ comes before that of $p'$. The same is true for the canonical paths in the snapshot.
\end{lemma}
\begin{proof}
Let $x\le x'$ be the starts. For the same request, $p_k\le p'_k$ by \cref{lem:monotone} with $I=I'=Z$. For different requests, $p_k\le\max Z\le\min Z'\le p'_k$. For $t=k-1,\dots,1$, $p_{t+1}\le p'_{t+1}$ and \cref{lem:split} for $P_t$ and $T_{t+1}$ give $p_t\le p'_t$.
\end{proof}

\begin{lemma}[Neighbours]\label{lem:neighbour}
Let three asks in this order in an ordered list have the starts $x^-\le x\le x^+$ and the canonical paths $p^-$, $p$, $p^+$. Let $Z=[z_0,z_1]$ belong to the middle one. Define $R_0=\{x\}$ and
\[ R_t=\bigl[\max(x,p^-_t),\ \min(z_1,p^+_t)\bigr]\ (1\le t<k),\qquad R_k=\bigl[\max(x,z_0,p^-_k),\ \min(z_1,p^+_k)\bigr]. \]
\begin{enumerate}[label=(\alph*),nosep]
\item\label{nb:in} $p_t\in R_t$ for all $t$, and $R_{t-1}\times R_t$ is a box for $1\le t\le k$.
\item\label{nb:pred} Let $1\le t<k$ and $z\in R_{t+1}$. The greatest $s\in[x,z]$ for which $P_t(x,s)+T_{t+1}(s,z)$ is maximal lies in $R_t$.
\end{enumerate}
If there is no ask before the middle one, the statements hold with $p^-_t=0$ for all $t$, and if there is none after it, with $p^+_t=n$.
\end{lemma}
\begin{proof}
\ref{nb:in} By \cref{lem:order}, $p^-\le p\le p^+$; also $x\le p_t\le p_k\le z_1$ and $p_k\ge z_0$. So $p_t\in R_t$, and the intervals are not empty. Since $p^-$ and $p^+$ do not decrease in $t$, neither do the lower and the upper ends of the $R_t$. For the step from $R_0$ note $x\in R_0$ and $x\le p_1$.

\ref{nb:pred} Let $\phi$ be the function of \cref{lem:split} for $P_t$ and $T_{t+1}$, and $s=\phi(x,z)$. From $x^-\le x$ and $p^-_{t+1}\le z$ we get $p^-_t=\phi(x^-,p^-_{t+1})\le s$, and in the same way $s\le p^+_t$. Finally $x\le s\le z\le z_1$.
\end{proof}

So to find $p$ when $p^-$ and $p^+$ are known, we need the scores $P_t(x,s)$ only for $s$ in the interval $R_t$, which we call the \emph{segment} at cut $t$:
\begin{equation}\label{eq:segment-dp}
P_{t+1}(x,z)=\max_{s\in R_t,\,s\le z}\bigl(P_t(x,s)+T_{t+1}(s,z)\bigr)\qquad(0\le t<k,\ z\in R_{t+1}).
\end{equation}
These are the true scores, although only heights $s\in R_t$ are used.

\subsection{Computing canonical paths}\label{sec:sweep}

$\Paths$ works by bisection. It first finds the path of the middle ask. This leaves two lists. In the next round it finds the paths of the middle asks of these two lists, then those of four lists, and so on. For $N\ge1$ asks, all paths are known after at most $\lfloor\log_2N\rfloor+1$ rounds.

Consider one round. The asks without a path form groups between asks whose paths are known, and the round treats the middle ask of each group. Let $x^1\le\dots\le x^{N'}$ be the starts of these middle asks. For the $i$-th one let $R^i_0,\dots,R^i_k$ be the segments of \cref{lem:neighbour}, computed from the two known paths next to its group, and let
\[ \gamma^i_t(s)=P_t(x^i,s)-P^0_t(x^i,s)\qquad\text{for }s\in R^i_t . \]
Between two middle asks there is an ask whose path $p^*$ was found in an earlier round. Hence $\max R^i_t\le p^*_t\le\min R^{i+1}_t$ for $t\ge1$, and $x^i\le p^*_0\le x^{i+1}$ (\cref{fig:sweep}). So for every $t$ the boxes
\begin{equation}\label{eq:segment-boxes}
R_t^i\times R_{t+1}^i,\qquad i=1,\dots,N',
\end{equation}
are an ordered list.

\begin{figure}[t]\centering
\begin{tikzpicture}[font=\footnotesize,line width=0.4pt,yscale=0.88,
  known/.style={black,line width=1pt},
  new/.style={blue!65!black,line width=0.9pt,dash pattern=on 2.5pt off 1.5pt},
  row/.style={blue!65!black,line width=2.6pt}]
\fill[blue!8] (0,0.95) -- (2.4,0.95) -- (4.8,1.6) -- (7.2,2.1) -- (9.6,2.7) -- (9.6,3.5) -- (7.2,3.2) -- (4.8,2.6) -- (2.4,1.9) -- cycle;
\fill[blue!8] (0,2.15) -- (2.4,2.15) -- (4.8,2.6) -- (7.2,3.2) -- (9.6,3.5) -- (9.6,5.0) -- (7.2,4.5) -- (4.8,3.9) -- (2.4,3.4) -- cycle;
\foreach \x/\l in {0/{cut $0$},2.4/{cut $1$},4.8/{cut $2$},7.2/{cut $3$},9.6/{cut $4$}} {
  \draw[dashed,black!60] (\x,0) -- (\x,5.4);
  \node[below] at (\x,0) {\l};}
\foreach \x/\l in {1.2/1,3.6/2,6/3,8.4/4} { \node[above] at (\x,5.05) {child $\l$}; }
\draw[known] (0,0.3) -- (2.4,0.75) -- (4.8,1.6) -- (7.2,2.1) -- (9.6,2.7);
\draw[known] (0,1.55) -- (2.4,1.9) -- (4.8,2.6) -- (7.2,3.2) -- (9.6,3.5);
\draw[known] (0,2.8) -- (2.4,3.4) -- (4.8,3.9) -- (7.2,4.5) -- (9.6,5.0);
\draw[new] (0,0.95) -- (2.4,1.3) -- (4.8,1.9) -- (7.2,2.8) -- (9.6,3.1);
\draw[new] (0,2.15) -- (2.4,2.6) -- (4.8,3.5) -- (7.2,3.8) -- (9.6,4.6);
\foreach \x/\a/\b/\c/\d in {2.4/0.95/1.9/2.15/3.4,4.8/1.6/2.6/2.6/3.9,7.2/2.1/3.2/3.2/4.5,9.6/2.7/3.5/3.5/5.0} {
  \draw[row] (\x,\a+0.04) -- (\x,\b-0.05);
  \draw[row] (\x,\c+0.05) -- (\x,\d-0.04);}
\fill[blue!65!black] (0,0.95) circle (2.2pt) (0,2.15) circle (2.2pt);
\node[left] at (0,0.95) {$x^1$}; \node[left] at (0,2.15) {$x^2$};
\node[right] at (9.7,2.65) {$p^-$ known}; \node[right] at (9.7,3.5) {$p^*$ known}; \node[right] at (9.7,5.0) {$p^+$ known};
\node[right,blue!65!black] at (9.7,3.07) {first new path}; \node[right,blue!65!black] at (9.7,4.35) {second new path};
\node[right,blue!65!black,inner sep=2pt] at (4.85,2.36) {$R^1_2$}; \node[right,blue!65!black,inner sep=2pt] at (4.85,3.02) {$R^2_2$};
\draw[->,line width=0.8pt] (4.8,-0.75) -- node[below] {$\Gains$ at child $3$: from $\gamma^i_2$ to $\gamma^i_3$, for $i=1$ and $i=2$ together} (7.2,-0.75);
\end{tikzpicture}
\caption{One round of $\Paths$, with two middle asks. Their starts are $x^1$ and $x^2$. The paths $p^-$, $p^*$ and $p^+$ are known from earlier rounds. The new paths (dashed) are not known yet, but they must cross each cut in the thick segments $R^1_t$ and $R^2_t$. The path $p^*$ separates the two segments at every cut. Segments also stay above their start, as at cut $1$.}\label{fig:sweep}
\end{figure}

\paragraph{The question to a child.} In one round and for one cut $t$ we ask the child $t+1$, in the \emph{backward} direction, the following list of requests. This is the only change of direction in the recursion. For $i=N',\dots,1$, in this order,
\begin{equation}\label{eq:flip}
\op{Req}^i_t:\quad X=n-R^i_{t+1},\qquad Z=n-R^i_t,\qquad y=n-x^i,\qquad\delta(n-s)=\gamma^i_t(s)\ \ (s\in R^i_t).
\end{equation}
So a height $z$ behind the child becomes the start $n-z$, and a height $s$ before it the end $n-s$ (\cref{tab:names}). The least best end is the greatest best $s$. The list is ordered, because the boxes~\eqref{eq:segment-boxes} are. The function $\gamma^i_{t+1}$ comes back as a list of runs of $n-z$, and the next request needs it in this form. Only at cut $k$ we go back to the heights $z$: a run $[a,b]$ becomes $[n-b,n-a]$.

\begin{procedure}{$\Paths$, for an ordered list of asks with their request selectors, at a node with children $1,\dots,k$}
\pl{0}{While some ask has no path, do one round with the middle asks $i=1,\dots,N'$ of all groups:}
\pl{1.5}{For each $i$, compute the segments $R^i_0,\dots,R^i_k$ from the two known paths next to its group. Let $\gamma^i_0(x^i)=0$.}
\pl{1.5}{For $t=0,\dots,k-1$: call $\Gains$ once at the child $t+1$ for the list $\op{Req}^i_t$ of all $i$. It returns the functions $\gamma^i_{t+1}$ (\cref{lem:step}).}
\pl{1.5}{For each $i$: for every run of $\gamma^i_k$ find the best end in this run for $g^0(x^i)$, with the request selector, and add the value of the run. The largest of these results is $g(x^i)$, and $p^i_k$ is the least end among those that attain it.}
\pl{1.5}{For $t=k-1,\dots,1$: call $\Ends$ once at the child $t+1$ for the list $\op{Req}^i_t$ of all $i$, with the starts $n-p^i_{t+1}$. It returns the ends $n-p^i_t$ (\cref{lem:back}).}
\end{procedure}

\begin{lemma}[One step]\label{lem:step}
For $t<k$, the call of $\Gains$ at the child $t+1$ with the $N'$ requests~\eqref{eq:flip} returns the functions $\gamma^i_{t+1}$. For a fixed $t$, all the functions $\gamma^i_t$ have at most $N'+2d$ maximal runs together.
\end{lemma}
\begin{proof}
By~\eqref{eq:segment-dp}, for $z\in R^i_{t+1}$,
\[ P_{t+1}(x^i,z)=\max_{s\in R^i_t,\,s\le z}\bigl(T_{t+1}(s,z)+P^0_t(x^i,s)+\gamma^i_t(s)\bigr). \]
In the backward direction the transfer of the child from $n-z$ to $n-s$ is $T_{t+1}(s,z)$. The siblings that follow the child in this direction are the children $t,\dots,1$, and their snapshot transfer from $n-s$ to $n-x^i$ is $P^0_t(x^i,s)$. So this is the function $g$ of $\op{Req}^i_t$ at the start $n-z$. The free value of the start $n-z$ is $\max_{x^i\le s\le z}\bigl(T^0_{t+1}(s,z)+P^0_t(x^i,s)\bigr)=P^0_{t+1}(x^i,z)$. So $\Gains$ returns $P_{t+1}(x^i,z)-P^0_{t+1}(x^i,z)=\gamma^i_{t+1}(z)$.

For the number of runs, consider the pairs $(x^i,s)$ with $s\in R^i_t$, for $i=1,\dots,N'$ and increasing $s$. Both coordinates never decrease along this list. By \cref{lem:count}\ref{count:line} for the concatenation of the first $t$ children, $P_t-P_t^0$ changes at most $2d$ times along the list. So the $N'$ functions have at most $2d$ breaks together.
\end{proof}

\begin{lemma}[Paths]\label{lem:back}
If \cref{thm:contract} holds for the children, then \ref{con:paths} holds for the node. A round with $N'$ middle asks makes one call of $\Gains$ and at most one call of $\Ends$ at each child. In each of these calls there are $N'$ requests, their functions $\delta$ have at most $N'+2d$ runs together, and so have the functions that $\Gains$ returns.
\end{lemma}
\begin{proof}
At cut $k$ we have for $z\in R_k^i$
\[ C(x^i,z)+\omega(z)=C^0(x^i,z)+\omega(z)+\gamma^i_k(z), \]
where $\omega$ belongs to the request of the $i$-th middle ask. On a run of $\gamma^i_k$ the last term is constant, and the request selector gives the least best end in the run. The least optimal end lies in $R^i_k$ by \cref{lem:neighbour}\ref{nb:in}. So $p^i_k$ is the least end among the results with the largest value, and this value is $g(x^i)$. The order in which we go through the runs does not matter.

Let $p^i_{t+1}$ be known for some $1\le t<k$. By \cref{lem:neighbour}\ref{nb:pred}, $p^i_t$ is the greatest $s\in R^i_t$ for which $P_t(x^i,s)+T_{t+1}(s,p^i_{t+1})$ is maximal. So $\Ends$ returns $n-p^i_t$ for $\op{Req}^i_t$ and the start $n-p^i_{t+1}$: the least best end $n-s$ belongs to the greatest $s$. The numbers of runs are those of \cref{lem:step}.
\end{proof}

\paragraph{Canonical paths in the snapshot.} We need no bisection for them. For one ask, the last height $p_k$ is found with one query to the request selector. For $t=k-1,\dots,1$, $p_t$ is the greatest $s\in[x,p_{t+1}]$ for which $P^0_t(x,s)+T^0_{t+1}(s,p_{t+1})$ is maximal, and this is one query to the backward selector of the child $t+1$. This takes $O(k\Lg^2+\Lg^3)$ time.

\section{Screening}\label{sec:screening}

We describe $\Screen$ for a node of level $j+1$ with $d\ge1$ edits, and prove part~\ref{con:screen} of \cref{thm:contract} for it. The children have level $j$ and $d_1,\dots,d_k$ edits, with $\sum_td_t=d$. For leaves see \cref{sec:leaf}.

\subsection{Testing a short list}\label{sec:test}

$\Test$ applies \cref{thm:certificate} to each box of a list. For a box it returns a number $c$ with $\Delta=c$ on the box, or it \emph{fails}.

\begin{procedure}{$\Test$, for an ordered list of boxes $X^i\times Z^i=[x_0^i,x_1^i]\times[z_0^i,z_1^i]$, $i=1,\dots,N$}
\pl{0}{Find the canonical paths $p^i$ and $\bar p^i$ in the present, for the pairs $(x_0^i,z_0^i)$ and $(x_1^i,z_1^i)$, by one call of $\Paths$ for all $i$. Find those in the snapshot, $q^i$ and $\bar q^i$, for the same pairs.}
\pl{0}{For each child $t$, call $\Screen$ at the child for the $N$ boxes $[p^i_{t-1},\bar p^i_{t-1}]\times[p^i_t,\bar p^i_t]$, and once more for the $N$ boxes $[q^i_{t-1},\bar q^i_{t-1}]\times[q^i_t,\bar q^i_t]$. If one of the boxes with the index $i$ is undecided in some child, the $i$-th box fails.}
\pl{0}{The values of the paths give $\Delta(x_0^i,z_0^i)$ and $\Delta(x_1^i,z_1^i)$. If they are different, the $i$-th box fails.}
\pl{0}{For the boxes that have not failed and whose corridors are apart at some cut, compute $\Delta(x_0^i,z_1^i)$ and $\Delta(x_1^i,z_0^i)$, with one call of $\Paths$ for the pairs of the first kind and one for those of the second. If one of these values differs from $\Delta(x_0^i,z_0^i)$, the $i$-th box fails.}
\pl{0}{For every box that has not failed, return $\Delta(x_0^i,z_0^i)$.}
\end{procedure}

All lists in these calls are ordered: for the pairs, taken box by box and in each box with $(x_0^i,z_0^i)$ first, this follows from the order of the boxes, and for the boxes at the children it follows from \cref{lem:order}, since all $2N$ paths are ordered. The pair $(x_1^i,z_0^i)$ in line 4 is feasible by \cref{lem:apart-feasible}.

\begin{lemma}\label{lem:test}
The answers of $\Test$ are correct, and at most $(2u_j+2)d$ boxes fail.
\end{lemma}
\begin{proof}
For a box that does not fail, the four paths are certified in the sense of~\eqref{eq:certified}, and the assumptions of \cref{thm:certificate}\ref{cert:pairs} hold. So $\Delta$ is constant on it. If a box fails in line 2, then a box with the same index is undecided in some child. There are at most $2\sum_tu_jd_t=2u_jd$ of these. On a box that fails in line 3 or 4, $\Delta$ is not constant. By \cref{lem:count}\ref{count:box} there are at most $2d$ such boxes.
\end{proof}

\subsection{Screening a long list by hulls}\label{sec:hulls}

The input of $\Screen$ can be much longer than $d$. We must not find paths for each box. Instead we test the hull of the whole list first. (For an empty list there is nothing to do.) In general we have some groups of consecutive boxes, and in one \emph{round} we call $\Test$ once with the hulls of all groups. If the hull of a group gets the answer $c$, then all its boxes get the answer $c$. If it fails and the group has at least two boxes, we split it into two halves, whose sizes differ by at most one, for the next round. If it fails and the group is a single box, this box stays undecided. The hulls of consecutive groups are an ordered list of boxes. For $d=0$ all answers are $0$.

\begin{lemma}\label{lem:screen}
\Cref{thm:contract}\ref{con:screen} holds for the node. In every round $\Test$ gets at most $u_{j+1}d$ hulls, and there are at most $\lfloor\log_2N\rfloor+2$ rounds for a list of $N\ge1$ boxes.
\end{lemma}
\begin{proof}
All feasible pairs of a box are feasible pairs of the hull. So the answers are correct. The first round has one hull, and $1\le u_{j+1}d$. By \cref{lem:test} at most $(2u_j+2)d$ hulls fail in a round, so the next round has at most $(4u_j+4)d=u_{j+1}d$ hulls. In round $i=0,1,\dots$ every group has $\lfloor N/2^i\rfloor$ or $\lceil N/2^i\rceil$ boxes. For $2^\varrho\le N<2^{\varrho+1}$ all groups before round $\varrho$ have at least two boxes, those of round $\varrho$ have one or two, and those of round $\varrho+1$ have one. So single boxes are tested in at most two rounds, and there is no round after round $\varrho+1$. At most $2(2u_j+2)d=u_{j+1}d$ single boxes fail.
\end{proof}

\subsection{Leaves}\label{sec:leaf}

In a leaf with $d\ge1$ edits one of the two transfers is $0$. In a gap, $C^0=0$ and $\Delta=C$. In the leaf of a deleted cell, $C=0$ and $\Delta=-C^0$. So $\Delta$ or $-\Delta$ is a transfer $T$, which we evaluate in $O(\Lg)$ time with \cref{lem:static}: for a gap this structure is built for the present word when the edits are put into the tree.

\paragraph{$\Screen$.} By \cref{lem:transfer}\ref{tr:unit}, $T(x,z)$ does not increase in $x$ and does not decrease in $z$. So on a box $[x_0,x_1]\times[z_0,z_1]$ it is largest at $(x_0,z_1)$. If $x_1\le z_0$, it is smallest at $(x_1,z_0)$. If $x_1>z_0$, then the box contains the pair $(x_1,x_1)$, where $T=0$. So we compare two values and decide exactly whether $\Delta$ is constant. By \cref{lem:count}\ref{count:box} at most $2d=u_0d$ boxes are undecided.

\paragraph{$\Paths$.} The leaf is a node with one child, itself: $k=1$, $T_1=C$ and $T^0_1=C^0$. A path is a pair $(x,p_1)$, and the segments are $R_0=\{x\}$ and $R_1$. Instead of the call of $\Gains$ we compute the difference $\gamma_1(z)=\Delta(x,z)$ on $R_1$ directly. It is monotone in $z$, so its runs can be found by binary search, in $O(\Lg^2)$ time for each run. $\Ends$ is not called, as $k=1$. By \cref{lem:count}\ref{count:line} there are at most $N'+2d$ runs in a round with $N'$ middle asks.

\paragraph{Certificates.} The two conditions~\eqref{eq:certified} are about the leaf itself, and we decide them exactly with the comparison above. At most $2d=u_0d$ boxes are undecided for the present paths, and at most $u_0d$ for the snapshot paths.

\section{Ends and gains}\label{sec:gains}

We now describe $\Ends$ and $\Gains$ for a node of any level with $d$ edits. Let $u$ be the number $u_j$ of~\eqref{eq:uj} for the level of the node itself. Let $u'$ be this number for the level of its children, or $u'=u_0$ if the node is a leaf. So at most $u'd$ boxes are undecided when all children, or the leaf itself, are called for one of the two families of paths. If the node is not a leaf, then $u=4u'+4$. In both procedures we first build the request selectors of all requests, and call $\Screen$ at the node for all boxes.

\subsection{Ends}

If $\Screen$ returns $c$ for the box $X\times Z$ of a request, then $C=C^0+c$ on its feasible pairs. So $g(x)=g^0(x)+c$ for the given start $x$, with the same optimal ends, and one query to the request selector gives the answer. This includes the case $d=0$. For the at most $ud$ undecided boxes we call $\Paths$ with the given starts. It returns the value $g(x)$, and the least optimal end is the last height of the canonical path. This proves part~\ref{con:ends} of \cref{thm:contract} for the node.

\subsection{Gains: the difference to the snapshot}\label{sec:gain-edit}

We write
\[ g-\free=(g-g^0)+(g^0-\free) \]
and compute the two parts separately, as lists of runs on $X$. In this subsection we compute $g-g^0$ for all requests. In the next one $g^0-\free$ depends only on the snapshot.

If $\Screen$ returns $c$ for the box, then $g-g^0=c$ on $X$. There are at most $ud$ undecided boxes. We work with \emph{parts}: a part is a request with an interval of its starts. In the beginning, each undecided box $X\times Z$ gives the part with all starts $X$. We keep the parts in the order of their requests, and those of one request in the order of their starts. In every \emph{round} we do the following for all parts $[x_0,x_1]$ together.
\begin{enumerate}[nosep,label=\arabic*.]
\item Find the canonical paths, in the present with $\Paths$ and in the snapshot, for the starts $x_0$ and $x_1$ in the request of the part.
\item If $x_0=x_1$, the value $g(x_0)-g^0(x_0)$ has been found. The part is done.
\item Otherwise call $\Screen$ at every child twice, as in line 2 of $\Test$, for the boxes between the two present paths and for those between the two snapshot paths. If all boxes of the part are decided and $g-g^0$ has the same value $c$ at $x_0$ and $x_1$, then $g-g^0=c$ on $[x_0,x_1]$, and the part is done.
\item Otherwise split $[x_0,x_1]$ into two halves. In the next round they take the place of the part, the lower half first.
\end{enumerate}
A part can be done before another one with smaller starts. So at the end we put the runs of each request together in the order of the starts, by going through the splits once more. As the parts are kept in order, the asks are ordered in all lists. So by \cref{lem:order} the boxes in step 3 are ordered.

\begin{lemma}\label{lem:rounds}
The result is correct. There are at most $\Lg+1$ rounds, and each has at most $8ud$ parts.
\end{lemma}
\begin{proof}
Correctness of step 3 is \cref{thm:certificate}\ref{cert:weights}. In round $i=0,1,\dots$ a part has at most $\lceil(n+1)/2^i\rceil$ starts, so round $\lceil\log_2(n+1)\rceil\le\Lg$ is the last one. The first round has at most $ud$ parts. If a part is split, then either some child, or the leaf itself, left one of its two kinds of boxes undecided; this happens for at most $2u'd$ parts. Or all boxes are decided, and $g-g^0$ has different values at $x_0$ and $x_1$. Then it has a break between them. The parts of one request are disjoint intervals in every round, so different parts of a request have different breaks of its function $g-g^0$. The boxes of the requests are an ordered list, so by \cref{lem:count}\ref{count:gain} the functions of all requests have at most $4d$ breaks together, and this happens for at most $4d$ parts. So at most $(2u'+4)d$ parts are split, and the next round has at most $(4u'+8)d$ parts. For a leaf this is $16d=8ud$. For the other levels it is $(u+4)d\le2ud$.
\end{proof}

\subsection{Gains: the difference to the free value}\label{sec:conversion}

This part uses only the snapshot, so it is done in the same way for all requests, one after the other. Consider a request with the box $X\times Z$ and let
\[ G(x,z)=C^0(x,z)+B(z,y),\qquad x\le z\le y. \]
So $\free(x)$ is the maximum of $G(x,z)$ over $x\le z\le y$, and $g^0(x)$ is the maximum of $G(x,z)+\delta(z)$ over $z\in Z$, $z\ge x$. As $B(z,y)$ does not depend on $x$, $G$ satisfies~\eqref{eq:swap}. Let $\zeta^*(x)$ be the least $z$ where the first maximum is attained, and $\zeta(x)$ the least $z$ where the second one is attained. By \cref{lem:monotone}, both are non-decreasing in $x$. The selector of the node returns $\zeta^*(x)$ in $O(\Lg^2)$ time, and the request selector returns $\zeta(x)$ in $O(\Lg^3)$ time.

Let $I=[\lambda_1,\lambda_2]$ be a run of $\delta$ with the value $\delta_I$. The starts $x\in X$ with $\zeta(x)\in I$ form an interval $X_I$ or none. For $x\in X_I$ we have $g^0(x)-\free(x)=\delta_I+\Psi_I(x)$ with
\[ \Psi_I(x)=\max_{z\in I,\,z\ge x}G(x,z)-\max_{x\le z\le y}G(x,z)\ \le\ 0. \]

\begin{lemma}\label{lem:conversion}
Let $x<x'$ be starts for which $I$ contains an allowed end.
\begin{enumerate}[label=(\alph*),nosep]
\item If $\zeta^*(x')<\lambda_1$, then $\Psi_I(x)\le\Psi_I(x')$.
\item If $\zeta^*(x)\in I$, then $\Psi_I(x)=0$. (This needs no $x'$, so it holds for the last start, too.)
\item If $\zeta^*(x)>\lambda_2$, then $\Psi_I(x)\ge\Psi_I(x')$.
\end{enumerate}
\end{lemma}
\begin{proof}
(b) is clear. (a) Let $\zeta'=\zeta^*(x')$ and let $z\in I$ be a best end in $I$ for $x$. Then $x<x'\le\zeta'<\lambda_1\le z$. By~\eqref{eq:swap},
\[ \Psi_I(x')\ge G(x',z)-G(x',\zeta')\ge G(x,z)-G(x,\zeta')\ge\Psi_I(x), \]
where the last step holds because $G(x,\zeta')\le\free(x)$.
(c) Let $\zeta=\zeta^*(x)$ and let $z'\in I$ be a best end in $I$ for $x'$. Then $x<x'\le z'\le\lambda_2<\zeta$. By~\eqref{eq:swap},
\[ \Psi_I(x)\ge G(x,z')-G(x,\zeta)\ge G(x',z')-G(x',\zeta)\ge\Psi_I(x'). \qedhere \]
\end{proof}

Since $\zeta^*$ does not decrease, each $X_I$ consists of at most three pieces: first $\zeta^*(x)<\lambda_1$ and $\Psi_I$ does not decrease, then $\Psi_I=0$, and then $\zeta^*(x)>\lambda_2$ and $\Psi_I$ does not increase. We find $X_I$ and the pieces by binary search with $\zeta$ and $\zeta^*$. On a piece where $\Psi_I$ is monotone, we find the end of each run by binary search. Each evaluation of $\Psi_I$ is two queries to the selector of the node. So we get $g^0-\free$ as a list of runs. We add the list for $g-g^0$ and join neighbouring runs with equal values.

\begin{lemma}\label{lem:gain-runs}
For an ordered list of $N$ requests let $H$ be the number of runs of all functions $\delta$ and of all returned functions $g-\free$ together. Then the lists for $g^0-\free$ have at most $3H+4d$ runs, and they are computed in $O((N+H+d)\Lg^4)$ time when the request selectors are known.
\end{lemma}
\begin{proof}
There are at most three pieces for each run of a function $\delta$. If two consecutive runs of $g^0-\free$ lie in the same piece, then there is a break between them. A break of $g^0-\free$ is a break of $g-\free$ or of $g-g^0$. There are at most as many breaks of the first kind as returned runs, and at most $4d$ of the second kind by \cref{lem:count}\ref{count:gain}, since the list is ordered. Finding a piece takes $O(\Lg)$ queries to the request selector, and finding a run takes $O(\Lg)$ queries to the selector of the node.
\end{proof}

The number of returned runs must appear in the bound, since $g-\free$ can have $n$ runs even without edits. In the calls that $\Paths$ makes, it is small by \cref{lem:back}.

\begin{proof}[Proof of \cref{thm:contract}]
By induction on the level. For a leaf, \cref{sec:leaf} gives \ref{con:screen} and replaces the calls to the children; then the arguments below prove the other parts. Let the node have children, and let the theorem hold for them. Then \ref{con:paths} holds by \cref{lem:back}, and \ref{con:screen} by \cref{lem:screen}, which uses \ref{con:paths} for the node. Part~\ref{con:ends} was shown above, from \ref{con:screen} and \ref{con:paths}. Part~\ref{con:gains} follows from \cref{lem:rounds} for $g-g^0$ and \cref{lem:conversion} for $g^0-\free$.
\end{proof}

\section{The cost of the recursion}\label{sec:cost}

\subsection{The cost of one level}

By \cref{tab:calls}, a node calls each of its children $O(\Lg^2)$ times: $\Screen$ and $\Gains$ have $O(\Lg)$ rounds, and each round uses $\Paths$, which has $O(\Lg)$ rounds itself. Added over all children, the cost for the elements of the lists is multiplied by $K$, but the cost for the edits is not, because $d_1+\dots+d_k=d$. For this it is essential that in a call of $\Screen$, $\Ends$ or $\Gains$ all lists that the node gives to its children have $O(u_jd)$ elements, however long its input is. (A call of $\Paths$ with $N$ asks gives each child, over all its rounds, up to $N$ requests for $\Gains$ and up to $N$ for $\Ends$. But these three procedures call $\Paths$ only with $O(u_jd)$ asks, and the root with one.)

For a call let $N$ be the number of boxes, requests or asks, and $H$ the number of runs of all functions $\delta$ in the input and of all functions in the output. For $\Screen$, $H=0$. We consider only calls with $N\le2^{8\Lg-2}$; at the end of the proof we check that the calls inside of such a call are of this kind, too. So the number of rounds in $\Paths$ and in $\Screen$ is at most $8\Lg$; without a bound for $N$ it would not be $O(\Lg)$.

\begin{lemma}\label{lem:recursion}
There are constants $c_1$, $c_2$ and $c_3$ such that the following holds with $W=c_1\Lg^4$ and
\[ F_0=c_2\Lg^2\,KW\,u_0,\qquad F_{j+1}=c_2\Lg^2\,(KW\,u_{j+1}+F_j)\quad(0\le j<J). \]
\begin{enumerate}[label=(\alph*),nosep]
\item\label{cost:three} A call of $\Screen$, $\Ends$ or $\Gains$ at a node of level $j\le J$ with $d$ edits takes at most $W\,(1+N+H)+F_jd$ time.
\item\label{cost:paths} A call of $\Paths$ with $N$ asks at a node of level $j+1$ with $0\le j\le J$ and $d\ge1$ edits, whose request selectors are known, takes at most $c_3\bigl(KW(N+\Lg d)+\Lg F_jd\bigr)$ time.
\end{enumerate}
\end{lemma}
\begin{proof}
In \ref{cost:three} we distinguish the \emph{outer} work, which depends on the length of the input and the output, and the \emph{inner} work, which is $0$ for $d=0$. The outer work is as follows. Reading the lists, forming hulls, splitting groups and writing the answers takes $O((1+N+H)\Lg)$ time. Building all request selectors takes $O((N+H)\Lg^3)$ time by \cref{lem:reqsel}, and one query for every request $O(N\Lg^3)$. By \cref{lem:gain-runs} the difference to the free value takes $O((N+H)\Lg^4)$ time, apart from $O(d\Lg^4)$, which we count as inner work. We choose $c_1$ so large that all this is at most $W(1+N+H)$. For $d=0$ there is nothing else.

Let $d\ge1$. We use induction on the level. In what follows, $c$ stands for constants, not always the same. Let the node have level $j+1$, and let its children have $d_1,\dots,d_k$ edits with $\sum_td_t=d$ and $k\le K$. Let $u=u_{j+1}$.

\emph{$\Paths$ for $N$ asks.} In a round with $N'\ge1$ middle asks, by \cref{lem:back} there are at most two calls at each child, each with $N'$ requests and with $H\le2N'+4d$. By the induction hypothesis all these calls together take at most $c\,KW(N'+d)+2F_jd$ time. The work at the last cut is at most $N'+2d$ queries to request selectors, and the work for the segments is $O(K(N'+d))$. There are at most $8\Lg$ rounds, and the numbers $N'$ add up to $N$. This gives \ref{cost:paths}. The $N$ canonical paths in the snapshot take $O(N(K\Lg^2+\Lg^3))\le c\,KWN$ time.

\emph{$\Test$ for $N$ boxes.} Single pairs need no request selectors. There are three calls of $\Paths$ with at most $2N$ asks each, and two calls of $\Screen$ at each child with $N$ boxes, which take $2KW(1+N)+2F_jd$ time. With the paths in the snapshot this is at most $c\,(KW(N+\Lg d)+\Lg F_jd)$.

\emph{$\Screen$.} By \cref{lem:screen} there are at most $8\Lg$ rounds, and in each $\Test$ gets at most $ud$ boxes. As $u\ge1$, the inner work is at most $c\,\Lg\bigl(KW(ud+\Lg d)+\Lg F_jd\bigr)\le c\,\Lg^2(KW\,u+F_j)\,d$.

\emph{$\Ends$.} In addition to $\Screen$ there is one call of $\Paths$ with at most $ud$ asks.

\emph{$\Gains$.} In addition to $\Screen$ there are, by \cref{lem:rounds}, at most $\Lg+1$ rounds with at most $8ud$ parts. A round makes one call of $\Paths$ with at most $16ud$ asks and two calls of $\Screen$ at each child with at most $8ud$ boxes. This is again at most $c\,\Lg^2(KW\,u+F_j)\,d$ in all rounds together. The lists for $g-g^0$ have at most $N+16\Lg ud$ runs, and joining them with those for $g^0-\free$ is covered by the bounds above.

So with a suitable $c_2$ the inner work is at most $F_{j+1}d$. At a leaf there are no calls to children. By \cref{sec:leaf} a round of $\Paths$ with $N'$ middle asks takes $O((N'+d)\Lg^3)$ time, and the exact tests take $O(\Lg)$ time for each box. So the same calculation with $F_j$ replaced by $0$ gives \ref{cost:three} for level $0$.

It remains to check $N\le2^{8\Lg-2}$ for the calls inside. The first call of $\Screen$ in $\Ends$ and $\Gains$ gets the boxes of the input, so it has the same $N$. In a round of $\Paths$, each call at a child gets at most one request for each middle ask, so at most $N$ requests. All other lists are made by the node itself: the hulls, the parts, their asks, and the boxes between paths. As we have just seen, they have at most $16ud$ elements. Here $u$ and $d$ belong to the node that \emph{makes} the list. (The child that gets it may have far fewer edits. So the input of a call can be much longer than $16ud$ for the $u$ and $d$ of the node that is called.) By \cref{sec:install}, $d\le2n<2^{\Lg+1}$, and by~\eqref{eq:uj} and~\eqref{eq:height} $u\le4^{J+1}\le2^{2\Lg+2}$ for the levels up to $J$. So these lists have at most $2^{3\Lg+7}\le2^{8\Lg-2}$ elements. The root, on level $J+1$, only runs $\Paths$.
\end{proof}

\begin{lemma}\label{lem:height}
There is a constant $c_0$ with $\Lg^2\,(KW+F_J)\le2^{\,c_0\lfloor\sqrt{\Lg\,\lgg}\rfloor}$.
\end{lemma}
\begin{proof}
We may assume $c_2\ge1$. Unfolding the recursion and using $u_i\le4^{i+1}$, we get
\[ F_J=\sum_{i=0}^{J}(c_2\Lg^2)^{J-i+1}KW\,u_i\le(J+1)\,(4c_2\Lg^2)^{J+1}KW\le(8c_2\Lg^2)^{J+1}KW . \]
Since $\lgg\ge\log_2\Lg$, there is a constant $c$ such that $\Lg^2$, $W$ and $8c_2\Lg^2$ are at most $2^{c\lgg}$. So the left-hand side of the claim is at most $2K\cdot2^{(J+3)c\lgg}$. By~\eqref{eq:height},
\[ J\,\lgg\le\frac{\Lg\,\lgg}{\sqrt{\Lg\,\lgg}}=\sqrt{\Lg\,\lgg} . \]
Moreover $\lgg\le2\Lg$, so $\lgg\le\sqrt{2\Lg\,\lgg}$, and $K\le2^{\sqrt{\Lg\,\lgg}+1}$. So the exponent is $O(\sqrt{\Lg\,\lgg})$. Rounding down changes it by a constant factor at most, since $\Lg\,\lgg\ge1$.
\end{proof}

\subsection{A query with changes}

\begin{theorem}[One snapshot]\label{thm:snapshot}
There is a constant $c$ such that the following holds with $\Phi=2^{\,c\lfloor\sqrt{\Lg\,\lgg}\rfloor}$. For every array $A$ with $n$ positions one can build in $(n+1)\Phi$ time a structure that does the following in $(1+e)\Phi$ time. Given $e$ different positions, a new content for each of them (an integer or empty), and $1\le l\le r\le n$, it returns $\LIS(A'[l..r])$ for the array $A'$ with these changes. The structure itself does not change.
\end{theorem}
\begin{proof}
The structure is the index of \cref{sec:index}. By \cref{lem:build} it is built in $O((n+1)K\Lg^4)$ time.

For a query we make the $d\le2e$ edits of \cref{sec:install}. Finding the leaves by binary search and sorting the new cells takes $O(e\Lg)$ time. For every gap that gets new cells we build the structure of \cref{lem:static} for its present word, in both directions. These words have at most $e$ heights together, so this takes $O(e\Lg^2)$ time. A node without edits is used as it is. For a node with edits we make a new node that refers to the same stored data, with a new list of at most $K$ children and the number of its edits. There are at most $2e$ such nodes on each of the $J+2\le\Lg+2$ levels, so this takes $O(eK\Lg)$ time.

By~\eqref{eq:answer} the answer is $C(l-1,r)$ at the root. If $d=0$, then the word of $A'$ is that of $A$, and we read the answer from the structure for the word of the root in $O(\Lg)$ time. This happens also for $e>0$, when all given positions are empty before and after the change. Let $d\ge1$. The answer is the value of an optimal path for the single pair $(l-1,r)$. We find it with $\Paths$ at the root for one ask: the request with $X=\{l-1\}$, $Z=\{r\}$, $y=r$ and $\delta=0$. By \cref{lem:recursion}\ref{cost:paths} for the root, whose children have level $J$, this takes $O(KW\,\Lg d+\Lg F_Jd)$ time. With $d\le2e$ and \cref{lem:height} the total is at most $(1+e)\Phi$ for a suitable $c$. At the end the new nodes are thrown away.
\end{proof}

\section{Rebuilding and the trade-off}\label{sec:rebuild}

\subsection{Amortised assignments}

\begin{proof}[Proof of \cref{thm:main}]
We keep the present array, the structure of \cref{thm:snapshot} for a snapshot, and the list of the different positions that have been assigned since the snapshot was made. A mark for each position tells whether it is in the list. Let $\Phi_0$ be the $\Phi$ of \cref{thm:snapshot} and $\Phi=2^{c\lfloor\sqrt{\Lg\,\lgg}\rfloor}$ with a larger $c$.

In preprocessing we make a snapshot of the initial array. An assignment changes the array and, if necessary, puts the position into the list. After the assignments number $E,2E,3E,\dots$ we make a new snapshot of the present array, throw the old one away, and empty the list and all marks. For a query, the list contains all positions where the present array can differ from the snapshot. We ask the structure with these $e$ positions and their present contents. After $t$ assignments these are the different positions among the last $t\bmod E$ assignments, so $e<E$. By \cref{thm:snapshot} the answer is exact and takes $(1+e)\Phi_0$ time, and reading the present contents takes $O(1+e)$ time.

Making a snapshot takes at most $(n+1)\Phi_0+O(n+1)$ time, with the first one in preprocessing. The first $t$ assignments make $\lfloor t/E\rfloor$ snapshots. Since $n+1\le E(\lfloor n/E\rfloor+1)$, their time is at most
\[ O(t)+\frac tE\,(n+1)\bigl(\Phi_0+O(1)\bigr)\le t\Bigl(\Bigl\lfloor\frac nE\Bigr\rfloor+1\Bigr)\Phi . \]
For the space, note that the structure for a snapshot has at most as many words as its construction has steps, up to a constant, and that the array, the marks and the list have $O(n+1)$ words. A query uses at most $(1+e)\Phi_0+O(1+e)$ words in addition, and the construction of a new snapshot at most $(n+1)\Phi_0+O(n+1)$. So at every moment there are $O((n+e+1)\Phi_0)$ words. As $\Phi$ has the larger constant and $e<E$, this is at most $(n+E+1)\Phi$.
\end{proof}

\subsection{Worst-case assignments}\label{sec:worst}

We spread the work for a new snapshot over many assignments. This is the usual technique of global rebuilding~\cite{OvermarsLeeuwen81,Overmars83}.

\begin{figure}[t]\centering
\begin{tikzpicture}[font=\footnotesize,line width=0.4pt,xscale=0.88]
\draw[->] (-0.6,0) -- (12.6,0) node[right] {$t$};
\foreach \x/\l in {0/{$(i-2)E$},3.9/{$(i-1)E$},7.8/{$iE$},11.7/{$(i+1)E$}} { \draw (\x,-0.12) -- (\x,3.35); \node[below] at (\x,-0.12) {\l}; }
\foreach \x/\l in {1.95/{period $i-2$},5.85/{period $i-1$},9.75/{period $i$}} { \node[below] at (\x,-0.12) {\l}; }
\foreach \y/\l in {2.9/{assignments logged},2.0/{structure built for},1.1/{structure used for}} { \node[left] at (-0.7,\y) {\l}; }
\foreach \a/\b/\c/\t in {0/3.9/blue!20/{log $i-2$},3.9/7.8/black!8/{log $i-1$},7.8/11.7/black!8/{log $i$}} { \draw[fill=\c] (\a+0.05,2.65) rectangle (\b-0.05,3.15); \node at (0.5*\a+0.5*\b,2.9) {\t}; }
\foreach \a/\b/\c/\t in {0/3.9/black!8/{time $(i-2)E$},3.9/7.8/blue!20/{time $(i-1)E$},7.8/11.7/black!8/{time $iE$}} { \draw[fill=\c] (\a+0.05,1.75) rectangle (\b-0.05,2.25); \node at (0.5*\a+0.5*\b,2.0) {\t}; }
\foreach \a/\b/\c/\t in {0/3.9/black!8/{time $(i-3)E$},3.9/7.8/black!8/{time $(i-2)E$},7.8/11.7/blue!20/{time $(i-1)E$}} { \draw[fill=\c] (\a+0.05,0.85) rectangle (\b-0.05,1.35); \node at (0.5*\a+0.5*\b,1.1) {\t}; }
\draw[->,line width=0.9pt,blue!65!black] (7.3,1.72) -- (8.3,1.38);
\draw[->,line width=0.9pt,blue!65!black] (3.4,2.62) -- (4.4,2.28);
\draw[line width=1pt] (10.4,-0.08) -- (10.4,0.62); \node[right] at (10.4,0.5) {query};
\draw[<->,line width=0.8pt,red!70!black] (3.9,0.35) -- node[above,inner sep=1.5pt] {$e$: positions assigned here} (10.4,0.35);
\end{tikzpicture}
\caption{Three periods of the worst-case structure. The array at time $(i-1)E$ gets its structure during period $i-1$, from the contents at time $(i-2)E$ and the log of period $i-2$. This structure (blue) is used during period $i$. A query then brings all positions assigned since time $(i-1)E$, in period $i-1$ and in the present one.}\label{fig:time}
\end{figure}

\begin{proof}[Proof of \cref{thm:worst}]
We call the assignments number $iE+1,\dots,(i+1)E$ the $i$-th \emph{period}, $i\ge0$. At the end of each period, a new snapshot is \emph{ordered}: the structure of \cref{thm:snapshot} is to be built for the array at this moment. The work is done during the next period, in equal shares, and the new structure is used from the end of that period on (\cref{fig:time}). The structure for the initial array is built in preprocessing.

\emph{What the work reads.} The work is paid in parts, so we have to say what it reads (\cref{sec:prelim}). The array changes in the meantime, so we need a copy that stays the same. For each period we write a log of its assignments. The work that is done during period $i\ge1$ gets two lists: the contents of the array at the end of period $i-2$ (for $i=1$: of the initial array), and the log of period $i-1$. Nobody changes these two lists any more. The work first writes the contents into an array of its own, performs the $E$ assignments of the log on it, makes a list of the result for the next period, and builds the structure. If $\Phi_0$ is the $\Phi$ of \cref{thm:snapshot}, this takes at most $(n+1)\Phi_0+O(n+E)$
time. We compute an upper bound for this number in preprocessing. Every assignment of period $i$ does an $E$-th part of it, rounded up. This is at most $(\lfloor n/E\rfloor+1)\Phi$ for a suitable constant $c$ in $\Phi$, larger than the one in $\Phi_0$ (in the formal proof, $153$ and $149$). At the end of period $i$ the work is finished.

\emph{Queries.} During period $i\ge1$ the structure for the array at the end of period $i-2$ is used, or that of the initial array for $i=1$. The positions assigned since then are those assigned in period $i-1$ and in the present period, that is, by the last $E+(t\bmod E)$ assignments. We keep them in a list without repetitions. A second list holds the positions assigned in the present period. The last assignment of a period changes only the second list. Then the two lists exchange their roles, together with their indices (see below), and the new second list is emptied. For each position we store two indices, its places in the two lists. The position is in a list if and only if the list has an entry with this index and the entry is this position. So a list is emptied by setting its length to $0$, and no other number has to be changed. The first list always has fewer than $2E$ entries, and the second one at most $E$. In period $0$ the initial array is used, and all $t$ assignments count. So a query asks the structure with $e<2E$ changed positions and is exact, in $(1+e)\Phi$ time.

\emph{The old structures.} At every moment there are at most two finished structures and one in construction, and two logs of at most $E$ assignments. The memory of a structure that is no longer used is given back in parts during the next period, with at most a constant number of words for each step that made it.
\end{proof}

\begin{proof}[Proof of \cref{cor:line}]
Let $\eps>0$. We use the structure of \cref{thm:worst}. Since $\sqrt{\Lg\,\lgg}=o(\Lg)$, we have $\Phi=O((n+1)^\eps)$, with a constant that depends on $\eps$ only. Let $0\le a\le1$ and $E=\lceil(n+1)^a\rceil\le2(n+1)^a$. Then $1+e\le2E\le4(n+1)^a$, and a query takes at most $4(n+1)^a\Phi$ time. Moreover $n/E\le(n+1)^{1-a}$, so an assignment takes at most $((n+1)^{1-a}+1)\Phi$ time. Preprocessing and space follow in the same way. For $a=1/2$ one can use $E=\lfloor\sqrt n\rfloor+1$.
\end{proof}

\paperpart{Insertions and deletions, formalisation, open problems}
\section{Empty positions, insertions and deletions}\label{sec:indel}

In \cref{part:ranges} an assignment may empty a position. We first allow this for the whole array, too. Then we insert and delete elements, which moves all later ones. Both steps turn an operation into assignments, and nothing changes inside the structures.

\paragraph{First step: the whole array with empty positions.} All values have absolute value at most $U$. Let $\bot=-(U+1)$.

\begin{lemma}\label{lem:front}
Let $A[1..n]$ be an array in which positions may be empty. Let $A'[1..n+1]$ have $A'[1]=\bot$ and, for $1\le h\le n$, $A'[h+1]=A[h]$, or $A'[h+1]=\bot$ if position $h$ of $A$ is empty. Then $\LIS(A'[1..n+1])=\LIS(A[1..n])+1$. This is also true if all positions of $A$ are empty.
\end{lemma}
\begin{proof}
All values of $A$ are larger than $\bot$. So we can put the $\bot$ of position $1$ in front of any increasing subsequence of $A$, also of the empty one. Conversely, an increasing subsequence of $A'$ contains $\bot$ at most once, because it increases strictly. Without it, it is an increasing subsequence of $A$.
\end{proof}

\begin{corollary}[Emptying a position]\label{cor:empty}
\Cref{thm:cube,thm:cube-amortised,thm:space} also hold if an assignment may empty a position. So in \cref{thm:cube,thm:space} every single assignment, also one that empties a position, takes $O(n^{1/3}\log^C(n+U))$ time.
\end{corollary}
\begin{proof}
We use the structure for the array $A'$, with $n+1$ positions and the bound $U+1$. Position $1$ is never assigned. To empty position $h$ is the assignment $A'[h+1]:=\bot$. We report the length for $A'$ minus $1$. An adversary that sees these reports is also one for $A'$. The number $t\le n^B\le(n+1)^B$ is allowed, and an error has probability at most $(n+1)^{-B}\le n^{-B}$. The bounds for $n+1$ and $U+1$ are at most a constant factor larger than those for $n$ and $U$.
\end{proof}

\paragraph{Second step: an array with gaps.} A \emph{list} has \emph{places}, and each of them holds an integer or is empty. We can assign an integer to a place, empty a place, insert a new place in front of any place or at the end, and delete a place. We keep the list in an array with gaps, a standard tool.

\begin{lemma}[Array with gaps]\label{lem:gaps}
Let $n\ge1$. A list that never has more than $n$ places can be kept in its order in an array of $N$ positions, $n\le N\le12n$, some of them empty. The array is built in $O(n)$ time. To assign to a place or to empty it is one assignment to one position. For every $k$ the first $k$ insertions and deletions together are $O(k\Lg^2)$ assignments. The position of a place with a given number is found in $O(\Lg)$ time. All other work takes $O(\Lg)$ time for each operation and $O(1)$ for each assignment.
\end{lemma}
\begin{proof}
Let $s=2\Lg$, and let $h\ge1$ be the least integer with $2^h\Lg>n$. We take a complete binary tree with $2^h$ leaves, and each leaf has $s$ positions. So $N=2^{h+1}\Lg>n$. If $h>1$, then $2^h\Lg\le2n$, and if $h=1$, then $N=4\Lg$. As $\Lg\le2n$, in both cases $N\le4(n+\Lg)\le12n$. A node of height $j$ gets the capacity $C_j=2^j(s-j)$. So a leaf can hold $s$ places, and the root more than $n$, because $h\le\Lg$. For each node we store its number of places, and for each leaf its places. A leaf has them in its first positions. So we find a place from the root in $O(\Lg)$ time.

To \emph{distribute} places below a node means: at each node of its subtree the two children get the same number, up to one. A node of height $j+1$ has at most $C_{j+1}=2(C_j-2^j)$ places, so afterwards its children have at most $C_j-2^j$. At the build we distribute all places below the root. A deletion writes the $s$ positions of one leaf anew. For an insertion we go down from the root to where the new place belongs. We stop at a leaf, or when the next child is full, that is, when it has $C_j$ places. The node where we stop is not full. We distribute its places and the new one below it, and write all its positions.

Let the potential of a node of height $j<h$ with $k$ places be $2s\max(0,k-C_j+2^j)$. After the build all potentials are $0$. If we stop at a node of height $j+1$ because a child is full, this child has the potential $2s2^j$. That is the number of positions that we write, and afterwards all nodes below have the potential $0$. An insertion increases the potentials on its path by at most $2sh$ together, and a deletion increases none. A deletion, and an insertion that stops at a leaf, write $s$ positions. So $k$ insertions and deletions write at most $k(2h+1)s=O(k\Lg^2)$ positions.
\end{proof}

\begin{corollary}[Insertions and deletions]\label{cor:indel}
Let $n\ge1$ be known in advance. The following holds for lists that never have more than $n$ places.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{indel:ranges} \Cref{cor:line} holds with places instead of positions. \emph{Every single} query takes $O((n+1)^{a+\eps})$ time, and \emph{every single} operation that assigns to a place or empties it $O((n+1)^{1-a+\eps})$. For every $k$ the first $k$ insertions and deletions take $k\cdot O((n+1)^{1-a+\eps})$ time together.
\item\label{indel:whole} For $n\ge2$, \cref{thm:cube,thm:space} hold with places instead of positions, for $t\le n^B$ operations on the list and with a larger $C$. \emph{Every single} operation that assigns to a place or empties it takes $O(n^{1/3}\log^C(n+U))$ time. For every $k$ the first $k$ insertions and deletions take $k\cdot O(n^{1/3}\log^C(n+U))$ time together.
\end{enumerate}
\end{corollary}
\begin{proof}
We use the array of \cref{lem:gaps}, and on it the structure of \cref{cor:line}, with $\eps/2$ in place of $\eps$, or that of \cref{cor:empty}. After an insertion or deletion only the last answer counts. A query for the places $l,\dots,r$ is one for the positions from that of $l$ to that of $r$. Between them there are only these places and gaps. The factor $\Lg^2$ goes into $\eps$ and $C$. In~\ref{indel:whole} we use \cref{cor:empty} with $B+1$ in place of $B$. This is enough, since $t\le n^B$ operations are at most $tN\le N^{B+1}$ assignments, and $N^{-(B+1)}\le n^{-B}$.
\end{proof}

In the array of \cref{lem:gaps} a single insertion may write all $N$ positions. To keep a list in order in an array with few moves for every single insertion is a classical problem, and Willard~\cite{Willard92} has an algorithm for it that needs less space and fewer moves than ours. For completeness we give a simpler one with a full proof. Its array is longer by a factor $O(\Lg^2)$, which is enough here.

\begin{lemma}[Sweeps]\label{lem:sweeps}
Let $n\ge1$. A list that never has more than $n$ places can be kept in its order in an array of $N=O(n\Lg^2)$ positions, $N\ge n$, some of them empty, such that \emph{every single} insertion or deletion is $O(\Lg^4)$ assignments, at most one for each position, and takes $O(\Lg^5)$ other time. To assign to a place or to empty it is one assignment. The position of a place with a given number is found in $O(\Lg^2)$ time, and the array is built in $O(n\Lg^2)$ time.
\end{lemma}
\begin{proof}
\emph{The tree.} Let $k=2\Lg+4$, and let $h\ge2$ be the least integer with $hk^h\ge n+1$. So $h\le\Lg$. We take a complete tree of height $h$ in which every inner node has $k+2$ children, its \emph{slots}, numbered from left to right. A leaf is a \emph{page} of $2h+2$ positions. So $N=(k+2)^h(2h+2)$. As $(1+2/k)^h\le e$, this is $O(hk^h)$, and $hk^h=O(\Lg^2)$ if $h=2$, and at most $2kn$ otherwise. The places are the \emph{records}. One more record is in front of all others and is never deleted; its position stays empty. A page has its records in its first positions, and each node stores its number of records. Let
\[ F_i=k^i(2h-i)\quad(0\le i\le h),\qquad r=16hk+1 . \]

\emph{Sweeps.} A node of height $i\ge1$ is \emph{open} or \emph{closed}. An open node $x$ makes \emph{sweeps}, alternately to the left and to the right. In a sweep to the left the \emph{targets} are the slots $k+2,k+1,\dots$ of $x$, one after the other, and the \emph{sources} are the records in the slots to the left of the present target. A \emph{move} takes the last source and puts it in front of all records of the target. When a target has received $F_{i-1}$ records by moves, the next slot becomes the target. The sweep ends when there is no source. (If a deletion or a move of another node took the last source, we notice this when $x$ makes its next moves.) A sweep to the right is the mirror image. A slot has no record when it becomes a target (\ref{sw:empty} below).

A node that becomes a target is closed. It is \emph{filled} by the moves of $x$ in the direction of $x$: these moves go to a target among its own slots, which changes by the same rule, with $F_{i-2}$, and so on down to a page. When a node has received its number of records, or the sweep of $x$ ends, it and all closed nodes below it become open. If it was filled to the left, its first sweep goes to the right, and conversely.

A new place is put directly behind its predecessor, in the same page. Then we go up from this page, and each open node on the path makes $r$ moves of its sweep, or fewer if the sweep ends. If it has no unfinished sweep, it begins one. A deletion only takes the record away. At the start the root is filled to the left with the whole list, and then opened.

The order of the records is always right, since a move takes a record over empty positions only.

\emph{The bounds.} Let $C_h=n+1$, and for $i=h,\dots,1$ let
\[ \tau_i=\lceil C_i/(r-1)\rceil,\qquad C_{i-1}=F_{i-1}+2\tau_i . \]
Then for $0\le i<h$
\begin{equation}\label{eq:sweep-numbers}
2\tau_{i+1}\le F_i,\qquad C_{i+1}+\tau_{i+1}\le kF_i,\qquad F_{i+1}<kF_i .
\end{equation}
To see this, we show $C_i\le2hk^i$ for $i\ge1$, from above. It holds for $i=h$, since $n+1\le hk^h$. If it holds for $i+1$, then $\tau_{i+1}\le\lceil k^i/8\rceil\le k^i/8+1$. This gives $2\tau_{i+1}\le k^i$ for $i\ge1$, as $k\ge8$, so $C_i\le F_i+k^i\le2hk^i$. For $i=0$ we get $\tau_1=1$ and $2\tau_1\le2h=F_0$. This is the first claim. We have $kF_i=F_{i+1}+k^{i+1}$, which is the third one. For $i+1<h$ the second one follows from $2\tau_{i+2}+\tau_{i+1}\le k^{i+1}/4+2+k^i/8+1\le k^{i+1}$, and for $i+1=h$ from $C_h\le F_h$ and $\tau_h\le k^h$.

We say that an insertion \emph{arrives} at a node if the new record is put below it. We claim, for every node $x$ of height $i$:
\begin{enumerate}[label=(\roman*),nosep]
\item\label{sw:cap} $x$ never has more than $C_i$ records.
\item\label{sw:time} If $i\ge1$, at most $\tau_i$ insertions arrive at $x$ during one filling of $x$, and at most $\tau_i$ during one sweep of $x$.
\item\label{sw:empty} If $i\ge1$, a filling or a sweep of $x$ uses at most $k$ targets, and each slot is empty when it becomes a target.
\end{enumerate}
We go from the root to the leaves. For the root \ref{sw:cap} is clear. Let \ref{sw:cap} hold for $x$, and let $i\ge1$.

\ref{sw:time} While $x$ is closed, the lowest open node above it fills it, and every insertion that arrives at $x$ also arrives there and gives $x$ another $r$ records, or its filling ends. So there are at most $\lceil F_i/r\rceil\le\tau_i$ of them. Suppose that a sweep has not ended after the moves of the $t$-th insertion that arrives during it. There were at most $C_i$ sources after the first insertion, the others brought at most $t-1$, and $rt$ have been moved. So $rt<C_i+t-1$, and $t<C_i/(r-1)$. Hence the sweep ends with the $\tau_i$-th insertion at the latest. (Deletions, and moves of the nodes above, only take sources away.)

\ref{sw:empty} We go through the filling of $x$ and the sweeps after it in their order. A filling moves at most $F_i<kF_{i-1}$ records into $x$, and a sweep moves at most $C_i+\tau_i-1<kF_{i-1}$, by~\eqref{eq:sweep-numbers}, \ref{sw:time} and its proof. So the $k$-th target never becomes full, and there are at most $k$ targets. A filling begins when $x$ is empty. Consider a sweep, to the right say. Before it there was a filling or a sweep of $x$ to the left. It used only the slots $3,\dots,k+2$, and at its end all other slots were empty. Its targets were empty when they became targets. A slot without records gets one only as a target or in a target, since a new place goes to a page that has a record. So the slots $1$ and $2$ are empty now. Let slot $j\ge3$ become a target. Then $(j-1)F_{i-1}$ records have been moved, always the first source. If slot $j$ still had a record, they would all have come from the slots $3,\dots,j$. But these $j-2$ slots got at most $(j-2)F_{i-1}$ records by moves in the filling or sweep before, and at most $2\tau_i\le F_{i-1}$ by insertions since it began, by \ref{sw:time}. These are at most $(j-1)F_{i-1}$ together, and one of them is still in slot $j$, a contradiction.

\ref{sw:cap} for the children. A child $y$ of $x$ is empty when it becomes a target. It gets at most $F_{i-1}$ records by moves. It is empty again at the end of the next sweep of $x$, or earlier. Until then at most $2\tau_i$ insertions arrive at $x$, by \ref{sw:time}. So $y$ never has more than $F_{i-1}+2\tau_i=C_{i-1}$ records.

For $i=0$, \ref{sw:cap} says that a page has at most $2h+2$ records, so there is always room.

\emph{Time.} An insertion makes at most $hr=O(\Lg^3)$ moves, and each changes two pages. We work on a copy of the pages, which we keep beside the array. At the end we write every changed page into the array, once, $O(\Lg)$ positions each. These are $O(\Lg^4)$ assignments. In a move we find the source and the target and change the numbers on two paths; this takes $O(hk)=O(\Lg^2)$ time. The other claims are clear.
\end{proof}

\begin{corollary}[Every single insertion]\label{cor:single}
In \cref{cor:indel} the bounds for insertions and deletions also hold for \emph{every single} one of them, with a larger $C$ in~\ref{indel:whole}.
\end{corollary}
\begin{proof}
We use the array of \cref{lem:sweeps} in place of the one of \cref{lem:gaps}. Now $N$ is larger than $n$ by a factor $O(\Lg^2)$, and an operation is $O(\Lg^4)$ assignments, never more than one for each position. These factors go into $\eps$ and $C$. The rest is as in \cref{cor:indel}; in particular $t\le n^B$ operations are still at most $tN\le N^{B+1}$ assignments.
\end{proof}

\begin{corollary}[Lists of any length]\label{cor:growth}
Let $m$ be the present number of places. \Cref{cor:indel}\ref{indel:ranges} holds without a bound for $m$, if we replace $n$ by $m$ in the bounds. \Cref{cor:indel}\ref{indel:whole} holds for lists that have at most $n$ places at the start, if we replace $n$ by $\max(n,m)$ in the bounds for time and space. The number $t$ of operations is still at most $n^B$. From time to time the structure is built again, and in~\ref{indel:whole} every build draws new random bits. An amortised bound now means that the first $k$ insertions and deletions take at most the sum of their bounds together.
\end{corollary}
\begin{proof}
Let $\ell=\max(1,m)$ for~\ref{indel:ranges} and $\ell=\max(n,m)$ for~\ref{indel:whole}, for the $m$ at the start. We build the structure of \cref{cor:indel} for at most $2\ell$ places. After $\lfloor\ell/2\rfloor+1$ insertions and deletions we forget everything but the list and build anew, with the $\ell$ of this moment. (The number $E$ of \cref{thm:worst} is given for each $\ell$.) Until then $m$ grows at most to $\ell+\lfloor\ell/2\rfloor+1\le2\ell$. It falls by at most $\ell/2+1$, so $\ell$ is always at most a constant times $m+1$, or $\max(n,m)$. The insertions and deletions since the last build pay for the next one, $O(\ell^{\eps})$ or a power of $\log(\ell+U)$ each. No other operation causes a build, so the bounds for every single operation stay.

In~\ref{indel:whole} every build draws new random bits, and we use $2B$ in place of $B$, so that $t\le n^B\le(2\ell)^{2B}$. Fix everything that happened before a build. Then its list is fixed, and the operations that follow come from an adversary that sees only the reported lengths. So this structure fails with probability at most $(2\ell)^{-2B}\le(2n)^{-2B}$. There are at most $t+1\le2n^B$ builds, so some structure fails with probability at most $2n^B(2n)^{-2B}\le n^{-B}$.

A build draws $O(\log^2n)$ random bits, as $\ell\le n+t$. Between two builds there are more than $n/2$ insertions and deletions. So up to the $k$-th insertion or deletion there are at most $1+2k/n$ builds, which draw $O((1+k/n)\log^2n)$ random bits together, and not only $O(\log^2n)$ as in \cref{thm:cube}.
\end{proof}

\section{What is machine-checked}\label{sec:formal}
Lean~4 proofs with Mathlib cover the upper bounds of \cref{part:whole,part:ranges}, for explicit programs whose steps are counted. They also cover the reduction behind the conditional lower bound of \cref{part:lower}. There the costs are only \emph{declared}, and nothing bounds the work inside one declared step; the end of this section says what is assumed. The rest of this section is about the upper bounds, if we do not say otherwise. Their formal proofs were written by the same AI systems as the proofs on paper. No human has reviewed any of the formal proofs yet. \Cref{app:formal} gives details. Of \cref{sec:indel} the following is proved: \cref{lem:front} (\lean{Cube.Gap.lis_front}); \cref{lem:gaps} (\lean{XGap.lem_gaps}); \cref{cor:empty} (\lean{thm_cube_empty}, \lean{thm_cube_amortised_empty}, \lean{thm_space_empty}); \cref{cor:indel}\ref{indel:ranges} (\lean{XGap.cor_indel}); and \cref{cor:indel}\ref{indel:whole} (\lean{thm_cube_list}, \lean{thm_space_list}). These names stand in the namespace \lean{RangeLIS.PaperText}. There are also theorems on the size of the stored numbers, for lists with at most $n$ places (\lean{XGap.cor_indel_sized}, \lean{thm_cube_list_small}, \lean{space_list_stored}) and with empty positions (\lean{thm_cube_empty_small}, \lean{space_empty_stored}). An instance of Claude that had not written these proofs compared the statements with the text. \Cref{cor:growth} is proved, too (\lean{XGap.grow_ranges}, \lean{thm_cube_grow}, \lean{thm_space_grow}). Its memory does not include random bits that no build has read yet. In the last two of these theorems a build pays one step for each random bit that it reads. The Lean definition has the random bits as a function on the natural numbers, and after a build it goes on with the same function, shifted by the number of bits that were read. This only describes which bits the next build gets. A machine that kept these functions one inside the other would need work and memory that are not counted. The count assumes another implementation: there is one cursor on the stream of random bits, a build reads its bits once from there on and moves the cursor behind them, and it keeps the words that it makes of them. That the count is right for this implementation is by reading. \Cref{lem:sweeps} (\lean{Sweep.lem_sweeps}) is proved with other powers of $\Lg$ for the times. The program there writes whole pages, also to assign to a place or to empty it; as in the text, it makes at most one assignment for each position in one operation. \Cref{cor:single} is proved for ranges (\lean{Sweep.cor_single}) and for the whole array (\lean{thm_cube_single}, \lean{thm_space_single}). The size of the numbers in the tree is not stated.
\paragraph{What is proved.} \Cref{tab:lean} lists the final theorems. Those for the upper bounds hold for every initial array and every $n$ (for the whole array $n\ge2$). The correct answer is defined by brute force. They have no unproved hypotheses, and they use no axioms beyond the three standard ones of Lean. \lean{Ram.intervalLIS} and \lean{Ram.wholeLIS} are described below; they differ from \cref{cor:line,thm:space} in a few points. \lean{Headline.Corridor} and \lean{Headline.CorridorWorst} hold for every $E\ge1$, every sequence of assignments and every query after it. \lean{Corridor.corridor_good} is about one fixed array and queries that bring changes. The three theorems \lean{Headline.Cube}\ldots{} for the whole array are about the variant of the algorithm in \cref{app:formal}. They speak of one run of $t\le n^B$ assignments, chosen by any function of the lengths reported so far. With probability at least $1-n^{-B}$ over the random bits \emph{all} its lengths are right and all bounds on the numbers of steps hold.

\begin{table}[ht]\centering
\small\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}llll@{}}\toprule
Result & Lean theorem & Exponent & What it states\\\midrule
\Cref{thm:cube} & \lean{Headline.CubeWorst} & $C=46$ & answers, time\\
\Cref{thm:cube-amortised} & \lean{Headline.CubeTime} & $C=46$ & answers, time\\
\Cref{thm:space} & \lean{Headline.CubeSpace} & $C=46$ & answers, time, space\\
\Cref{thm:space} & \lean{Ram.wholeLIS} & $C=47$ & one program of a word RAM, see below\\
\Cref{thm:main} & \lean{Headline.Corridor} & $c=153$ & answers, time, space\\
\Cref{cor:line,thm:worst} & \lean{Headline.CorridorWorst} & $c=153$ & answers, time, space\\
\Cref{cor:line} & \lean{Ram.intervalLIS} & any $\varepsilon>0$ & one program of a word RAM, see below\\
\Cref{thm:snapshot} & \lean{Corridor.corridor_good} & $c=149$ & answers, time\\
\midrule
\Cref{gl:thm} & \lean{Headline.WholeLower} & $a\ge1/5$ & conditional bound in \emph{declared} cost\\\bottomrule
\end{tabular}
\caption{Final theorems in \lean{RangeLIS}, with stated exponents. The upper bounds count steps, or instructions and cells for \lean{Ram.intervalLIS} and \lean{Ram.wholeLIS}.
For the last row, suppose one structure reports whole-array LIS parity online after each assignment.
On every fixed input with $N\ge1$ positions, values in $[1,2N]$ and $t\ge0$ assignments, require error $\le1/3$ per report and expected total declared cost at most $P(N)+t\,U(N)$, including setup and reports. Here $P$ is a fixed polynomial and $U(N)=cN^{a+\eta(N)}$ (\cref{gl:thm}).
In this finite-seed model the structure receives $h\ge\max\{N,t\}$ and a uniform seed at setup. Both bounds hold uniformly in $h$.
Under OMv hardness in declared cost for the family of constructions and parameter choices specified below, \lean{Headline.WholeLower} gives $a\ge1/5$.
For any $U$ of rate $a<1/5$, \lean{Headline.WholeLower_reduction} constructs an online OMv algorithm without assuming hardness. On each input it gets all products right together with probability $\ge2/3$. Its total declared cost including setup is $O(n^{3-\delta})$ on every seed for some fixed $\delta>0$.
Checking the word-RAM cost of this reduction lies outside Lean.}\label{tab:lean}
\end{table}

\paragraph{Text and formal proof.} For ranges the formal algorithm is that of the text, up to small differences. For the whole array it is a \emph{variant}. It has the same parts, but some parameters and some procedures inside them are different. \Cref{app:formal} lists the differences.

So the proofs of the theorems do not check the lemmas of the text one by one. This was done separately. Every lemma and theorem of this paper outside \cref{part:lower,sec:indel} also has a Lean theorem that follows the words of the text, in the folder \lean{RangeLIS/PaperText}. These statements were written from the text, and instances of Claude that had written neither the text nor the statements compared them with it. A time bound in these theorems counts the steps of the formal program for the same task. The theorems for \cref{lem:probe,lem:true-history,thm:block} (\lean{lem_probe}, \lean{lem_true_history}, \lean{thm_block}) contain neither times nor counts. The counts are separate theorems: \lean{Cube.probe_count} for the answers that one probe compares, \lean{Cube.loc_counts} and \lean{Cube.ext_counts} for the probes, changed seams and rebuilt rows of one local and one external event, and \lean{thm_cube_counts} for their totals over the first $t'$ assignments, for every $t'\le t$. The steps of these procedures are part of \lean{thm_cube_amortised_text} below.

The algorithm of the text for the whole array is also written down in Lean as a whole, with the choices and searches of $\Probe$, $\External$ and $\Local$ in \cref{sec:probe,sec:local} (\lean{thm_cube_a}). The searches in the strips and the repairs of the stored structures are not part of it, but of the counted programs below. It is proved that all answers are right with the stated probability, for every adversary that sees only the answers. The numbers of probes, of changed seams and of rebuilt rows have the bounds of the text, too (\lean{thm_cube_counts}). The running time is not part of these theorems, and some values in them are taken from their definitions, and not from the structures that keep them.

So there are also two counted programs that compute these values and pay for them. \lean{thm_cube_amortised_text} is \cref{thm:cube-amortised} for one explicit program that follows our procedures, stores all trees and score structures, and draws its random bits. With the stated probability all reports are right, both time bounds hold, and after every assignment all stored trees, tails and score structures are right. The structure for static range-LIS in the proof of \cref{lem:static} is not assumed. In its place there is a program of our own with the same bounds. For the array $B$ it computes numbers $\varphi(s)$ such that $\LIS(B[l..r])$ is the number of $s\in[l,r]$ with $\varphi(s)>r$. It does this by divide and conquer over the values, with one product of two kernels for each node, and it counts with a wavelet tree. The strips of a layer, their selectors and the legs are kept as in \cref{sec:legs,app:strip}, with the search~(A) in the strip of the changed point, also if it is the first one, and the search~(B) in the later ones. Some things are done in another way; the list stands at the theorem in Lean. For example, $u(t)$, $r_0(t)$ and $r_1(t)$ do not come from the sorted list of the pieces, but from two sorted arrays of the changed steps, one for the steps whose column falls and one for those whose column rises. The values and the bounds are the same. The product of two permutations is not assumed either: it is computed by the program described in \cref{app:strip}. \lean{thm_cube_text} is \cref{thm:cube} itself, with the bound for every single assignment, for the same procedures with the copies of \cref{sec:background}; that its work in the background reads nothing that is overwritten in the meantime is by reading, as for the program of \cref{tab:lean}. An instance of Claude that had not written the program read this. It is one program for all $n$, but its budget is not a number that one can read: it has the form of \cref{sec:background}, with two constants that come from a proof that such constants exist. The time is a number of steps in the cost model below, and not of instructions of a machine. After preprocessing and after every single event of an assignment, the numbers that these programs store have $O(\log(n+U))$ bits. For the program of \cref{thm:cube-amortised} this holds for every outcome of the random bits: \lean{cubeT_stored_events} bounds the numbers after every event by $(n+U+Q+2)^{16}$, where $Q=O(\log n)$, and \lean{cubeT_stored_bits} is about the states after preprocessing and after whole assignments. For the program of \cref{thm:cube} it holds with the stated probability, together with all its other properties (\lean{cubeTW_stored_small}). These theorems do not cover numbers that exist only inside of an event, the parameters, and the lengths of lists and arrays. For a copy that is being made in the background, the last theorem bounds the numbers in the finished copy and the number of steps that are not paid yet, but not the variables of the program that is stopped in between. The cuts of a strip are stored as functions, and for them the theorems only say that each is equal, as a function, to one with small numbers inside. In all these places it is by reading. The theorems also ask that the unused cell $0$ of the array in Lean holds no larger number than the others. We also ran compiled versions against brute force, with planted errors to see that the runs can fail. No answer was wrong. The arrays were small, so these runs say nothing about the probability or the growth, and with the real constants they reach only a part of the cases. The names of the theorems follow the labels in the source of this text. A table in the repository gives them for each number.

\paragraph{Two theorems about a machine.} For \cref{cor:line} there is a second formal theorem, \lean{Ram.intervalLIS}. Its statement does not use our cost model. It defines a word RAM with $32$ registers. The instructions add, subtract, multiply, divide, compare and jump, load and store, and each takes one unit of time. Division rounds down. When a number is not a word, or an address is outside of the memory, the machine stops without a result. The theorem says that there is \emph{one} program with the following property. For every $k\in\mathbb N$ and $\varepsilon>0$ there is a $C$ such that for every $a\in[0,1]$, every array of $n\ge1$ positions, each empty or with an integer of absolute value at most $U$, and every adversary that chooses at most $n^k$ operations (positions in the array, and integers of absolute value at most $U$), each with knowledge of all earlier answers, every answer is exact. Let $b=\lfloor\log_2(n+U+1)\rfloor+1$. The words have $(1000+2k)\,b$ bits. Preprocessing takes at most $Cb\,n^{1+\varepsilon}$ instructions, every single assignment at most $Cb\,n^{1-a+\varepsilon}$, and every single query at most $Cb\,n^{a+\varepsilon}$. The memory has $Cb\,n^{1+\varepsilon}$ cells, the input included. The program is given $U$, $\lceil(n+1)^a\rceil$ and the number of bits of a word, but not $\varepsilon$. So in two ways this is less than \cref{cor:line}: the bounds have a factor $b$ more, which also depends on $U$, and the number of operations is at most $n^k$, where $k$ enters the length of the words.

For the whole array, \lean{Ram.wholeLIS} is a theorem on the structure of \cref{thm:space}, on the same machine. Here there are one program and one constant $C$ for everything, and $C=2^{1000}$ will do. Take $k,e\in\mathbb N$, an array of $n\ge2$ positions as above, and an adversary that chooses at most $n^k$ assignments of such integers, each with knowledge of all earlier answers. Let $d=2k+e+8$ and $\Lambda=C\,d^3\,b^{47}$. The words have $(1000+d)\,b$ bits, and at the start the memory holds $64\,d\,b$ uniformly random words and the array. For fixed $k$ and $e$ these are $\Theta(\log^2(n+U))$ random bits, while \cref{thm:space} needs only $O(\log^2n)$; for $U$ polynomial in $n$ this is the same up to a constant factor. With probability at least $1-n^{-e}$, the length after every assignment is exact, preprocessing takes at most $\Lambda n$ instructions, every single assignment at most $\Lambda n^{1/3}$, and the memory has $\Lambda n$ cells, the random words included. For the other random words nothing is claimed, also not that the program stops. The program is given $U$, $d$ and the number of bits of a word.

Both programs were made from the formal algorithms in two steps, by a translation into a program for a machine whose memory consists of pairs, and by a simulation of that machine on the word RAM with reference counts. The kernel checks the results of both, so a reader has to trust neither of them, nor our cost model, but only the definitions of the machine, of its input and output, and of the problem. The theorems are about growth and nothing else. In the first one, the constant $C$ of the proof is above $2^{103937}$ for $\varepsilon=1$. In the second one, the bound for an assignment is below $n$ only from about $n=2^{2300}$ on, with $U=n$, $k=0$ and $e=1$. The words are long, too. They have $O(\log(n+U))$ bits, but for numbers of $60$ bits a computer would need about a thousand of its words for each of them. The program of \lean{Ram.intervalLIS} is a list of $314{,}001$ instructions, \lean{Ram.First.program}. We ran it in a simulator, with the word size of the theorem, on arrays with at most $9$ positions: $34$ runs with $396$ operations, and no wrong answer. The simulator is not verified. That the program it ran is \lean{Ram.First.program} was checked by its length and a fingerprint, which are computed in Lean, too. The program of \lean{Ram.wholeLIS} has $736{,}701$ instructions, but its preprocessing is too long to be run to the end. The programs for the machine with pairs, from which these are made, were run for both. We have no such theorem for the other results of this paper.

\paragraph{What is trusted.} There is no machine in the other upper-bound statements. They are about explicit programs, and time is a number of \emph{steps} that the definitions of these programs count in a monad and return with their values. So a reader has to check that the counting is honest. The following was not checked by the Lean kernel, but only by AI systems, by reading.
\begin{itemize}[nosep]
\item A step pays for a constant number of operations of a word RAM, and creates a constant number of memory words. In \cref{thm:main,thm:worst} the space bound counts the steps spent on what is stored since the last snapshot was made; that nothing older is stored is by reading. In \cref{thm:space} it counts those of preprocessing and of the last three periods, and here the formal statement itself says that nothing else is stored. (By reading: an unfinished job holds only what its paid steps made, and no stored function keeps older data alive.) The space used \emph{during} an operation is not covered by a theorem.
\item The definitions charge for all their work. A separate program reads the compiled definitions and everything that they call, and allows only what is on an explicit list. With a few more rules it also reads the programs in \lean{RangeLIS/PaperText}; not charged there are the form of the input, given parameters, the adversary with its reports, and one computation that its theorem names as given. It finds mistakes and is no protection against deception: in each of four rounds of attacks a reviewer found gaps, and it was repaired each time. The definitions behind \cref{thm:main,thm:worst,thm:snapshot} were also looked at separately, and they use none of these gaps. For \cref{thm:cube,thm:cube-amortised,thm:space} we rely on this program and on the reviews below.
\item This program cannot see, among other things, whether an old state of an array, or of a computation that is paid in parts, is used again (a second program looks for this in all definitions that the theorems of this paper name, and lists $88$ places; an AI reviewer read each of them and found no such use, but Lean does not check it, and the second program has gaps of its own); whether a number has more than $O(1)$ words; how large the constant behind one step is; and whether a final theorem is about the program that was checked. The list and the cost model have to be read, too.
\item The cost model does not limit the size of a number: arithmetic is counted in the same way for numbers of any size, and with huge numbers a program could do more in one step than a word RAM. For the programs of \cref{thm:worst,thm:space} there are separate Lean theorems on the numbers that are stored between two operations: for every outcome of the random bits they have $O(\log n)$ bits for ranges and $O(\log(n+U))$ bits for the whole array, under weak conditions on the sequence of operations. For ranges, the values in the array are only compared and copied, and not counted here. \Cref{app:formal} gives the bounds and their conditions. These theorems do not cover numbers that exist only during an operation, and what a computation has made so far that is paid in parts and not finished. That these numbers are small, too, was only checked by reading, except for the theorems about a machine, because such a number would stop the machine. The programs of \lean{Headline.Corridor}, \lean{Headline.CubeWorst} and \lean{Headline.CubeTime} consist of the same parts, but have no such theorem of their own. For the programs that follow our procedures for \cref{thm:cube,thm:cube-amortised} see above.
\item For \cref{thm:worst,thm:cube,thm:space}, work is paid in parts, under the condition of \cref{sec:prelim}. In the formal algorithms, as in \cref{sec:worst,sec:background}, this work reads only what is never changed and what it has made itself. Giving back memory is free in the cost model. The space bound of \cref{thm:space} for lists (\cref{cor:indel,cor:single}) counts the tree over the places as it is now, and all steps of the present operation: nodes that nothing reaches any more count as given back.
\end{itemize}

\paragraph{Reviews.} All reviews so far were made by AI systems, and many of them by instances of the system that had also written the proofs. So they are not independent evidence, and they do not replace a human one. This is what they were; each item gives the order of the events.
\begin{itemize}[nosep]
\item \emph{The Lean proofs for \cref{part:whole,part:ranges}.} For each final theorem an instance of Claude that had not written the proofs read the statement and the definitions behind it. These reviews found no uncharged work. One statement was too weak: the first statement for \cref{thm:space} had also been true for a program that never frees anything. It was changed, and what we describe above is the new one. Two more things were changed after the reviews. A lemma had led to $C=336{,}492$ in \cref{thm:cube-amortised}, and the budget in \cref{sec:background} had existed only inside the proof.
\item \emph{Other kernels.} All theorems of \cref{tab:lean} were exported with everything that they use, Mathlib included, and checked again by three programs that do not use the kernel of Lean: \lean{nanoda}, \lean{con-leche} and \lean{con-ron}. The last one is a translation of the second. All three accepted the theorems, and they refused controls with planted errors. This protects against an error in the kernel, and not against a wrong definition.
\item \emph{The theorems about a machine.} For \lean{Ram.intervalLIS}, an instance of Claude and Gemini read a first version of the statement before anything was proved, and it was changed after their findings. Then three instances of Claude that had not written the proofs read the statement, and each of them one part of the proof: the time, the memory, and the step from pairs to the word RAM. What was changed after the first two reviews was read again. They found no error in the theorem. One finding was that the number of bits of a word had a factor above $10^{30}$; it is $1000+2k$ now. In the runs of the programs for the machine with pairs in the first of these reviews, none of about $145{,}000$ queries had a wrong answer; but most of them were asked in arrays with at most $4$ positions, and none in an array with more than $100$. The step to the word RAM was tested with small programs only, and there was no difference. The reviewers planted errors in the programs. A few were not noticed in any run, so for these places only the proof speaks. For \lean{Ram.wholeLIS}, three such instances read the statement before the proof was finished, ran the finished programs for the machine with pairs, and read the last part of the proof, the step to the word RAM; the rest of it was only checked by Lean and the other kernels. In the runs, with $n=2$, $3$ and $6$ and $10{,}678$ assignments, all answers were right. At these sizes the answers do not depend on the random words, and a third of the code never ran, so the runs do not test the probability.
\item \emph{The text of \cref{part:whole,part:ranges}.} Google's Gemini read two earlier versions, without the Lean files. It found one real gap, in \cref{sec:legs}, and several smaller gaps and errors. They have been corrected.
\item \emph{OMv in \cref{part:lower}.} The proof and the formal statements were reviewed by an instance of OpenAI's Codex that had not written them, and an earlier version of the text also by Gemini.
\end{itemize}

{\emergencystretch=3em \paragraph{Lean~4 formalisation.}
\Cref{gl:thm} and the variants in \cref{gl:threshold,gl:paid} are
formalised in Lean~4 with Mathlib in a model of declared costs.
Only Lean's three standard axioms are used.
Under \path{RangeLIS/}, see
\lean{Headline/WholeLower.lean} and \lean{Headline/WholeLowerMore.lean}.
The fixed-horizon bound in \cref{gl:horizon} and the cell-probe bound in
\cref{gl:probes} are outside this formalisation.
The proof of \cref{gl:score} in \lean{LowerWhole/Band} uses increasing
labels (\lean{Block.score}) for the integer array with its sentinels.
\lean{RangeLIS.lis} defines strict LIS length by brute force.

\smallskip\noindent\emph{Model.}
One structure serves all $N\ge1$, with values in $[1,2N]$.
For any initial array and finite legal stream fixed before the coins are
drawn, each required answer has error at most $1/3$. The expected total
cost, including failures, is at most
$K_P N^{c_P}+u\,U(N)+q\,Q(N)$ for $u$ assignments and $q$ paid queries.
This covers empty streams and no-op assignments. Assignment costs include
automatic reports. Deterministic answers must be correct.
A rate $a\ge0$ for $U$ means that for every $a'>a$ there is a constant
$c$ with $U(N)\le cN^{a'}$ for all $N\ge1$, and similarly for $b$ and $Q$.
This covers the bounds with $\eta(N)\to0$ (\lean{rate_eta}).

A randomised structure in the finite-seed model receives at preprocessing
a bound $h$ on both $N$ and the stream length and a uniform seed from a
finite nonempty set that may depend on $h$. The bounds hold uniformly in $h$.
In the fair-bit model there is no horizon. Each declared tick receives one
independent fair bit, with no bound on the number of bits.
The separate module \lean{LowerWhole/TapesMeasure} identifies the
finite-prefix bounds with the error and expectation on infinite fair tapes.
Finite expected cost implies almost sure completion.

\smallskip\noindent\emph{Statements.}
For automatic parity \lean{WholeLower} gives $a\ge1/5$ as in \cref{gl:thm}.
\lean{WholeLowerDet} is the deterministic case. Both use $U(N)=cN^{a+\eta(N)}$.
For general rates, apply OMv hardness to each reduction. With silent assignments,
\lean{WholeLowerPaid} and \lean{WholeLowerPaidRand} give $a\ge1/5$
or $2a+b\ge1$ for exact lengths by testing $\LIS\ge H_j$ without a marker.
\lean{WholeLowerPaidParity} gives the same tradeoff for parity.
\lean{WholeLowerThreshold} gives $a\ge1/5$ for automatic reports of
$[\LIS\ge K]$. The bounds must hold uniformly for every $K\in[1,N]$ supplied
at preprocessing, only on streams with $\LIS\in\{K-1,K\}$ initially
and after every assignment.

The suffix \lean{Tapes} covers automatic parity, paid parity and the fixed
threshold with fair bits. Fixed $W,d$ bound expected ticks by $W(h+1)^d$
whenever $N$ and the stream length are at most $h$. We use $h$ only for
truncation. The structure receives no horizon. We cap three independent runs at $24W(h+1)^d+1$
ticks each, including preprocessing. Markov's inequality gives error at most
$3/8$ per answer for one run. Independence gives at most $81/256$ for the majority.

\smallskip\noindent\emph{Assumptions.}
Each formal lower bound assumes OMv hardness in declared cost for a class containing
the corresponding construction for the given structure and bookkeeping charge.
The class must cover all choices of block dimensions $A=C=t^x$, $B=t^y$ with
$t=\lfloor n^{1/H}\rfloor$ and integers $x\ge1$, $2x\le y$, $x+y\le H$,
restricted to $y=2x$ for the threshold. Randomised constructions also
range over every natural preprocessing degree and all nonnegative rational
budget parameters, and the tape versions over all natural $W,d$.
The constructed streams respect the structure's promises and size bounds
(\lean{runs_inside}, \lean{mask_runs_inside} and \lean{threshold_runs_inside}).

Without any OMv assumption, each theorem with suffix \lean{_reduction} turns
a violation of the exponent bound into an explicit online OMv algorithm.
On each fixed input all products are correct together with probability
at least $2/3$. Total declared cost including preprocessing is
$O(n^{3-\eps})$ on every seed for some fixed $\eps>0$.
For the tape reductions Lean gives explicit bijections between the OMv seeds
and bit strings of polynomial length.

\smallskip\noindent\emph{Differences.}
The automatic reductions start with $X[1]:=X[1]$ and rewrite all $AB$
real candidates per vector. Lean also verifies $N=48d^5+O(d^4)$ for
the marker array at $A=C=d$, $B=d^2$ and the exact Hamming-distance
count for the script that skips unchanged candidates.
The threshold construction uses
$K=H_C+1=\Theta(N^{3/5})$, a high prefix and an increasing tail of
$H_C-H_j$ active cells followed by a new sentinel. Each batch first
clears all scheduled positions to this sentinel, then installs their values.
The promise holds even during these edits.

The paid script writes padding too. At $A=B=C=1$ it writes two candidates,
one of them padding, and toggles the sentinel twice.
\lean{Block.paid_score} gives the full inequality of \cref{gl:paid}.
For paid parity we mask whole candidate lists to isolate one containing
a hit. Independent trials reuse their ranks across scales, vectors and
blocks. The rank tables need
at most $540n^2$ fair bits in total. The voters' seeds are mutually independent
and independent of the ranks. Blocks and masks share these seeds.
Each voter keeps a separate state per block and mask, with separate
limits on preprocessing and on all later work combined.

\smallskip\noindent\emph{Outside Lean.}
With a bookkeeping charge \lean{kb}${}\ge1$, one must still check by reading
that for each parameter tuple a uniform word RAM can implement the construction
within a constant factor of its declared cost. This includes the structure's
own work, sampling, stored tables and interruption during an operation.
Lean puts no bound on the work hidden in a single declared tick.
Even a uniform choice among three seeds cannot be sampled exactly with
a bounded number of fair bits. The tape reductions can read bits as
needed and store them for reuse.
\par}

\paragraph{Where it is.} This paper and the companion paper~\cite{AnderssonBelow26} share one Lean project. It is at \url{https://github.com/Matistjati/dynamic-lis}, version \texttt{v1}.

\section{Open problems}\label{sec:open}
\begin{enumerate}[nosep]
\item \textbf{The whole-array exponent.} Can we narrow the gap between $1/5$ and $1/3$? The three cost terms in \cref{sec:cube-cost} have product $n$. Assume OMv and require whole-array LIS parity online after each assignment with error $\le1/3$ per report on every fixed input.
In the word RAM model of \cref{gl:thm}, no uniform expected amortised exponent below $1/5$ is possible even with one polynomial setup allowance for all stream lengths.
For the high-probability setting of \cref{thm:cube}, \cref{gl:horizon} excludes total time $\tO(n)+t\,n^{a+o(1)}$, $0\le a<1/5$, with probability $\ge23/24$ on every fixed stream of $t\le n^B$ assignments in that model ($B>4/5$ fixed).
\item \textbf{The whole array without random bits.} In \cref{part:whole} the sampled ranks are the only place where random bits are used. This paper gives no deterministic structure for the whole array with an exponent below $1/2$, that of~\cite{Akiba26dynamic}. It also gives none that is always right and fast in expectation.
\item \textbf{Range queries with stronger guarantees.} The companion paper~\cite{AnderssonBelow26} achieves $O(n^{1/3+\eps})$ for both operations for every fixed $\eps>0$, with random bits and amortised assignments. Can both exponents be below $1/2$ deterministically? Can they be below $1/2$ with a worst-case bound on each assignment, even allowing random bits?
\item \textbf{The deterministic range trade-off.} Can a power of $\log n$ replace the factor $\Phi$ in \cref{thm:worst}? The recursion here multiplies the cost by a polylogarithmic factor on each level, and a tree of constant degree has $\Theta(\log n)$ levels.
\end{enumerate}

\section*{Acknowledgements}
This is independent work, done outside any course and without supervision. Thanks to Harry Zhang for donating some spare tokens.

{\footnotesize
\bibliographystyle{plainurl}
\bibliography{refs}
}

\appendix
\crefalias{section}{appendix}
\small
\section{Two selectors}\label{app:selector}

We prove \cref{lem:selector,lem:reqsel}. Both structures are switch trees. We need one more property of transfers.

\begin{lemma}\label{lem:jump}
Let $T$ be the transfer of a word $w$. For every $j\in\{1,\dots,n\}$ there is a number $\theta_j\in\{0,\dots,j\}$ such that $T(x,j)-T(x,j-1)=[\theta_j\le x]$ for all $x<j$.
\end{lemma}
\begin{proof}
By \cref{lem:transfer}\ref{tr:unit} the difference is $0$ or $1$, and by \ref{tr:monge} for $x\le x'\le j-1\le j$ it is non-decreasing in $x$. Let $\theta_j$ be the first $x<j$ where it is $1$, or $j$ if there is none.
\end{proof}

\begin{proof}[Proof of \cref{lem:selector}]
\emph{Candidates.} Let $c_0<c_1<\dots<c_m$ be $0$ and the heights of $w_1$ and $w_2$. For $s\in[0,n]$ let $\kappa(s)$ be the largest $k$ with $c_k\le s$. No height of $w_1$ or $w_2$ lies in $(c_{\kappa(s)},s]$. So for $x\le s\le y$
\begin{equation}\label{eq:project}
T_1(x,s)+T_2(s,y)=T_1(c_i,c_k)+T_2(c_k,c_j)\qquad\text{with }i=\kappa(x),\ k=\kappa(s),\ j=\kappa(y),
\end{equation}
and $i\le k\le j$. With $I\cap[x,y]=[s_0,s_1]$, the numbers $\kappa(s)$ run over all of $[\kappa(s_0),\kappa(s_1)]$. So it suffices to find the least $k$ in this interval for which the right-hand side of~\eqref{eq:project} is largest. The result is then $s=\max(s_0,c_k)$.

\emph{The tree for one $j$.} Let $b_j(k)=T_2(c_k,c_j)$ for $k\le j$ and $b_j(k)=0$ for $k>j$. We take the switch tree with the candidates $k$ as rows, the weights $b_j(k)$, the numbers $i$ as columns and the scores $T_1(c_i,c_k)$, for $i\le k$. A single value is computed in $O(\Lg)$ time by \cref{lem:static}. By \cref{lem:switch} the least best $k$ in an interval is found in $O(\Lg^2)$ time.

\emph{All $j$.} For $j=0$ all weights are $0$, and the tree is built in $O((m+1)\Lg^2)$ time. Let the tree for $j$ be known, and let $\theta$ be the number $\theta_{c_{j+1}}$ of \cref{lem:jump} for $T_2$. Then $b_{j+1}(k)-b_j(k)=[\theta\le c_k<c_{j+1}]$: for $k\le j$ this is the lemma, since $T_2(c_k,c_{j+1}-1)=T_2(c_k,c_j)$, and for $k>j$ both sides are $0$. We find $\theta$ by binary search. The weights in one interval increase by $1$, so there are at most two seams, at its two ends, and the tree is repaired in
$O(\Lg^3)$ time. We copy the paths that change, and store the roots for all $j$. A query uses the one for $j=\kappa(y)$.
\end{proof}

\begin{proof}[Proof of \cref{lem:reqsel}]
We take the switch tree with the runs of $\delta$ as rows and the starts $x$ as columns. A run is feasible for $x$ if its last height is at least $x$, and its value is the maximum of $C^0(x,z)+\omega(z)$ over the $z\ge x$ in the run. This is one query to the selector of the node, plus a constant, and takes $O(\Lg^2)$ time. Condition~\eqref{eq:crossing} holds because the runs are groups of consecutive ends. By \cref{lem:switch} the tree is built in $O(H\Lg^3)$ time.

A query splits the part of $I$ with $z\ge x$ into at most two parts of runs, which are evaluated directly, and an interval of whole runs, in which the tree finds the least best run in $O(\Lg^3)$ time. We evaluate this run. Each of the three pieces can be missing. Of the results we take the one with the largest value, and if there are several, the one with the least end.
\end{proof}

\section{The matrix of a strip under one change}\label{app:strip}

We prove \cref{lem:strip}. The last part was shown in the text. Let $\Gm\le\Gm'$ be the two staircases, $\cs=(\js,\ks)$ the point that appears or disappears, and
\[ [s_0,s_1]=\{s:\Gm(s)<\cs\},\qquad[t_0,t_1]=\{t:\cs\le\Gm'(t)\}. \]
Step $s_0$ of $\Gm$ goes west through $\js$, and step $s_1+1$ goes north through $\ks$. Step $t_0$ of $\Gm'$ goes north through $\ks$, and step $t_1+1$ goes west through $\js$.

\paragraph{How many values change.} By \cref{lem:one-point} the two matrices are equal outside $[s_0,s_1]\times[t_0,t_1]$. By~\eqref{eq:kernel}, $[\pi(\xi)=t]=K(\xi,t)-K(\xi-1,t)-K(\xi,t-1)+K(\xi-1,t-1)$. So $\pi(\xi)$ can only change if $\xi\in[s_0,s_1+1]$ and $\pi(\xi)\in[t_0,t_1+1]$, and then both hold before and after the change. The number of such $\xi$ in one of the states is
\[ K(s_1+1,t_1+1)+K(s_0-1,t_0-1)-K(s_0-1,t_1+1)-K(s_1+1,t_0-1). \]
The first two terms are at most $\Lambda$. In the third, the start has position $\js$ and a key below $\ks$, and the end has position $\js-1$ and a key $\ge\ks$. So $K(s_0-1,t_1+1)=-1$. In the same way $K(s_1+1,t_0-1)=-1$. This gives at most $2\Lambda+2$ steps $\xi$, and we can list them. By the same formula, the number of steps $\xi\in(x,y]$ with $\pi(\xi)\in[t_0,t_1+1]$ is $K(y,t_1+1)+K(x,t_0-1)-K(x,t_1+1)-K(y,t_0-1)$ for all $x<y$. We begin with $(x,y]=(s_0-1,s_1+1]$, halve it again and again, and give up each interval where the number is $0$. At each of the $O(\log N)$ depths at most $2\Lambda+2$ intervals are halved. So this reads $\tO(\Lambda+1)$ values of $K$. For each step $\xi$ that we find,
$\pi(\xi)$ is the first $t\in[t_0,t_1+1]$ with $K(\xi,t)-K(\xi-1,t)>K(\xi,t_0-1)-K(\xi-1,t_0-1)$, and binary search finds it.

\paragraph{A tree over the positions.} We take a balanced binary tree over the positions $1,\dots,M$. A node $\kappa$ stands for an interval of positions, and we store it only if it contains a point of the strip or has contained one. It has the matrices of the points of the strip with positions in $\kappa$, for \emph{four} pairs of staircases: the lower staircase is $\Gm$ or the lowest staircase $\Gm_{\min}$ of all, and the upper staircase is $\Gm'$ or the highest one $\Gm_{\max}$. Let $\kappa$ have the children $a$ and $b$, and let $d$ be the last position of $a$. We write $\ch_\kappa$, $\ch_a$, $\ch_b$ for the scores that count only
points with positions in $\kappa$, $a$, $b$. For $u=\Gm(s)$ and $v=\Gm'(t)$ we have
\begin{equation}\label{eq:node}
\ch_\kappa(u,v)=\begin{cases}\ch_a(u,v)&\text{if }v_1\le d,\\ \ch_b(u,v)&\text{if }u_1\ge d,\\ \max_{0\le k\le Y}\bigl(\ch_a(u,(M,k))+\ch_b((0,k),v)\bigr)&\text{if }u_1\le d\le v_1.\end{cases}
\end{equation}
In the third case, $u_1\le d$ gives $\ch_a(u,(M,k))=\ch_a(u,(d,k))$, and likewise $\ch_b((0,k),v)=\ch_b((d,k),v)$. If $u_2\le v_2$, the terms with $u_2\le k\le v_2$ give $\ch_\kappa(u,v)$. A step of $k$ outside this interval gains at most $1$ in one term and loses $1$ in the other. If $u_2>v_2$, then the terms with $v_2\le k\le u_2$ have the value $-(u_2-v_2)=\ch_\kappa(u,v)$, and the others are not larger. The same formula holds for the other three pairs of staircases. The matrices
on the right belong to the children again: $(M,k)$ is a vertex of $\Gm_{\max}$, and $(0,k)$ one of $\Gm_{\min}$.

\paragraph{Products.} For a permutation $\pi$ of $\{1,\dots,N\}$ and $0\le s,t\le N$ let $\Sigma_\pi(s,t)=\#\{\xi>s:\pi(\xi)\le t\}$. For any two permutations $\pi'$, $\pi''$ of $\{1,\dots,N\}$ there is exactly one permutation $\pi$, which we call their \emph{product}, with
\begin{equation}\label{eq:product}
\Sigma_\pi(s,t)=\min_{0\le x\le N}\bigl(\Sigma_{\pi'}(s,x)+\Sigma_{\pi''}(x,t)\bigr)\qquad\text{for all }s,t,
\end{equation}
and it can be computed in $O(N\log N)$ time~\cite{Tiskin15}, see also~\cite[Theorem~1.2]{GGK25}. The formal proof does not assume this. It contains a program for it, a version of Tiskin's: halve the range of the $x$, multiply the two halves, and join the two results along a staircase in linear time.

\begin{lemma}[Product]\label{lem:product}
Let $\Gm\le\Gm''\le\Gm'$ be staircases, and let points past $\Gm$ and under $\Gm'$ be given. The permutation of \cref{lem:kernel} for $\Gm\le\Gm'$ and all these points is the product of the one for $\Gm\le\Gm''$ and the points under $\Gm''$, and the one for $\Gm''\le\Gm'$ and the points past $\Gm''$.
\end{lemma}
\begin{proof}
Let $u=\Gm(s)$ and $v=\Gm'(t)$, and for $0\le x\le N$ let $w=\Gm''(x)$. A point counted in $\ch(u,w)$ is under $\Gm''$, and one counted in $\ch(w,v)$ is past it. So the matrices of the three pairs are $\ch(u,v)$, $\ch(u,w)$ and $\ch(w,v)$. In~\eqref{eq:kernel} we have $\#\{\xi\le s:\pi(\xi)\le t\}=t-\Sigma_\pi(s,t)$. As $w$ is on the diagonal $w_2-w_1=x-M$, the first two terms of~\eqref{eq:kernel} for $\ch(u,w)$ and for $\ch(w,v)$ add up to $-u_2-(M-v_1)-x$. So~\eqref{eq:product} says that
\[ \ch(u,v)=\max_{0\le x\le N}\bigl(\ch(u,w)+\ch(w,v)\bigr). \]

``$\ge$'': this is true for every vertex $w$. If $w_1>v_1$ and we decrease $w_1$ by $1$, then $\ch(w,v)$ increases by $1$, and $\ch(u,w)$ decreases by at most $1$, as there is at most one point in a position. If $w_1<u_1$ and we increase $w_1$ by $1$, then $\ch(u,w)$ increases by $1$, and $\ch(w,v)$ decreases by at most $1$. The same holds for the keys. So the sum does not decrease if we move each coordinate $w_i$ into $[u_i,v_i]$, or to $v_i$ if $u_i>v_i$. If then $u\le w\le v$, two chains make one, and the sum is at most $\ch(u,v)$. Otherwise some $w_i=v_i<u_i$.
Then $w\le v$ and $\ch(w,v)=0$, and $\ch(u,w)=-\max(0,u_1-v_1)-\max(0,u_2-v_2)=\ch(u,v)$.

``$\le$'': we need one $w\in\Gm''$ with equality. For $u\le v$ this is \cref{lem:cut-split}. Let $u\not\le v$. It is not possible that $v<u$, because $\Gm(t)\le v$ and two vertices of $\Gm$ do not differ in this way. By symmetry let $u_1>v_1$ and $u_2\le v_2$. Let $w$ be the highest vertex of $\Gm''$ with $w_1=u_1$. As $u$ is under $\Gm''$, $w_2\ge u_2$. Also $w_2\le v_2$: the vertex of $\Gm''$ on the diagonal of $v$ is $\le v$, so it is further north-west than $w$, and its key is at least $w_2$. So $\ch(u,w)=0$ and $\ch(w,v)=-(u_1-v_1)=\ch(u,v)$.
\end{proof}

\paragraph{Build.} We compute each of the four matrices of a node by itself. Let $\kappa$ be a node with $m_\kappa$ points, and $\Gm\le\Gm'$ one of its four pairs of staircases. For $0\le d\le M$ let $\Gm^d$ be the staircase that follows $\Gm$ up to the position $d$, then goes north on the line $u_1=d$ up to $\Gm'$, and then follows $\Gm'$. The position of $\Gm^d(s)$ is $\max(\Gm(s)_1,\min(\Gm'(s)_1,d))$. So a vertex of $\Gm^d$ is read from one of $\Gm$ and one of $\Gm'$, and $\Gm=\Gm^0\le\Gm^1\le\dots\le\Gm^M=\Gm'$. A point $c$ past $\Gm$ and under $\Gm'$ is
under $\Gm^d$ if and only if $c_1\le d$: on its diagonal it has a larger position than $\Gm$, and at most that of $\Gm'$.

For $0\le l<r\le M$ let $Z$ be the set of points of $\kappa$ with positions in $(l,r]$. They are the ones between $\Gm^l$ and $\Gm^r$. We compute the pairs $(\xi,\pi(\xi))$ of the pair $\Gm^l\le\Gm^r$ and the points of $Z$, for all steps $\xi$ of $\Gm^l$ through a position or key of $Z$. For the other steps, $\pi(\xi)$ is known from \cref{lem:kernel}. The matrix of $\kappa$ is the case $l=0$, $r=M$.

If $Z$ is empty, there is nothing to do. If $Z$ has one point $\cs$, then $\pi(s_0)=t_0$ and $\pi(s_1+1)=t_1+1$, with the numbers from the beginning of this section for $\Gm^l\le\Gm^r$. Indeed, the other steps are known from \cref{lem:kernel}, so $\pi$ maps $\{s_0,s_1+1\}$ onto $\{t_0,t_1+1\}$. Without the point it is $\pi(s_0)=t_1+1$, and with the point $K$ is different, so the two values are exchanged. Otherwise let $d=\lfloor(l+r)/2\rfloor$. We compute the pairs for $(l,d]$ and for $(d,r]$ first. By \cref{lem:product} the permutation for $(l,r]$ is the product of these two. 

Before that we delete all positions and keys that no point of $Z$ has. Let us delete the position $j$: coordinates $u_1\ge j$ of vertices and points decrease by $1$, and in each staircase the step through $j$ disappears. Then a score $\ch(u,v)$ increases by $[v_1<j\le u_1]$. In~\eqref{eq:kernel} the term $-(M-v_1)$ increases by $[v_1<j]$. By \cref{lem:kernel}, $\pi$ maps the step of the first staircase through $j$ to that of the second; without this pair the count decreases by $[u_1<j]\,[v_1<j]$. The two sides change by the same amount. So~\eqref{eq:kernel} holds for the other pairs, numbered anew in the same order, and as it determines the permutation, they are the permutation of the smaller problem. For a key $k$ the score increases by $[v_2<k\le u_2]$, the term $-u_2$ by $[u_2\ge k]$, and the count decreases by $[u_2\ge k]\,[v_2\ge k]$. So we may assume that $M$ and $Y$ are the number of points in $Z$. (To do this we sort the remaining steps of each staircase and number them.) Then the product takes $O(|Z|\log|Z|)$ time. The pairs of the first factor for the positions and keys of points in $(d,r]$ are missing so far. By \cref{lem:kernel} they consist of the two steps of $\Gm^l$ and $\Gm^d$ through this position or key, and we find these steps by binary search. The same holds for the second factor and the points in $(l,d]$.

Each point is in one set $Z$ at each of the $O(\log M)$ depths of this recursion, so one matrix of $\kappa$ takes $\tO(m_\kappa+1)$ time. At last we find $\pi_0(\xi)$ for the marked $\xi$ by binary search and make the range tree. The sum over all nodes $\kappa$ is $\tO(m+1)$, and the turns of the staircases are sorted in $\tO(m'+1)$ time.

\paragraph{Update.} Only the $O(\log M)$ nodes on the path to position $\js$ change. If a node of this path is missing, we make it; without points $K=K_0$, and the range tree is empty. A child that is not stored has no points, so its matrix is $K_0$, too. We treat the nodes from the leaf to the root, and in each node all four pairs of staircases. We describe the pair $(\Gm,\Gm')$ in a node $\kappa$. The length of the points in $\kappa$ is at most $\Lambda$. It is enough to be able to read the new matrix $K$ at any place in $\tO(1)$ time. Then we find the new $\pi(\xi)$ of each of the $O(\Lambda+1)$ listed steps $\xi$ in the same way
as the old one. When all of them are known, we change the range tree where the two are different: we first take out all old pairs and then put in the new ones, because two steps can exchange their values. If $\xi$ was not marked, its old value is $\pi_0(\xi)$; it is marked from now on, and the pair $(\xi,\pi_0(\xi))$ is stored, too. Outside $[s_0,s_1]\times[t_0,t_1]$ we read the old matrix. Inside, we have $u<\cs\le v$. In the leaf, which has only the position $\js$, $K$ is $1$ there if $\cs$ is present, and $0$ if not. In an inner node, by~\eqref{eq:node}, we read the new matrix of the first child if $v_1\le d$, and that of the second if $u_1\ge d$. We call the other pairs, those with $u_1<d<v_1$, \emph{crossing}.

If there is no crossing pair in $[s_0,s_1]\times[t_0,t_1]$, nothing has to be prepared for this node. Suppose that there is one, and let $(s,t)$ be crossing. We write $C(s,k)=\ch_a(u,(M,k))$ and $D(k,t)=\ch_b((0,k),v)$ for the new matrices of the children, and $k_0=\ks-1$. As $u_2\le k_0<v_2$, the maximum in~\eqref{eq:node} is the larger one of the maxima over $k\ge k_0$ and over $k\le k_0$. The second becomes the first if we turn everything by $180$ degrees: then $k$ becomes $Y-k$, and starts and ends change their roles. Below we use only $u_2\le k_0\le v_2$, and this stays true. So we describe only how to prepare the node for $\max_{k\ge k_0}(C(s,k)+D(k,t))$, for all crossing pairs, and do the same once more in the turned node. We need \emph{both} maxima: if $\cs=(1,2)$ disappears, $(2,1)$ is left and $d=1$, then from $(0,0)$ to $(2,2)$ the sums for $k=0,1,2$ are $1,0,0$, and $k_0=1$.

\emph{Few candidates.} The rows $s\in[s_0,s_1]$ with $u_1<d$ form an interval, which is not empty. Let $\hat s$ be the last of them. By the Monge property $C(s,k)-C(s,k-1)\in\{0,1\}$ does not decrease with $s$. Let $k_1<\dots<k_q$ be the $k>k_0$ where $C(\hat s,\cdot)$ grows. Then $q\le\Lambda$, and for each $j$ there is a first row $\lambda_j$ from which on $C(s,\cdot)$ grows at $k_j$; no row grows elsewhere. We find the $k_j$ one after the other, and each $k_j$ and each $\lambda_j$ takes one binary search. As $D(k,t)$ does not increase with $k$, the maximum is attained at one of $k_0,\dots,k_q$. With
$E_j(t)=D(k_0,t)-D(k_j,t)$ it is
\begin{equation}\label{eq:psi}
C(s,k_0)+D(k_0,t)+\max_{0\le j\le q}\bigl(\#\{i\le j:\lambda_i\le s\}-E_j(t)\bigr).
\end{equation}

\emph{Losses of at most one.} Let $E'_0=0$ and $E'_j=\min(E_j,E'_{j-1}+1)$. If we replace $E_j$ by $E'_j$ in~\eqref{eq:psi}, the maximum stays the same: where $E'_j\ne E_j$, we have $E'_j=E'_{j-1}+1$, and then $j$ is not better than $j-1$. Since $E_j\ge E_{j-1}\ge E'_{j-1}$, the difference $E'_j-E'_{j-1}$ is $0$ or $1$. It is $1$ if and only if $E_j(t)>E'_{j-1}(t)=\min_{i<j}(E_i(t)+j-1-i)$. By~\eqref{eq:kernel}, which holds for all $k$ and $t$, $E_j-E_i=D(k_i,\cdot)-D(k_j,\cdot)$ does not increase with $t$ for $i<j$. So there is a $\delta_j$ with
$E'_j(t)-E'_{j-1}(t)=[t<\delta_j]$ for the columns $t$ of crossing pairs: the first of them where the difference is $0$, or the one after the last if there is none. We find $\delta_1,\delta_2,\dots$ in this order by binary search, where $E'_{j-1}(t)=\#\{i<j:\delta_i>t\}$ is read from a search tree with subtree sizes that holds the pairs $(\delta_i,i)$ already known. (Some $\delta_i$ may be equal, and each of them counts.)

\emph{All rows and columns at once.} It remains to compute $\Psi(s,t)=\max_{0\le j\le q}\bigl(\#\{i\le j:\lambda_i\le s\}-\#\{i\le j:\delta_i>t\}\bigr)$. The first number is $j-\#\{i\le j:\lambda_i>s\}$, and the second is $j-\#\{i:\delta_i\le t\}+\#\{i>j:\delta_i\le t\}$. So
\begin{equation}\label{eq:Psi}
\Psi(s,t)=\#\{i:\delta_i\le t\}-\min_{0\le j\le q}\bigl(\#\{i\le j:\lambda_i>s\}+\#\{i>j:\delta_i\le t\}\bigr).
\end{equation}
The minimum is an entry of a product of two permutations. We sort the indices $1,\dots,q$ by $\lambda_i$, and equal ones by $i$. Let $\pi'(\xi)$ be the $\xi$-th index in this order. We sort them also by $\delta_i$, equal ones by $i$, and let $\pi''(i)$ be the place of $i$ in that order. Let $s'=\#\{i:\lambda_i\le s\}$ and $t'=\#\{i:\delta_i\le t\}$. Then $\lambda_i>s$ if and only if $i$ is not among the first $s'$ indices of the first order, and $\delta_i\le t$ if and only if $\pi''(i)\le t'$. So the minimum is
$\min_j(\Sigma_{\pi'}(s',j)+\Sigma_{\pi''}(j,t'))$, and with the product $\pi$ of $\pi'$ and $\pi''$ (here $N=q$) we get
\[ \Psi(s,t)=t'-\#\{\xi>s':\pi(\xi)\le t'\}. \]
We compute $\pi$ in $O((q+1)\log(q+2))$ time and put the pairs $(\xi,\pi(\xi))$ into a range tree. Then a value $\Psi(s,t)$ takes two binary searches for $s'$ and $t'$ and one count.

So for a crossing pair $K(s,t)$ is the larger one of two numbers~\eqref{eq:psi}, one from the node and one from the turned node, and each takes $\tO(1)$ time. We can read the new matrix in $\tO(1)$ time everywhere, and one node takes $\tO(\Lambda+1)$ time.

\begin{procedure}{Update of a node $\kappa$, for one pair of staircases. The children are updated already.}
\pl{0}{list the $\xi\in[s_0,s_1+1]$ with $\pi(\xi)\in[t_0,t_1+1]$ by halving; find each $\pi(\xi)$ by binary search}
\pl{0}{\textbf{if} $\kappa$ is an inner node and $[s_0,s_1]\times[t_0,t_1]$ contains a crossing pair:}
\pl{1.5}{find $k_1,\dots,k_q$ and $\lambda_1,\dots,\lambda_q$ from the matrix $C$ of the first child}
\pl{1.5}{\textbf{for} $j=1,\dots,q$: find $\delta_j$ by binary search with the matrix $D$ of the second child, and insert $(\delta_j,j)$ into the search tree}
\pl{1.5}{compute the product for $\Psi$ and its range tree; do lines 3 to 5 also for $k\le k_0$, in the turned node}
\pl{0}{\textbf{for} each listed $\xi$: find the new $\pi(\xi)$ by binary search. After that, take all old pairs that have changed out of the range tree, and then put in the new ones. The new $K(s,t)$ is}
\pl{1.5}{the old $K(s,t)$ if $(s,t)\notin[s_0,s_1]\times[t_0,t_1]$; otherwise $1$ or $0$ in a leaf, if $\cs$ is present or not;}
\pl{1.5}{in an inner node the new value of the first child if $\Gm'(t)_1\le d$, and of the second if $\Gm(s)_1\ge d$;}
\pl{1.5}{for a crossing pair the larger one of the maxima for $k\ge k_0$ and for $k\le k_0$, both by~\eqref{eq:psi}}
\end{procedure}

This proves \cref{lem:strip}.\qed

\section{Static scores from an antichain}\label{app:static}

We prove \cref{lem:static-scores}, for $r\ge1$; without a pivot there is nothing to do. The lemma is related to the multiple-source shortest paths of Klein~\cite{Klein05} in planar graphs: longest chains are longest paths in a grid, and the sources lie on one staircase. Let $p_1,\dots,p_r$ be the antichain, from south-east to north-west, and $\Pts$ the set of the $m$ points. We call the $p_i$ \emph{pivots}, and $i$ a \emph{source}. We replace every coordinate $j$ of a point by $4j$ and every coordinate $j$ of a vertex by $4j+2$. This does not change any of the relations $u<c$, $c\le v$ and $u\le v$ that define the scores. Now the pivots, the points $c$ and the vertices $c-(1,1)$ all have different positions and different keys, and $p_i\le c$ implies $p_i\le c-(1,1)$ for all points $c$. From now on, a vertex is any pair of integers. Let
$\sigma_i(u)=\ch(p_i,u)$ if $u\ge p_i$, and $-\infty$ otherwise.

\paragraph{A sparse grid.} We take a balanced binary search tree over all possible positions, the integers from $0$ to $4M+2$. Let $\operatorname{anc}(j)$ be the set of the nodes on the path from the root to $j$, with $j$ itself. The tree is not stored: $\operatorname{anc}(j)$ is computed by bisection of the interval $[0,4M+2]$, in $O(\log(n+U))$ time. The \emph{terminals} are the pivots, the points $c$, and the vertices $c-(1,1)$. Let $V$ be the set of all $(j',k)$ such that there is a terminal $(j,k)$ with $j'\in\operatorname{anc}(j)$. So $V$ has $O((m+r)\log(n+U))$ elements. For $u\in V$ let $W(u)$ be the next element of $V$ to the west of $u$ with the same key, and $\Sigma(u)$ the next one to the south with the same position, if they exist.

We store $V$ in an array, sorted by position and then by key. In this order $W(u)$ and $\Sigma(u)$ come before $u$, and so does $u-(1,1)$ if $u$ is a point. If $\Sigma(u)$ exists, it is the element directly before $u$. As the terminals have different keys, the elements of $V$ with the key of $u$ all come from one terminal $(j,k)$. So the position of $W(u)$ is the largest element of $\operatorname{anc}(j)$ below $u_1$. We note it when we make $V$, and later find the places of $W(u)$ and of $u-(1,1)$ in the array by binary search.

\begin{lemma}\label{lem:grid}
Let $u\in V$ and $u\ge p_i$. If $u=p_i$, then $\sigma_i(u)=0$. If $u$ is a point, then $\sigma_i(u)=\sigma_i(u-(1,1))+1$. Otherwise $\sigma_i(u)=\max(\sigma_i(W(u)),\sigma_i(\Sigma(u)))$, where a vertex that does not exist has the score $-\infty$. For any vertex $u\ge p_i$ whose position is in the search tree, $\sigma_i(u)$ is the largest $\sigma_i(j',k)$ over the positions $j'\le u_1$ in $\operatorname{anc}(u_1)$, where $k$ is the largest key $\le u_2$ with $(j',k)\in V$; positions $j'$ without such a $k$ are left out.
\end{lemma}
\begin{proof}
If $u$ is a point, no other point has its position or key, and $p_i\le u-(1,1)$. In the other cases ``$\ge$'' is clear. For ``$\le$'' take a longest chain from $p_i$ to $u$, and let $q=(q_1,q_2)\le u$ be its last point, or $q=p_i$ if it is empty. Then $q$ is a terminal. Let $j'$ be the last common ancestor of $q_1$ and $u_1$ in the search tree; so $q_1\le j'\le u_1$. We have $q'=(j',q_2)\in V$ and $q\le q'\le u$, and $\sigma_i(q')=\sigma_i(u)$. This proves the last claim. Now let $u\in V$ be neither a point
nor $p_i$. Then $u\ne q$, and there is a terminal $(j,u_2)$ with $u_1\in\operatorname{anc}(j)$. If $j'=u_1$ and $q_2<u_2$, then $\Sigma(u)$ exists and $q'\le\Sigma(u)$. If $j'=u_1$ and $q_2=u_2$, then $q_1<u_1$, and $q\in V$ gives $q\le W(u)$. If $j'<u_1$, then $j'\in\operatorname{anc}(u_1)\subseteq\operatorname{anc}(j)$, so $(j',u_2)\in V$ and $q\le(j',u_2)\le W(u)$.
\end{proof}

\paragraph{West or south.} Let $u\in V$ be neither a pivot nor a point. We say that the source $i$ \emph{prefers west} at $u$ if
\begin{enumerate}[label=(\roman*),nosep]
\item $W(u)$ exists and its position is at least that of $p_i$, and
\item $\Sigma(u)$ does not exist, or its key is less than that of $p_i$, or $\sigma_i(W(u))\ge\sigma_i(\Sigma(u))$.
\end{enumerate}
At a pivot or a point no source prefers west. This is also defined if $p_i\not\le u$. The two scores are compared only if $p_i\le W(u)$ and $p_i\le\Sigma(u)$: if (i) holds and the key of $\Sigma(u)$ is at least that of $p_i$, then $W(u)$ has the larger key $u_2$, and $\Sigma(u)$ has the larger position $u_1$.

\begin{lemma}\label{lem:side}
Let $u\in V$ be neither a pivot nor a point.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{side:mono} If $i$ prefers west at $u$, then so does every $i'>i$.
\item\label{side:link} Let $p_i\le u$. If $i$ prefers west at $u$, then $p_i\le W(u)$ and $\sigma_i(u)=\sigma_i(W(u))$. Otherwise $p_i\le\Sigma(u)$ and $\sigma_i(u)=\sigma_i(\Sigma(u))$.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{side:mono} The pivot $p_{i'}$ is further west and further north than $p_i$. So (i) holds for $i'$. Suppose that $\Sigma(u)$ exists and that its key is at least that of $p_{i'}$. Then it is also at least that of $p_i$, both pivots are $\le W(u)$ and $\le\Sigma(u)$, and $\sigma_i(W(u))\ge\sigma_i(\Sigma(u))$. By \cref{lem:cut-monge}, for the starts $p_i,p_{i'}$ and the ends $\Sigma(u),W(u)$, we get $\sigma_{i'}(W(u))\ge\sigma_{i'}(\Sigma(u))$.

\ref{side:link} As $W(u)$ has the key of $u$, (i) says that $W(u)$ exists and $p_i\le W(u)$. As $\Sigma(u)$ has the position of $u$, the first two cases of (ii) say that $\sigma_i(\Sigma(u))=-\infty$. So $i$ prefers west if and only if $\sigma_i(W(u))\ne-\infty$ and $\sigma_i(W(u))\ge\sigma_i(\Sigma(u))$. By \cref{lem:grid} the larger of the two scores is $\sigma_i(u)\ge0$, and the claim follows.
\end{proof}

So there is one place in the order of the sources where $u$ changes from $\Sigma(u)$ to $W(u)$. We could go from $u$ to $W(u)$ or $\Sigma(u)$, and from there on in the same way, until we reach $p_i$. These paths can be long. The recursion makes them short.

\paragraph{Recursion over the sources.} A \emph{reference} is a pair $(v,\lambda)$, where $v$ is an element of $V$ or the symbol $\emptyset$, and $\lambda\ge0$ is a number. Its \emph{value} for the source $i$ is $\sigma_i(v)+\lambda$, or $\lambda$ if $v=\emptyset$. We say that it \emph{stands for} $u$ at $i$ if its value is $\sigma_i(u)$ and $v=\emptyset$ or $p_i\le v$.

A node of the recursion belongs to an interval $I$ of sources. It gets a list $F$ of elements of $V$, in the order of the array. Each $u\in F$ comes with the position of $W(u)$, the key of $\Sigma(u)$ and two references, a western and a southern one. If $W(u)$ or $\Sigma(u)$ does not exist, this is noted instead of the position or the key. The references lead to elements of $F$ before $u$ or to $\emptyset$. A reference $(v,\lambda)$ in this node contains the \emph{place} of $v$ in the list $F$, a number. So what the node knows about $v$ is read in constant time. The following holds.
\begin{itemize}[nosep]
\item If $u$ is neither a pivot nor a point, then the western reference stands for $W(u)$ at all $i\in I$ with $p_i\le W(u)$, and the southern one for $\Sigma(u)$ at all $i\in I$ with $p_i\le\Sigma(u)$.
\item If $u$ is a pivot or a point, then the southern reference stands for $u$ at all $i\in I$ with $p_i\le u$.
\end{itemize}
At the top $I$ contains all sources, and $F=V$, so the places are those in the array. If $u$ is neither a pivot nor a point, the references are $(W(u),0)$ and $(\Sigma(u),0)$, or $(\emptyset,0)$ if the vertex does not exist. For a point $u$ the southern one is $(u-(1,1),1)$, by \cref{lem:grid}. For a pivot $u$ it is $(\emptyset,0)$: as the pivots form an antichain, $p_i\le u$ only for $u=p_i$. At a pivot or a point we note that there is no western neighbour, whether $W(u)$ exists or not. This note stays with $u$ in all nodes. With it, (i) is never true there, as it is never true at any other element without a western neighbour. Their western reference is $(\emptyset,0)$ and is never used. The two properties of the references and \cref{lem:side}\ref{side:link} give in every node, for all $u\in F$ and $i\in I$:
\begin{equation}\label{eq:stands}
\text{if $p_i\le u$, then the reference on the side that $i$ prefers at $u$ stands for $u$ at $i$.}
\end{equation}

Let $i_0$ be the middle source of $I$. The node makes a list $F^-$ for the sources of $I$ before $i_0$ and a list $F^+$ for those after $i_0$. It goes through $F$ \emph{once}, from the front, and computes three things for each $u\in F$: a number $s(u)$, which is $\sigma_{i_0}(u)$ if $p_{i_0}\le u$, a reference $e^-(u)$ into $F^-$ that stands for $u$ at all $i\in I$ with $i<i_0$ and $p_i\le u$, and a reference $e^+(u)$ into $F^+$ that does the same for $i>i_0$. When we come to $u$, all this is known for the elements before $u$, so for both references of $u$. We \emph{evaluate} a reference $(v,\lambda)$ as $s(v)+\lambda$, or as $\lambda$ if $v=\emptyset$. This is its value for $i_0$ if $v=\emptyset$ or $p_{i_0}\le v$, and otherwise a number without a meaning. And we can \emph{continue} $(v,\lambda)$ into $F^-$: if $e^-(v)=(v',\lambda')$, we take $(v',\lambda+\lambda')$. For the sources before $i_0$ this stands for everything for which $(v,\lambda)$ stands. In the same way we continue it into $F^+$ with $e^+(v)$. A reference to $\emptyset$ stays the same.

Now we test whether $i_0$ prefers west at $u$, by (i) and (ii). We know the position of $W(u)$, the key of $\Sigma(u)$ and, if they are needed, both scores. When we append $u$ to $F^-$ or $F^+$, its place there is the next one, so it is known from the present length of the list.
\begin{itemize}[nosep]
\item If $i_0$ prefers west at $u$, then $s(u)$ is the western reference, evaluated. By \cref{lem:side}\ref{side:mono} all sources after $i_0$ prefer west, too. So $e^+(u)$ is the western reference, continued into $F^+$, and $u$ is not needed there. We append $u$ to $F^-$, with both references continued into $F^-$, and set $e^-(u)=(u,0)$.
\item Otherwise $s(u)$ is the southern reference, evaluated, and no source before $i_0$ prefers west. So $e^-(u)$ is the southern reference, continued into $F^-$. We append $u$ to $F^+$, with both references continued into $F^+$, and set $e^+(u)=(u,0)$.
\end{itemize}
By \eqref{eq:stands} this is right. If $p_{i_0}\not\le u$, then the same rules give some number $s(u)$ without a meaning, but no result depends on it: a reference that stands for something at $i_0$ leads to $\emptyset$ or to a $v\ge p_{i_0}$. The node stores $s$, $e^-$ and $e^+$ in an array, by the places in $F$. Then the recursion goes on with $F^-$ and the sources of $I$ before $i_0$, and with $F^+$ and those after $i_0$, until there is no source left.

\emph{Time.} The middle source is in neither half. So there are $r$ nodes with sources on at most $\lfloor\log_2r\rfloor+1$ levels. A node takes constant time for each element of $F$: the references contain places, so nothing is searched. Every element of $F$ goes to exactly one of the two lists. So the lists of one level have at most $|V|$ elements together, and the recursion takes $O(|V|\log(r+1)+r)$ time. To make, sort and link $V$ takes $O(|V|\log(n+U))$ time. This is $\tO(m+r)$ together.

\paragraph{Reading.} Let first $u\in V$ and $u\ge p_i$. A binary search in the array finds the place of $u$. We begin at the top with the reference $(u,0)$. In a node with the middle source $i_0$ and with a reference $(v,\lambda)$, we are finished if $i=i_0$: then $\sigma_i(u)=s(v)+\lambda$. If $i\ne i_0$, we continue the reference into the list for the half that contains $i$, and go there. If we get to $\emptyset$, then $\sigma_i(u)=\lambda$. The search takes $O(\log(n+U))$ time and the way down $O(\log(r+1))$.

For any other vertex $u\ge p_i$ we use the last claim of \cref{lem:grid}. For each position $j'\le u_1$ in $\operatorname{anc}(u_1)$, a binary search finds the last element of $V$ that is not behind $(j',u_2)$ in the array. If it has the position $j'$ and is $\ge p_i$, we read its score, beginning with the place that we have just found. The largest of these scores is $\sigma_i(u)$. There are $O(\log(n+U))$ positions $j'$, so this takes $\tO(1)$ time.\qed

\section{Details of the formalisation}\label{app:formal}

\paragraph{Steps in the counted upper-bound programs.} The intended implementation uses a constant number of word operations per step. Every call of a recursive function and every array entry written costs a step. The charges of some basic routines (for ranges: sorting, binary search and the static structure of \cref{lem:static}) are written by hand. For these three a separate theorem shows that a count in which every call and every list entry pays for itself is at most $7$ times as large. In the theorems of \cref{tab:lean}, and in those that follow the text, some parameters are given to the program: $E$, unless it is $\lfloor\sqrt n\rfloor+1$, and in \cref{part:whole} $S$, $M$, $Q$ and a few more numbers that depend only on $n$, $U$ and $B$. In \cref{cor:growth} they are given for each $\ell$. For \cref{thm:cube,thm:cube-amortised,thm:space,cor:line,cor:indel,cor:single,cor:growth} there are also theorems for programs that compute them with counted steps (\lean{RangeLIS.PaperText.The}). Besides the input and the random bits, these get at most three natural numbers, which depend only on $B$, $\varepsilon$ and $a$. Not all exponents of the logarithms are explicit there.

\paragraph{The size of the numbers.} The theorems are about the state between two operations, after any number of them, for every outcome of the random bits.
\begin{itemize}[nosep]
\item \emph{\Cref{thm:worst}} (\lean{Corridor.Worst.stored_small}). The values of the array are only compared and copied, and we do not count them here. All other numbers in the finished snapshots are at most $2n+2$. The period is $E$. The share of the work for one assignment, and what is left of the work, are at most $(n+1)(\Phi_0+2)+2E+5$, where $\Phi_0$ is the $\Phi$ of \cref{thm:snapshot}, with the constant $149$. Two kinds of numbers are not bounded in $n$ and $E$. Positions of assignments are stored as they come, even if they are outside of the array. And the formal program stores numbers of periods, which are at most $t/E+2$ after $t$ assignments. The text avoids this (\cref{sec:worst}), and this small change is not formalised. So all these numbers have $O(\log n)$ bits if $E\le n+1$ and there are polynomially many assignments, with positions in the array.
\item \emph{\Cref{thm:space}} (\lean{CubeOuter.Words.stored_valid}, in the namespace \lean{DynLIS}). If all positions are in the array, all numbers have $O(\log(n+U))$ bits. Most of them are at most $256(n+U+2)$, and those inside the structures for short intervals and for legs at most $2^{30}(n+U+3)^4$. The budgets in \cref{sec:background} have at least $301$ bits, because their constants are so large.
\end{itemize}

\paragraph{Ranges: statements.} Assignments may empty a position. The theorems \lean{Headline.Corridor} and \lean{Headline.CorridorWorst} of \cref{tab:lean} count positions from $0$, and in them assignments outside the array change nothing in the array, but they count as assignments. The theorems \lean{thm_main}, \lean{thm_worst} and \lean{cor_line}, which follow the text (\cref{sec:formal}), count from $1$ and ask that all assignments are to positions in the array (\lean{B.InRange}); without this their programs would take position $0$ for position $1$. The final theorems contain the bounds with $\Phi$ for every $E$, the case $E=\lfloor\sqrt n\rfloor+1$, and those of \cref{cor:line} with one constant for all $0\le a\le1$. The constant $c=153$ comes from generous estimates. With it, $\Phi<n$ only for numbers $n$ with more than about $440{,}000$ binary digits. In the formal version of \cref{thm:worst} an assignment does $\lfloor(n+1)(\Phi_0+2)/E\rfloor+5$ steps of the work. This share comes from the bound of \cref{thm:snapshot}, with the constant $149$ and not $153$, and not from the real number of steps. In our runs with this share, for $n\le8$, one assignment did all the work for each new snapshot.

\paragraph{Ranges: differences between text and formal proof.}
The formal algorithm is that of the text, with small differences. The conversion of \cref{sec:conversion} tries every run of $\delta$ for every request, and some selectors are built twice. The estimates in \cref{lem:recursion} have explicit constants. The lower bounds of~\cite{Andersson26} are not part of this formalisation. The proof does not use \cref{rem:needed}, but its examples are Lean theorems, too.

\paragraph{Whole array: statements.} The formal theorems have two natural numbers in place of $B$, one for the number of assignments and one for the probability. Assignments cannot empty a position, although positions may be empty at the start; \cref{cor:empty} adds this.

\paragraph{Whole array: differences between text and formal proof.} This list is about the program of \lean{Headline.CubeTime} and \lean{Headline.CubeWorst}, and not about the programs of \lean{thm_cube_amortised_text} and \lean{thm_cube_text}, which follow the text. What is different there is listed at these two theorems in Lean. The formal program is a variant of the algorithm in the text. Its outer half, the chain of blocks, the windows and the search for the interval of change, works with values and rules for equal values. Its inner half, the strips and the legs, uses staircases, kernels and integer keys as in the text, with separate keys for the pivots. The differences are:
\begin{itemize}[nosep]
\item The product of two permutations is not taken from the literature (\cref{app:strip}). So the formal proof depends on no cited theorem.
\item In the first strip the intervals $H_i$ are found by a sweep over the sources. When $\cs$ lies in a strip $\nu_0\ge2$, the formal program asks at the next full column, as in the search (A) of \cref{sec:layer-event}.
\item In each round the walk first looks for a short window that contains the least best row and $q$, and uses a pivot only if there is none. Short windows have layers, too.
\item An event adds $2$ to the age of a copy, copies are replaced after $\lfloor S/4\rfloor$ local events, and $S=\max(5,\lfloor(n+3)^{1/3}\rfloor+1)$. In \lean{CubeTime} a block is built again before its copy can get too old.
\item There is a branch for jobs that are late (\cref{sec:background}). The log is a list that has to be turned around, which takes slightly more rounds.
\item The build of a strip selector copies the list of the pivots. So it takes $\tO(m_\nu+r+1)$ time for each strip, and not $\tO(m_\nu+1)$.
\end{itemize}

\paragraph{Tests.}
The formal programs can be run, and their answers were compared with brute force. With the constants of the text no answer was wrong, for arrays with at most $200$ positions and, in \cref{part:whole}, with far fewer random numbers than the theorem demands. This says little: for ranges, a program without the test at the other corners passed them, too, and for the whole array the pivots matter only for $n$ above about $800^3\approx5\cdot10^8$. So \cref{sec:certificates} was tested separately, where without any one of the conditions there were counterexamples, and the sampling was tested with smaller constants than $400$ and $800$. Before they had Lean proofs, the lemmas of \cref{part:whole} and the searches of \cref{sec:layer-event} were compared with brute force on small cases. The programs of \lean{thm_cube_amortised_text} and \lean{thm_cube_text}, which follow the procedures of the text (\cref{sec:formal}), were run as whole programs, too, the second one with a number in the place of its budget. With the constants of the text they were run for $n$ up to $4096$ and $1000$; in these runs no layer had a pivot. With small constants and $n$ up to $108$, layers, strips, bands, the walk and rebuilds occur, and all stored trees and tails were compared after every event. The legs and the static scores of one layer were also tested alone. No answer was wrong, and every planted error was noticed in some run. For $n=1000$ and $B=1$, one assignment of the program of \lean{Headline.CubeTime} takes about $2\cdot10^{11}$ steps, scaled up from a run with fewer random numbers, and recomputing takes about $10^4$. If they grew like $n^{1/3}$ and $n$, without logarithms, they would be equal at about $n=10^{14}$. This is a rough estimate for this program, and not a bound.
The test programs and logs are in the repository.

{\footnotesize\section{Symbols}\label{app:symbols}

Letters used in only one proof are left out. Many letters have one meaning in each part, or also a local one. So look first in the paragraph of the part that you read.

\smallskip\noindent\emph{Words with more than one meaning.}
\emph{Mask}: in \cref{part:ranges} the function $T'-T$ of one edit. In \cref{part:lower} a random choice of lists or entries that are kept.\;
\emph{Layer}: a sampled antichain in \cref{part:whole}; in \cref{part:lower} the $Z$ runs at one occurrence of a height in a segment's sequence $1,\ldots,C,C,\ldots,1$.\;
\emph{Word}: a sequence of heights (\cref{sec:prelim}), but a ``machine word'', or a number of words, is about memory.\;
\emph{Period}: the time from one rebuilding of everything to the next, $E$ assignments in \cref{part:ranges} and $2M$ in \cref{thm:space}.\;
$\tO$: hides factors polylogarithmic in $n$ in the introduction, for values polynomial in $n$, in $n+U$ in \cref{part:whole}.

\smallskip\noindent\emph{Common.} $T_w(x,z)$, $T$: transfer of a word, start $x$, end $z$.\; $\omega$, $\sigma$, $g$: weights, scores, maxima (winners).\; $\up$, $\dn$: the higher and the lower of two states.\; $U$, $Y$: bound for the values, bound for the keys.

\smallskip\noindent\emph{\Cref{part:whole}.} $B$, $C$: exponents in \cref{thm:cube}.\; $S$, $M$, $n'$: about $n^{1/3}$; $S^2$; number of blocks.\; $f_k$, $f$, $\fo$: profile at boundary $k$, before and after a block.\; $\Pts$, $\Pts_0$: points now and at the build.\; $\Keys$: keys of all points since the build.\; $\cs=(\js,\ks)$: point that appears or disappears.\; $u\le v$, $\ch(u,v)$: vertices, longest chain.\; $\Gm$, $\Gm(s)$: staircase, its vertex $s$.\; $K(s,t)$, $\pi$, $\xi$: scores, kernel, step.\; $r_0(t)$, $r_1(t)$: ends of the rows that gain.\; $\Delta(s,t)$, $\mathcal X$: change of $K$, steps whose column changes.\; $D$, $W$: scale, window $(\alpha,\beta]$.\; $\beta_j$, $g$: cuts of the keys for one scale, number of the intervals between them.\; $m_W$, $P_D$: points in $W$, range of ranks.\; $\chi_q$, $Q$: random numbers, how many.\; $p_i$, $r$: pivots of a layer, how many.\; $r_{\mathrm{all}}$, $g_{\mathrm{short}}$: all pivots and all short windows of a copy, only in $\op{Walk}$.\; $a_i$, $b_i$, $w_i$: first leg, second leg, weight of $p_i$.\; $H_p$: columns where the second leg of $p$ changes.\; $\lambda(z)$, $\rho(z)$: least and greatest best row at $z$.\; $J$: columns where $\fo$ changes.\; $\Lambda$: length of the chain in \cref{sec:cube-windows}, largest side rank in \cref{sec:strips}, bound for the length of a strip in \cref{lem:strip}.\; $\Gm_\nu$, $g$, $\nu_0$: staircases, number of strips between them (in \cref{sec:legs}), changed strip.\; $m$, $N$: in \cref{sec:legs} the points of the window at the build, $M+Y$.\; $\kappa$, $\theta_\kappa(i)$: node of a tree, its switch for the source $i$.\; $d_\nu(i,s)$, $H_i$: score from $p_i$ to $\Gm_\nu(s)$, its change.\; $u(t)$: next full column.\; $\Sigma_\pi(s,t)$: number of $\xi>s$ with $\pi(\xi)\le t$, in \cref{app:strip}.\; $V$, $W(u)$, $\Sigma(u)$: sparse grid, next element to the west and to the south, in \cref{app:static}.

\par\smallskip\noindent\emph{\Cref{part:lower}.} This part has its own notation, and its letters have nothing to do with those of the other parts.\; $n$: dimension of the matrix in OMv, \emph{not} the length of the array.\; $N$, $X$: length of the array, the array.\; $a$, $b$, $P$, $\eta$: exponents, preprocessing, error in the exponent.\; $M$, $v$: Boolean matrix and vector.\; There are $A$ candidate lists, $B$ real columns per list and $C$ rows of $M$. List $i$ has $w+(C-1)i$ entries including padding. The proof of \cref{gl:thm} uses $(A,B,C)=(d,d^2,d)$.\; $(i,r)$, $j$: column and row of $M$.\; $\ell=r+ij$, $w$: line, number of lines.\; $P_{j,\ell}$: whether line $\ell$ has a hit in row $j$.\; $S=2C+1$, $z(i,r)$, $Z$: shift from list to list, bin of a candidate, number of bins.\; $q$: offset of a candidate with $v_{i,r}=1$.\; $W_t$, $p_j$, $g_j$: entries in a run of height $t$, entries of an end in a bin, number of layers of height at least $j$.\; $R_j$, $H_j$: bonus of a segment, target length.

\smallskip\noindent\emph{\Cref{part:ranges}.} $\Lg$, $\lgg$, $\Phi$: about $\log n$ and $\log\log n$; $2^{c\lfloor\sqrt{\Lg\,\lgg}\rfloor}$.\; $E$, $e$: period, number of different positions assigned since the snapshot.\; $K$, $J$: degree, level below root.\; $v$, $w_v$, $w_v^+$: node, its word, the word behind it.\; $C$, $C^0$, $\Delta$: transfer now, before, difference.\; $B$: snapshot transfer of $w_v^+$.\; $d$, $\mu$, $h^*$: number of edits, mask, extra row.\; $X\times Z$, $y$, $\delta$: box and data of a request.\; $g$, $g^0$, $\free$: value now, before, free value.\; $T_t$, $P_t$, $\gamma_t$: child $t$, the first $t$ children, $P_t-P_t^0$.\; $p,p',q,q'$: paths in the present and in the snapshot.\; $u_j$, $N$, $H$: undecided per edit, items, runs.

\par\smallskip\noindent\emph{\Cref{sec:indel}.} $\bot$: a value below all others.\; $N$: number of positions of the array with gaps.\; $s$, $C_j$: positions of a leaf, capacity of a node of height $j$, in \cref{lem:gaps}.\; $k$, $h$, $r$: slots of a node without the two spare ones, height of the tree, moves of a node for one insertion, in \cref{lem:sweeps}.\; $F_i$, $C_i$, $\tau_i$: records that fill a node of height $i$, bound for its records, bound for the insertions during one of its sweeps, in \cref{lem:sweeps}.\; $m$, $\ell$: present number of places, and $\max(1,m)$ or $\max(n,m)$ at the last build.
\par}
\end{document}